\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,array}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{vextendsingle}{23D0}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{hatwide}{0302}
  \pdfglyphtounicode{tildewide}{0303}
\fi
\hypersetup{pdfauthor={Haibo Lu},pdfsubject={Local control of real analytic systems},pdftitle={Small-Time Local Controllability in Dimension Three: Reachable-Ball Bounds and Finite-Jet Determination}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\lbase}{\lambda_{\mathrm{base}}}
\newcommand{\Khor}{K_{\mathrm{hor}}}
\newcommand{\Lcov}{L_{\mathrm{cov}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\hor}{\mathrm{hor}}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Ran}{\mathbb R_{\mathrm{an}}}

\newcommand{\high}{O_{\infty}}
\newcommand{\pr}{\operatorname{pr}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Lip}{Lip}

\begin{document}
\title[Reachable-ball bounds and finite-jet determination in dimension three]{Small-Time Local Controllability in Dimension Three: Reachable-Ball Bounds and Finite-Jet Determination}
\author[Haibo Lu]{Haibo Lu\\\normalfont\itshape\NoCaseChange{Shanghai Institute of Technology}}
\begin{abstract}
We prove that if a real analytic control-affine system in
dimension three is small-time locally controllable at a drift
equilibrium, then the points reachable in time at most $T$
contain a ball of radius $cT^p$ about that equilibrium for
all sufficiently small $T>0$, with fixed $c,p>0$. Controls
are measurable with values in a fixed finite-dimensional
cube. Consequently, local controllability in small time
persists under analytic perturbations preserving the Taylor
polynomials of all fields through a system-dependent order.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Does small-time local controllability imply a power bound
on the size of a reachable neighborhood? Does it persist when
a finite Taylor jet is fixed? We address these questions
\cite[Conjectures 1.1 and 1.2]{Jaf} for real analytic fields
$X=(X_0,\ldots,X_m)$ near $0\in\R^3$, with $m$ finite, in
\begin{equation}\label{eq:sys}
 \dot q=X_0(q)+\sum_{j=1}^m u_j X_j(q),\qquad
 X_0(0)=0,\qquad q(0)=0 .
\end{equation}
Controls on $[0,\tau]$ are arbitrary measurable maps to
$[-1,1]^m$. Solutions are absolutely continuous and satisfy
\eqref{eq:sys} almost everywhere. Uniform local bounds on
the fields and their first derivatives give existence and
uniqueness for a common short time, so we work with germs.

\begin{definition}\label{def:stlc}
Write $R_X(T)$ for the set of endpoints $q(\tau)$ with
$0\le\tau\le T$. We say that $X$ is \emph{small-time locally
controllable} (STLC) at zero if
$0\in\operatorname{int}_{\R^3}R_X(T)$ for every sufficiently
small $T>0$.
\end{definition}

We may wait at zero with $u=0$. For two such systems with
the same input dimension write
\begin{equation}\label{eq:jets}
 j^N_0Y=j^N_0X
 \quad\Longleftrightarrow\quad
 D^\alpha Y_j(0)=D^\alpha X_j(0)
 \quad(0\le j\le m,\ |\alpha|\le N).
\end{equation}
We prove the power bound under STLC and deduce persistence.

\begin{theorem}\label{thm:main}
Let $X$ be a system as in \eqref{eq:sys} which is STLC at zero.
\begin{enumerate}
\item There exist $c_0,p_0,T_0>0$ depending on $X$ such that
\begin{equation}\label{eq:power}
 B(0,c_0 T^{p_0})\subset R_X(T)\qquad(0<T<T_0).
\end{equation}
\item Consequently there exists a positive integer $N=N(X)$
such that for every real analytic control-affine germ $Y$ on
$\R^3$ with the same input dimension and control cube,
\begin{equation}\label{eq:persistence}
 j^N_0Y=j^N_0X\quad\Longrightarrow\quad
 \exists\, T_Y>0\quad\forall\,0<T<T_Y,\quad
 0\in\operatorname{int} R_Y(T).
\end{equation}
\end{enumerate}
\end{theorem}

The control reaching a point in \eqref{eq:power} may depend
on the point and on $T$. In \eqref{eq:persistence}, $N$ is
chosen before $Y$, whereas $T_Y$ may depend on $Y$.
In particular the Taylor polynomial system itself is STLC.
The theorem gives no finite test for failure of STLC.

\subsection*{The two questions}
Bianchini and Stefani \cite[pp.~15, 17]{BS} formulated the
finite-order question for finite families of fields with a
prescribed travel time. Agrachev \cite[\S\S1.1--1.2]{Agr}
asked both questions for finite concatenations in time less
than $T$, distinguishing them from the problem of bounding the
number of switches independently of $T$. Petrov's planar
criterion \cite[Definition 2 and p.~963]{Pet} concerns steering
\emph{to} the origin with finitely many control values.
In the measurable model of \eqref{eq:sys}, two preprints of
Jin \cite[Theorem 1]{JinBall}, \cite[Theorem 1]{JinJet}
give negative answers to both questions in dimension five,
for the same polynomial system with two inputs.

Jafarpour \cite[Assumption 1 and Theorem 7.1]{Jaf}
proved that a power bound of integer order transfers to systems
with matching jets of that order, assuming both systems are
complete for piecewise constant controls. We prove the implication
for germs, allowing a larger order. For systems with matching
jets a fixed family of flows still covers a ball on one
side of a plane. A single subsequent control maps that region
over a ball about zero (Proposition~\ref{prop:transfer}).

\subsection*{Three difficulties in the ball estimate}
The difficulty arises when analytic endpoint curves give both
signs in a plane but only one sign transverse to it.
If \eqref{eq:power} fails, we construct two ordered graphs
over the plane by minimizing terminal heights with a time cost
$\lambda$, in opposite time directions. Where their gap is small
compared with $\lambda$, both graphs satisfy a differential
inequality. Along a trajectory to the negative vertical axis
the height would have to lie between the graphs up to an error
$O(T\lambda)$. Decreasing $\lambda$ to zero for this very
trajectory excludes the entire open half-axis.

\paragraph{\textbf{A common initial height.}}
To control winding, we allow a minimizing path to restart on
a ray. The height prescribed there must keep the graphs ordered
and make restarting cheaper even after an arbitrarily short return.
If no such height existed, tests on the ray would give returns
closing to every finite order. We obtain exact loops on a band
and use their variations to recover a \emph{single} differential
equation for the initial height. Its convergent solution
contradicts the failure of the tests
(Sections~\ref{sec:heights}--\ref{sec:loops}).

\paragraph{\textbf{One finite choice for all small costs.}}
Each minimum uses a finite list of fields. Failure for every
fixed list and every fixed set of price factors would give
minimizers repeating all the fields of a sublist arbitrarily
often. Independent variation of the prices gives a lower
bound for the second variation on a subspace of bounded
codimension. Together with a bound on crossings of plane
arcs this limits repetition even when transverse velocities
tend to zero. Section~\ref{sub:budget} specifies which bounds
must be independent of the list.

\paragraph{\textbf{A vanishing leading coefficient.}}
During a radial passage the radius can decrease by a factor
tending to zero. An error smaller than the common leading
term at entry can still exceed the whole comparison at exit.
We recover the first term of each field separately and vary the
path while restoring the radius at every intermediate step.
A second variation restricts increases of the leading
coefficient. A cheaper path using three earlier positions
bounds how far apart these increases can occur
(Lemmas~\ref{lem:radial-second} and~\ref{lem:replace}).

\paragraph{\textbf{Organization.}}
Part~\ref{part:directions} reduces Theorem~\ref{thm:main}
to the two differential inequalities in Proposition~\ref{prop:graphs}.
Part~\ref{part:ray} orders the graphs and constructs their initial
data. Part~\ref{part:prices} derives the repetitions and their
geometric and variational constraints.
Part~\ref{part:ordered} bounds repetitions on short intervals.
Part~\ref{part:sectors} treats motion near an axis and reduces
the remaining case to two different power scales.
Part~\ref{part:unbalanced} compares the two ends of each radial
passage and returns to a fixed pair of graphs.

\paragraph{\textbf{Conventions and notation.}}
We use Euclidean norms, open balls, row covectors and
$[V,W]=DW\,V-DV\,W$. Neighborhoods may be reduced.
For eventually positive quantities, $a\lesssim b$ means
$a=O(b)$, $a\ll b$ means $a=o(b)$ and $a\asymp b$ means
$a\lesssim b$ and $b\lesssim a$. We use the same comparisons
for nonnegative quantities against a positive scale.
One-sided germs in a scalar parameter are taken at $0^+$
unless otherwise specified.

\tableofcontents

\part{The reduction to a comparison of two graphs}\label{part:directions}
\section{A plane of leading displacements}\label{sec:directions}

We construct a one-sided region of reachable points. It will
serve both to prove \eqref{eq:persistence} and to restrict the
possible returns to zero if \eqref{eq:power} fails.

Write $V_i$ for the fields $X_0+\sum \sigma_j X_j$ at the vertices
$\sigma\in\{-1,1\}^m$, keeping their labels even in case of equality.
At almost every time
\[
 X_0+\sum_j u_jX_j=\sum_\sigma\theta_\sigma V_\sigma,\qquad
 \theta_\sigma=2^{-m}\prod_j(1+\sigma_j u_j).
\]
The weights are measurable, nonnegative and sum to one.
Conversely, any measurable convex weights give an admissible
control $u=\sum_\sigma\theta_\sigma\sigma$. A \emph{word} is
a finite list of labels. Its flow applies the corresponding
fields successively for nonnegative durations.

A fixed measurable control of duration
$\tau$ has local flow $\Phi$ satisfying, uniformly in the control,
\begin{equation}\label{eq:flow}
 \begin{split}
 \Phi(q+h)&=\Phi(q)+h+O(\tau |h|),\\
 \Phi^{-1}(\Phi(q)+h)&=q+h+O(\tau |h|).
 \end{split}
\end{equation}
Both maps have first derivative $I+O(\tau)$ and second derivative
$O(\tau)$ on a fixed smaller neighborhood. These estimates follow
from the integral equations for the flow and its first two
derivatives, also in reverse time.

\subsection{The cone from analytic times}
We record the first nonzero displacements of words with
analytic durations.

\begin{definition}\label{def:cone}
Let $\mathcal C$ consist of zero and all nonzero vectors $v$ for
which a fixed word from zero has endpoint
\begin{equation}\label{eq:leading}
 s^k v+O(s^{k+1}),\qquad k\in\N,\quad k\ge1 ,
\end{equation}
with all durations analytic at $s=0$, zero there and nonnegative for
small $s>0$.
\end{definition}

This set is a convex cone. Indeed, for finitely many such words
take a common multiple $k_*$ of the orders $k_i$ and substitute
$\theta_i^{1/k_i}s^{k_*/k_i}$ for the $i$-th parameter, with
$\theta_i>0$. The initial-state derivatives of the flows are
$I+O(s)$, so the concatenation has leading expression
$s^{k_*}\sum_i\theta_i v_i+O(s^{k_*+1})$. This calculation is analytic
also in $\theta$ near any fixed positive vector. A word with
zero coefficient can be omitted. The space
\[
 H=\operatorname{span}\{X_j(0):1\le j\le m\}
\]
lies in $\mathcal C$ since the initial vertex velocities
come in opposite pairs and span $H$. In rank zero every field
vanishes at zero. In rank three we already have all directions,
and in rank two we have a plane. In rank one we seek a line
in the quotient by $H$.

\begin{lemma}\label{lem:plane}
If $X$ is STLC and $\dim H=1$, there is a plane $H'$ with
$H\subset H'\subset\mathcal C$.
\end{lemma}

Write $(x,w)\in\R\times\R^2$ with $H$ the $x$-axis.
We describe the finite list of transverse displacements from
Appendix~\ref{sub:rankone}.
When opposite initial velocities give orbit graphs differing
first by $c x^d$, the two orders of the outward and return
legs give $c,(-1)^{d+1}c$ by \eqref{eq:pairterm}.
Let $D$ be the maximum contact order, possibly infinite.
Along a pair attaining $D$, insert a field vanishing at zero
for time $\sqrt{|x|}$. A first transverse term $b x^e$ with
$e<D$ gives $b,(-1)^e b$ by \eqref{eq:slowterm}.

An empty list gives a common invariant curve. Otherwise, if
the list generates no line, a linear functional $\ell$ is
strictly positive on it. For finite $D$ subtracting a multiple
of $x^D$ from the straightened transverse coordinate separates
the two sets of order-$D$ coefficients. Write $S$ for the
integral of the sizes of the separated velocities with their
control weights, and $r=\max|x|$. By \eqref{eq:sepint},
\[
 r^D/D\le\int_0^\tau |x|^{D-1}|\dot x|\dd t
       \le C S+C\tau r^D,\qquad
 \ell w(\tau)\ge\gamma S-C\tau(S+r^D).
\]
Absorbing $C\tau r^D$ gives $\ell w(\tau)\ge0$ for every short
measurable control. For $D=\infty$ the second bound holds
without its $r^D$ term. On $x=0$ all changes of $w$ are trivial,
contradicting STLC in both cases.

\subsection{A one-sided ball}
In coordinates $(P,z)\in\R^2\times\R$ we can correct the
horizontal component alone or, with one more direction, cover
a whole region.

\begin{proposition}\label{prop:half}
Suppose $\{z=0\}\subset\mathcal C$. There are integers $\Khor,\Lcov\ge1$
depending only on $X$ and the coordinates such that for each
fixed $A>0$ and all sufficiently small $d>0$ the following hold.
\begin{enumerate}
\item From each $|q|\le Ad$ the horizontal projection can be
moved to any prescribed $|P|\le Ad$ by a word of duration
$O(d^{1/\Khor})$ with change of height $O(d^{1+1/\Khor})$.
\item If also $e_z\in\mathcal C$, every point in the region
\begin{equation}\label{eq:slab}
 |P|\le Ad,\qquad d/2\le z\le 3d/2
\end{equation}
is the endpoint of a word from zero of duration $O(d^{1/\Lcov})$.
For every system $Y$ with $j^{\Lcov}_0Y=j^{\Lcov}_0X$, the same assertion
holds for its vertex fields with the same exponent.
\end{enumerate}
The lengths of the words are bounded independently of $d$.
The threshold in (2) may depend on $Y$.
\end{proposition}

\begin{proof}
\noindent\textbf{(1)} Use \eqref{eq:leading} for the four directions
$\pm e_1,\pm e_2$ in the plane, with common order $\Khor$. Take
coefficients $B+\theta_j,B$ for each pair, where $B>2A+3$,
$|\theta_j|\le 2A+1$. The flow $F_{s,\theta}$ has
\begin{equation}\label{eq:corr}
 F_{s,\theta}(q)=q+s^{\Khor}(\theta,0)+O(s^{\Khor+1}+s|q|).
\end{equation}
With $d=s^{\Khor}$ the horizontal increment divided by $d$ is
$\theta+O(s)$ uniformly. For a target increment $d\zeta$ with $|\zeta|\le2A$, write
$e_s(\theta)$ for the error in the normalized increment.
The continuous map $\theta\mapsto\zeta-e_s(\theta)$ takes the
parameter box into itself for small $s$. A fixed point exists
by Brouwer's theorem and gives exactly the required increment.
The height estimate follows from \eqref{eq:corr}.
The same estimate holds for the inverse flows with leading
increment $-\theta$.

\smallskip
\noindent\textbf{(2)} Combine the four horizontal directions and $e_z$ at common order
$\Lcov$, with coefficients as in (1) and an additional coefficient
$\theta_3\in[1/4,2]$. The endpoint divided by $s^{\Lcov}$ is
$(\theta_1,\theta_2,\theta_3)+O(s)$. Run the same durations on $Y$ with matching $\Lcov$-jets.
Both trajectories stay in $|q|=O_Y(s)$ for time $O(s)$.
The fields differ there by $O_Y(s^{\Lcov+1})$, so Gronwall's
inequality gives an endpoint error $O_Y(s^{\Lcov+2})$.
For each $Y$ the normalized maps thus converge to the identity
uniformly on the parameter box. The normalized targets in \eqref{eq:slab} have distance at
least $1/4$ from the boundary of the parameter box. The same
fixed point argument therefore gives \eqref{eq:slab} with
$d=s^{\Lcov}$. All durations were fixed as functions
of the parameters before changing the fields.
\end{proof}

We next justify the extra hypothesis in (2).
If $X$ is STLC, uniqueness excludes $H=0$. By
Lemma~\ref{lem:plane} and $H\subset\mathcal C$, we may choose
the horizontal plane in $\mathcal C$ to contain $H$ when
$\dim H\le2$. When $H=\R^3$ any plane will do.

\begin{lemma}\label{lem:transverse}
If $X$ is STLC and $\{z=0\}\subset\mathcal C$, we may choose
the sign of $z$ so that $e_z\in\mathcal C$.
\end{lemma}

Indeed the endpoint map of some word has rank three in
the durations. Otherwise all fields are tangent to a common
lower-dimensional manifold through zero. Inverse flows enter
only in this rank argument. A nonzero analytic minor remains
nonzero somewhere in every small positive duration box.
After horizontal correction by \eqref{eq:corr}, the height
cannot vanish identically since the two correction parameters
contribute rank at most two. See Appendix~\ref{sub:fullrank}
for the orders of the durations.

The linear horizontal coordinates may be changed by an invertible
linear map and a shear $P\mapsto P+v z$. Indeed,
\eqref{eq:slab} then requires only a change in $A$, and
\eqref{eq:corr} retains its form after a linear change in $\theta$.

\subsection{From a centered ball to finite jets}
Suppose a control of duration $\tau=o(1)$ has flow $\Phi$ with
$\Phi(0)=-(w,d)+e$, $|w|\le Cd$ and $|e|=o(d)$ as $d\downarrow0$.
In \eqref{eq:flow} put $h=q-\Phi(0)$. Uniformly for $|q|\le d/4$,
\begin{equation}\label{eq:preimage}
 \Phi^{-1}(q)=(w,d)+q+O(|e|+\tau d).
\end{equation}
The horizontal norm is at most $(C+1/4)d+o(d)$ and the height
lies between $3d/4-o(d)$ and $5d/4+o(d)$. Thus all preimages
lie in \eqref{eq:slab} for $A=C+1$. In any system admitting
the coverage in Proposition~\ref{prop:half}\textup{(2)}, we may
reach each preimage first and then use the same control for
every target.

\begin{proposition}\label{prop:transfer}
If \eqref{eq:power} holds for $X$, choose a plane in
$\mathcal C$ and orient $z$ as in Lemma~\ref{lem:transverse}. Then any integer
$N>\max\{p_0,\Lcov\}$ suffices in \eqref{eq:persistence},
where $\Lcov$ is the covering order in Proposition~\ref{prop:half}.
\end{proposition}

\begin{proof}
The estimate \eqref{eq:power} implies STLC, so by
Lemmas~\ref{lem:plane} and~\ref{lem:transverse} we can apply
Proposition~\ref{prop:half}(2). Work in its coordinates,
adjusting $c_0$ if necessary. Fix $N$ as stated, and let
$Y$ satisfy \eqref{eq:jets}. For each small $T>0$ put $d=T^N$.
Since $d<c_0(T/2)^{p_0}$, there is a measurable control
of duration $\tau\le T/2$ ending at $-d e_z$ for $X$.
Fix this control and write $\Phi$ for its flow for $Y$.
Both paths from zero stay in $|q|\le C_Y T$.
By \eqref{eq:jets} the difference of the controlled velocities
at the same state is $O_Y(|q|^{N+1})$, uniformly in the control.
Hence $\Phi(0)=-d e_z+O_Y(T^{N+2})$ by Gronwall's inequality.
With $w=0$, \eqref{eq:preimage} gives
\begin{equation}\label{eq:inverse-ball}
 \sup_{|q|\le d/4}|\Phi^{-1}(q)-d e_z-q|
 \le C_Y(T^{N+2}+Td)=o_Y(d).
\end{equation}
Since $N>\Lcov$, the covering in
Proposition~\ref{prop:half}\textup{(2)} holds for $Y$ itself.
Taking $A=1$ in the preimage argument gives
\[
 C_Y T^{N/\Lcov}+\tau\le T,\qquad B(0,T^N/4)\subset R_Y(T)
\]
for all sufficiently small $T$, since $N/\Lcov>1$.
Returning to the original linear coordinates costs only a
fixed factor in the radius.
\end{proof}

If $\mathcal C=\R^3$, we may use all six signed coordinate
directions at one common order $k$. The construction of
\eqref{eq:corr} in three coordinates gives a ball of radius
$d$ from zero in time at most $C d^{1/k}$ for every small $d$.
Taking $d=(T/C)^k$ gives \eqref{eq:power}. In the remaining
case $\dim H\le2$ and all vertex fields have zero vertical
component at zero.

\section{A comparison that excludes the negative axis}\label{sec:comparison}

Write $V_j=(A_j,B_j)$ in plane and height components.
For a graph $z=G(P)$, the derivative of $z-G(P)$ along $V_j$
on the graph, at a point of differentiability, is
\begin{equation}\label{eq:res}
 R_j(G)(P)=B_j(P,G(P))-dG(P)A_j(P,G(P)).
\end{equation}
A lower bound for $R_j$ controls the height from below
along a forward path and from above when integrated backward
from a prescribed endpoint. We use a different graph in each
direction and need the bounds only where the graphs are close.

\begin{proposition}\label{prop:graphs}
Suppose that $B_j(0)=0$ for all vertex fields,
$\mathcal C$ contains $\{z\ge0\}$, and \eqref{eq:power} fails.
After a fixed shear $P\mapsto P+zv$ there are $b,c,C>0$ and
functions $U_\lambda,D_\lambda$, jointly continuous in
$(P,\lambda)$ for $|P|<c$ and $0<\lambda<c$, with
\[
 \Lip_P U_\lambda,\ \Lip_P D_\lambda\le b,\qquad
 U_\lambda(0)=D_\lambda(0)=0,\qquad
 e_\lambda:=U_\lambda-D_\lambda\ge0.
\]
For each $0<\lambda<c$, almost everywhere on
$\{|P|<c,\ e_\lambda(P)<c\lambda\}$ we have
\begin{equation}\label{eq:reslow}
 R_j(U_\lambda),\, R_j(D_\lambda)\ge-C\lambda
                   \qquad\text{for every } j .
\end{equation}
\end{proposition}

We prove Proposition~\ref{prop:graphs} in
Sections~\ref{sec:scales}--\ref{sec:sorting}. First we show
why it suffices. The exceptional null set in \eqref{eq:reslow}
may contain the entire projection of a trajectory.

\begin{lemma}\label{lem:meas}
If the functions in the conclusion of Proposition~\ref{prop:graphs}
exist, no trajectory of \eqref{eq:sys} from zero of sufficiently
small duration reaches the open negative vertical axis in the
chosen coordinates.
\end{lemma}

\begin{proof}
Suppose there is such a trajectory $(P(t),z(t))$ of duration $T$ and put
$E(\lambda)=\max_{[0,T]}e_\lambda(P(t))$. Joint continuity
and compactness of $[0,T]$ give continuity at each positive
$\lambda<c$. Also $E(\lambda)\le 2b\max|P(t)|\le C_0 T$. Suppose first
that $E(\lambda)\le c\lambda/2$. For $T$ small the projected
trajectory is compactly contained in the open set in the
hypothesis. We prove there that
\begin{equation}\label{eq:close}
 z(t)-U_\lambda(P(t))\ge-C' T\lambda,\qquad
 z(t)-D_\lambda(P(t))\le C' T\lambda .
\end{equation}

For fixed $\lambda$ convolve either graph with a smooth
nonnegative mollifier of support radius $\delta$ and integral
one. Write $G_\delta$ for the result. For small enough $\delta$
on the projected trajectory,
\[
 B_j(P,G_\delta(P))-dG_\delta(P) A_j(P,G_\delta(P))
        \ge-C\lambda-C_1\delta .
\]
Indeed the Lipschitz function $G$ is absolutely continuous
on coordinate lines. By Fubini its weak derivatives agree with
the corresponding components of $dG$ almost everywhere.
Thus $dG_\delta$ is the average of $dG$ with the same kernel.
Using $|dG|\le b$, the cost of replacing the field arguments
in that average by $(P,G_\delta(P))$ is $O(\delta)$. The estimate holds for all convex
combinations at each point. Use the weights of Section~\ref{sec:directions} for the given control.
For $y=z-G_\delta(P)$ the mean value formula in height gives
almost everywhere
\[
 \dot y\ge a(t)y-C\lambda-C_1\delta,\qquad |a(t)|\le C_2 .
\]
The constants depend only on $C$, the fixed fields and $b$.
With $a_*(t)=\int_0^t a(v)\dd v$ we have
\[
 e^{-a_*(t_2)}y(t_2)-e^{-a_*(t_1)}y(t_1)
 \ge -e^{C_2 T}(C\lambda+C_1\delta)(t_2-t_1),
 \qquad t_1\le t_2 .
\]
For $U_\lambda$ take $t_1=0$ and use $y(0)=O(\delta)$.
For $D_\lambda$ take $t_2=T$ and use $y(T)\le O(\delta)$,
since $P(T)=0$ and $z(T)<0$. Sending $\delta$ to zero
gives \eqref{eq:close}.

Fix $\lambda_0\in(0,c)$. Choose the upper bound on $T$
independently of the trajectory so that $C_0T<c\lambda_0/2$
and $2C'T<c/2$. For the given trajectory the set
\[
 \{\lambda\in(0,\lambda_0]: E(\lambda)\le c\lambda/2\}
\]
contains $\lambda_0$ and is relatively closed by continuity.
At each of its points \eqref{eq:close} gives the strict
improvement $E(\lambda)\le 2C'T\lambda<c\lambda/2$. Hence
the set is relatively open as well and equals $(0,\lambda_0]$.
For this same trajectory, $P(T)=0$ and $U_\lambda(0)=0$
give $z(T)\ge-C'T\lambda$ throughout the interval. Letting
$\lambda\downarrow0$ yields $z(T)\ge0$, a contradiction.
No value of either graph at $\lambda=0$ is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:graphs}]
\textup{(1)} Let $X$ be STLC. If \eqref{eq:power} fails,
then $\mathcal C\ne\R^3$ by Section~\ref{sec:directions}.
By Lemmas~\ref{lem:plane} and~\ref{lem:transverse} we have
a horizontal plane in $\mathcal C$ containing $H$ and an
$e_z\in\mathcal C$. Convexity gives the upper half-space.
Thus Proposition~\ref{prop:graphs} applies. In its fixed
coordinates Lemma~\ref{lem:meas} excludes the same open
half-axis from $R_X(T)$ for every sufficiently small $T$.
This contradicts STLC, which is invariant under the shear.
The negation ruled out is failure of the whole assertion
\eqref{eq:power}, including its quantifier over all small times.

\textup{(2)} Proposition~\ref{prop:transfer} gives
\eqref{eq:persistence} with $N$ chosen from $X$ alone.
\end{proof}

\section{Comparison on intermediate scales}\label{sec:scales}

To prove Proposition~\ref{prop:graphs} we restrict returns
to zero. Since invertible linear changes preserve the power
estimate, we first make the fixed shear of
Section~\ref{sec:prices}.
Since \eqref{eq:power} fails, for each $n$ we can choose an
arbitrarily small time violating the inclusion with exponent $n$
and constant one. Thus there are $T_n\downarrow0$ such that
\begin{equation}\label{eq:badtime}
 B(0,T_n^n)\not\subset R_X(T_n).
\end{equation}

\subsection{Returns with additional increments}
Write $r_n=T_n^{\sqrt n}$. For all fixed $a,b>0$,
\begin{equation}\label{eq:scales}
 r_n^a=o(T_n),\qquad T_n^n=o(r_n^b).
\end{equation}
Both estimates persist on subsequences and after replacing $r_n$
by any $s_n$ with $c r_n^A\le s_n\le C r_n^{1/A}$ for fixed
$A\ge1$ and $c,C>0$.

\begin{definition}\label{def:comp}
A positive increment is an additional displacement $(w,d)$ with
$d\ge0$ and $|w|\le C d$ for a fixed $C$. We allow jumps or
integrable added velocities with values in the same cone. Their
mass is the total added height. A compensated path follows
\eqref{eq:sys} with such increments, and may also have specified
errors measured in total variation. Countably many successive
pieces of finite total duration and variation can be joined at
their limiting points.
\end{definition}

We will always measure the increments in the fixed linear coordinates.
Any fixed horizontal shear is allowed by increasing $C$. We may also
describe a path in reverse time with height negated. The fields then
become $-D\iota\, V_i\circ\iota$ with $\iota(P,z)=(P,-z)$.
Returning to the original convention preserves positivity of the
increments.

We record how to remove increments in any fixed coordinates.
Write $q$ for the path with cumulative added displacement
$A(t)$, including errors, and $q^0$ for the path with the same
initial state and the same control coefficients but no increments.
Let $F_t$ be the common time-dependent field and
$L=\int\Lip(F_t)\dd t\le1$ on the neighborhood in use. Then
\begin{equation}\label{eq:strip}
 q^0(t)-q(t)=-A(t)+O\big(L\operatorname{Var} A\big).
\end{equation}
Indeed, adding $A(t)$ to the left side gives
$\int_0^t(F_v(q^0(v))-F_v(q(v)))\dd v$.
Gronwall's inequality gives $\sup|q^0-q|\le e^L\operatorname{Var} A$
and substitution gives \eqref{eq:strip}. We count an initial jump
in the variation. The formula holds on every prefix, including
limits of countably many pieces with summable variation.

\begin{lemma}\label{lem:prohibit}
On no subsequence in \eqref{eq:scales} is there a compensated
return from zero to zero with duration $O(r_n^a)$, mass
$r_n^b\lesssim M_n\lesssim r_n^a$ and error $o(M_n)$, for any
fixed $a,b>0$ and $C$.
\end{lemma}

\begin{proof}
Let $(w_n,M_n)$ be the sum of the positive increments. Their
total variation is $O(M_n)$ and $|w_n|\le CM_n$.
Since $L=O(r_n^a)$, the original control has flow $\Phi_n$
satisfying $\Phi_n(0)=-(w_n,M_n)+o(M_n)$ by \eqref{eq:strip}.
Thus \eqref{eq:preimage} places all preimages of
$B(0,M_n/8)$ in \eqref{eq:slab} for $d=M_n$, $A=C+1$.
By Proposition~\ref{prop:half}(2) we can reach each in time
$O(M_n^{1/\Lcov})$ and then apply the original control. The total
time is $o(T_n)$ and $M_n/8>T_n^n$ for large $n$, contradicting
\eqref{eq:badtime}.
\end{proof}

In particular, if the time and mass have positive-power upper
bounds and the errors have size $O(r_n^k)$ for any fixed $k>0$,
the mass is $O(r_n^k)$. Otherwise the lemma applies to a
subsequence. If the path stays near zero, with endpoints zero,
an upper bound on its mass also follows from the duration and
total error by integrating the height equation. This reasoning
does not require the controls to depend regularly on $r_n$.

\subsection{Finite-dimensional choices}
Only finite families of tests will require definability.
We work in $\Ran$, the real field with restricted analytic
functions, allowing real parameters. Its definable sets and
maps are the globally subanalytic ones.

The expansion by restricted analytic functions and powers in
a subfield $K\subset\R$ is o-minimal and admits analytic cell
decomposition \cite[\S1 and Facts 3.1(1)]{DM}. We take $K=\Q$,
since rational powers on the positive half-line are semialgebraic.
Thus a definable family of subsets of the line has uniformly
bounded numbers of components. We take decompositions compatible
with finitely many sets and maps, analytic on each cell.
Quantification, suprema and differentiation where defined
preserve definability. Successive selections from graphs
and intervals give a definable point in each nonempty fiber.
In particular, a failure arbitrarily close to a limit can be
witnessed on a definable arc by imposing a variable upper bound
on the distance.

Here is the form of preparation we use
\cite[Definitions 3.4, 3.6, 3.8, Proposition 3.10 and Remarks
3.5, 3.12]{CCMRS}.
For finitely many definable functions of $(x,y)$, $y$ scalar,
one can use a finite cell decomposition with a center
$\gamma(x)$ outside each open fiber. On such a cell each
function is zero or has the form
\begin{equation}\label{eq:prep}
 A(x)|y-\gamma(x)|^\alpha
 U\big((c_j(x))_j,(b_i(x)|y-\gamma(x)|^{\alpha_i})_i\big)
\end{equation}
with rational powers, analytic definable base functions on the
base cell, bounded arguments of the unit $U$, and $U$ analytic
and bounded away from zero on a neighborhood of their compact
closure. We use the multiplicative subanalytic assertion of
Remark 3.12. On the last interval of a fiber unbounded above,
the center is zero by Definition 3.4(3), since otherwise
$|y/\gamma(x)|$ would be bounded. The arguments depending
on $y$ are then expressed using $(a(x)/y)^{1/d}$ with a positive
integer $d$. Graph cells are handled on the base.

In particular a definable function of $r>0$ has a convergent
Laurent--Puiseux expansion at zero. We call a convergent series
in $r^{1/d}$ with at most finitely many negative powers a
Puiseux germ. Conversely every such germ is definable on a small
interval. For a nonzero germ $f$ the order $\ord f$ is the
leading exponent. Termwise differentiation gives
\begin{equation}\label{eq:euler}
 r f'(r)=(\ord f+o(1)) f(r),\qquad
 r^j f^{(j)}(r)=O_j(|f(r)|).
\end{equation}
An identically zero germ has order $+\infty$.

We will need uniform information about the exponents even when
the radius of convergence depends on parameters.
\begin{lemma}\label{lem:parameters}
For a finite list of definable functions $f(r,x)$ there is a
common denominator for all the Puiseux expansions as
$r\downarrow0$ at fixed $x$. On an open box of parameters one
can pass to a smaller open box on which the expansions have
analytic coefficients and, after multiplication by a fixed
power of $r$, are analytic in $r^{1/d}$ and $x$ locally up
to $r=0$. In the case of a single parameter $x>0$ tending to zero
all coefficients are analytic on one common interval
$0<x<x_0$. For a nonzero germ the order takes only finitely many
values as $x$ varies.
\end{lemma}

\begin{proof}
Extend the functions by zero outside their domains. Apply
\eqref{eq:prep} with last variable $y=1/r$. For fixed $x$ the
final unbounded cell gives a power of $r$ times an analytic
function of base arguments and $(a(x)r)^{1/d}$. Take a common
multiple of the finitely many denominators. On open parameter
cells the arguments independent of $r$ are analytic and the
expansion is locally convergent also in the parameters. In one
parameter the same final cell applies on an interval ending at
zero. The order of each nonzero germ is a definable function
of the parameters by the limit of $rf_r/f$. Its values are
rational, so its image is finite.
\end{proof}

For a definable $f$, including a definable supremum, a bound
$f(r_n)=O(r_n^k)$ on a subsequence holds on a whole small
interval by the leading term. For a fixed finite family of
flows we may therefore select a violating arc and test it at
$r_n$ in Lemma~\ref{lem:prohibit}. Strictly positive gains have
power lower bounds. Supplementary paths used to close a return
need only exist at each parameter with the required power bounds.
We never assume the full reachable set definable.

Also, on a compact definable set, if $f,g$ are continuous and
definable and $g=0$ wherever $f=0$, then
\begin{equation}\label{eq:loj}
 |g|\le C |f|^\delta
\end{equation}
for some $\delta>0$. Indeed $\max_{|f|\le t}|g|$, taken as zero
for the empty set, tends to zero and is definable. This proves
the assertion by the one-variable expansion.

\part{The two minima and their initial data}\label{part:ray}
\section{Comparisons on a transverse ray}\label{sec:ray}

We seek heights along a plane arc such that short returns to
the arc cannot lower the height appreciably relative to the
prescribed values. Charging for time will then exclude these
returns from minimizing paths.

We call a field \emph{fast} if it is nonzero at zero and \emph{slow}
if it vanishes there. Its axis, in the fast case, is the germ of
the unoriented space orbit through zero. If two fast vertex fields
have opposite initial directions and the same axis, a half of this
axis can be traversed both ways. For now suppose
\begin{equation}\label{eq:noaxis}
 \text{fast vertex fields of opposite initial directions
 have distinct axes}.
\end{equation}
Take linear coordinates $(x,y)$ in the plane so that $x=0$ is
transverse to all fast vertex fields at zero. There are two more
genericity requirements on this line. For each pair $V_i,V_j$ of
fast fields we consider the functions
\begin{equation}\label{eq:generic}
 V_i\wedge V_j,\qquad \det(V_i,V_j,[V_i,V_j]).
\end{equation}
Whenever one of them is a nonzero germ, its restriction to the
plane $x=0$ in space must be a nonzero germ. To see that this
is possible, take a nonzero scalar component, one nonzero coefficient
in its expansion in $z$, and the lowest homogeneous part of that
coefficient in the horizontal variables. Only finitely many
directions are excluded. The ray will be $x=0,\ y=r>0$, with
horizontal position denoted by $P_r=(0,r)$.

\subsection{Finite-dimensional families of tests}
We fix the types and number of pieces, allowing continuous
parameters on compact sets. The tests include short comparisons
involving slow fields. They also apply to opposite fields
sharing an axis.

A nonnegative combination of vertex fields, with bounded
coefficients, is allowed at the cost of a bounded change in
duration. Indeed we use the sum of the coefficients as time
density, omitting intervals of zero motion. This follows also by
factoring the absolutely continuous path through the nondecreasing
integral of the density. We use this convention for positive
analytic multiples and for analytic fields given by fixed convex
combinations. All such choices below are from finite lists.

\begin{definition}\label{def:tests}
Choose a positive number $a$ and a finite bound on the number of
pieces. The following data specify a family of tests.
\begin{enumerate}
\item For each time direction take a compact definable set of
pairs $(q,h)$ with $h\ge0$, including $(0,0)$. Each $q$ can be
reached from zero in that direction in time at most $C h$.
In reverse time we negate height. These sets are called the
\emph{sources}. They are restricted as needed by upper bounds
on $h$.
\item Ordinary pieces are flows of vertex fields for nonnegative
times. Extra pieces, if used, have on $0\le u\le1$ the form
\begin{equation}\label{eq:profiles}
 \frac{dq}{du}=l\left(
 \sum_j B_j(\xi,u)^2 W_j(q)
 +\rho^2 |Q|\sum_i A_i(\xi,u)^2 E_i(q)\right).
\end{equation}
Here $Q$ is the state at the start of the piece, $l\ge0$ its
duration parameter, $|\rho|\le1$ and $\xi$ belongs to a compact
box. The $W_j$ are slow and the $E_i$ fast, chosen as above.
The functions $A_i,B_j$ are analytic on a neighborhood of the
parameter box times $[0,1]$. There are finitely many such
formulas. We include the ordinary flow of any slow field on the
list by a constant profile. The prescribed fields and profiles
can be used in reverse time with height negated, also with
profile parameter $1-u$.
\item Jumps $(v,d)$ with $d\ge a|v|$ are allowed. The sum of
ordinary times, duration parameters $l$, jump norms and source
bounds $h$ used in a test is denoted by $\tau$. A final increment
described below is excluded from this sum.
\end{enumerate}
The lists include empty words and zero durations. We take the
bound on the number of pieces at least as large as required for
the horizontal corrections in Proposition~\ref{prop:half}(1),
in either time direction.
\end{definition}

Let $F(r)$ be a Puiseux germ tending to zero, with $F(0)=0$.
A test from radius $p$ to radius $q$ starts at $(P_p,F(p))$
and has target $(P_q,F(q))$. At a zero radius one may substitute
a source. At a zero final radius the target is the initial state
of the corresponding return to zero, with the sign of height
restored. We allow either direction of computation. In a reverse
calculation the two radii are exchanged, $F$ is replaced by
$-F$, and all the rules are applied in the reversed system.
The symbols $p,q$ always refer to the original order. If in
the chosen calculation the endpoint before final correction is
$(P,Z)$ and the target is $(P_*,Z_*)$, define
\begin{equation}\label{eq:gain}
 J=Z_*-Z-a|P-P_*|,\qquad R=\max(p,q).
\end{equation}
Whenever $J>0$, the test gives a path joining the required points
exactly with positive increments, including $J$ units of extra
height after paying for the horizontal correction. In original
time the same is true of a test computed in reverse order.

Here and below all times are bounded by sufficiently small
constants. In \eqref{eq:profiles} one has
\begin{equation}\label{eq:mixedbounds}
 |q(u)-Q|\le C l |Q|,\qquad |q'(u)|\le C l |q(u)|.
\end{equation}
The endpoint as a function of $Q$ is the identity plus a function
of Lipschitz constant $O(l)$. Indeed one can first replace
$\rho^2|Q|$ by an independent coefficient $b^2$. The resulting
map is analytic, and its derivative with respect to the coefficient
is $O(l)$. Substitution preserves the stated estimate since
$Q\mapsto |Q|$ is Lipschitz. This proves definability of all
finite tests, including points inside each piece.
Upon reversal of an already specified path we keep the value
of the coefficient and reverse the profile. This gives an
admissible motion after a change of time. Its stored coefficient
need not satisfy the same cap at the new initial state.

We first dispose of tests whose two ends are sources, including
the case of opposite fields sharing an axis.
\begin{equation}\label{eq:two-sources}
 p=q=0,\quad \tau\ \text{sufficiently small}
          \quad\Longrightarrow\quad J\le0 .
\end{equation}
Otherwise we can choose a test with $J>0$ definably for each
small upper bound $r$ on $\tau$. The gain has a positive power
lower bound. Joining the two source paths gives a compensated
return of duration $O(r)$ with no error. Its mass is at least
$J$ and is $O(r)$ by the height equation. Taking $r=r_n$
contradicts Lemma~\ref{lem:prohibit}.

For tests involving a positive radius we seek either a single
height with no gain or a range of heights with controlled gain
per unit time.

\begin{proposition}\label{prop:ray}
Under the hypotheses of Proposition~\ref{prop:graphs},
assume \eqref{eq:noaxis}. For any fixed data in
Definition~\ref{def:tests}, on sufficiently small ranges of
$R,\tau$ one of the following holds.
\begin{enumerate}
\item There is a Puiseux germ $F=o(r)$ for which all tests have
$J\le0$.
\item There are a Puiseux germ $F=o(r)$, a rational $h>1$ and
$d>0$ such that for every $F_\theta=F+\theta r^h$,
$0\le\theta\le d$, every test with $J>0$ satisfies
\begin{equation}\label{eq:neutral}
 p,q>0,\qquad |p-q|\le C\tau R,\qquad J\le C\tau R^h .
\end{equation}
\end{enumerate}
\end{proposition}

The factor $\tau$ in \eqref{eq:neutral} allows comparison
with the charge saved by deleting a prefix, even when that
prefix is extremely short. We use the proposition first in
Section~\ref{sec:prices} and prove it in
Sections~\ref{sec:heights} and~\ref{sec:loops}, with the detailed estimates in
Appendices~\ref{app:classes}--\ref{app:loopdiff}.

\section{Two graphs obtained by charging for time}\label{sec:prices}

Assuming Proposition~\ref{prop:ray}, we now construct ordered
graphs and prove that their minimizing paths cannot return
to the prescribed arc when the gap is sufficiently small.

\subsection{Data and order of choice}
We fix coordinates and horizontal penalties before choosing the
lists and tests. The tests determine the initial points. Time
prices come last.

We allow a generic linear shear $P\mapsto P+zv$ of our
original plane coordinates, leaving height unchanged. Use it
before choosing the coordinates of Section~\ref{sec:ray}.
In addition to all vertex fields, include among the slow
fields for comparisons a constant convex combination of
each pair of fast fields with opposite initial directions,
chosen to vanish at zero. For each fast field $E$ and every
field $W$ on these lists we require the following. In a flow
box of $E$ with transverse first integrals $Y,Z$, where
$dY(0)e_z=0$ and $dZ(0)=dz$, the order of $WY$ on the axis
of $E$ is the order of the pair $(WY,WZ)$ there.
Here $e_z$ denotes the vertical vector in the sheared coordinates.
This choice is possible simultaneously. Along the axis take the
class of $W$ modulo $E$, identifying the quotients analytically
with a fixed two-dimensional space. Its first nonzero coefficient
is well defined up to the induced change of basis at zero and
a scalar from the choice of axis parameter. The requirement
says that this coefficient is not parallel to the class of
the chosen vertical vector. There are only finitely many
proper affine subspaces of shear parameters to avoid. A zero
class along the whole axis requires no choice. We take
\eqref{eq:badtime} in the resulting coordinates.

Fix finite lists of flow boxes for all pairs under consideration,
including the interchanged fields and the reversed systems. We
also permit any prescribed finite list of analytic plane
projections $\pi$ taking zero to zero, with $D_P\pi(0)$ invertible.
For the crossing count we use the projections with $D\pi(0)e_z=0$.
The others serve only on lifted arcs in Section~\ref{sec:orientation}.
Choose $b>0$ small in terms of the fixed coordinate changes
and bounds at zero specified there. Take $0<a<b/4$ sufficiently
small for \eqref{eq:exins} and \eqref{eq:largetrans}.
These choices do not depend on the lists of positions or
the time prices.

For each time direction fix a finite ordered list of positions.
At each position prescribe one vertex field, allowing any
nonnegative duration, including zero. For each such pair of
lists choose the following data of Definition~\ref{def:tests}
before setting prices.
\begin{itemize}
\item The sources include zero, the outgoing half of every fast
axis, and all source comparisons of
Propositions~\ref{prop:fs}, \ref{prop:independent}
and~\ref{prop:parallel}, with their final flows. We use
both directions with their own signs of height.
The fixed height bounds there may be chosen large
in terms of the coordinate changes.
\item Include the fixed families of \eqref{eq:profiles} that
realize the short insertions \eqref{eq:su} for the applicable pairs, with a prescribed
small error ratio. Include also the individual slow flows. Allow enough pieces for a prefix
of one word, an insertion of at most three pieces, a suffix
of a second word and a return word, also for their truncations.
Ordinary flows of a vertex field include partial segments.
\end{itemize}
Part~\ref{part:sources} constructs these finite families
independently of the arc to be tested.
The path reaching a source need not be a word on either
list. Its time bound enters $\tau$ in Definition~\ref{def:tests},
while only durations at listed positions will incur charges.

We call the chosen plane arc, including zero, the \emph{cut}.
Under \eqref{eq:noaxis} it is the ray $P_r$. Otherwise take
the projection of a common half-axis traversable both ways,
write $P_r$ for its point at distance $r$ from zero and $F_0(r)$
for the actual height there. The following choices specify the
two starting heights and the common height used for comparison.
In the last row take $0<\chi<\omega<\theta<d$.
\begin{equation}\label{eq:initial-table}
\begin{array}{l|cccc}
 &G_+ &G_c&G_-&w(r)\\ \hline
 \text{common half-axis}&F_0&F_0&F_0&0\\
 \text{Proposition~\ref{prop:ray}(1)}& F&F&F&0\\
 \text{Proposition~\ref{prop:ray}(2)}& F_\theta&F_\omega&F_\chi&r^h
\end{array}
\end{equation}
In addition to sources, forward words may start at
$(P_r,G_+(r))$ and reverse words at $(P_r,-G_-(r))$ in their
own coordinates. In the first row these are already sources,
so \eqref{eq:two-sources} applies to all comparisons.
In the two ray cases the prescribed starting points need not
be reachable from zero.

Choose small fixed upper bounds on the source parameters $h$
of Definition~\ref{def:tests}, the radii of the cut, and the
total duration of each word. They give compact definable sets
of choices and can be small enough to apply all the tests
just described. We allow also additional short comparisons
within these bounds, choosing the upper bounds for the individual
parts strictly inside the ranges of the tests.

\subsection{The gap between the graphs}
Let $\Lambda_i>0$ be the price at position $i$, separately in
each direction, and write $t_i$ for its duration. Denote
by $\mathcal T$ all the data just chosen, including the two
lists, the bounds and the initial sets. For a fixed vector
$\rho^0$ with one factor $\rho_i^0\ge1$ per position of the two
lists, put $\Lambda_i=\lambda\rho_i^0$, $\lambda>0$.
For forward and reverse words minimize, in their respective
coordinates,
\begin{equation}\label{eq:min}
 Z_*+b|P-P_*|+\sum_i\Lambda_i t_i ,
\end{equation}
where $(P_*,Z_*)$ is the true endpoint of the word from its
chosen initial point. This minimum is attained by compactness.
Denote the resulting functions by
$U_\lambda$ and $-D_\lambda$, respectively, and put
$e_\lambda=U_\lambda-D_\lambda$. They are definable, and
$U_\lambda,D_\lambda$ have Lipschitz constant at most $b$
in $P$. For fixed $\rho^0$ the slopes of the affine functions of
$\lambda$ being minimized are bounded by the duration bound
times $\max_i\rho_i^0$. Thus both graphs are jointly continuous
in $(P,\lambda)$. For $V_j=(A_j,B_j)$ the reversed field in our
convention is $(-A_j(P,-z),B_j(P,-z))$. In particular
\[
 R^{\rm rev}_j(-D_\lambda)
  = B_j(P,D_\lambda)-dD_\lambda\,A_j(P,D_\lambda)
  = R_j(D_\lambda).
\]
Thus we may exchange the two minimizations in studying
\eqref{eq:reslow}. For the comparison below assign radius zero to any source,
including a point on the common half-axis. This convention
sets its weight $w$ to zero. We still use the true source
position to compute the endpoint in \eqref{eq:min}.

\begin{lemma}\label{lem:gap}
At the same $P$ take any pair of forward and reverse candidates.
Write $\Delta Z$ for the forward endpoint height minus the height
of the reverse endpoint expressed in forward coordinates, $l$
for the sum of the horizontal distances of these endpoints to
$P$, and $r,s$ for the two initial radii. Then
\begin{equation}\label{eq:gap}
 \Delta Z+b l\ge c(l+w(r)+w(s)).
\end{equation}
Consequently for minimizers in both directions,
\begin{equation}\label{eq:gapprice}
 2b|P|\ge e_\lambda(P)\ge
 c(l+w(r)+w(s))+\sum_{\text{both words}}\Lambda_i t_i .
\end{equation}
Also $U_\lambda(0)=D_\lambda(0)=0$.
\end{lemma}

\begin{proof}
In forward time start the first word at its source or at height
$G_c(r)$, then follow the second word in the direction of
return, using the durations already specified. At the end
compare with the return source or with height $G_c(s)$.
Let $t$ be the sum of durations of the words. Since the return
flow differs from the identity by a function of Lipschitz
constant $O(t)$, and the same holds for the forward flow,
the gain \eqref{eq:gain} satisfies
\begin{equation}\label{eq:gaptest}
 J\ge-\Delta Z-a l+c_1(w(r)+w(s))-
          C t\big(|\Delta Z|+l+w(r)+w(s)\big).
\end{equation}
Here $c_1>0$ may be taken as the smaller of
$\theta-\omega,\omega-\chi$ in the interval case. Indeed the
horizontal difference at the join is at most $l$. A vertical
change at either end is transmitted with its original sign
up to the indicated error.

For two positive cut radii the upper bound for $J$ is
$C t\max(w(r),w(s))$, since the test uses only the words.
For a zero radius $J\le0$. Choosing $t$ small and $a<b/4$,
we obtain
$\Delta Z+C t|\Delta Z|\ge -b l/2+c_2(w(r)+w(s))$
with $c_2>0$. Separating the two signs of $\Delta Z$ gives
\eqref{eq:gap}. Adding the charges gives the lower bound in
\eqref{eq:gapprice}. For the other bound take zero and empty
words for both candidates. At zero each minimum is at most
zero, so both are zero.
\end{proof}

\subsection{Restarting on the cut}\label{sub:restart}
Consider minimizers for which $P\to0$, $\lambda\downarrow0$,
$e_\lambda(P)=o(\lambda)$ and $\Lambda_i\ge\lambda$.
The factors may vary. By \eqref{eq:gapprice} both durations
are $o(1)$, so the duration constraints are slack.
Both endpoints tend to zero since the graphs vanish there
and have common Lipschitz bound $b$. Hence both words tend
uniformly to zero. We claim that after any positive elapsed
time the projected path of either word avoids the cut.

In forward coordinates suppose the word meets it at radius
$v$ after time $t'>0$. If the height falls short of $G_+(v)$
by $\alpha>0$, the prefix has positive gain. By
\eqref{eq:two-sources} and Proposition~\ref{prop:ray} only
the last row of \eqref{eq:initial-table} with both radii
positive is possible. The prefix test then has budget exactly
$t'$. By \eqref{eq:neutral}, $v\le2r$, and by \eqref{eq:gapprice},
\begin{equation}\label{eq:restart}
 \alpha\le C t' r^h=o(\lambda t').
\end{equation}
Restart at $(P_v,G_+(v))$, keeping the positions of the suffix
and shortening the interrupted position if necessary. This
starting point is available since $v\to0$. By \eqref{eq:flow}
the increase in the terminal height plus the horizontal penalty
is at most $(1+o(1))\alpha$. If there was no shortfall,
restart only lowers the initial height or keeps it fixed.
The horizontal change at the endpoint is then $o(1)$ times the
height decrease and the terminal cost cannot increase.
In either case we save at least $\lambda t'$ in charges, a
strict improvement. In reverse time we use $-G_-$ in the same
argument.

It follows that a continuous polar angle at positive elapsed
times has range of length at most $3\pi$. Indeed, after subtracting
the angle of the cut at the current radius, the range has length
at most $2\pi$, and the angle of the cut oscillates by $o(1)$.

\section{Finding the initial heights on the cut}\label{sec:heights}
To prove Proposition~\ref{prop:ray}, fix the tests of
Definition~\ref{def:tests} under \eqref{eq:noaxis}. We first
compare radii whose relative difference is large compared
with the time, then bound the gain per unit time for nearby radii.

\subsection{Directions of travel on Puiseux germs}
For $R=r>0$ and smaller radius $sr$ with $0\le s<1$ set
\[
 Q_F(r,s)=\frac{F(r)-F(sr)}{1-s},\qquad
 \psi_k(s)=\frac{1-s^k}{1-s},\qquad \psi_k(1)=k .
\]
We extend $Q_F$ to $s=1$ by $rF'(r)$. For $k>0$,
$\min(1,k)\le\psi_k\le\max(1,k)$. A leading term $c r^k$ of $F$
gives
\begin{equation}\label{eq:qlead}
 Q_F(r,s)=c r^k\psi_k(s)+o(r^k)
\end{equation}
uniformly in $s$, by using the derivative for $s\ge1/2$.
For $k\ge1$ the functions $\psi_k$ are Lipschitz with constant
at most $C(1+k)^2$, by the difference quotient or its integral
representation on $s\ge1/2$.

\begin{definition}\label{def:classes}
Call $F$ \emph{upper} if there are tests with $p=sr,\ q=r$,
$J>0$, and
\begin{equation}\label{eq:rapid}
 0<r<\eps,\qquad \tau\le\eps(1-s)
\end{equation}
for arbitrarily small $\eps>0$. Call it \emph{lower} if the same
holds with $p=r,\ q=sr$. Call a germ in neither class neutral.
\end{definition}

The next lemma expresses both conditions using a single height as
argument, even when tests are computed from the smaller radius.

\begin{lemma}\label{lem:thresholds}
There are bounded definable functions $T_\eps(r,s,z)$ and
$S_\eps(r,s,z)$ on the ranges $0<r<\eps$, $0\le s<1$ and a fixed
small interval in $z$, with Lipschitz constants in $z$ bounded by
$C\eps$. As $\eps$ increases, $T_\eps$ is nonincreasing and
$S_\eps$ nondecreasing. Subject to \eqref{eq:rapid}, existence
of a test of positive gain at these two radii is equivalent to
\begin{align}
 Q_F(r,s)&>T_\eps(r,s,F(r)) &&\text{outward},\label{eq:Tout}\\
 Q_F(r,s)&<S_\eps(r,s,F(r)) &&\text{inward}.\label{eq:Sin}
\end{align}
An upper germ satisfies \eqref{eq:Tout} for some $s$ at every
sufficiently small $r$ for each fixed small $\eps$. The analogous
assertion holds for a lower germ.
\end{lemma}

In \eqref{eq:gain} the dependence on the initial height
after subtracting its identity contribution has Lipschitz
constant $O(\tau)$. Hence division by $1-s$ costs only
$O(\eps)$ in \eqref{eq:rapid}. For tests starting at the
smaller radius one solves the contraction \eqref{eq:qcontract}
to use the height at $r$ alone. Appendix~\ref{app:classes}
gives the proof and the following consequences for the
eventual order of germs.

\begin{lemma}\label{lem:marked}
For each upper germ $U$ there are compensated paths from zero to
$(P_r,U(r))$ for all small $r>0$, with duration and mass bounded
above by $C r^a$ and mass at least $c r^b$ for some $a,b>0$.
Lower germs give such paths back to zero. The two classes are
disjoint. The upper class is upward closed and the lower class
downward closed. Membership in either class persists under
changes of sufficiently high order. For some rational $\beta>1$
the germs $r^\beta,-r^\beta$ are upper and lower, respectively.
\end{lemma}

Along an upper test chosen definably,
$1-s\asymp r^\alpha$ and $\tau=O(r^\gamma)$ with
$\gamma>\alpha\ge0$. Iterating towards zero gives a total
time bounded by $C\int_0^r v^{\gamma-\alpha-1}\dd v$.
The gain on the outermost step gives a power lower bound on the mass.
An upper and a lower test at the same germ would thus give
a return forbidden by Lemma~\ref{lem:prohibit}.

\subsection{Gain per unit time at a neutral germ}
Here we drop the restriction on $\tau/(1-s)$.
We show that one neutral germ suffices for the entire comparison.

\begin{lemma}\label{lem:neutral}
If there is a neutral germ, Proposition~\ref{prop:ray} holds.
\end{lemma}

The proof in Appendix~\ref{app:classes} considers the supremum
of $J_+/\tau$ at comparable radii in \eqref{eq:rate}. If it
vanishes, we have the single height. Otherwise let $h$ be
its order. An interval of neutral coefficients of $r^h$
gives \eqref{eq:neutral}, since changing the coefficient
changes the gain by $O(\tau R^h)$. If there were only one
such coefficient, one could bracket the neutral germ by
upper and lower germs differing by $O(r^{h+\delta})$ for
some $\delta>0$. Repeated tests at comparable radii give
mass at least $c r^{h+\gamma+l}$ in time $O(r^l)$ with
$0<\gamma+l<\delta$ and $l>0$. The two bracketing paths
would close this return with error negligible compared to
the mass.

\subsection{Contact and the limiting series}\label{sub:contact-step}
Suppose there is no neutral germ. For lower $D$ and upper
$U$ the order of contact is $\ord(U-D)$, since $D<U$ by
Lemma~\ref{lem:marked}. The thresholds
\eqref{eq:Tout}--\eqref{eq:Sin} have the following consequence.

\begin{proposition}\label{prop:cut}
If every Puiseux germ tending to zero is upper or lower,
the contact orders of pairs $D,U$ with $D$ lower and $U$
upper are unbounded. The common truncations of pairs with
arbitrarily high contact determine a formal sum $H$ with rational
exponents at least $\beta$ and only finitely many terms below
each bound. No Puiseux germ has all these truncations.
\end{proposition}

To see why moving ratios matter, suppose the supremum of the
contact orders is finite, say $\lambda$. By
Lemma~\ref{lem:accum} the common terms $c_jr^{k_j}$ have
exponents $k_j$ increasing to $\lambda$. At a fixed ratio $s_0$ the
coefficient at a suitable $k_j$ outside the denominator
lattice of the prepared functions differs by
$c_j(\psi_{k_j}(s_0)-\alpha)$, with $|\alpha|\le 1/4$.
This is nonzero since $k_j>1$. Lemma~\ref{lem:fixedratio}
gives a bound below $\lambda$ on the possible order of
agreement. The ratio in a test, however, can move with $r$.

The proof in Appendix~\ref{sec:cut} first confines the
near-equality set \eqref{eq:ratioset} to finitely many components
with $|s-s_j(\eps)|=O_\eps(r^\delta)$, $\delta>0$ independent
of $\eps$. Choose a lower germ $D_b$ in a pair of contact
$k_b>\lambda-\delta$. For a lower germ $D$ strictly inside
that pair, replacing $s$ by $s_j(\eps)$ in the secant of
$D-D_b$ costs $O_\eps(r^{k_b+\delta})$. We can therefore
apply Lemma~\ref{lem:fixedratio} a second time, now to the
infimum of $T_\eps-Q_{D_b}$ on each component. This rules
out the finite supremum.

We use $H$ through its finite truncations
$P_N=\sum_{\sigma\le N}H_\sigma r^\sigma$.
An approximant through $N$ means a Puiseux germ $P$ with
$P-P_N=o(r^N)$. In particular we can choose pairs $D_N,U_N$
of such approximants by Proposition~\ref{prop:cut}.

For a fixed definable family, the orders of its nonzero
leading terms on sufficiently narrow bands have a common
upper bound, independent of the precision.

\begin{lemma}\label{lem:band}
Let $A(r,\eta,z)$ be definable, with $\eta>0$ a scalar parameter.
For some integer $N_0$, for every integer $N\ge N_0$ and every
sufficiently small fixed $\eta$, on
\begin{equation}\label{eq:band}
 0<r<r_0(\eta,N),\qquad z=P_N(r)+r^N w,\quad |w|\le2 ,
\end{equation}
the function either vanishes identically or has leading term
$c_\eta r^{a_\eta}$ with relative error $o(1)$ uniform in $w$,
where $c_\eta\ne0$ and $a_\eta\le N_0$. Domains can be treated
by adjoining their indicator functions. With the parameter fixed
or absent, after $r=t^d$ the expression on this band is
$t^{-m}G(t,w)$ near $(0,0)$ with $G$ analytic and integers
$d>0$, $m\ge0$.
\end{lemma}

We say a sequence of errors indexed by $N$ is of arbitrarily
high order, written $\high$, if for every $j>0$ the errors
are $O_N(r^j)$ for all sufficiently large $N$. Here $r$ tends
to zero at each fixed $N$ first. We use the same convention on
subsequences tending to infinity. For definable errors, derivatives
of any fixed order are still $\high$ by \eqref{eq:euler}.
The convention is invariant under a definable reparametrization
by a positive $s$ satisfying
\begin{equation}\label{eq:comppowers}
 c_N r^A\le s\le C_N r^{1/A}
\end{equation}
with $A\ge1$ fixed. We will obtain a single slope function valid at
every precision, which the next lemma rules out.

\begin{lemma}\label{lem:regODE}
Let $A(r,z)$ be bounded and definable on an open band
\eqref{eq:band} with Lipschitz constant in $z$ at most $C/r$.
There cannot be a sequence of approximants $P$ of increasing
precision to $H$ satisfying
\begin{equation}\label{eq:regerr}
 P'(r)-A(r,P(r))=\high .
\end{equation}
\end{lemma}

Both lemmas are proved in Appendix~\ref{sec:cut}. For
Lemma~\ref{lem:band} any preparation center in $z$ must
separate from $H$ by a bounded order. Otherwise the common
denominator and the common interval of analyticity in
Lemma~\ref{lem:parameters} would give a convergent Puiseux
germ realizing all the truncations. For Lemma~\ref{lem:regODE}
the change $t=r^N$, $v=z-P_N$ with $N>2C+2$ sufficiently
large reduces the Lipschitz bound to $C/(Nt)$. We apply
Lemma~\ref{lem:singular} once and then compare that solution
with increasingly precise approximants. The initial error at $s$ contributes at most
$(r/s)^C O(s^N)$, which tends to zero as $s\downarrow0$.

\subsection{Obtaining a return through the opposite half of the section}
We need a return with a second crossing of $x=0$ so that
two independent perturbations of its endpoint will be available.
In the family \eqref{eq:profiles} allow the coefficient
$\rho^2|Q|$ to vary independently as $b^2$ and allow a cut or
reversal of a profile. The enlarged parameter boxes are fixed
as in Appendix~\ref{sec:precision}. With the number of pieces
bounded, these are still analytic flows of nonnegative
combinations. The following consequence of high contact is the
geometric input for the slope equation.

\begin{proposition}\label{prop:nearloop}
For arbitrarily high precision $N$ and every sufficiently small
$v>0$, there is an enlarged word starting at $(0,v,U_N(v))$,
with a fixed bound $L_0$ on its number of pieces, whose path
meets $x=0,\ y\le0$ and whose endpoint differs from its starting
point by $\high$ in $v$. Its total duration parameters tend to
zero at each fixed $N$. For every extra piece the free coefficient
$b^2$ replacing $\rho^2|Q|$ can be required to satisfy
\begin{equation}\label{eq:slowcenter}
 b^2\le C |Q_{\rm start}|
\end{equation}
for a common constant $C$.
\end{proposition}

We describe the proof in Appendices~\ref{sec:precision}--\ref{sec:winding}.
For upper $U$ and lower $D$, joining the paths of
Lemma~\ref{lem:marked} to any enlarged word from $(P_r,U(r))$
gives the comparison
\eqref{eq:compare}, namely $Z+a_0|P-P_s|\ge D(s)$ at its
endpoint for every fixed $a_0>0$ and sufficiently small data.
A strict reverse inequality would allow a positive final
increment and contradict Lemma~\ref{lem:prohibit}.
A path starting at zero stays separated from the formal
height by a fixed power, by Lemma~\ref{lem:band} and
\eqref{eq:directgap}.

For a pair $D_N,U_N$ take an outward test ending at radius
$r$ on $U_N$ and an inward test starting at $r$ on $D_N$.
The only downward adjustment needed to join them is
$O_N(r^N)$. The added mass is then $O_N(r^N)$ along
\eqref{eq:scales}, and this bound extends to the definable
parts. If a plane position were too close to zero compared
with the largest ray radius $m$, replaying the finite path
from zero to the point of radius $m$ would violate
\eqref{eq:directgap}. In particular \eqref{eq:awayzero} gives
$|P|\ge m^A$ for one $A$ independent of $N$. This allows
the changes of parameter in \eqref{eq:comppowers}.

Lemmas~\ref{lem:pairgap} and~\ref{lem:variation} give a fixed
power lower bound on each relative step (Lemma~\ref{lem:step}).
Lemma~\ref{lem:overlap} excludes a projected overlap of fast
pieces on different axes if the overlap length and the time
margins on the second piece have fixed power lower bounds
and the parameters satisfy \eqref{eq:comppowers}. Otherwise
\eqref{eq:critical} would hold to arbitrarily high order. At
fixed entrance radius the critical values lie on finitely many
Puiseux germs, none agreeing with $H$ to all orders.

Cutting the plane at the ray, Lemma~\ref{lem:windtypes}
and the step bound give two arcs joining opposite sides
in the same direction, one increasing and one decreasing
the endpoint radius. Their endpoint order reverses, so they
intersect. At the intersection the two heights agree up to
$\high$. Rejoining there gives a return of winding number
of absolute value one. By \eqref{eq:awayzero} removing the
small jumps preserves a visit to the opposite half of the
section. The bound \eqref{eq:slowcenter} survives the cuts
by \eqref{eq:mixedbounds}.

\section{Exact loops and a differential equation on the ray}\label{sec:loops}

We pass from Proposition~\ref{prop:nearloop} to exact loops
on a band by using two horizontal penalties. Varying the
loops then gives the same slope at every precision.

\subsection{An open band of closed paths}
Fix $0<a_0<a_1$. For initial point $(0,r,z)$ and endpoint
$(P,Z)$ let
\[
 \begin{split}
 C_\eta(r,z)&=\min\big\{Z-z+a_0|P-P_r|\big\},\\
 E_\eta(r,z)&=\min\big\{Z-z+a_1|P-P_r|\big\}.
 \end{split}
\]
Use only ordinary vertex flows and the enlarged profiles obtained
by restricting, reversing and freeing the coefficients in
\eqref{eq:profiles}. In particular, the only ordinary fast fields
are the original vertices transverse to $x=0$. These lists suffice
in Proposition~\ref{prop:nearloop}, since its two arcs are cut out
of the original tests. For $C_\eta$ use at most $2L_0+2$ pieces
with total duration parameters at most $3\eta$, without jumps.
For $E_\eta$ use at most $L_0$ pieces with total at most $\eta$,
requiring \eqref{eq:slowcenter} and a visit to $x=0,y\le0$.
An empty class gives $E_\eta=1$. Take the compact parameter
boxes in Proposition~\ref{prop:nearloop} for $E_\eta$ and
slightly larger ones for $C_\eta$. This permits two-sided
variation of free parameters even after a cut, by varying
the profile endpoints within the interval of analyticity.
Durations remain nonnegative. Both extrema are definable,
with $C_\eta\le0$ by the empty word and $C_\eta\le E_\eta$.

By Lemma~\ref{lem:band} there is one sufficiently narrow band
\eqref{eq:band} on which for every sufficiently small fixed
$\eta$, eventually in $r$,
\begin{equation}\label{eq:zeroloops}
 C_\eta=E_\eta=0 .
\end{equation}
Indeed, fix a pair of approximants $D_N,U_N$ from
Proposition~\ref{prop:nearloop}, so precise that their difference
and the return error are of order strictly above the uniform
order bound in Lemma~\ref{lem:band}, and $U_N$ is inside the band.
Then \eqref{eq:compare} gives
$C_\eta(r,U_N(r))\ge D_N(r)-U_N(r)$ for all sufficiently small
fixed $\eta$. Proposition~\ref{prop:nearloop} bounds
$E_\eta(r,U_N(r))$ above by the return error times a constant
for each such $\eta$ upon shrinking $r$. Neither function can
have a nonzero first term on the band. For any minimizer
of $E_\eta$ there, its admissibility for $C_\eta$ gives
\[
 0\le Z-z+a_0|P-P_r|=-(a_1-a_0)|P-P_r|.
\]
Since $a_1>a_0$ we have $P=P_r$, and then $Z=z$ exactly.

Fix a small $\eta_0$ with \eqref{eq:zeroloops}, and work inside
an open band
\[
 \mathcal B=\{0<r<r_0,\ |z-P_n(r)|<r^n\},\qquad n>3 ,
\]
shrunk to lie in that band. Among the exact closed paths for
$E_{\eta_0}$ take one of smallest total duration parameter, by
definable choice. Its duration $\tau$ tends to zero uniformly
in the band, by \eqref{eq:zeroloops} for every smaller fixed
$\eta$. These words contain a positive-time ordinary fast piece.
Otherwise \eqref{eq:slowcenter} and the slow velocity bound imply
a total displacement $O(\tau r)=o(r)$, preventing the required
visit. In particular there is a duration variation with $x$
derivative bounded away from zero.

\subsection{Two independent variations}
Let $T$ denote the terminal horizontal displacement from $P_r$
and $Z_0$ the terminal height minus the starting height. At a
selected word, $T=0,\ Z_0=0$. By $C_{\eta_0}=0$, for every
two-sided variation of positive durations, free parameters
and the initial $(r,z)$,
\begin{equation}\label{eq:loopfirst}
 |dZ_0|\le a_0 |dT|.
\end{equation}
Only the central path needs to meet the opposite half of the
section and satisfy \eqref{eq:slowcenter}. This freedom gives
two quantitative variations.

\begin{lemma}\label{lem:twopar}
Along any Puiseux arc $z=F(r)$ in $\mathcal B$ consider
the selected exact loops. Allow a cut in one piece.
At each sufficiently small $r$ there are two parameters in
the positive durations and free coefficients for which the
terminal horizontal derivative has bounded inverse. At
the center, the first derivatives of the endpoint with
respect to these parameters and the independent initial
coordinates $(r',z')$ are bounded, and the second derivatives
are $O(1/r)$. The bounds may depend on the arc.
\end{lemma}

In Appendix~\ref{app:loopdiff} we split the loop at a visit to
$(0,-s(r),w(r))$ on the opposite half of the section.
Varying the first half gives a horizontal derivative with
second component $-1-s'$ to leading order, by
\eqref{eq:largevariation}. Since $1+s'\ge1$, dividing by
this factor gives one column tending to $(0,-1)$. A fast
duration provides the other column. In the second derivative
\eqref{eq:loopsecond} we divide by $(1+s')^2$ to obtain
the required $O(1/r)$ bound.

\subsection{The common slope}
We now transfer this estimate to the band and compare paths
from nearby heights. At a point $(r,z)\in\mathcal B$ use the
selected central word, allowing a cut in one piece. Consider
variations by two variables in the positive durations and free
parameters with invertible horizontal derivative. Starting at $(0,r',z')$, impose the final position
$(0,r'+h)$ by the implicit function theorem.
Write $G(r',z',h)$ for the resulting terminal height minus $z'$.
At $(r,z,0)$, \eqref{eq:zeroloops} and \eqref{eq:loopfirst} give
\begin{equation}\label{eq:centerloop}
 G=G_{r'}=G_{z'}=0,\qquad G_h=k,\qquad |k|\le a_0 .
\end{equation}

By Appendix~\ref{sub:uniform-loop} there is a definable choice
with $\|D^2G(r,z,0)\|\le C/r$ on a smaller band. The
argument takes the infimum of $r\|D^2G\|$ before selecting
a possible arc of failure, so the arc-dependent constants in
Lemma~\ref{lem:twopar} suffice.

All admissible variations at the same center give the same $k$.
Start with one at displacement $h$ and follow with the other
at displacement $-h$, adjusting the initial state of the second.
By \eqref{eq:centerloop} the resulting height increment has
linear term $(k_1-k_2)h$. This increment is nonnegative by
$C_{\eta_0}=0$ for both signs of $h$, using at most $2L_0+2$
pieces and duration bound $3\eta_0$. We used that the two
central durations tend to zero. Thus $k=k(r,z)$ is well
defined and definable.

There is a definably chosen positive radius at each center
on which
\begin{equation}\label{eq:looptaylor}
 |G(r',z',h)-k(r,z)h|
 \le \frac{C'}r\big(|r'-r|+|z'-z|+|h|\big)^2 .
\end{equation}
We can require the varied duration sum to be at most the
central sum plus $r$. On a narrower closed band the radius
is still at least $r^K$ for one $K$
(Appendix~\ref{sub:uniform-loop}). At fixed $r$
take nearby heights $z_1,z_2$. Compose the variation at the
first center with the one at the second, with displacements
$h,-h$ for $h=\pm|z_1-z_2|$. The intermediate height differs
from $z_2$ by $O(|z_1-z_2|)$ using \eqref{eq:looptaylor} for
sufficiently small differences. The final horizontal displacement
is zero, so $C_{\eta_0}=0$ implies
\[
 0\le (k(r,z_1)-k(r,z_2))h+O(|z_1-z_2|^2/r).
\]
This gives a Lipschitz constant $C''/r$ for $k$ in height,
first locally and then on the whole vertical interval by
subdivision. 

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:ray}]
Take any sufficiently large integer $j>K$ and a pair $D_N,U_N$
of precision $N>2j+2$ in the narrower band. At $z=U_N(r)$
use \eqref{eq:looptaylor} with $h=\pm r^j$. The times tend to
zero, so \eqref{eq:compare} gives
\[
 \begin{split}
 U_N(r)+k(r,U_N(r))h+O(h^2/r)
 &\ge D_N(r+h)\\
 &= U_N(r)+U_N'(r)h+O_N(h^2/r).
 \end{split}
\]
Thus $U_N'-k(r,U_N)=O_N(r^{j-1})$. We may take $j$ arbitrarily
large after fixing $k$ and its Lipschitz bound. This contradicts
Lemma~\ref{lem:regODE}. Some Puiseux germ is therefore neutral,
and Lemma~\ref{lem:neutral} proves the proposition.
\end{proof}

\part{Consequences of failure for every finite list}\label{part:prices}
\section{Testing the differential inequalities}\label{sec:failure}
With the initial heights now constructed, Lemma~\ref{lem:gap}
leaves only \eqref{eq:reslow} to prove. We turn its failure
into conditions on the minimizers.

\subsection{A test for one fixed pair of lists}\label{sub:fixed-test}
Fix $\mathcal T,\rho^0$ and a small open disk about zero.
For each $\lambda>0$ let $\Omega_\lambda$ be the open subset on
which both graphs are locally $C^2$ in $P$. By analytic cell
decomposition its complement in the disk has measure zero for
each $\lambda$. Membership in $\Omega_\lambda$ is definable
also with $\lambda$ and $\rho^0$ as parameters.

For $P\in\Omega_\lambda$, $G\in\{U_\lambda,D_\lambda\}$ and a
vertex index $j$, set $d=-R_j(G)(P)$. Use only triples with
$d>0$ in the infimum
\begin{equation}\label{eq:failureinf}
 m_{\mathcal T,\rho^0}(\lambda)
   =\inf_{P,G,j}\left(|P|+\frac{e_\lambda(P)}{\lambda}
                              +\frac{\lambda}{d}\right),
\end{equation}
with value one if there is no such triple. All three terms
are nonnegative.

\begin{lemma}\label{lem:fixed-test}
For fixed $\mathcal T,\rho^0$, the following conditions are equivalent.
\begin{enumerate}
\item $\liminf_{\lambda\downarrow0}m_{\mathcal T,\rho^0}(\lambda)>0$.
\item Some $c,C>0$ give \eqref{eq:reslow} for these graphs
for every $0<\lambda<c$, almost everywhere on
$\{|P|<c,\ e_\lambda(P)<c\lambda\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1) $\Rightarrow$ (2).}
For all small $\lambda$, take a common lower bound $\eta>0$
in \eqref{eq:failureinf}. Choose $2c+1/C<\eta$, reducing $c$
so the disk and parameter range are admissible. A violation
$d>C\lambda$ in $\Omega_\lambda$ on the indicated set would
give a sum less than $\eta$. The complement of $\Omega_\lambda$
can be discarded for this $\lambda$.

\textup{(2) $\Rightarrow$ (1).}
If the lower limit is zero, then for any $c,C>0$ there are
arbitrarily small $0<\lambda<c$ and smooth points with
$|P|<c$, $e_\lambda(P)<c\lambda$ and $d>C\lambda$. Indeed
we may take a sum less than $\min(1,c,1/C)$. All three strict
inequalities persist in a neighborhood of that point at the
same $\lambda$, contradicting the almost everywhere assertion.
\end{proof}

\subsection{Minimizers at a violation}\label{sub:violation}
Suppose, towards a contradiction, that \emph{every} admissible
choice of $\mathcal T$ and \emph{every fixed} $\rho^0$ fails
condition~\textup{(2)} of Lemma~\ref{lem:fixed-test}. By the
lemma and one-variable definability,
\begin{equation}\label{eq:allfail}
 \text{for each }\mathcal T\text{ and each fixed }\rho^0,\qquad
 \lim_{\lambda\downarrow0}m_{\mathcal T,\rho^0}(\lambda)=0 .
\end{equation}
No rate uniform in $\rho^0$ is needed. We use definability
only after fixing the two finite lists and the rest of
$\mathcal T$. We can then choose a triple within $\lambda$ of the infimum and
exact minimizers of both problems \eqref{eq:min} definably in
$(\lambda,\rho^0)$ wherever the set of triples is nonempty.
For each fixed $\rho^0$ it is nonempty for all sufficiently
small $\lambda$. The choice of graph and letter is then
eventually constant. If necessary we exchange the time
directions and negate height, exchanging the initial arcs as
well. The identity for $R_j^{\rm rev}$ and the order of the
two heights give, in this convention,
\begin{equation}\label{eq:failure}
 P\longrightarrow0,\qquad e_\lambda(P)=o(\lambda),\qquad
 R_j(U_\lambda)(P)=-d,\qquad d>0,\qquad\lambda=o(d).
\end{equation}

By \eqref{eq:gapprice}, since $\Lambda_i\ge\lambda$,
\begin{equation}\label{eq:smallcost}
 \sum_{\rm both}t_i=o(1),\qquad
 l+w(r)+w(s)+\sum_{\rm both}\Lambda_i t_i=o(\lambda).
\end{equation}
The two actual endpoints differ from $(P,U_\lambda(P))$ by
$o(\lambda)$ in forward coordinates, hence all points of both
words tend to zero. The source paths themselves are subject
only to their fixed small upper bounds.

Denote by $\Phi(q_0,t)$ the forward endpoint as a function
of the initial point and duration vector. Define the terminal
covector
\[
 p_f=dz-dU_\lambda(P).
\]
Pull it back by the differential of the remaining flows to any
point of the word. Denote the resulting row by $p$, without
normalization. Thus
\begin{equation}\label{eq:p0}
 p=dz+O(b)+o(1),\qquad p_z=1+o(1),\qquad
 \dot p=-p\,DV_i
\end{equation}
on a segment of field $V_i$, with $p$ continuous at the joins.
For a position $k$ write $i(k)$ for its field index. Then
\begin{equation}\label{eq:pairing}
 \begin{cases}
 p V_{i(k)}=-\Lambda_k &\text{on the whole segment if }t_k>0,\\
 p V_{i(k)}\ge-\Lambda_k &\text{at the position if }t_k=0 .
 \end{cases}
\end{equation}
Indeed, set $h=P-P_*$ for the chosen minimizer. At the same
prices, every nearby admissible initial point and duration
vector $(q'_0,t')$ satisfies
\begin{equation}\label{eq:moving}
 \Phi_z(q'_0,t')+b|h|+\sum_k\Lambda_k t'_k
       -U_\lambda\big(\Phi_{\hor}(q'_0,t')+h\big)\ge0 ,
\end{equation}
with equality at $(q_0,t)$. The fixed $h$ removes the norm
from the differentiation, even when $P=P_*$. The derivative
in $t_k$ is $p_f\partial_{t_k}\Phi+\Lambda_k$. It vanishes
at positive durations and is nonnegative from the right at
zero, since the total duration constraint is slack. By
\eqref{eq:p0} the pairing is constant on a segment of its
own field. This proves \eqref{eq:pairing}. For any smooth
two-sided variation of the initial point in its allowed set
we similarly obtain
\begin{equation}\label{eq:pstart}
 p_{\rm initial}\,\delta q_0=0 .
\end{equation}
In particular at the true endpoint $p_f V_j=-d+o(\lambda)$.
When $\max_i\Lambda_i=o(d)$, a final empty position for the
violating field would contradict \eqref{eq:pairing}. All these
deductions, including the exclusion of returns in
Section~\ref{sub:restart}, apply also to varying factors
provided \eqref{eq:failure}, $\Lambda_i\ge\lambda$ and
$\max_i\Lambda_i=o(d)$ hold.

\section{Lists forcing repeated use of several fields}\label{sec:positions}

Under \eqref{eq:allfail} we can prescribe lists that test
every competing field at many of the same states where
\eqref{eq:pairing} is an equality. Fix $B\ge2$ an integer and
$K>1$ a real number. Write $\lbase=\lambda$ for the graph
parameter. A group of positions will have its own price scale
$\lambda_*$, possibly much larger than $\lbase$.

The vertex indices form an alphabet of $n_0$ letters, even
if some fields coincide. Zero duration means an empty position.
We choose prices increasing along each list with successive
ratios greater than $K$.

We construct the lists recursively, starting
with the full alphabet in each direction. For the empty alphabet
the list is empty. A node with nonempty alphabet $I$ has $B$
successive \emph{groups}, each containing $B$ successive
\emph{cycles}. A cycle uses a fixed order of the elements of
$I$. For each $i$ in that order it contains in succession
\begin{equation}\label{eq:child}
 \text{a new child list on }I\setminus\{i\},
       \qquad \text{one position of letter }i .
\end{equation}
The last position in \eqref{eq:child} is \emph{designated}
at this node. Each cycle includes the entire child lists.
We will force positive durations at designated positions
without requiring those positions to be consecutive in the
actual motion.

\begin{proposition}\label{prop:repeat}
Assume \eqref{eq:allfail}. For every $K>1$ and integer $B\ge2$
there are fixed data $\mathcal T$, a violating direction and a
family of minimizing words defined for small $s>0$ and an open
box of independent factors $\rho=(\rho_k)$ with these properties.
\begin{enumerate}
\item Both words satisfy \eqref{eq:smallcost} at $\lambda=\lbase=s^L$.
In the violating direction \eqref{eq:failure}, \eqref{eq:pairing}
and the restriction of Section~\ref{sub:restart} hold.
The prices satisfy $\max_k\Lambda_k=o(d)$,
$\Lambda_{k+1}>K\Lambda_k$ and
\begin{equation}\label{eq:rates}
 \begin{split}
 &\Lambda_k=\rho_k s^{L-\varpi_k},\qquad
 \rho_k\ge1,\qquad 0\le \varpi_k<L/2,\\
 &\partial=\frac{s}{L}\frac{d}{ds},\qquad
 \partial\Lambda_k=\kappa_k\Lambda_k,\qquad
 \kappa_k=1-\varpi_k/L .
 \end{split}
\end{equation}
Here $L$ is a positive integer and the $\varpi_k$ are
nondecreasing integers along each word. The selected initial points, endpoints,
durations and terminal covectors have locally convergent Puiseux
expansions in $s$ with coefficients analytic in $\rho$.
At fixed $s$ we may vary the factors independently, with
\begin{equation}\label{eq:tder}
 |\partial_{\rho_j}t_k|\le C t_k,\qquad
 \partial t_k\asymp t_k\quad(t_k>0).
\end{equation}
The first estimate includes the empty positions.
\item In the violating word one node on an alphabet $I$,
$2\le |I|\le n_0$, supplies $B$ consecutive groups of $B$
consecutive cycles each. Every designated position of this
node has positive duration. At its start, if it has letter $i$
and price $\Lambda$, an empty position of each other letter
$j\in I$ with price $\Lambda_j^*$ gives
\begin{equation}\label{eq:design}
 p V_i=-\Lambda,\qquad p V_j\ge-\Lambda_j^*>-\Lambda/K
                      \quad(j\in I\setminus\{i\}).
\end{equation}
\item Within group $g$ of this node the price is $\lambda_*\rho_k$
with $\lambda_*=s^{L-\varpi_*}$ for a single exponent $\varpi_*$
common to the group. The next group's price scale divided by
this one tends to infinity.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Fix the lists \eqref{eq:child} and their comparison
data as in Section~\ref{sec:prices}. Take positive parameters $h_1,\ldots,h_{n_0}<1$ for successive
depths, starting at depth one. In the order of limits
\begin{equation}\label{eq:hier}
 \lbase\downarrow0\ \text{first},\qquad
 h_1\downarrow0,\quad h_2\downarrow0,\quad\ldots,\quad
 h_{n_0}\downarrow0 ,
\end{equation}
we can take each variable sufficiently small depending on all
later ones. At depth $\ell$ group $g$, numbered from zero, has
factor $h_\ell^{-g}$. Additional factors depending on deeper
levels separate prices within a group. Each position also has
its own factor $\theta_k\in(1,2)$. Appendix~\ref{app:prices}
specifies the products and verifies the price ratios.

For fixed $h$ and $\theta$ the multipliers
$\rho_k^0=\Lambda_k/\lbase$ are now fixed as well. Apply
\eqref{eq:allfail} with these multipliers and use the definable
choice following it, including both minimizing words.
For each $\theta$, the violating direction, the violating
letter and all empty positions have eventual values in
\eqref{eq:hier}, by one-variable definability at each step.
These values give a definable map to a finite set, so they
are constant on a nonempty open box of the independent
$\theta_k$. In the first limit we have
$\max_k\Lambda_k/d\to0$ for each fixed $h,\theta$ by
\eqref{eq:failure}. We may therefore include the condition
$\max_k\Lambda_k<d/2$ among the eventual conditions.

For \emph{any} depth $\ell$ we can realize these choices with
$h_\ell=s$ by freezing the deeper parameters, taking successive
ancestors to sufficiently high integer powers of $s$, then
taking $\lbase=s^L$. Indeed the bounds for each parameter have
positive Puiseux leading terms on a smaller open box.
Appendix~\ref{app:prices} proves that we can retain independent
coordinates $\rho_k=c_k\theta_k$, $c_k\ge1$, and arrange
\[
 |P|+e_{\lbase}(P)/\lbase+\max_k\Lambda_k/d<s .
\]
This gives \eqref{eq:failure}--\eqref{eq:smallcost} and
\eqref{eq:rates}. At a positive duration,
$t_k=s^{\nu_k}u_k(s^{1/q},\rho)$ with $\nu_k>0$ and
$u_k(0,\rho)>0$ analytic, giving \eqref{eq:tder}.

\textup{(2)} After a string of empty positions the next
positive segment cannot use any letter in the string. Moving
it to the earlier position would preserve the endpoint and
reduce the charge. The same argument combines successive
positive segments of the same letter. Thus in the violating
word an empty string containing all letters could occur only
at the end. There $p_f V_j=-d+o(\lbase)<-d/2$ for the violating
letter, contradicting \eqref{eq:pairing}.

Starting at the root, descend to a nonempty child that has no
empty string containing its entire alphabet, until none exists.
At the stopping node each nonempty child has such a string,
necessarily extending to its end by the same cheaper move.
If the following designated position were empty,
\eqref{eq:child} would supply an empty string containing the
whole parent alphabet $I$. Thus every designated duration is
positive. This also holds for a singleton node with empty
children, where the resulting $B^2$ positive segments of the
same letter could be combined. Hence $2\le |I|\le n_0$.

At each designated start the empty child suffix has the same
state and transported covector as that start. Thus
\eqref{eq:pairing} and the price ratios give \eqref{eq:design}.

\textup{(3)} Use the curve of (1) at this stopping depth.
The ancestors contribute a common exponent, the frozen
descendants contribute zero, and group $g$ contributes $g$.
\end{proof}

\subsection{What must be uniform}\label{sub:budget}
The factors in \eqref{eq:failureinf} along the curve are
$\rho_k^0(s)=s^{-\varpi_k}\rho_k$. We differentiate in the open
box, then fix an interior $\rho$ and take $s\downarrow0$ for
each finite word. To contradict Proposition~\ref{prop:repeat}
it suffices to fix $K$ and bound the required numbers of groups
and cycles using only the right column below.

\begin{center}
\begin{tabular}{@{}*{2}{>{\raggedright\arraybackslash}p{.46\linewidth}}@{}}
\hline
\textbf{May depend on the word} &
\textbf{Uniform over all words}\\
\hline
Initial sets, cut heights, duration bounds and the constant
in \eqref{eq:gapprice}. &
The alphabet size $n_0$, the shear, the projections and
the finite lists of charts and exponents.\\
Puiseux orders and coefficients, the price exponent $L$,
the factors within a group and the smallness threshold for $s$. &
Bracket order in \eqref{eq:noeth}, crossing count in
Proposition~\ref{prop:cross} and the exceptions in
Corollary~\ref{cor:exc}.\\
The strict fractions in \eqref{eq:h}, the lower bound
coefficient in \eqref{eq:subh} and the constants in
\eqref{eq:twoorders}. &
Block bounds in Propositions~\ref{prop:ordered},
\ref{prop:marked} and~\ref{prop:unmarked} and the division
count in Lemma~\ref{lem:modes}.\\
Rates of the small errors and the admissible variation
neighborhood in Lemma~\ref{lem:radial-second}. &
Price separation, the counts in Lemmas~\ref{lem:outcount}
and~\ref{lem:no-rise}, and the remaining cuts in Section~\ref{sub:fixed-return}.\\
\hline
\end{tabular}
\end{center}

If at most $d$ cuts each remove at most
$k$ consecutive units, a sufficient original length to retain
$m$ consecutive units is
\begin{equation}\label{eq:cuts}
 (d+1)m+kd .
\end{equation}
Indeed the remaining units form at most $d+1$ runs. Any
required boundary units can be added to $m$ before applying
\eqref{eq:cuts}.

Once the two length bounds hold, taking $B$ larger than both
contradicts
\eqref{eq:allfail}. Its negation gives \emph{one} $\mathcal T$
and a \emph{constant} $\rho^0$ for which the nonnegative definable
function in \eqref{eq:failureinf} has positive lower limit.
By Lemma~\ref{lem:fixed-test} the very same graphs would
satisfy \eqref{eq:reslow} at every small $\lambda$.
We next derive two restrictions on repetitions, one from
crossings and the other from variations of the durations.

\section{The direction of crossing}\label{sec:orientation}

Consider a minimizing word of Proposition~\ref{prop:repeat}. The two fields at a
switch have negative pairing with the same covector. We show
they cross the projected arc of switch points in the same
direction. Applying the same test inside segments will bound
the number of crossings of a fixed plane arc.

Write $q=q(s)=(P,z)$ for a definably chosen point of the word
in the violating direction. Here $P$ denotes the true plane
position. We may choose the initial or final point, a switch,
or a point part way along any positive segment. Let $r=|P|$.
We have $r>0$ at positive elapsed time by
Section~\ref{sub:restart}. At the initial point $P=0$ would
give $z\ge0$ by \eqref{eq:gap}, comparing with zero. Strict
inequality is impossible by replacing this point by zero and
using \eqref{eq:flow}. From zero the first segment would
either be stationary or could be taken as a source on a fast
axis, saving its charge. Hence $r>0$ also at the start.
Call a field $V$ on our lists negative at $q$ if
\begin{equation}\label{eq:negative}
 p V(q)\le-c\lbase
\end{equation}
for some fixed $c>0$ along the germ. At a switch both incident
fields have this property by \eqref{eq:pairing}.

\begin{proposition}\label{prop:cross}
For the fixed plane projection, all negative fields at a
chosen $q$ have the same strict sign of
$\det(\partial P,V_{\hor}(q))$, and
\begin{equation}\label{eq:cross}
 |\det(\partial P,V_{\hor}(q))|\gtrsim r|p V(q)|.
\end{equation}
The sign is common to all segments of the word. The same
statements hold with $\partial P,V_{\hor}$ replaced by
$\partial\pi(q),D\pi(q)V$ for any of the prescribed projections
satisfying $D\pi(0)e_z=0$, with reversal of sign for a change
of orientation. In each such projection a fixed definable
half-arc issuing from zero is met at most four times for
sufficiently small $s$.
\end{proposition}

We first lift the selected arc so that its tangent lies in
the kernel of $p$. We then compare negative fields on the lift
and transfer the crossing signs back to the actual word.

\subsection{Changing the height on a selected arc}
Use \eqref{eq:rates} and denote the charges up to the chosen
point, and a related sum, by
\begin{equation}\label{eq:pre}
 \Gamma=\sum_{\rm pre}\Lambda_i t_i,\qquad
 B_0=\sum_{\rm pre}\Lambda_i\partial t_i,\qquad
 p\partial q=-B_0 .
\end{equation}
The last time counts only the portion traversed. Differentiating
the state along the selected arc, the initial term vanishes by
\eqref{eq:pstart} and the time terms give $-B_0$ by
\eqref{eq:pairing}. No derivative of a price enters. Each positive partial duration
is a Puiseux germ tending to zero. Hence
$0\le B_0\lesssim\Gamma=o(\lbase)$ and $B_0\asymp\Gamma$
if $\Gamma>0$.

Define for this selection alone
\begin{equation}\label{eq:lift}
 h(s)=\int_0^s\frac{L B_0(v)}{v p_z(v)}\dd v,\qquad
 \widetilde q=q+h e_z=(P,\widetilde z).
\end{equation}
This integral is a Puiseux germ since $B_0$ has positive
order or vanishes. A term with $t_i\sim c_i' s^{\nu_i}$,
$\nu_i>0$, contributes asymptotically
$\nu_i\Lambda_i t_i/(\nu_i+L-\varpi_i)$ to $h$, by
\eqref{eq:p0}. Therefore, for some $\delta>0$ depending
on the arc,
\begin{equation}\label{eq:h}
 0\le h\le (1-\delta)\Gamma,\qquad
 p\partial\widetilde q=0,\qquad h=o(\lbase),\quad
 \partial h=o(\lbase).
\end{equation}
We view $p$ at $\widetilde q$ by translation in the fixed
coordinates. For negative fields
$pV(\widetilde q)=(1+o(1))pV(q)$. Put $n=p/p_z$.

We compare $\widetilde q$ with sources in both directions.
At every forward source endpoint $(P_*,z_*)$, and every
initial point $(P^*,z^*)$ of a return source in original
coordinates, we have
\begin{equation}\label{eq:bothsrc}
 z^*-2b|P^*-P|\le\widetilde z\le z_*+2b|P_*-P|.
\end{equation}
In fact replace the prefix by the forward source, keep
all remaining durations at their positions and use the
same graph argument in \eqref{eq:min}. The charge saved is
$\Gamma$. With $\Delta=z_*-z$, $l_*=|P_*-P|$,
\eqref{eq:flow} and minimality give
\[
 \Gamma\le\Delta+b l_*+o(1)(|\Delta|+l_*).
\]
For $\Delta<0$ we get $\Delta+2b l_*\ge\Gamma$, and
for $\Delta\ge0$ we get
$\Delta+2b l_*\ge(1-o(1))\Gamma$. This proves the upper
bound by \eqref{eq:h}. For the lower bound test the uncharged
prefix with the return source as target. Use its own initial
cut value $G_+$ if needed. A positive gain is forbidden at a
zero final radius. Hence $z\ge z^*-a|P-P^*|$, giving the
assertion.

Taking zero as both sources also gives
\begin{equation}\label{eq:qsmall}
 |z|+|\widetilde z|+\Gamma\le C b r,\qquad
 |z_r|+|\widetilde z_r|\le C' b .
\end{equation}
Since $r$ has positive order, it is a valid parameter. We have
$z\ge-a r$, and using $\Delta=-z$ in the saved
charge inequality gives the upper bounds. The derivative
bounds follow by the leading terms, since for any $O(b r)$
germ of order greater than one its derivative tends to zero.
The derivative $P_r$ tends to a unit vector.

\subsection{Excluding a short height decrease}\label{sub:insert}
Suppose that for arbitrarily small fixed duration bounds
we can insert a path from the prescribed family between two
points of the lifted arc, starting at $\widetilde q(s_-)$ and
ending at $\widetilde q(s_+)+(v,-m)$, where $s_\pm\asymp s$ and
\begin{equation}\label{eq:exins}
 m\ge c_0\lbase,\qquad |v|\le C_* m .
\end{equation}
Here $C_*$ is any constant fixed before choosing $a$,
with $a C_*<1/4$. Choose the duration bound within the
test budget. We join the true prefix at $s_-$ to the true
suffix at $s_+$ by this insertion and append the return word
for $s_+$, omitting the charges.
Substitute the common cut value $G_c$ at each positive cut
radius. The associated height changes are $o(\lbase)$ by
\eqref{eq:gapprice} and \eqref{eq:failure}, since
$s_\pm^L\asymp s^L$. The two lifts add only $o(\lbase)$
errors by \eqref{eq:h}. At the join with the return word
the original endpoint discrepancy is $o(\lbase)$ as well.
The insertion can use \eqref{eq:profiles} with the same
parameters at its changed starting point, by
\eqref{eq:mixedbounds} and the Lipschitz estimate there.
Thus the resulting test has
\[
 J\ge m-a|v|-o(m+|v|)\ge m/2 .
\]
Indeed the difference due to the insertion is transported
by the suffix and return word, both of duration $o(1)$.
All other errors are $o(\lbase)$. With a source at either
end positive gain is impossible. Otherwise the bound from
Proposition~\ref{prop:ray} is $o(\lbase)$ because both
radius weights are $o(\lbase)$ and the test duration is
bounded. This contradicts $J\ge m/2$.

We will use two kinds of comparisons in fixed analytic coordinates
with $dZ(0)=dz$. For a source, any strict decrease contradicts
\eqref{eq:bothsrc} if the horizontal error in those coordinates
is of smaller order. Indeed, returning to the original coordinates
adds at most a fixed multiple of the decrease to the horizontal
error, and we chose $b$ small relative to these bounds.
The reverse comparison uses negated height.

For a short insertion we need quantitative savings.
Fix an error ratio $\eps>0$.
Write $Q(t)$ for the arc and $T>0$ for the scale of its parameter.
Given $D_0(T)>0$, the desired conclusion is a motion from
$Q(t_-)$ to
\begin{equation}\label{eq:su}
 Q(t_+)-m_* e_z+v,\qquad
 m_*\ge c_* D_0(T),\qquad |v|\le\eps m_*,
 \qquad T/2<t_\pm<2T .
\end{equation}
We require this for all sufficiently small $T$ at any
prescribed small bound on duration, with $c_*>0$ independent
of $T$. We require at most three pieces of \eqref{eq:profiles},
from a list fixed independently of the arc and of the duration
bound. In particular, the two endpoints need not be in order
of increasing arc parameter.

When $D_0(T)\gtrsim\lbase$ and $t_\pm$ correspond to parameters
$s_\pm\asymp s$, \eqref{eq:su} gives precisely the forbidden
insertion \eqref{eq:exins}. Indeed the original height decrease
is at least $m_*/2$ for small $\eps$, and the horizontal error
is $O(m_*)$, with constants fixed before $a$.

\subsection{Transverse velocity on the lifted arc}
We first show that in the original plane, for any prescribed
large $A_0$, our choices of $b$ and then $a$ can be made so
that each negative field has
\begin{equation}\label{eq:largetrans}
 |\det(P_r,V_{\hor}(\widetilde q))|
              \ge A_0 |nV(\widetilde q)| .
\end{equation}
This permits comparison between different projections.

For a fast field use its flow box $(X,Y,Z)$ with
$V=\partial_X$, $dZ(0)=dz$ and axis $Y=Z=0$.
Positive analytic rescalings of $V$ are harmless. In these
coordinates normalize $n$ to have last component one, obtaining
\[
 n_1=dZ-\mu\,dY-\alpha\,dX,\qquad
 |\mu|\le Cb,\quad 0<\alpha\le Cb,\quad
 \alpha\asymp -n V(\widetilde q).
\]
The comparison factors here are bounded in terms of the
coordinate changes alone. Write $X,Y,Z$ for the coordinates
of $\widetilde q$. We have $Z_r=\mu Y_r+\alpha X_r$.
For $X>0$ use the forward axis point at the same $X$ in
\eqref{eq:bothsrc}, which gives $Z\le C b|Y|$.
Indeed the old height difference equals
$Z+o(1)(|Y|+|Z|)$, and the old horizontal difference
is $O(|Y|+|Z|)$. Since $X_r>0$ in this case, integration
gives $Z\ge-C b|Y|$, using monotonicity of $Y$.
For $X<0$ use the return axis point for the lower bound
and integration for the upper one. If $X\equiv0$ integrate
directly. By leading terms we conclude that
\begin{equation}\label{eq:fastangle}
 |Z|\le C b|Y|,\qquad |Z_r|\le C' b |Y_r|,\qquad
 \alpha |X_r|\le C'' b |Y_r|.
\end{equation}
The derivative estimate follows from equality of the orders
when $Z$ and $Y$ are comparable, and from $Z_r=o(|Y_r|)$
when $Z=o(|Y|)$ and $Y\ne0$. If $Y$ vanished identically
then $Z$ and $X_r$ would also vanish, which is impossible.
As $|X_r|+|Y_r|$ is bounded below, $|Y_r|\gtrsim\alpha/b$
with a factor depending only on the coordinate changes.
In returning to the original plane, the determinant with
$\partial_X$ includes the term from $Y_r$ with coefficient
bounded away from zero and an $O(|Z_r|)$ remainder. This
proves \eqref{eq:largetrans} for small $b$. In the box
itself its sign with the arc tangent first is $-\sgn Y$.

For slow fields we use a frame adapted to the arc. Write the arc in fixed orthonormal plane coordinates as
\[
 Q(x)=(x,Y(x),H(x))\to0,\qquad
 n=dz-H'\dd x-\mu(dy-Y'\dd x).
\]
Suppose $Y,H,\mu$ are Puiseux germs and $Y',H',\mu$ are bounded.
For $W_1,W_2$ vanishing at zero set
\begin{equation}\label{eq:vw}
 \begin{split}
 W_i(Q)&=(a_i,b_i,c_i),\qquad v_i=b_i-a_iY',
      \qquad d_i=-n W_i(Q),\\
 W_i(Q)&=a_i Q'+v_i e_y+(\mu v_i-d_i)e_z .
 \end{split}
\end{equation}

For a single slow $V$ we omit the index. Choose from finitely
many signed orthonormal frames so that the lifted arc has
$x\asymp r$, $x_r\gtrsim1$ and $Y'$ bounded, by a finite
cover of the unit circle. Use $n=p/p_z$, so
$|\mu|\le C b$ and $d=-nV>0$.
Failure of \eqref{eq:largetrans} would give
$|v|\le C A_0 d$ as germs. With $b$ small enough,
$d-\mu v\ge d/2$. Follow the arc by $\dot x=V_x$ for
a small fixed time starting at the chosen point. As
$V_x=O(x)$ the final $x$ is comparable to the initial $x$
and $d$ is comparable to its initial value along this motion.
By \eqref{eq:vw} the reference velocity exceeds the field
by $-v e_y+(d-\mu v)e_z$. Its vertical integral $m_0$
is at least a fixed multiple of $\lbase$ and the horizontal
integral in absolute variation is at most $2C A_0 m_0$.
Deleting these additions gives a decrease at least $m_0/2$
and horizontal error at most $(2C A_0+1)m_0$, by \eqref{eq:strip} with a sufficiently short time.
Comparable $x$ gives comparable $s$ by the Puiseux leading
term. Choosing $a$ sufficiently small in terms of $A_0$
contradicts \eqref{eq:exins}.

To transfer \eqref{eq:largetrans} to the finitely many other
projections, replace $V$ momentarily by $V-(nV)e_z$.
This vector and the lifted tangent are in $\ker n$.
Each prescribed projection restricts on this plane to an
isomorphism, with determinant bounded away from zero and of
the sign of $\det D_P\pi(0)$, for small $b$. Restoring $V$
adds an error bounded by $C|nV|$ to the determinant with
the derivative in $r$, since the tangent is bounded. Taking
$A_0$ sufficiently large in advance preserves the signs up
to the specified orientation and gives comparable absolute
determinants. This argument on the lifted arc also permits
a projection whose differential at zero does not annihilate
$e_z$.

\subsection{Tests for opposite crossing signs}\label{sec:pairs}
If two negative fields had opposite signs on the lifted arc,
we could use one of the following comparisons. Their proofs
in Part~\ref{part:sources} use only the fields, charts and
prescribed bounds, so Section~\ref{sec:prices} can include
the families before the heights and prices are chosen.
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.46\linewidth}>{\raggedright\arraybackslash}p{.48\linewidth}@{}}
\hline
Source test \eqref{eq:bothsrc}, any gain
 & Insertion \eqref{eq:exins}, $m\gtrsim\lbase$\\
\hline
Independent fast fields (Prop.~\ref{prop:independent}) &
Two slow fields (Prop.~\ref{prop:shortss})\\
Same direction, distinct axes (Prop.~\ref{prop:parallel}) &
Fast and slow, axis term bounded by the transverse coordinate
(Prop.~\ref{prop:shortfs})\\
Fast and slow, dominant axis term (Prop.~\ref{prop:fs}) &\\
\hline
\end{tabular}
\end{center}
We include both time directions and all applicable ordered
pairs. Positive analytic changes of speed with positive value
at zero affect durations by at most a fixed factor.
Bounds on times can be reduced after the choices. The threshold
along a Puiseux arc may depend on that arc and on the bound.

\paragraph{\textbf{Two slow fields.}}
We begin with \eqref{eq:vw} in any fixed orthonormal plane
frame for which $Q(x)=(x,Y(x),H(x))$ tends to zero and the
Puiseux germs $Y',H',\mu$ are bounded.

\begin{proposition}\label{prop:shortss}
If $d_1,d_2>0$ and $v_1v_2\le0$, then \eqref{eq:su}
holds with $D_0(T)=\min(d_1(T),d_2(T))$ for the arc parameter
$x$. The fields may coincide.
\end{proposition}

If the signs differ, use the frame of \eqref{eq:vw} for the lifted arc.
The transverse coefficients in \eqref{eq:vw} have opposite
signs and $d_i\gtrsim\lbase$. Proposition~\ref{prop:shortss}
then gives the excluded insertion \eqref{eq:exins}. The
same argument about comparable parameters applies when
using any nonzero coordinate of positive Puiseux order
as arc parameter.

\paragraph{\textbf{One fast and one slow field.}}
In a fixed flow box of the fast field, take $E=\partial_x$
and $W=(a,f,g)$ with $W(0)=0$. Let $d$ be the order of the
pair $(f(x,0,0),g(x,0,0))$, possibly infinite.

\begin{proposition}\label{prop:shortfs}
Let $Q(t)=(A(t),t,H(t))\to0$ be a Puiseux arc with
$H(t)=O(t)$. Suppose either $d=\infty$ or $|A(t)|^d=O(t)$.
If along the arc
\[
 L=A'f-a\ge0,\qquad D=H'f-g>0,
\]
then \eqref{eq:su} holds with $D_0(T)=D(T)$.
\end{proposition}

We give the proofs in Appendices~\ref{sec:profiles}--\ref{sec:shortpaths}.
The essential uniformity is in Proposition~\ref{prop:window}.
In the scaled flow box the reference motion uses at most
three pieces from a fixed analytic family and adds vertical
velocity $k\ge0$ and an error $\epsilon$ satisfying
\[
 \int k\ge c\,d_0,\qquad
 \int|\epsilon|\le\eta\int k,\qquad \epsilon_X=0 ,
\]
where $d_0$ is a lower bound for the required vertical velocity
on the chosen subinterval. In Proposition~\ref{prop:shortfs}
the spatial scales are $(|A(T)|+T,T,T)$. The exact zero in
the first component ensures that both the gain and the error
are multiplied by $T$ on returning to the original coordinates.
The same cancellation is needed when the two slow fields
require very different longitudinal and transverse scales.
Removing the added velocities gives the genuine endpoint
estimate \eqref{eq:remove}.

The arc-dependent representation in \eqref{eq:Bgood} estimates
a derivative. The control uses \eqref{eq:Bt} and \eqref{eq:alpha}
with bounded parameters. Equations \eqref{eq:alphaL} and
\eqref{eq:Xstar} justify the analytic square root and the zero
first error component. The bound in \eqref{eq:profiles} is
restored at the actual starting point of each piece.

When the term on the axis dominates, we need a source instead.
In a fast flow box consider
\begin{equation}\label{eq:fs}
 \begin{split}
 E&=(1,0,0),\qquad W=(a,f,g),\qquad W(0)=0,\\
 f(x,0,0)&=c x^d+O(x^{d+1}),\quad
 g(x,0,0)=e x^d+O(x^{d+1})
 \end{split}
\end{equation}
with $d\ge1$, $c>0$, and use $t=y$.

\begin{proposition}\label{prop:fs}
Fix $C_0>0$. For every Puiseux arc $(A(t),t,H(t))\to0$ with
\begin{equation}\label{eq:fstarget}
 A>0,\qquad t=o(A^d),\qquad |H|\le C_0 t,\qquad
 H'>(g/f)(A,t,H),
\end{equation}
there is a point $(x_*,t_*,z_*)$ of a fixed set of sources with
\begin{equation}\label{eq:fsgoal}
 D=H(t)-z_*>0,\qquad |x_*-A(t)|+|t_*-t|=o(D).
\end{equation}
This holds for every fixed small time bound on the sources,
for all sufficiently small $t$. The sources are independent
of the tested arc.
\end{proposition}

In Appendix~\ref{sec:fastslow} we select from finitely many
positions $B(t)$ using Lemma~\ref{lem:position}. The limiting
case $B\asymp t^{1/d}$ has reciprocal speed of order $1/t$.
Lemma~\ref{lem:fslowend} uses three flows $E,W,E$ there.
One first chooses a large fixed $L$ so that the middle
duration $O(L^{-d})$ fits the source time bound and only
then lets the target parameter tend to zero. At this scale
a source need only respect the prescribed upper bound.

In the fast flow box reflect the transverse coordinate if
needed to have $t=Y>0$. Write
\[
 \widetilde q=(A(t),t,H(t)),\quad
 E=\partial_X,\quad W=(a_1,f,g),\quad
 n_1=dZ-\mu\,dt-\alpha\,dX .
\]
By \eqref{eq:fastangle} we have $|H|\le C b t$.
Since the determinant with $E$ is negative, opposite signs
give
\begin{equation}\label{eq:conflict}
 L_1=A'f-a_1>0,\qquad
 H'f-g=-n_1 W+\alpha L_1\gtrsim\lbase .
\end{equation}
Let $d$ be the order of $(f,g)$ on the axis. If it is infinite
or $|A|^d=O(t)$, Proposition~\ref{prop:shortfs} gives the
forbidden insertion \eqref{eq:exins}. Otherwise $t=o(|A|^d)$, and $f$ has order
$d$ on the axis by the initial shear. Thus
$|A'f|\gg |A|$ and $a_1=O(|A|)$, so $A'f>0$.
For $A>0$ we have $f>0$ and Proposition~\ref{prop:fs}
gives a forbidden source comparison. For $A<0$ reverse time
and negate $X,Z$. In these coordinates the new field has
components $(a_1,-f,g)$ at the corresponding point, the arc
has components $(-A,t,-H)$, and both inequalities in
\eqref{eq:conflict} persist. The reverse source comparison
is equally impossible.

\noindent\textbf{Two fast fields with opposite initial directions.}
Their convex combination chosen to vanish at zero is a negative
slow field. If the signs of the fast fields differ, the
combination has either zero determinant or sign opposite to
one fast field. Both possibilities have been excluded.

\subsection{Independent and parallel fast fields}\label{sub:fast-pairs}
Let the fields be $E,W$, with independent horizontal velocities
at zero. Choose an analytic first integral $t$ of $E$ and $a$ of
$W$, with $Et=Wa=0$ and $Ea,Wt>0$. Choose $Z$ a first integral
of $E$ with $dZ(0)=dz$. We take all three coordinates zero at
zero, and $da(0),dt(0)$ dual to the two velocities on the plane
and zero on $e_z$. These choices follow from local analytic
flow boxes. The two fields increase $a$ and $t$ separately.
The height equation is $dZ=k(t,a,Z)\dd t$, $k=WZ/Wt$ analytic.

\begin{proposition}\label{prop:independent}
Fix $C_0>0$. Include the chart with $E,W$ interchanged,
swapping $a,t$ and using a first integral of $W$ for height
with the same differential $dz$ at zero. Suppose that $a,t$ strictly increase along a
Puiseux arc from zero. In both choices of coordinates assume
$|Z|\le C_0\max(a,t)$ and let $n$ be a covector along the
arc annihilating its tangent, with positive height component
and $nE,nW<0$. There are fixed sources in
Definition~\ref{def:tests} which, under any given small
time bound, reach the same $a,t$ with strictly smaller
height for every sufficiently small point of the arc.
\end{proposition}

The construction in Appendix~\ref{sec:fastpair} uses the
larger coordinate as parameter and the actual height
equation \eqref{eq:actual}.

Since the two fields increase $a$ and $t$ separately,
opposite determinants would place the tangent
in the strict positive or strict negative quadrant. In the
latter case pass to reverse time with reverse horizontal
coordinates and negated height. The covector is then the
negative of the transformed covector, preserving both
negativities and positivity of its height component. Now both
coordinates increase. By \eqref{eq:qsmall} and invertibility
on the plane their maximum is comparable to $r$, and the
height relative to it is bounded in both choices of first
integral for height. The vertical vector is preserved at
zero in both charts, so $n$, which is close to $dz$, has
positive height component in both. Proposition~\ref{prop:independent}
therefore contradicts \eqref{eq:bothsrc}.

For two fields in the same initial direction we use the order
of separation of the axes. In a flow box of the
first field and after changes of speed, let
\begin{equation}\label{eq:parallel}
 \begin{split}
 E&=(1,0,0),\quad W=(1,f,g),\qquad c>0,\quad d\ge1,\\
 f(x,0,0)&=c x^d+O(x^{d+1}),\quad
 g(x,0,0)=e x^d+O(x^{d+1}).
 \end{split}
\end{equation}
Let $Y,Z$ be the $y,z$ coordinates at $x=0$ on the $W$-orbit
and write $b=-Y$, $t=y$, $s=d+1$. Here the letters $b,s$ refer only to this local comparison.
The expansions at the section are given in \eqref{eq:bc}.

\begin{proposition}\label{prop:parallel}
Fix $C_0>0$. For \eqref{eq:parallel} there exist sources in
Definition~\ref{def:tests} with the following property for
every Puiseux arc $(x(t),t,H(t))\to0$ satisfying
\[
 x,t,b>0,\qquad |H|\le C_0 t,\qquad H'>g/f
\]
at its points. For every fixed small bound on the source times,
at each sufficiently small $t$ there is a source point
$(x(t),t_*,z_*)$ with
\begin{equation}\label{eq:fasttrial}
 z_*<H(t),\qquad |t_*-t|=o(H(t)-z_*).
\end{equation}
\end{proposition}

By \eqref{eq:bcest} the inverse speeds grow like the integrable
power $(b+t)^{-d/(d+1)}$. Restoring $x$ after a height gain $D$
can require truncation by $O(x^{1-d}D)$, but the lost transverse
motion is only $O(x^d x^{1-d}D)=o(D)$.

We return to the lifted arc, with $b$ again denoting the
horizontal penalty. If the determinants have opposite signs,
the limiting plane
tangent must be parallel to the common initial direction.
Use reverse time and negated height if necessary to have
both pointing outwards. Straighten the first field $E$ and
use its $x$ coordinate as time for both, so that
$E=(1,0,0)$, $W=(1,f,g)$ and $x\asymp r$ is positive.
Use $y,z$ at the section $x=0$ also for the transverse
first integrals $Y_W,Z_W$ of $W$. Reflect $y$ to have
$t=y>0$. By \eqref{eq:fastangle}, $|z|\le C b t$ and
opposite signs require $Y_W<0$. If the axes agree, however,
$Y_W=t+O(x)(|t|+|z|)>0$. Otherwise the expansion
\eqref{eq:bc}, with nonzero coefficient $c$ by the generic
shear, gives
\[
 0<t-Y_W=c x^{d+1}/(d+1)+O(x^{d+2}+xt).
\]
Since $t\le t-Y_W$, we have $c>0$, $t=O(x^{d+1})$
and $f>0$. As in \eqref{eq:conflict}, $x'f-1>0$ and
$H'>g/f$ for height $H(t)$. Proposition~\ref{prop:parallel}
gives the forbidden comparison. This completes the proof
of agreement on the lifted arc.

\subsection{Returning to the word and counting crossings}
In the original plane the lift has no horizontal component
and changes the field by $O(h)=o(\lbase)$. Moreover
$\partial r\asymp r$ along each chosen arc. Hence
\eqref{eq:largetrans} gives \eqref{eq:cross} with the same
sign on the actual arc. For another prescribed projection
with $D\pi(0)e_z=0$, the difference in $\partial\pi$ between
the two arcs is
\[
 O(h r)+O(r|\partial h|)=o(r\lbase)
\]
by \eqref{eq:qsmall} and \eqref{eq:h}. The projected fields
differ by $O(h)$, which proves the assertion for this
projection as well.

Within a segment use a parameter $u\in[0,1]$ giving the fraction
of its duration. In the determinant of the projected velocities,
replacing $\partial$ at fixed $u$ by differentiation along
$u=u(s)$ adds to the first column a multiple of the second.
If a determinant at fixed $u$ vanished somewhere for arbitrarily
small $s$, definable selection would therefore contradict
\eqref{eq:cross}. Each segment has constant sign by continuity,
and at a join the two signs agree by the result for negative
fields. This proves the common sign along the word.

Finally consider a fixed definable plane arc from zero.
Near zero we use its distance to zero as parameter, with
outward tangent. At any definably selected intersection this
tangent is a positive multiple of the derivative in $s$ of
the projected point, by the positive order of its distance.
Consequently every crossing is transverse, with the same
direction, including the two sides of a switch. A violation
for arbitrarily small $s$ could again be selected definably.
The angular range from Section~\ref{sub:restart} remains
bounded under the other projections. Indeed by
\eqref{eq:qsmall} we have
$\pi(q)=D_P\pi(0)P+O(r^2)$ uniformly, since a violation of
the height bound could be selected definably. An invertible linear map induces a monotone lift on
angles, gaining or losing $2\pi$ per turn. The interval of
length at most $3\pi$ from Section~\ref{sub:restart} therefore
maps into one of length at most $4\pi$. The remaining error
in angle is $o(1)$. Subtract the angle of the given arc as a
function of radius from the lifted angle of the motion. The
former has a finite limit at zero. The difference ranges over
an interval of length less than $5\pi$, and each multiple of
$2\pi$ can be crossed at most once. Even counting both endpoints, this gives at most four crossings,
as claimed in Proposition~\ref{prop:cross}.

\section{Second variation and independent prices}\label{sec:variations}

Independent prices give a lower bound for the duration
Hessian in terms of a projection of the duration variation.
The projection loses at most seven dimensions among the
selected coordinates. Comparing this bound with an upper
bound from Lie brackets will limit the number of exceptional
switches.

In this section omit all empty positions. Use $i=1,\ldots,N$
for actual segments, with $V_i$ the field at that position,
$q_i,p_i$ the state and covector at its end, and $q_0$ the
initial point. We use \eqref{eq:rates}, allowing also $\partial$
multiplied by a fixed positive factor. Then all $\kappa_i$ in
the formulas are multiplied by the same factor, and are still
bounded above and below by positive constants. For example
in a group of common price scale $\lambda_*=s^{L-\varpi_*}$ one
can use $\partial=s(d/ds)/(L-\varpi_*)$ and have $\kappa_i=1$
within the group.

\subsection{A lower bound on selected coordinates}
Let $\Phi(q_0,t)$ denote the terminal state of the full word,
$t$ the vector of positive durations. Set
\begin{equation}\label{eq:HC}
 H=D_t^2[p_f\Phi(q_0,t)],\qquad
 \mathcal K=\ker(D_t\Phi)_{\hor}.
\end{equation}
With $p_f,q_0$ fixed and $\mathcal L=(D_t\Phi)_{\hor}$,
the duration Hessian in \eqref{eq:moving} at the minimum is
\[
 H-\mathcal L^{\mathsf T}D^2U_{\lbase}(P)\mathcal L .
\]
It is positive semidefinite, since the durations retained here
are strictly positive. Thus $H$ is nonnegative on $\mathcal K$.

\begin{lemma}\label{lem:subh}
Let $\mathcal J$ be any nonempty set of positions within one
group with common price scale $\lambda_*$. There is a subspace
$G\subset\R^{\mathcal J}$ of codimension at most seven such
that for all $v\in\mathcal K$,
\begin{equation}\label{eq:subh}
 H(v,v)\ge \frac{c\lambda_*}{\max_{i\in\mathcal J} t_i}
        |\operatorname{proj}_G v_{\mathcal J}|^2 .
\end{equation}
The subspace may depend on $s$, but $c>0$ does not.
\end{lemma}

\begin{proof}
Along the selections of Section~\ref{sec:positions}
we differentiate the stationarity equations
\[
 (D_t\Phi)^{\mathsf T}p_f^{\mathsf T}=-(\Lambda_i)_i
\]
with respect to $\rho_j=\Lambda_j/\lambda_*$ for $j\in\mathcal J$.
The open box in Proposition~\ref{prop:repeat} allows us to
fix $s$ and all other multipliers.
For $A=D_{\rho_{\mathcal J}}t$ and the inclusion $\iota:\R^{\mathcal J}\to\R^N$ by zero
extension, this gives
\begin{equation}\label{eq:rank5}
 HA=-\lambda_*\iota+R,\qquad \rank R\le5.
\end{equation}
Indeed, the direct derivative of the right side gives the
inclusion term. The derivatives through $q_0$ and $p_f$
have ranks at most three and two respectively, since the
last component of $p_f$ is fixed.
Every entry of row $i$ of $A$ is $O(t_i)$ by \eqref{eq:tder}.

Take $G=\{w:Rw=0,\ Aw\in\mathcal K\}$. Its codimension
is at most $5+2$. For $w\in G$,
\[
 0\le H(Aw,Aw)=-\lambda_* w\cdot(Aw)_{\mathcal J}
       \le C\lambda_*\max_{i\in\mathcal J} t_i\,|w|^2 .
\]
Only the selected rows are used in this upper bound. Since
$H(v,Aw)=-\lambda_* v_{\mathcal J}\cdot w$, Cauchy--Schwarz
on $\mathcal K$ gives \eqref{eq:subh}.
\end{proof}

\subsection{Pairs of segments}
Introduce a scalar coordinate $u$ on the chosen family with
$d/du=\partial$ and vary the starting point as $q_0(u)$,
independently of the times. This is a local logarithmic
coordinate on $s>0$. At the chosen point, put
\[
 \mathcal H=D_{u,t}^2[p_f\Phi(q_0(u),t)] .
\]
We hold $p_f$ fixed in this Hessian. The initial points $q_0(u)$
all belong to the same admissible set. Thus \eqref{eq:moving}
applies to them with the prices fixed at their central values.
Using the full derivative in $(u,t)$ in place of $\mathcal L$ gives
\begin{equation}\label{eq:kernel}
 D_{u,t}\Phi_{\hor}\,v=0
     \quad\Longrightarrow\quad \mathcal H(v,v)\ge0 .
\end{equation}
The pure duration submatrix of $\mathcal H$ is $H$.

Write $e_i$ for the unit vector of duration $i$ in the
extended space, and define
\begin{equation}\label{eq:bi}
 \begin{split}
 b_i^*&=(1,\partial t_1,\ldots,\partial t_i,0,\ldots,0),\\
 B_i&=\sum_{m\le i}\Lambda_m\partial t_m,\qquad
 \widehat B_i=\sum_{m\le i}\kappa_m\Lambda_m\partial t_m .
 \end{split}
\end{equation}
Take zero sums at $i=0$. Thus $p_i\partial q_i=-B_i$.
For $i<j$ let $\Psi_{ij}$ be the flow from $q_i$ to the start
of segment $j$, keeping all intervening durations fixed.
Write $W_{ij}=\Psi_{ij}^* V_j$ for the pullback field.
In particular $W_{i,i+1}=V_{i+1}$.
For each chosen pair $(i,j)$, indexed by its first position,
consider a variation
\begin{equation}\label{eq:pairvariation}
 a_i=\sigma_i b_i^*+l_i e_i+h_i e_j,\qquad
 r_i=\sigma_i\partial q_i+l_i V_i(q_i)+h_i W_{ij}(q_i).
\end{equation}
If $D_i$ is the differential of the whole suffix after $i$,
the terminal derivative in this direction is $D_i r_i$.
We will choose the coefficients so that $r_i$ lies on the
line through a given analytic vector $Z(q_i)$ with
$p_i Z(q_i)$ bounded away from zero. In this case set
$k_i=D_i Z(q_i)/(p_i Z(q_i))$. A second option is to impose
that the terminal derivative itself is vertical, in which
case set $k_i=e_z$. Use one convention and the same $Z$ for
the whole group of pairs under comparison.
Then $p_f k_i=1$, $k_i$ is bounded and
\begin{equation}\label{eq:kdiff}
 |k_i-k_{i-1}|\le C t_i .
\end{equation}
Indeed the state, covector and suffix differential change
by $O(t_i)$ across one segment. For a vertical vector in a
fixed flow box we take its expression as a vector field in
the original coordinates. In the use of \eqref{eq:kdiff}
we assume $p Z$ bounded away from zero throughout, as holds
for such a vector with $Z(0)=e_z$.

Set
\begin{equation}\label{eq:UC}
 \begin{split}
 C_i&=\Lambda_i l_i+\Lambda_j h_i,\qquad
 \widehat C_i=\kappa_i\Lambda_i l_i+\kappa_j\Lambda_j h_i,\\
 U_i&=\sigma_i B_i+C_i,\qquad
 \widehat U_i=\sigma_i\widehat B_i+\widehat C_i .
 \end{split}
\end{equation}
Since $p_i W_{ij}=-\Lambda_j$, \eqref{eq:pairing} gives
$D_i r_i=-U_i k_i$.

\subsection{The mixed derivatives}\label{sub:mixed}
For a segment $m$ push its field $V_m$ through the fixed
suffix after $m$, obtaining a field $\widetilde V_m$ near
the endpoint. Define the bounded row
$\xi_m=p_f D\widetilde V_m(q_N)$. At a fixed target point, varying a later duration differentiates
both the flow and its inverse. The bracket $[V_m,W_{mj}]$ in
\eqref{eq:commute} therefore has a plus sign.
For each pair $(i,j)$ put
\begin{equation}\label{eq:hinge}
 \begin{split}
 Z_i^*&=-\partial p_f-\sum_{m>i}(\partial t_m)\xi_m,\qquad
 L_i^*=l_i\xi_i+h_i\xi_j,\\
 Q_i&=l_i h_i p_i[V_i,W_{ij}](q_i),\\
 E_i&=h_i\sum_{i<m<j}(\partial t_m)
                        p_m[V_m,W_{mj}](q_m).
 \end{split}
\end{equation}
In particular $E_i=0$ for adjacent positions. By
\eqref{eq:tder} and boundedness of the Puiseux covector
$p_f$, $Z_i^*=o(1)$ and $|Z_i^*-Z_{i-1}^*|\le C t_i$.
The diagonal of the second variation is
\begin{equation}\label{eq:Hpair}
 \mathcal H(a_i,a_i)=Q_i-\sigma_i E_i
  -\sigma_i\widehat U_i-U_i(\sigma_i Z_i^*+L_i^*)k_i.
\end{equation}
Indeed, differentiating along the entire family and subtracting
the duration derivatives after $i$ leaves $-\sigma_i E_i$
from the intervening segments. See \eqref{eq:commute}--\eqref{eq:allpairs}
for the calculation. When $D_i r_i$ itself is vertical,
\eqref{eq:kernel} gives $\mathcal H(a_i,a_i)\ge0$ for
\emph{every} such pair.

\subsection{An upper bound and exceptional switches}
We call the pairs \emph{ordered} if the second index of
each is at most the first index of the next. For these pairs
we can discard the entire part quadratic in the possibly
large coefficients $\sigma_i$.

\begin{lemma}\label{lem:upperH}
For ordered pairs with variations \eqref{eq:pairvariation} suppose
$|l_i|+|h_i|\le C$, $|\sigma_i|\le C\Sigma$ with
$\Sigma\ge1$ possibly depending on $s$. Put
$A_*=\max_{(i,j)}(\Lambda_i|l_i|+\Lambda_j|h_i|)$.
For $v=\sum_i u_i a_i$,
\begin{equation}\label{eq:upperH}
 \mathcal H(v,v)\le
   \sum_i u_i^2(Q_i-\sigma_i E_i)
       +C' A_* \Sigma\sum_i u_i^2 .
\end{equation}
\end{lemma}

The proof in Appendix~\ref{app:hessian} uses tail sums of
$\sigma_i u_i$ and takes a difference in each matrix index.
The resulting diagonal of the part to be subtracted is
$(1+o(1))(\widehat B_i-\widehat B_{i-1})$. The off-diagonal
terms are bounded in quadratic form by $O(\sum_m t_m)$
times that diagonal. This is why \eqref{eq:upperH} has an
error linear in $\Sigma$ even for large $\sigma_i$.

We now bound the number of exceptions. The finitely many
ratios in the proof have extended limits by definability
or after passage to a subsequence.

\begin{corollary}\label{cor:exc}
Under the hypotheses of Lemma~\ref{lem:upperH} the following hold.
\begin{enumerate}
\item Except for at most three pairs,
$Q_i-\sigma_i E_i\ge-O(A_*\Sigma)$.
\item Suppose the pairs are in a single group of common price
scale $\lambda_*$. At each pair designate one of the two
duration coordinates $m(i)$ at which the coefficient $l_i$
or $h_i$ has modulus bounded below, with
$\Sigma t_{m(i)}=o(1)$. Except for at most twenty pairs,
\begin{equation}\label{eq:stricth}
 (Q_i-\sigma_i E_i)/(\lambda_*\Sigma)\longrightarrow+\infty .
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
\textup{(1)} Four failures would give a negative definite upper bound
in the four corresponding coefficients $u_i$ by
\eqref{eq:upperH}. One can impose a zero initial component
and zero terminal horizontal derivative by at most three
linear conditions. This contradicts nonnegativity on that
kernel. For $A_*=0$ the assertion follows with a zero
remainder by the same reasoning.

\textup{(2)} From twenty-one failures take eleven pairs with no shared
duration coordinate, by taking every other one. Let
$\mathcal J$ consist of their eleven designated coordinates.
The duration part of $v=\sum u_i a_i$ restricted to these
coordinates is a diagonal map of $u$ bounded below, plus
$o(|u|)$ by \eqref{eq:tder} and the bound on $\Sigma t_{m(i)}$.
Impose a zero initial component and zero terminal horizontal
derivative, and require the restricted vector to lie in $G$
of Lemma~\ref{lem:subh}. These are at most ten conditions,
so some nonzero $u$ satisfies them. For this vector
\[
 \frac{c\lambda_* |u|^2}{\max_{m\in\mathcal J}t_m}
 \le\mathcal H(v,v)\le C\lambda_*\Sigma |u|^2 ,
\]
using $A_*=O(\lambda_*)$ and failure of \eqref{eq:stricth}.
This is impossible.
\end{proof}

\subsection{Intervening segments after rescaling}
To skip short intervening segments we use fixed analytic
coordinates $(x,y,z)$ with vertical coordinate vector $Z$
satisfying $p Z\gtrsim1$. On a subword consider scales
$R,S,M>0$ and durations $d_i>0$ bounded above. In these
coordinates put
\begin{equation}\label{eq:scaleweak}
 \begin{split}
 (x,y,z)&=(R X,S Y,z_*+M Z'),\quad
 D=\operatorname{diag}(R,S,M),\\
 \mathcal V_i&=d_i D^{-1}V_i,\qquad \bar p=pD/M .
 \end{split}
\end{equation}
The fields on the right are evaluated at the indicated
unscaled point. All scale factors and the translation $z_*$
are frozen when taking spatial and duration derivatives.

\begin{lemma}\label{lem:compressed}
Assume the scaled path and covectors are bounded and the scaled
fields are bounded with their first two derivatives on a fixed
neighborhood of the scaled path. For ordered pairs $(i,j)$
with variations \eqref{eq:pairvariation}, suppose
\begin{equation}\label{eq:smallpair}
 t_m/d_m=o(1)\quad(i<m<j),\qquad
 \Lambda_i d_i+\Lambda_j d_j=o(M).
\end{equation}
Suppose $J=(\partial x/R,\partial y/S)$ at $q_i$ is bounded
and its determinants with the two scaled plane velocities,
at the end of $i$ and start of $j$ respectively, have the
same sign and are bounded away from zero. Then except for
at most three pairs,
\begin{equation}\label{eq:weakbr}
 \bar p_i[\mathcal V_i,\mathcal V_j](q_i)\le o(1)
\end{equation}
in scaled coordinates.
\end{lemma}

The intervening flow is $I+o_{C^2}(1)$. The signed minors of
the three horizontal columns in \eqref{eq:pairvariation} give
$(l_i/d_i)(h_i/d_j)\le-c<0$ and $|E_i|\lesssim
 M\sum_{i<m<j}t_m/d_m$. Appendix~\ref{sub:compressed}
deduces \eqref{eq:weakbr} using only Corollary~\ref{cor:exc}(1).

\part{Local bounds on repetitions}\label{part:ordered}
\section{Transport of bracket pairings}\label{sec:transport}

To compare different switches we write the bracket pairing
as a difference of scalars times two transverse velocities,
up to a controlled error. Either velocity can tend to zero.
We track these quantities between switches.

\subsection{Fixed scales in the derivatives}\label{sub:frozen}
For a group write $\lambda_*$ for the common price scale and
use $\partial$ such that $\partial\lambda_*=\lambda_*$.
The prices in the group are distinct fixed multiples of
$\lambda_*$. We work in fixed analytic coordinates $(x,y,z)$
with the vertical vector at zero equal to $e_z$ in the original
coordinates. In this and the next section let $i$ index
letters and let $m$ index segments. We denote the actual letter
on $m$ by $i(m)$. Bars denote quantities in this chart
before scaling. For each letter we choose one time scale $d_i$
for all its occurrences. We set
\begin{equation}\label{eq:scaletrans}
 \begin{split}
 &D=\operatorname{diag}(D_x,D_y,D_z),\qquad
 q=D^{-1}\bar q,\qquad
 V_i=d_i D^{-1}\bar V_i,\qquad p^0=\bar pD/D_z,\\
 & T=\sum_m t_m/d_{i(m)}=o(1),\qquad 0<d_i\le1 .
 \end{split}
\end{equation}
All factors are positive Puiseux germs. We use $p^0$ for
the unnormalized covector in these coordinates. The field
is evaluated at $\bar q=Dq$, and time on a segment of
letter $i$ is divided by $d_i$. The choice of box depends on the application.

Use a dot for differentiation in the scaled time. A parameter
derivative of a scaled quantity is always taken with the
scales frozen at the current parameter. For example
$\partial q=D^{-1}\partial\bar q$, and
$\partial(p^0 V_i)=(d_i/D_z)\partial(\bar p\bar V_i)$
along a chosen point arc. We apply one linear scaling locally to the original family.
In particular
\begin{equation}\label{eq:frozen}
 |\delta f|\lesssim |f|
\end{equation}
on a definably selected arc for a scalar $f$ equal to an
unscaled definable scalar times a product of frozen factors.
Here $\delta$ denotes differentiation in the parameter along
the selection, using the same Euler derivative as $\partial$.
This follows by \eqref{eq:euler} applied to the unscaled
scalar, also if it vanishes identically.

On segment $m$ of letter $i$, put $\tau_m=t_m/d_i$. If $q_-$
is its initial point, then at fraction $u$ its state is
$q=\exp(u\tau_m V_i)(q_-)$. Write $J=\partial q$ at fixed
$u$. At a switch the end of one segment and the start of the
next agree for every $s$, so both $J$ and $\partial p$ agree
from the two sides. With $V=V_i$ and $p=p^0$, differentiation
of the flow and its adjoint gives
\begin{equation}\label{eq:Jdelta}
 \begin{split}
 \dot p&=-p DV,\qquad \dot J=DV\,J+\omega V,
        \qquad\omega=\partial t_m/t_m=O(1),\\
 \delta q&=J+\Delta V,\qquad
 \delta p=\partial p-\Delta p DV,\qquad
 \Delta=(t_m/d_i)\partial u=o(t_m/d_i).
 \end{split}
\end{equation}
Here $\delta$ follows the selected fraction $u=u(s)$.
In the first line $\partial\tau_m=\omega\tau_m$ since $d_i$
is frozen. In the second line $\partial u=o(1)$ since $u$
is bounded and definable.
To use commuting derivatives at a selected point, take the
signed time from that point as the second variable on its
segment. In this local description the Euler derivative at
the selected point is $\delta$, and it commutes with the dot
derivative. We use one-sided segment extensions at endpoints.
A bound established along every definably chosen point for a
definable ratio is uniform on the word portion. Indeed if the
ratio were unbounded one could select points where it tends
to infinity. We use this observation only for a fixed finite
word.

\subsection{Transverse velocities and a finite list of brackets}
Choose a reference field $E$ among the letters and put $e=e_z$
in scaled coordinates. Assume $E,J,e$ are independent. Let
$\pi,\psi$ be the first and second coordinate rows in this
basis, so for any field $W$ we write
\begin{equation}\label{eq:decomp}
 W=a_W E+b_W J+c_W e,\qquad a_W=\pi W,\quad b_W=\psi W .
\end{equation}
Subscripts of $a,b,c$ may be letters. With no subscripts use
the actual letter. For example $a=\det(J,V)_{\hor}/
\det(J,E)_{\hor}$, where the determinant is taken in the
first two coordinates. Define, for any letter $j$,
\[
 K_{j,k}=\ad_E^k V_j,\qquad F_{j,k}=p K_{j,k}\qquad(k\ge1),
 \qquad P=p E,\qquad P_j=pV_j .
\]
There is a common $d\ge2$ such that
\begin{equation}\label{eq:noeth}
 K_{j,d+1}=\sum_{k=2}^d u_{j,k} K_{j,k},
 \qquad |u_{j,k}|\le C .
\end{equation}
Indeed before scaling, the submodule generated by the
brackets from $k=2$ onward in the free module of analytic
germs of rank three is finitely generated. We use
Noetherianity of the convergent power series ring
\cite[Corollary~3.15]{Ad}, passing to real coefficients as
in Lemma~\ref{lem:normalize}. Take a common cutoff for
the finitely many original ordered pairs and express the next
bracket by generators up to that cutoff on a small neighborhood.
The scaled coefficients acquire only the factors
$d_E^{d+1-k}\le1$. This observation will also be used with
a normalized covector.

\subsection{Bounds for possibly small transverse velocities}\label{sub:markedbounds}
We specify the hypotheses for the first of two local estimates.
They apply throughout a subword in a single group, in the
scaling \eqref{eq:scaletrans}. We take $p=p^0$ and
$\xi=\lambda_*/D_z$. Assume that $p,\partial p,J$ are
bounded and $p_z=p e=1+o(1)$. We require bounds on the
scaled fields and their spatial derivatives through order
$d+1$, sufficient for differentiating $K_{j,d}$.
For all letters $|a_j|+|b_j|\le C$, and $a>0$ on each
actual segment. Suppose
\begin{equation}\label{eq:base0}
 |pJ|+|p V|+|\delta(p V)|\le C\xi
\end{equation}
with the last derivative on each
selection in the segment. In \eqref{eq:decomp} we also
use $J+\Delta V$ in place of $J$ for computations along
that selection. The coefficients of $V$ then become
$a/(1+\Delta b), b/(1+\Delta b), c/(1+\Delta b)$.
Thus the first is $(1+o(1))a$, and \eqref{eq:base0}
still holds.

We require one of the following sets of bounds, in both
bases and for all $1\le k\le d$.
\begin{itemize}
\item In the first case $\sigma=1$. For some $0<m_0\le C$
we have
\begin{equation}\label{eq:firstscale}
 \begin{split}
 &\|\pi\|+\|\psi\|\lesssim 1/m_0,\qquad
 |P|+|c_j|\lesssim m_0,\qquad \xi\lesssim a m_0,\\
 &|\pi K_{j,k}|+|\psi K_{j,k}|\lesssim1 .
 \end{split}
\end{equation}
\item In the second case $E=\partial_x$ and
$0<S_0\lesssim r\lesssim\sigma\le1$, with $r$ allowed to
vary along the word. We have
\begin{equation}\label{eq:secondscale}
 \begin{split}
 &\|\pi\|\lesssim r/S_0,\quad \|\psi\|\lesssim1/S_0,\quad
 |P|\lesssim S_0/\sigma,\quad \xi\lesssim\min(S_0,a S_0/r),\\
 &|\pi K_{j,k}|\lesssim \sigma^{1-k},\qquad
 |\psi K_{j,k}|\lesssim\sigma^{-k}.
 \end{split}
\end{equation}
\end{itemize}
In both cases $\int_0^T a=O(\sigma)$ is required. We assume
nonsingularity and the coefficient bounds both at fixed
fractions and along definable selections.

\subsection{A scalar at switches}
To extract a difference from the bracket, subtract the
vertical component of $E$ measured by $p$ and put
\begin{equation}\label{eq:Sdef}
 \begin{split}
 &\theta=P/p_z,\quad U=E-\theta e,\quad
 V=aU+bJ+\gamma e,\quad \gamma=(pV-bpJ)/p_z,\\
 &\ell=p DV-a\,p DE+b\,\partial p,\qquad G=\ell U,\qquad S=G/a .
 \end{split}
\end{equation}
Thus $p U=0$, $c=\gamma-a\theta$ and $|\gamma|\lesssim\xi$.
On $E$ we have $S=0$. At a switch we use the same $J,\partial p$
for both sides. We claim that
\begin{equation}\label{eq:Sbracket}
 p[V_i,V_j]=a_i a_j(S_j-S_i)+O(\xi)
               \qquad (i\to j).
\end{equation}
Indeed expand using \eqref{eq:Sdef}. Terms involving
$\gamma_i,\gamma_j$ are $O(\xi)$. In
$b_i p DV_j J-b_j p DV_i J$ substitute
$p DV_j J=\partial P_j-(\partial p)V_j$ and the analogous
formula for $i$. Here $\partial P_i,\partial P_j=O(\xi)$
at the switch by \eqref{eq:base0}. The two terms in
$b_i b_j$ cancel, leaving
\[
 a_i p DV_j U-a_j p DV_i U+
 (a_i b_j-a_j b_i)(\partial p)U+O(\xi).
\]
This is \eqref{eq:Sbracket}, since the terms involving
$p DE$ in $a_i G_j-a_j G_i$ also cancel.

On changing to the derivative along a selection, use
$J+\Delta V$ and $\partial p-\Delta p DV$. The new row in \eqref{eq:Sdef} is
\[
 p DV-\frac{a}{1+\Delta b}p DE+
 \frac{b}{1+\Delta b}(\partial p-\Delta p DV)
 =\frac{\ell}{1+\Delta b}.
\]
Since the new first coefficient is $a/(1+\Delta b)$ and $U$
is unchanged, $S$ is unchanged. This identity also
holds in a local extension along the segment, so for the
time derivative of $S$ we may use commuting derivatives at
a chosen point.

\subsection{Estimates along the segments}
For the choice $p=p^0$ in this section we use
\begin{equation}\label{eq:Zpair}
 Z_{j,k}=\sigma^{k-1} F_{j,k}\qquad (1\le k\le d).
\end{equation}
Appendix~\ref{app:transport} gives the following estimates
under the bounds just specified. First, \eqref{eq:aW}
for every letter $W$ gives \eqref{eq:amp} and relative
variation $1+O(T)$ of the active $a$. Second, at a selected
point use the commuting derivatives of Section~\ref{sub:frozen}
in $G,a$ and extend them locally in time along the segment.
Then
\[
 \dot P=-F_{i,1},\qquad |F_{i,1}-aS|\lesssim |P|+\xi,\qquad
 \dot G=aF_{i,2}+O\big(|G|+(\xi+a|P|)/\sigma\big).
\]
Since $|\dot a|\lesssim a$, dividing the equation for $G=aS$
by $a$ gives
\[
 |\dot S-F_{i,2}|\lesssim |S|+(\xi/a+|P|)/\sigma.
\]
Only $\xi$ incurs the loss $1/a$. The identity of $S$ in
both conventions and the factor $1+o(1)$ in $a$ give
\eqref{eq:orderflow} at fixed fraction.

For every letter, including inactive ones, \eqref{eq:FK}
gives an equation for $\dot Z_{j,k}$ with leading term
$(a_*/\sigma)Z_{j,k+1}$. The same measurable
$a_*\in[a/2,2a]$ works for every letter and level
(Appendix~\ref{sub:commonshift}). Since \eqref{eq:noeth}
starts at level two, the error bound \eqref{eq:orderchain}
can start at level one or omit level one entirely.

\subsection{How transport limits repetition}\label{sec:count}
Call a consecutive string containing all $n$ letters a
\emph{block}. For Proposition~\ref{prop:ordered} in
Appendix~\ref{app:count}, mark a nonempty set of letters
with $a_i=O(\sigma)$ when active. The others must have a
positive lower bound when active. Besides the transport
estimates we need \eqref{eq:order} at successive switches,
\[
 S_i-S_j\gg \xi/\min(a_i,a_j)^2
       \quad\text{if either letter is marked},\qquad
 S_j-S_i\le C\xi\quad\text{otherwise}.
\]
Here the first comparison requires a positive difference.
Under these hypotheses the number of disjoint blocks is
bounded in terms of $n,d$ alone. We explain why the two
starting levels matter.

By Lemma~\ref{lem:dir}, a chain with nonnegative shift
coefficient and small integrated errors has a bounded
partition on which the first vector has nearly constant
direction wherever it exceeds the error threshold. One also
has the size comparison \eqref{eq:quasi}. Lemma~\ref{lem:polylim}
controls higher terms even when the integral of the shift is
small, by rescaling each level with a power of that integral.

In Appendix~\ref{app:count} we select blocks on which $|S|$
attains successive maxima and use \eqref{eq:Dsplit} to
separate two sets of letters. Those in $\mathcal D$, including
$E$, have $a_i$ nearly constant and large compared with the
integral of $a$ on the span of the retained blocks. For the
other letters, repeated violations of \eqref{eq:secondsmall}
would give large values of $Z_{j,2}$ of both signs on many
disjoint intervals, by Lemma~\ref{lem:polylim}. Applying
Lemma~\ref{lem:dir} starting at $k_0=2$ rules this out.

Starting now at $k_0=1$, use the first vector $W_1$ of
\eqref{eq:zd}, whose entries are $Z_{i,1}$ divided by the
corresponding reference values of $a_i$ for $i\in\mathcal D$.
On an interval of nearly constant direction it is still
necessary to compare its magnitudes at the two ends $u,v$
of a gap between successive occurrences in $\mathcal D$.
On the larger interval $I$ of \eqref{eq:gapshort}, put
$A=\int_I a$ and $K=|W_1(u)|+|W_1(v)|$. The gap contributes
only $o(A)$ to $\int_I a_*$. Since $|W_2|=O(\sigma K/A)$,
the integrated shift in $W_1$ over the gap is
$o(A)O(\sigma K/A)/\sigma=o(K)$. Together with the error
bound this gives \eqref{eq:across}.

Both local estimates end with the following argument. On a
subset of the letters containing $E$, suppose $w_E=0$ and
$|w|\to1$. Suppose also that $w_j\le w_i+2\delta+o(1)$
for successive occurrences $i,j$ in this subset, with
$\delta<1/(20n^{3/2})$. Two whole blocks contain paths in
both directions between $E$ and each letter. Deleting loops
leaves at most $n-1$ edges per path. Thus
\begin{equation}\label{eq:walk}
 \max_i |w_i|\le 2n\delta+o(1),\qquad
 |w|\le 2n^{3/2}\delta+o(1)<1/2 .
\end{equation}
In Appendix~\ref{app:count} the vector is a unit direction
of $W_1$ on $\mathcal D$. The magnitude comparison
\eqref{eq:across} permits division by a common norm on the
two sides of a gap. All intervening segments enter that
comparison, even between nonconsecutive selected blocks.

\section{Two criteria for a local bound on cycles}\label{sec:localcriteria}

We derive the two switch inequalities of \eqref{eq:order}
from Corollary~\ref{cor:exc}. When all transverse coefficients
have positive limits, the weak estimate alone suffices and
allows a large vertical component of the scaled parameter
derivative.

\subsection{The sign from the second variation}
Use the scaling \eqref{eq:scaletrans} on a subword within
one group. Assume $p^0_z=1+o(1)$, the coefficients $a_i,b_i$
in \eqref{eq:decomp} are bounded, and $a_i>0$ when $i$ is
active. At an adjacent switch with letters $i,j$ put
$h_0=\min(a_i,a_j)$. Take the coefficients in
\eqref{eq:pairvariation} for this switch to be
\begin{equation}\label{eq:scaledvar}
 l=d_i h_0/a_i,\qquad h=-d_j h_0/a_j,\qquad
 \sigma_{\rm var}=h_0(b_j/a_j-b_i/a_i).
\end{equation}
They are bounded, and the variation has zero first two
coordinates at the switch in the fixed analytic chart.
Indeed after scaling its three terms in \eqref{eq:pairvariation}
have horizontal sum
$\sigma_{\rm var}J+h_0(V_i/a_i-V_j/a_j)$ projected to the
plane, which vanishes by \eqref{eq:decomp}. The bracket term
in the original second variation is
\begin{equation}\label{eq:Qscaled}
 Q_{\rm var}=-D_z\frac{h_0^2}{a_i a_j}\,p^0[V_i,V_j] .
\end{equation}
This follows by invariance of Lie brackets under the coordinate
change and the two constant multipliers in the fields.
Put
\[
 D_*=\max_i d_i,\qquad \xi=\lambda_*/D_z,\qquad \zeta=\xi D_* .
\]
Corollary~\ref{cor:exc}(1) with $A_*=O(\lambda_*D_*)$ and
$\Sigma=1$ gives, except for at most three switches,
\begin{equation}\label{eq:weakQ}
 p^0[V_i,V_j]\le C\zeta
    \qquad\text{when }a_i,a_j\text{ are bounded below}.
\end{equation}
If at a collection of switches at least one of $|l|,|h|$
in \eqref{eq:scaledvar} is bounded below, then by
Corollary~\ref{cor:exc}(2), except for at most twenty of
these switches,
\begin{equation}\label{eq:strongQ}
 -p^0[V_i,V_j]\gg \xi\,a_i a_j/h_0^2 .
\end{equation}
All limits here concern finitely many definable ratios
for a fixed word. At small transverse coefficients we need
\eqref{eq:strongQ} to dominate the $O(\xi)$ error of
\eqref{eq:Sbracket}. This explains the duration hypothesis
in the next proposition.

\begin{proposition}\label{prop:marked}
On a subword with $n\ge2$ letters in a group of
Proposition~\ref{prop:repeat}, assume the bounds of
Section~\ref{sub:markedbounds}. Thus $p=p^0$, $d$ is fixed
by \eqref{eq:noeth} and either \eqref{eq:firstscale} or
\eqref{eq:secondscale} holds.
Let a nonempty set of letters have
$a_i=O(\sigma)$ when in use, and all remaining letters have
$a_i$ bounded below when in use. Suppose that at every
switch involving the first set, one of $|l|,|h|$ in
\eqref{eq:scaledvar} is bounded below. Then the subword
contains only boundedly many disjoint blocks containing
all letters, with a bound depending only on $n,d$.
\end{proposition}

\begin{proof}
Mark the first set of letters. Omit the exceptional switches
of \eqref{eq:weakQ} and \eqref{eq:strongQ} by subdividing
the subword at them. By \eqref{eq:Sbracket} the strong
estimate gives the first inequality in \eqref{eq:order},
since $a_i a_j/h_0^2\ge1$. The weak estimate for the
remaining switches gives the second inequality, since
$\zeta\le\xi$. The other hypotheses of
Proposition~\ref{prop:ordered} have been verified in
Section~\ref{sec:transport}, using also $|P|\le C\xi$
on $E$ by \eqref{eq:base0}. Apply that proposition on each
piece. At most one additional disjoint block crosses each
division point.
\end{proof}

\subsection{Positive limiting coefficients}
We now take $p=p^0/p^0_z$, $P_i=pV_i$, $P=pE$,
$F_{j,k}=p K_{j,k}$. This second criterion is independent
of Section~\ref{sub:markedbounds}.

\begin{proposition}\label{prop:unmarked}
For a subword with $n\ge2$ letters in one group of
Proposition~\ref{prop:repeat}, take the scaling \eqref{eq:scaletrans} and the order $d$ of
\eqref{eq:noeth}. Suppose $p^0_z=1+o(1)$, $p^0$ and the
scaled fields with spatial derivatives through order $d+1$
are bounded, and $0<T\lesssim\sigma\le1$, $T=o(1)$.
Use $D_*=\max_i d_i$, $\xi=\lambda_*/D_z$ and $\zeta=\xi D_*$.
Assume at fixed
fractions and along arbitrary definable selections that
$E,J,e$ are independent and
\begin{equation}\label{eq:unmarked}
 \begin{split}
 &a_i=A_i+o(1),\quad A_i>0\ \text{constant},\quad
 |b_i|\lesssim1,\quad |pJ|\lesssim\xi,\\
 &|\pi K_{j,k}|\lesssim\sigma^{1-k},\qquad
 |\psi K_{j,k}|\lesssim\sigma^{-k},\\
 &|DV_i\, e|+|DK_{j,k}\,e|\lesssim D_* .
 \end{split}
\end{equation}
The coefficient limits hold for all letters throughout the
subword. Then the number of disjoint blocks containing all
letters is bounded in terms of $n,d$ only.
\end{proposition}

\begin{proof}
Normalization gives $(\partial p)e=0$. Hence the possibly
large $pJ$ occurs only in vertical components multiplied
by $O(D_*)$. Appendix~\ref{sub:normalized} derives the
following bounds with $\zeta=\xi D_*$.
Writing $M_1=\max_j|F_{j,1}|$, $M_P=\max_j|P_j|$
pointwise, we have
\begin{equation}\label{eq:unmarkflow}
 \begin{split}
 |\dot P_j|&\lesssim M_1+M_P+\zeta,\\
 p[V_i,V_j]&=a_i F_{j,1}-a_j F_{i,1}+O(|P|+\zeta)
                    \quad\text{at a switch }i\to j .
 \end{split}
\end{equation}
For $Z_{j,k}=\sigma^{k-1}F_{j,k}$ there is a common measurable
$a_*$ bounded above and below by positive constants such that
\begin{equation}\label{eq:unmarkZ}
 \left|\dot Z_{j,k}-(a_*/\sigma) Z_{j,k+1}\right|
       \lesssim |Z_{j,k}|+M_1+(|P|+\zeta)/\sigma .
\end{equation}
At the last level omit the shift and add
$C\sum_{\ell=2}^d |Z_{j,\ell}|$ on the right using
\eqref{eq:noeth}.

Cut at the exceptional switches (at most three) of \eqref{eq:weakQ}.
On each remaining interval use
\[
 W_1=\big((F_{i,1}/A_i)_i,\ (T^{-1/2} P_i)_i,\ T^{-1/2}\zeta\big),
 \qquad
 W_k=(Z_{i,k}/A_i)_i\quad(2\le k\le d).
\]
By \eqref{eq:unmarkflow}--\eqref{eq:unmarkZ} these satisfy
\eqref{eq:chain} with the first shift in the first $n$
coordinates, $Q=0$, $\alpha=a_*/\sigma$ and
\[
 \beta=C(1+T^{-1/2}+\sqrt T/\sigma),\qquad \gamma=0 .
\]
Thus $\int\alpha=O(1)$ and $\int\beta=o(1)$ since $T=O(\sigma)$.
Apply Lemma~\ref{lem:dir} with $\delta<1/(20n^{3/2})$.
The vector $W_1$ never vanishes.

Suppose a single direction interval contains two whole blocks.
We may use a subsequence with their indices fixed. On the span
of the two blocks let $M=\max_{i,t}|F_{i,1}|/A_i$.
By the actual price at one use of each letter and
\eqref{eq:unmarkflow},
\[
 \sup M_P\lesssim\zeta+T M .
\]
A letter attaining $D_*$ occurs at two distinct positions.
The corresponding two values of $P_i$ differ by at least
$c\zeta$, since $p^0_z=1+o(1)$ and the price multipliers
are distinct constants. Integrating the first line of
\eqref{eq:unmarkflow} again gives
$\zeta\lesssim T M$ and hence $\sup M_P\lesssim T M$.

Let $w$ be the first $n$ coordinates of the unit direction
of $W_1$ at a point of maximum $M$. We have $w_E=0$
and $|w|\to1$, since the remaining coordinates are
$O(\sqrt T)$ after normalization. At every switch divide
\eqref{eq:unmarkflow} in its second line by
$A_i A_j |W_1|$ and use \eqref{eq:weakQ}.
The remainder is $O(\sqrt T)$ in view of the last $n+1$
coordinates of $W_1$. Thus $w_j\le w_i+2\delta+o(1)$.
Applying \eqref{eq:walk} to the two blocks contradicts
$|w|\to1$. At most one disjoint block can cross each cut,
which proves the proposition.
\end{proof}

\section{Groups consisting of slow fields}\label{sec:slowblock}

The original system has a fast field, but the alphabet at
the stopping node may consist entirely of slow letters.
We use Proposition~\ref{prop:marked} without rescaling, taking
the largest transverse velocity at the group entrance as the
single scale $m_0$ in \eqref{eq:firstscale}.

\begin{proposition}\label{prop:slowblock}
In the construction of Section~\ref{sec:positions}, a group
at the stopped node whose letters are all slow cannot contain
arbitrarily many cycles.
\end{proposition}

\begin{proof}
Take the whole group and use $D=I$, $d_i=1$, $\sigma=1$,
$\xi=\lambda_*$ in \eqref{eq:scaletrans}. Mark every letter.
Write $T=o(1)$ for its duration, $q_0$ for the start of the
group and $r=|q_0|$. Since all fields in the group are slow,
$q=q_0+O(T r)$ throughout. By \eqref{eq:qsmall} we can
take a signed horizontal coordinate $x>0$ of size comparable
to $r$ throughout and write $y$ for the other coordinate.
At every definably selected point
\[
 |\delta q|\lesssim r,\qquad
 \delta x\asymp r,\qquad |p\delta q|=o(\xi).
\]
Indeed the position estimate can be differentiated along
the selection by \eqref{eq:euler}, and the last bound is
\eqref{eq:pre} since $\lbase\le\lambda_*$.
The same bounds hold with $J$ at fixed fraction by
\eqref{eq:Jdelta}. The covector and its parameter derivative
are bounded as well, by \eqref{eq:p0}, \eqref{eq:euler}
and \eqref{eq:Jdelta}. Condition \eqref{eq:base0} follows
from \eqref{eq:pairing} for each active field.

For a letter $i$ put
\[
 v_i=(V_i)_y-(J_y/J_x)(V_i)_x,\qquad P_i=pV_i .
\]
At the initial point use
\[
 m_0=\max_i |v_i(q_0)|,\qquad
 m_1=\max\big(m_0,\max_i |P_i(q_0)|\big).
\]
Orient $y$ so that $v_i$ is positive when $i$ is active.
By Proposition~\ref{prop:cross} we have $v_i\gtrsim\xi$
at these points, since $\partial x\asymp r$ and the
determinant is unchanged under the change in
\eqref{eq:Jdelta}. Thus $m_0\gtrsim\xi$. At $q_0$ we have
\begin{equation}\label{eq:nearline}
 V_i=\beta_i J+O(m_1),\qquad |\beta_i|\lesssim1 .
\end{equation}
Take $\beta_i=(V_i)_x/J_x$. The horizontal error is bounded
by $m_0$, and pairing with $p$ bounds the vertical error by
$C m_1$.

Appendix~\ref{sub:slowverify} extends \eqref{eq:nearline} to
every selected point. Following the initial curve $Q(x)$
with the first component of the active velocity gives
$q-Q(x)=O(Tm_1)$ also after Euler differentiation.
For fields within $O(m_1)$ of multiples of $\delta q$,
the two terms containing $\delta^2q$ in the bracket cancel
by \eqref{eq:nearbracket}. Consequently $|p[V_i,V_j]|\lesssim m_1$ throughout by
definable selection. Along a segment of letter $j$,
$\dot P_i=p[V_j,V_i]$. Each letter occurs somewhere in the
group and there its pairing is $O(\xi)$. Hence
\[
 \max_i|P_i(q_0)|\le C\xi+C Tm_1,\qquad m_1=O(m_0).
\]

Choose $E$ attaining $m_0$. Since
$v_i=v_i(q_0)+O(Tm_0)$ for either derivative
(Appendix~\ref{sub:slowverify}), $v_E=(1+o(1))m_0$,
with sign fixed at an active use. Thus a single reference
letter works throughout the group.

We now check the basis bounds. For any field $W$ as in
\eqref{eq:nearline} we have
\[
 a_W=v(W)/v_E,\qquad b_W=(W_x-a_W E_x)/J_x .
\]
Both are bounded and $\|\pi\|+\|\psi\|\lesssim1/m_0$
since $m_0\lesssim r$. Also $c_W=O(m_0)$ for the letters
by pairing with $p$, and $a\gtrsim \xi/m_0$ when active.
Repeated use of \eqref{eq:nearbracket} gives
\eqref{eq:nearline} for every bracket needed in
\eqref{eq:firstscale}. This proves all of those bounds,
including $|P|\lesssim m_0$.
Finally in \eqref{eq:scaledvar} one duration coefficient
has modulus one at every switch. Proposition~\ref{prop:marked}
bounds the number of cycles since each contains all letters.
\end{proof}

\part{Passage near an axis}\label{part:sectors}
\section{Coordinates near fast axes}\label{sec:sectors}

After Proposition~\ref{prop:slowblock} we may assume the
stopping alphabet $I$ contains a fast field. We choose a single
flow box for a long string of groups, discarding only boundedly
many groups at crossings.

\subsection{Fixing a reference axis}
Split the plane about zero into finitely many small closed
angular sectors. On each, choose a linear functional $\ell$
of the plane coordinates with
$|\ell(P)|\gtrsim |P|$ there and with $\ell$ nonzero on
every fast initial velocity. This is possible locally in
each radial direction and a finite cover suffices.
For each fast field $V_i$ take its time flow box
$(x_i,Y_i,Z_i)$ from the section $\ell(P)=0$, where $Y_i$
is a plane coordinate on the section and $Z_i$ the original
height there. Thus
\[
 V_i=\partial_{x_i},\qquad dx_i(0)=d\ell/\ell(V_i(0)),
 \quad dY_i(0)e_z=0,\qquad dZ_i(0)=dz .
\]
Here $\ell$ acts on the plane component of $V_i(0)$.
Along the word within this sector $|x_i|\asymp |P|$
by \eqref{eq:qsmall}. We consider also the functions
\begin{equation}\label{eq:sectorlist}
 Y_i,\qquad Y_i\pm c_{ij}Y_j
\end{equation}
with $Y_i$ included for every fast letter and the combinations
for every ordered pair of distinct fast letters. Choose
$1<c_{ij}<2$ so that all the plane differentials at zero
are nonzero. Each of these functions can serve as the second
coordinate of a plane projection as in
Proposition~\ref{prop:cross}, by adjoining a suitable linear
first coordinate. All choices here form a finite list to be
made before choosing $b$ in Section~\ref{sec:prices}.

Apply Proposition~\ref{prop:cross} to sector boundaries and
to both half-lines for each zero in \eqref{eq:sectorlist}.
Discard both incident groups at a boundary point if necessary.
By \eqref{eq:cuts} we can retain arbitrarily many consecutive
groups in one sector with all these signs fixed.
At one point choose $E$ with $|Y_E|$ minimal among the fast
letters of $I$. The signs remain fixed, hence
\begin{equation}\label{eq:nearest}
 0< |Y_E|\le 2|Y_i|\qquad(i\in I\text{ fast})
\end{equation}
throughout. For instance the strict inequality
$|Y_E|<c_{Ei}|Y_i|$ for $i\ne E$ cannot change without
crossing one of the listed zero sets.

Write $x=\pm x_E>0$, $y=\pm Y_E>0$, $z=Z_E$ and
$E=\varepsilon\partial_x$, $\varepsilon=\pm1$.
We now use $r=x$ and $Y=y$ for the two positive sizes.
At times we will reflect the $y$ coordinate, retaining $Y$
for its modulus. In this flow box write
\begin{equation}\label{eq:ui}
 V_i=(u_i,f_i,g_i),\qquad
 h_i=\ord_x (f_i(x,0,0),g_i(x,0,0)).
\end{equation}
Use the minimum of the two orders, with value $\infty$
when both vanish identically. Then $h_E=\infty$, every fast
letter has $u_i(0)\ne0$, and when $h_i<\infty$,
$f_i(x,0,0)\sim c_i x^{h_i}$, $c_i\ne0$, by the initial
shear. We use $r^\infty=0$ for $0<r<1$.

\subsection{The transverse size at an active fast field}
We give a lower bound more precise than \eqref{eq:cross}.
Use $\partial$ in \eqref{eq:rates}, or its multiple for
a group. At every definably selected point of an active fast
segment with letter $i$ and price $\Lambda$, including its
endpoints, we have
\begin{equation}\label{eq:axisdet}
 \begin{split}
 |Y_i|&\asymp Y+r^{h_i+1},\qquad r\Lambda\lesssim |Y_i|,\\
 |z|&\le C(Y+r^{h_i+1})+o(\lbase),\\
 |\det(\partial(x,y),(u_i,f_i))|&\gtrsim Y+r^{h_i+1}.
 \end{split}
\end{equation}
Here $\lbase=s^L$ is the base price, at most $\Lambda$.

To prove this first use the lift of the selected point and
the flow box of $i$ itself. By \eqref{eq:fastangle} and
\eqref{eq:largetrans}, $|\partial Y_i(\widetilde q)|$
is bounded below by a positive multiple of $r\Lambda$.
By Puiseux leading terms it is comparable to
$|Y_i(\widetilde q)|$. The change in $Y_i$ from the lift
back to the actual arc is $o(r\lbase)$ by $dY_i(0)e_z=0$
and \eqref{eq:h}. Also $|Z_i|\le C |Y_i|+o(\lbase)$.
The determinant in the $E$ projection on the lifted arc
has magnitude comparable to that in the $i$ projection
by the comparison after \eqref{eq:largetrans}. The error on
returning to the actual arc is $o(r\lbase)$ by
Section~\ref{sec:orientation}. Thus it remains to compare
$|Y_i|$ with $Y+r^{h_i+1}$.

In the $E$ box the $i$-axis has transverse coordinates of
size $O(r^{h_i+1})$. Its second coordinate has first term
$c_i r^{h_i+1}/((h_i+1)u_i(0))$ for finite $h_i$.
When $Y=o(r^{h_i+1})$ this term gives the lower bound for
$|Y_i|$. Otherwise \eqref{eq:nearest} suffices.
Appendix~\ref{sub:axiscompare} gives the Taylor estimates,
including the case of coincident axes.

\subsection{A finite choice of exponents}
Fix a finite list of positive rational numbers $\nu$
containing one and all finite positive $h_i,h_i+1$.
Include at this stage the finitely many exponents specified in Section~\ref{sub:monomials}. These compare powers
in the analytic fields in every candidate coordinate chart,
including the charts for individual radial fields. Only the
fields, signs and possible subsets of the finite alphabet
enter their choice. For each $\nu$
the extended limits of $Y/r^\nu$ at definable points are
ordered monotonically along the path. In fact the arc
$Y=c r^\nu$ has strictly positive outward first component
of its tangent. By Proposition~\ref{prop:cross} it can be
crossed only in one direction, the same for every $c>0$
at sufficiently small parameter depending on $c$. A pair
of limits in the wrong strict order is excluded by choosing
a single constant strictly between them.

Thus we may partition according to the three possible
types of limit for each exponent, namely zero, finite positive
and infinite. There are only boundedly many divisions, since
the list is fixed. If the two ends of a segment have the
same type, every definably selected point between them
has that type. On discarding groups containing boundaries
between types, we may therefore retain arbitrarily many
successive whole groups with the same types throughout.
Suprema or infima over this fixed subword can be selected
definably, so the corresponding estimates are uniform.

If some $Y/r^\nu$ has finite positive limit, then $r$ has
one common order on this subword, as does $Y$. Indeed, on
a slow segment the space norm changes by only a factor
$1+o(1)$ and is comparable to $r$. On a fast segment the
first integral $Y_i$ is constant. By \eqref{eq:axisdet}
its modulus is comparable to $r^\nu+r^{h_i+1}$, which
determines the order of $r$. The conclusion follows along
the finitely many segments. In this case $\nu\ge1$ since
$Y=O(r)$.

\subsection{Order of the cases}\label{sub:branches}
After the all-slow case of Proposition~\ref{prop:slowblock}
and the divisions just made, we first test whether
\begin{equation}\label{eq:long}
 r^{h_i+1}=o(Y)\quad(i\text{ fast}),\qquad
 r^{h_i}=O(Y)\quad(i\text{ slow}).
\end{equation}
We apply \eqref{eq:cuts} at two levels. The following
alternatives specify whether a bound counts whole groups
or cycles within one group.
\begin{enumerate}
\item If \eqref{eq:long} holds, Proposition~\ref{prop:long}
bounds the cycles within a group, even if $r$ changes order.
\item If \eqref{eq:long} fails and some $Y/r^\nu$ has a finite
positive limit, Proposition~\ref{prop:comparable} bounds
the number of whole groups with sufficiently many cycles.
Inside that proof, Proposition~\ref{prop:box} applies when
relative displacements and the scaled total time are small.
It excludes a group of zero limiting angular increment.
\item If \eqref{eq:long} fails and every listed ratio tends to
zero or infinity, the motions separate into the three classes
of \eqref{eq:HVS}. Lemma~\ref{lem:zeroheight} treats vanishing
height terms. For a nonzero leading term,
Sections~\ref{sec:outward} and~\ref{sec:inward}--\ref{sec:sorting}
treat increasing and decreasing radius separately. The
exclusions now count cycles in one group, apart from a
bounded loss of whole groups at \eqref{eq:ptable}.
\end{enumerate}

\section{Local bounds in the fast flow box}\label{sec:nearaxis}

We bound cycles under \eqref{eq:long} even when the radius
changes order. We also need a local bound for a group with
small relative displacements and small total time in separate
units for the two coordinates.

All arguments in this section concern one group of price
scale $\lambda_*$. Use the Euler derivative with
$\partial\lambda_*=\lambda_*$. In applications of
\eqref{eq:scaletrans} we may reflect $x$ so that
$E=\partial_x$, using $r=|x|$. Before rescaling, write
$(u_i,f_i,g_i)$ for the field components and $\bar p$ for
the transported covector in the flow box. In particular
$\bar p_z=1+o(1)$ and $\bar p$ is bounded.

For \eqref{eq:long} we use the following scales.
\[
 R=\max r,\qquad S=\max Y,\qquad
 H=\min\big(\{1\}\cup\{S/R^{h_i}:i\text{ fast},\ h_i<\infty\}\big).
\]
The maxima are over the group.
When both coordinates have small relative changes, let $R,S$
be positive Puiseux scales with $S=O(R)$ and put
\begin{equation}\label{eq:digeneral}
 d_i=\min(d_i^0,S/R^{h_i}),\qquad
 d_i^0=\begin{cases}R & i\text{ fast},\\ 1&i\text{ slow}.\end{cases}
\end{equation}
As before omit the term involving $h_i$ for $h_i=\infty$.

The choices in the three applications of the local bounds
are
\begin{equation}\label{eq:local-table}
\begin{array}{@{}lllll@{}}
 \text{Hypothesis}&D& d_i &\sigma&\text{Marked letters}\\
 \hline
 \text{All slow}&I_3&1&1&\text{all}\\
 \eqref{eq:long}&H I_3&H\ \text{fast},\ 1\ \text{slow}
   &R/H&\text{slow}\\
 \eqref{eq:smbox}&\operatorname{diag}(R,S,S)&\eqref{eq:digeneral}
   &1& a_i\to0
\end{array}
\end{equation}
With a nonempty marked set we apply
Proposition~\ref{prop:marked}. With no marks we apply
Proposition~\ref{prop:unmarked}. We proved the first row in
Section~\ref{sec:slowblock}. In the last row the time unit
of each marked letter must be bounded below.

\subsection{Small transverse displacement}
Under \eqref{eq:long} every fast field has initial direction
parallel to $E$, since $h_i=0$ for a fast field would imply
$r=o(Y)$. We use the second row of \eqref{eq:local-table}.

\begin{proposition}\label{prop:long}
A group satisfying \eqref{eq:long} throughout, with all letters
of $I$ in each cycle, has a bounded number of cycles.
\end{proposition}

\begin{proof}
We obtain a common transverse scale, rescale time and apply
the appropriate criterion from Section~\ref{sec:localcriteria}.

\noindent\textbf{Step 1. A common transverse scale.}
Assume there are at least two cycles. At a point of maximum $r$
we have $R^{h_i+1}=o(S)$ for fast letters, and
$R^{h_i}=O(S)$ for slow letters, omitting infinite orders.
In particular $R/H=o(1)$. Each fast segment has duration
$O(R)$ by the fixed lower bound on $|u_i|$. The total fast
duration is also $O(R)$ since the word is held fixed.
The slow duration is $o(1)$.

At an $E$ point, \eqref{eq:axisdet} gives
$|z|\le C S+o(\lambda_*)$. For either transverse component,
the velocity bound is $C(S/H+Y+|z|)$ on fast segments and
$C(S+Y+|z|)$ on slow segments. Integration in both directions
from the $E$ point gives
\begin{equation}\label{eq:RSlong}
 |z|\le C S+o(\lambda_*),\qquad
 \operatorname{osc} y=o(S)+o((T_f+T_s)\lambda_*),
\end{equation}
where $T_f,T_s$ are the two total durations. Indeed
$T_f/H+T_s=o(1)$, and the integrated term involving the maximum
of $|z|$ can be absorbed in its own bound.

If there is a slow letter, use \eqref{eq:cross} at an endpoint
of its segment. Since $|\partial x|\lesssim r$,
$|\partial y|\lesssim S$, $|u_i|\lesssim r$ and
$|f_i|\le C S+o(\lambda_*)$, we get
$r\lambda_*\lesssim r(S+o(\lambda_*))$ and $\lambda_*\lesssim S$.
With only fast letters we claim $\lambda_*\lesssim S/H$.
Otherwise $S/H=o(\lambda_*)$ as germs. Then
$|y|+|z|=o(\lambda_*)$ and, for every letter,
\[
 |f_i|+|g_i|+R|\partial_x f_i|+R|\partial_x g_i|=o(\lambda_*) ,
\]
by Taylor expansion from the axis. The active pairing and
$|u_i|\gtrsim1$ give $|\bar p_x|=O(\lambda_*)$.
Thus $|\bar p[V_i,V_j]|=o(\lambda_*/R)$ for all the letters,
using the bounded first derivatives on transverse components
of the velocity and the preceding bounds on its $x$ derivative.
Over total time $O(R)$ this gives a change of $o(\lambda_*)$
in each $\bar p V_j$. A repeated letter has distinct prices
differing by at least $c\lambda_*$, a contradiction.
In either case \eqref{eq:RSlong} now gives
$Y=(1+o(1))S$ throughout.

\noindent\textbf{Step 2. Scaling fast time.}
Take
\begin{equation}\label{eq:scaleH}
 D=H I_3,\qquad \sigma=R/H,\qquad S_0=S/H,\qquad
 d_i=\begin{cases}H &\text{fast},\\ 1 &\text{slow}.\end{cases}
\end{equation}
Then $E=\partial_x$, $p^0=\bar p$,
$T=T_f/H+T_s=o(1)$ and $\xi=\lambda_*/H$.
Appendix~\ref{sub:longverify} proves \eqref{eq:derH}
and the basis bounds of \eqref{eq:secondscale} with
$r'=r/H$. The key estimates are
$|J_y|\asymp S_0$ and $|J_x|\lesssim r'$, even for $r=o(R)$.
Indeed on a fast segment of duration $t_m$, the distance
from its smaller end gives $t_m\min(u,1-u)\lesssim r$.
This bounds the change in $J_x$ under \eqref{eq:Jdelta}
because $|\partial u|\lesssim\min(u,1-u)$.
Thus $b_i=f_i'/J_y=O(1)$ for the scaled transverse
component $f_i'$, and $a_i=(V_i)_x-b_iJ_x$ has a positive
limit for fast letters and is $O(r')$ for slow ones.

\noindent\textbf{Step 3. The two criteria.}
With only fast letters, $T=O(\sigma)$ and $D_*=H$.
All bounds of \eqref{eq:unmarked} follow, since the vertical
derivatives of $V_i,K_{i,k}$ are $O(H)$. Thus
Proposition~\ref{prop:unmarked} applies.

If there are slow letters, mark all of them. Then
$\xi\lesssim S_0$ and $|J_z|\lesssim S_0$ by
\eqref{eq:RSlong} and \eqref{eq:Jdelta}. We have
\eqref{eq:base0} from \eqref{eq:pre}, \eqref{eq:pairing}
and the frozen derivative convention. The parameter derivative
of $p^0$ is bounded by \eqref{eq:euler} and \eqref{eq:Jdelta}.
By \eqref{eq:cross} on an actual slow segment,
\[
 a\gtrsim \frac{r\lambda_*}{H^2 S_0}
          =r'\xi/S_0 .
\]
For fast segments this follows from $a\asymp1$ and
$\xi\lesssim S_0$. Further,
$P=p^0 E=O(S_0/\sigma)$. Indeed at an actual $E$ point it
is $O(\lambda_*)$, and everywhere
$|\dot P|\lesssim |P|+S_0/\sigma$ by \eqref{eq:derH} for
$k=1$. Thus \eqref{eq:secondscale} holds with local radius
$r'$. The integrated $a$ is $O(\sigma)$ since the scaled
fast duration is $O(\sigma)$ and on the remaining segments
$a=O(\sigma)$. At a switch involving a marked letter the
smaller of the two coefficients $a_i,a_j$ belongs to a
slow letter, hence one duration coefficient in
\eqref{eq:scaledvar} has modulus one. This verifies
Proposition~\ref{prop:marked} and finishes the proof.
\end{proof}

\subsection{Small relative changes in both coordinates}
We now give a local estimate for use within the proof of
Proposition~\ref{prop:comparable}. We scale the two plane
coordinates separately.

\begin{proposition}\label{prop:box}
Suppose throughout a group in the chosen sector that
\begin{equation}\label{eq:smbox}
 r=(1+o(1))R,\qquad Y=(1+o(1))S,\qquad
 T=\sum_m t_m/d_{i(m)}=o(1).
\end{equation}
Then the group has a bounded number of cycles.
\end{proposition}

\begin{proof}
We verify the scale bounds and then decide which letters to
mark. At an actual $E$ point $|z|\le C S+o(\lambda_*)$ by
\eqref{eq:axisdet}. At any point on a segment of letter $i$
the transverse speed is $O(S/d_i+|z|)$ by
\eqref{eq:digeneral}. Integration over the finite word gives
$|z|\le C S+o(\lambda_*)$ throughout. Also $|u_i|\lesssim R/d_i$
since $|q|=O(R)$ in original coordinates.
Using \eqref{eq:cross} at an actual point of each letter
with $|\partial x|\lesssim R$, $|\partial y|\lesssim S$ gives
\[
 R\lambda_*\lesssim R(S/d_i+o(\lambda_*)),\qquad
 \xi d_i=O(1),\quad \xi=\lambda_*/S .
\]
Thus $|z|=O(S)+o(S/D_*)$ and $\operatorname{osc}z=o(S)$.
The height itself may be larger than $S$.

Use $D=\operatorname{diag}(R,S,S)$ in
\eqref{eq:scaletrans}, with $\sigma=1$.
Appendix~\ref{sub:boxverify} checks the bounds on the scaled
fields, $p^0$, $p^0J$ and the basis. In particular the signed
orders of $R,S$ give nonzero limits for $J_x,J_y$. Each $a_i$
has a nonnegative constant limit and $a_i\gtrsim\xi d_i$ where
active. For a fast letter \eqref{eq:axisdet} gives a positive
limit since $Y+r^{h_i+1}\asymp RS/d_i$.

If $d_i\to0$ for a slow letter, then $S=o(R^{h_i})$,
$|z|=o(R^{h_i})$ and $d_i=S/R^{h_i}$.
Thus the scaled plane velocity has first component tending to
zero and second component with nonzero limit by the order
condition on $f_i$. The limit of $a_i$ is strictly positive
by the nonzero limit of $J_x$. Consequently each letter with
$a_i\to0$ is slow and has $d_i$ bounded below.

If there is no such letter, the bounds just proved give
\eqref{eq:unmarked}, so Proposition~\ref{prop:unmarked} applies.
Otherwise mark precisely the letters with $a_i\to0$.
Then $D_*\gtrsim1$, $\xi=O(1)$, and the bound for $p^0J$
with the horizontal estimates gives bounded $J_z$.
The scaled $p^0$ has bounded parameter derivative, first along
each selection by \eqref{eq:frozen} componentwise, then at
fixed fractions by \eqref{eq:Jdelta}. We have
\eqref{eq:base0} for $p=p^0$ by the price equalities, and
\eqref{eq:firstscale} with $m_0=1$. Indeed $\xi\lesssim a$
at marked letters by the lower bound on $d_i$, and at
the others by their positive limits. At a switch involving
a marked letter, the smaller coefficient belongs to a
marked letter. Hence one of $|l|,|h|$ in
\eqref{eq:scaledvar} is bounded below. This proves the
result by Proposition~\ref{prop:marked}.
\end{proof}

In both applications the reference $E$ is fixed by the sector.
The field bounds hold on the pieces left after removing
exceptional switches, including pieces on which $E$ is inactive.

\section{A common power scale for the two coordinates}\label{sec:comparable}

When \eqref{eq:long} fails and $Y/r^\nu$ has a finite positive
limit, a group can change the transverse coordinate by a fixed
fraction of its size. We pass to a limiting motion. Segments
of positive limiting duration increase an angular coordinate.
Those of zero limiting duration still constrain the covector.

Keep a string of successive whole groups in one sector,
with common alphabet $I$. Suppose for a fixed rational
$\nu\ge1$ and some $\alpha>0$ we have throughout
\begin{equation}\label{eq:twoorders}
 R=s^\alpha,\qquad S=R^\nu,\qquad
 x=r\asymp R,\qquad |y|\asymp S .
\end{equation}
By Section~\ref{sec:sectors} these are precisely the size
bounds available when $Y/r^\nu$ has finite positive limit.
Keep $x>0$ and take $E=\varepsilon\partial_x$. Allow reflection
of $y$ so that the common sign in Proposition~\ref{prop:cross}
is positive. The time factors \eqref{eq:digeneral} now read
\begin{equation}\label{eq:delta}
 d_i=R^{\delta_i},\quad
 \delta_i=\max(\delta_i^0,\nu-h_i),\quad
 \delta_i^0=\begin{cases}1&i\text{ fast},\\0&i\text{ slow}.\end{cases}
\end{equation}
Failure of \eqref{eq:long} means there is a letter $J$ with
\begin{equation}\label{eq:carrier}
 \delta_J>0,\qquad \delta_J+h_J=\nu .
\end{equation}
Indeed a fast letter with $h_i+1\le\nu$ or a slow letter
with $h_i<\nu$ has this property.

\begin{proposition}\label{prop:comparable}
Under \eqref{eq:twoorders} and \eqref{eq:carrier} the number
of consecutive whole groups with sufficiently many cycles
in each is bounded in terms of the fixed fields, charts
and $\nu$. The bound is independent of $\alpha$ and of
the constants of comparison in \eqref{eq:twoorders}.
\end{proposition}

We prove the proposition in this and the next section.
We may assume at least two groups and use the Euler derivative
$\partial=(s/L)d/ds$ of \eqref{eq:rates} on the whole string.

\subsection{Height and the cost of a segment}
First change the height to $z-\zeta(y)$. Write $f_{J,h_J}$
and $g_{J,h_J}$ for the coefficients of $x^{h_J}$ in
the corresponding field components. Take the analytic
solution of
\begin{equation}\label{eq:calibrate}
 \zeta'(y)=g_{J,h_J}(y,\zeta(y))/f_{J,h_J}(y,\zeta(y)),
 \qquad \zeta(0)=0 .
\end{equation}
Indeed $f_{J,h_J}(0,0)=c_J\ne0$ by the initial shear.
On the new zero section, the height velocity is
$g_i(x,y,\zeta(y))-\zeta'(y)f_i(x,y,\zeta(y))$.
With $z,f_i,g_i$ now
denoting the new coordinate and components, respectively,
\begin{equation}\label{eq:noh}
 \text{the coefficient of }x^{h_J}\text{ in }g_J(x,y,0)
                   \text{ vanishes identically}.
\end{equation}
The orders $h_i$ and $E$ are unchanged. The transported
covector $p$ in the new coordinates has bounded components
and $p_z=1+o(1)$. The vertical direction is unchanged.

Use $a$ to index the actual segments and write
$d_a=d_{i(a)}$, $\Lambda_a$ for their time factors and
prices. Put
\[
 D=\max_{i\in I}d_i,\qquad
 A=\max_a\Lambda_a d_a,\qquad Z_0=\sup |z|.
\]
We first prove
\begin{equation}\label{eq:compfirst}
 Z_0=O(S)+o(\lbase),\qquad A=O(S),\qquad
 \sum_a t_a/d_a=O(1)
\end{equation}
with $\lbase=s^L$ the base price. At an $E$ point the
height bound holds by \eqref{eq:axisdet} and $\zeta(y)=O(S)$.
If $R^{h_i}\gg S+Z_0$, then $f_i\sim c_i x^{h_i}$, it
has fixed sign, and $|g_i|\lesssim|f_i|$. Thus each such
segment changes height by $O(S)$, by integration with
respect to $y$. For the other letters $|g_i|\lesssim S+Z_0$,
so their total contribution is $o(S+Z_0)$. We may fix this
classification by the Puiseux orders of the maxima on the
given finite word. This proves the first bound.

At an endpoint of segment $a$ with letter $i$ we have
$|\partial x|\lesssim R$, $|\partial y|\lesssim S$,
$|u_i|\lesssim R/d_i$ and $|f_i|\le C S/d_i+o(\lbase)$.
Proposition~\ref{prop:cross} implies
\[
 R\Lambda_a\lesssim |(\partial x) f_i-(\partial y)u_i|
           \le C R(S/d_i+o(\lbase)).
\]
Thus $A=O(S)$ and $Z_0=O(S)+o(S/D)$, since $A\ge\lbase D$.
For each letter satisfying \eqref{eq:carrier}, with its own
indices, $f_i\sim c_i x^{h_i}$ and each duration is
$O(S/R^{h_i})=O(d_i)$. The other fast letters have nonzero
$x$ speed at zero so have durations $O(R)$, and the remaining
slow letters have $d_i=1$. This proves \eqref{eq:compfirst}.

Let $M=R^m$ be comparable to
\begin{equation}\label{eq:Mcomp}
 \max\big(\{A\}\cup
   \{R^{\delta_i+k+\nu l}:
          [x^k y^l]g_i(x,y,0)\ne0,\ i\in I\}\big).
\end{equation}
Here $[x^k y^l]$ denotes the coefficient of that monomial.
The smallest weighted degree of each nonzero series exists
because $\nu>0$. We have $m\ge\nu$ by
\eqref{eq:compfirst}, $\delta_i+h_i\ge\nu$ and the
nonnegative exponents in the series. If a monomial attains
the scale $M$, $m$ belongs to a fixed finite list. If none
does, $A\asymp M$ and no such restriction on $m$ is needed.

\subsection{The horizontal covector components}
We show that the same scale $M$ works for the two components
of the covector after scaling the plane. Put
\[
 P=R p_x,\qquad Q=S p_y,\qquad
 \mathcal P=\sup (|P|+|Q|).
\]
We claim
\begin{equation}\label{eq:compsecond}
 \mathcal P=O(M),\qquad Z_0=O(M)+o(\lbase).
\end{equation}
It matters here that $M$ can be much smaller than $S$.

Appendix~\ref{sub:adjointverify} gives
\begin{equation}\label{eq:absorbcommon}
 \begin{split}
 Z_0&\le C(M+\mathcal P)+o(\lbase),\\
 \mathcal P&\le C M+o(\mathcal P)+\eta Z_0,
          \qquad \eta=o(1),\quad \eta=O(D).
 \end{split}
\end{equation}
For the first line, use \eqref{eq:pre} at an $E$ point in the
first group and integrate the height velocity. For the second,
start there with $|P|\le A$ and stop at the next letter
satisfying \eqref{eq:carrier}. This occurs by the second
group. Until then either the scaled time is small or the
coefficient of $|P|+|Q|$ in the bound for $|\dot P|$ is small.
At the stopping point $|(d_i/S) f_i|\gtrsim1$, so the
active pairing bounds $Q$ too. Integrating the adjoint equations
in both directions gives the second line. The coefficient
of $Z_0$ from integration is bounded by the original duration
and also by $D$ times the scaled duration, up to constants.
Thus $\eta=o(1)$ permits absorption of $\eta\mathcal P$,
while $\eta=O(D)$ gives $\eta\,o(\lbase)=o(M)$ since
$D\lbase\le A\lesssim M$. This proves \eqref{eq:compsecond}.

\subsection{The limiting fields and their constraints}
Take $z_*=0$ if $D=1$, and otherwise the height of the
chosen first-group $E$ point. In the first case
$Z_0=O(M)$ since $\lbase\le A$. In the second case
$D\to0$ and $D|z_*|=o(M)$ by \eqref{eq:compsecond}.
Integration of the bound $|\dot z|\lesssim M+d_i Z_0$
then gives $|z-z_*|=O(M)$ in both cases.
Use \eqref{eq:scaleweak}, so
\begin{equation}\label{eq:limitvars}
 X=x/R,\qquad Y=y/S,\qquad Z=(z-z_*)/M,\qquad
 \bar p=(R p_x/M,S p_y/M,p_z).
\end{equation}
Through Section~\ref{sec:modes}, $Y$ denotes the signed scaled
coordinate.
The paths and covectors lie in a fixed compact set with
$X,|Y|$ bounded away from zero. Each scaled field converges
with every fixed number of derivatives there to a polynomial
field $\mathcal V_i^\circ$.

For $\delta_i>0$ this field is independent of $Z$ and equals
\begin{equation}\label{eq:limfield}
 \mathcal V_i^\circ=
  \big(U_i,\ F_i X^{h_i},\ G_i(X,Y)\big),
\end{equation}
where $U_i=u_i(0)$ if $i$ is fast and $\delta_i=1$,
and zero otherwise. The second component is zero
if $h_i=\infty$ or $\delta_i+h_i>\nu$, and otherwise $F_i=c_i$.
Here and below $G_i(X,Y)$ consists of the terms of weight
$m-\delta_i$ of $g_i(x,y,0)$ for weights $1,\nu$.
Indeed the terms involving $z$ in the height component tend
to zero after scaling since $d_i\to0$, $d_i|z_*|=o(M)$.
In the second component use in addition $M=O(S)$, and in
the first $S\le R$. The terms involving $y$ in the second
component acquire a factor $d_i$. For a slow field
$u_i(0)=0$, so its first component also disappears.

For $\delta_i=0$ the letter is slow, $D=1$, $z_*=0$.
The three components of the limiting field are weighted
homogeneous of degrees $1,\nu,m$ respectively in the
weights $1,\nu,m$ on $X,Y,Z$. There are no terms of lower
weight in the original series, by the slow condition,
$h_i\ge\nu$ and \eqref{eq:Mcomp}. At $Z=0$ the height
component is $G_i(X,Y)$. For both kinds of field the
derivative convergence follows by Taylor expansion to
sufficient order on a neighborhood of the compact set,
since the sizes in the original variables are bounded by
positive powers of $s$. The contributions involving $z_*$
obey the same estimates after scaled spatial derivatives,
by expanding first in $z$.

Take limits of the scaled durations and endpoint data for
the fixed word. The motion on each segment in the limit is
the flow of its limiting field, with the covector transported
by that flow. Indeed reparametrizing each segment to $[0,1]$
gives convergence by the integral equations for the state
and the covector, using the uniform derivative bounds.
A segment of limiting duration zero changes neither one.
Write $\bar p$ also for the limit, with $\bar p_Z=1$.
Since every group contains a letter with $d_i=D$ and the
price scales increase by powers between groups, before the
last group we have
\begin{equation}\label{eq:unpriced}
 \Lambda_a d_a=o(A),\qquad
 \bar p\mathcal V_{i(a)}^\circ=0
\end{equation}
where the pairing is evaluated on the corresponding limiting
segment, even for zero duration. When $D=1$ we have in
addition
\begin{equation}\label{eq:eulerlim}
 X\bar p_X+\nu Y\bar p_Y+m Z=0 .
\end{equation}
Indeed for points at fixed segment fractions, the limits of
$\partial x/R,\partial y/S,\partial z/M$ with scales frozen
are $\gamma X,\gamma\nu Y,\gamma m Z$, respectively, with
$\gamma=\alpha/L>0$. This follows from the Puiseux leading
terms, also when the last limiting coordinate is zero.
Since $p\partial q=o(\lbase)$ in original coordinates by
\eqref{eq:pre} and $\lbase\lesssim M$ when $D=1$, we get
\eqref{eq:eulerlim}. We will not need this equality for
$D\to0$.

\subsection{The angular variable}
Use
\[
 u=Y/X^\nu,\qquad w=\log X .
\]
For $\delta_i>0$ let $b_i(u)$ denote the affine function
$F_i-\nu u U_i$, with absent terms in \eqref{eq:limfield}
interpreted as zero. The angular velocity is
\begin{equation}\label{eq:limangle}
 \dot u=X^{-\delta_i} b_i(u).
\end{equation}
Indeed $U_i$ can be nonzero only when $\delta_i=1$.
This velocity is strictly positive at the endpoints of
every such segment. For a fast field the scaled determinant
of $(\partial x/R,\partial y/S)$ with its scaled plane
velocity is positive and bounded below by \eqref{eq:axisdet},
since $RS/d_i\asymp |y|+r^{h_i+1}$. For a slow field with
$\delta_i>0$ the limiting plane velocity is strictly
transverse to $(X,\nu Y)$, by \eqref{eq:carrier} for that
letter and $U_i=0$. The sign is positive by
Proposition~\ref{prop:cross}. In each case
$(\partial x/R,\partial y/S)$ tends to $\gamma(X,\nu Y)$.
Along the limiting segment the solution of \eqref{eq:limangle}
cannot pass through a zero of $b_i$ by uniqueness. Letters
with $\delta_i=0$ have zero limiting duration. Hence $u$
is nondecreasing and increases strictly on every segment
of positive limiting duration.

Every group has a positive increment of $u$ if the prescribed
number of cycles is sufficiently large. Otherwise all its
scaled durations tend to zero and the scaled plane coordinates
change by $o(1)$ on it. Taking the absolute initial plane
coordinates in the original box as the two scales in
\eqref{eq:smbox} changes the $d_i$ only by bounded factors
with bounded inverses. At the $E$ point in that group
\eqref{eq:axisdet} holds with the base price, which is
at most the group scale. Thus Proposition~\ref{prop:box}
excludes this possibility.

Consider now successive segments of positive limiting duration
before the last group. All intervening scaled durations tend
to zero. The angular velocity bounds prove the determinant
hypotheses of Lemma~\ref{lem:compressed}, and \eqref{eq:unpriced}
gives the required price bound. We obtain, with at most
three exceptions among these transitions,
\begin{equation}\label{eq:compbr}
 \bar p[\mathcal V_i^\circ,\mathcal V_j^\circ]\le0 .
\end{equation}
The common point in the limit includes the intervening
zero-duration segments. Their equations \eqref{eq:unpriced}
are retained.

\section{Ordering the limiting motions}\label{sec:modes}

To finish Proposition~\ref{prop:comparable} we use
\eqref{eq:compbr} to order the scalar equations in $u$.
This will allow us to impose the two constraints from $E$
and $J$ on a common interval.

\subsection{A finite family of scalar equations}
Work before the final group. Omit the groups containing
an exception to \eqref{eq:compbr} or a zero of any
nonidentically zero $b_i$ in \eqref{eq:limangle}. Here and
below a group is counted by its closed interval of $u$ values,
which has positive length. A division point meets at most
two such intervals. No $b_i$ for a letter of positive limiting
duration vanishes identically.

On a positive-duration segment divide the limiting field
by its angular velocity. In $(w,u,Z)$ it becomes
\[
 (A_i(u),1,e^{mw}B_i(u)),\qquad
 A_i=U_i/b_i,\qquad B_i=G_i(1,u)/b_i .
\]
The covector is transported also by this reparametrized
field, since the additional term from the derivative of the
multiplier is proportional to the vanishing pairing in
\eqref{eq:unpriced}. Similarly \eqref{eq:compbr} is
preserved at a join, with the pairing multiplied by a
positive factor. Write
\begin{equation}\label{eq:modes}
 v=e^{-mw}\bar p_w,\qquad H=-e^{-mw}\bar p_u,\qquad
 H_i(u,v)=A_i(u)v+B_i(u).
\end{equation}
Then $v,H$ are continuous and along a piece of letter $i$
\begin{equation}\label{eq:modeode}
 H=H_i(u,v),\qquad v'=-m H .
\end{equation}
Indeed the annihilating covector gives the first equality
and $\bar p_w'=-m e^{mw}B_i$ gives the second.
At an $i,j$ join the bracket pairing divided by $e^{mw}$
for these fields equals
\[
 (A_j'-A_i')v+B_j'-B_i'+m(A_i B_j-A_j B_i)
              =\frac{d}{du}(H_j-H_i)(u,v(u)).
\]
We used $H_j=H_i=H$ at the join. Hence this derivative is
nonpositive.

We need the following elementary bound, with uniformity
in $m$. The number and degrees of all rational functions
$A_i,B_i$ have fixed bounds. Indeed if some $G_i$ is nonzero,
$m$ is in the finite list following \eqref{eq:Mcomp}.
Otherwise all $B_i$ vanish.

\begin{lemma}\label{lem:modes}
Suppose continuous $v,H$ satisfy \eqref{eq:modeode} on
successive intervals from a finite list of rational functions
$A_i,B_i$ without poles on the domain. Suppose at each join
from $i$ to $j$ that $d(H_j-H_i)(u,v(u))/du\le0$.
The domain can be divided into a bounded number of intervals
on each of which a single index gives \eqref{eq:modeode}
throughout. The bound depends only on the size of the list
and the degrees of its rational functions.
\end{lemma}

The proof in Appendix~\ref{sub:modeverify} partitions at
zeros of rational functions of bounded degree, including
the signed areas of triples $(A_i,B_i)$ and the derivatives
at pairwise intersections. On each remaining interval,
a strict join followed by another join places the middle
slope strictly between its neighbors. Hence the slopes of
successive pieces are strictly ordered. At equality, the
intersection curve solves both linear equations, so uniqueness
permits merging the pieces. This dichotomy gives a bound
independent of the value of $m$.

\subsection{The constraints from two letters}
If the number of groups were unbounded, we could retain
arbitrarily many complete groups on one interval where
$H=A_i v+B_i$ for a single $i$, by Lemma~\ref{lem:modes}
and \eqref{eq:cuts}. We show that two equations, each known
somewhere in every group, then hold on a common open interval.

In the coordinates of \eqref{eq:limitvars},
\[
 \bar p_X=X^{m-1}(v+\nu u H),\qquad
 \bar p_Y=-X^{m-\nu}H .
\]
Therefore by \eqref{eq:unpriced} at a use of $E$ and a use
of $J$ respectively,
\begin{equation}\label{eq:EJ}
 v+\nu u H=0,\qquad
 U_J(v+\nu u H)-F_J H+G_J(1,u)=0 .
\end{equation}
Here $F_J\ne0$ by \eqref{eq:carrier}. At a zero-duration
position the continuous covector gives exactly the same
equation. Every group has a position of each kind.

Upon substitution of the single equation for $H$, each
constraint is $a(u)v+b(u)=0$ with rational functions of
uniformly bounded degrees. For $a\equiv0$ it is an identity
or has only boundedly many roots. Otherwise divide at the
zeros of $a$ and put $\phi=-b/a$. The equation
\[
 (v-\phi)'=-m A_i(v-\phi)-m H_i(u,\phi)-\phi'
\]
has a rational inhomogeneous term. Divide at its zeros if
it is not identically zero. On each remaining interval,
by an integrating factor, $v-\phi$ has at most one zero or
is identically zero. All division counts are bounded
independently of the coefficients and $m$. Since distinct
groups have disjoint interiors, at most two can use a given
isolated zero. Thus we can retain an open interval with
arbitrarily many whole groups on which both equations
\eqref{eq:EJ} hold everywhere.

The first equation and $v'=-mH$ imply
\[
 v=C|u|^{m/\nu}
\]
since $u$ has fixed nonzero sign. The second equation says
$G_J(1,u)=F_J H$. If $C\ne0$, the right side is a nonzero
multiple of $|u|^{m/\nu-1}$. A polynomial agreeing with this
function on an open interval must consist of the single power
of degree $m/\nu-1$, by applying $u\,d/du$ to the polynomial.
Even when this degree is an integer, the corresponding
$x$-exponent in the original series must be
\[
 m-\delta_J-\nu(m/\nu-1)=h_J .
\]
This is excluded by \eqref{eq:noh}. It follows that
$v=H=0$ throughout.

\subsection{Exclusion of the limiting scale}
The horizontal covector is therefore zero on this interval.
When $D=1$ we also have $Z=0$ by \eqref{eq:eulerlim}.
For every letter $j$, apply \eqref{eq:unpriced} at one
use per group. The equation reduces to $G_j(1,u)=0$,
also when $\delta_j=0$ since then $D=1$.
These polynomials have uniformly bounded degrees, so with
sufficiently many groups they all vanish identically. By
weighted homogeneity this excludes every monomial attaining
the scale in \eqref{eq:Mcomp}.

It remains possible only that $A\asymp M$. But then all
positive-duration limiting fields have identically zero
height component. The adjoint equation transports the
covector with zero horizontal components and last component
one unchanged to the end, including through the last group.
This uses only the original scaled adjoint equation, valid
also where the limiting price contributes. The height stays
constant, in particular zero when $D=1$. Zero-duration
positions do not change either quantity. Thus the pairing
at every position from this interval onwards is zero.
The maximum defining $A$ is attained in the last group.
At such a position the pairing has limit
$-\lim\Lambda_a d_a/M<0$, a contradiction. This proves
Proposition~\ref{prop:comparable}.

\part{Passage between different power scales}\label{part:unbalanced}
\section{Radial and transverse motions}\label{sec:unbalanced}

It remains to consider failure of \eqref{eq:long} when
every listed ratio $Y/r^\nu$ tends to zero or infinity.
Only one plane coordinate at a time can then change by
a nonvanishing fraction of its size.

\subsection{The three classes of letters}
We use the coordinates of \eqref{eq:ui} with both $r$ and
$Y$ positive. Since $Y=O(r)$ and $\nu=1$ is on the list,
$Y=o(r)$. Partition $I$ by
\begin{equation}\label{eq:HVS}
\begin{array}{c|l|c}
 &\text{condition}&\text{time unit up to a constant}\\ \hline
 H&\text{fast},\quad r^{h_i+1}\ll Y&r\\
 V&\text{fast},\quad Y\ll r^{h_j+1}
       \quad\text{or slow},\quad Y\ll r^{h_j}&Y/r^{h_j}\\
 S&\text{slow},\quad r^{h_k}\ll Y&1 .
\end{array}
\end{equation}
Thus $E\in H$ and $V$ is nonempty. We use $V$ without a
subscript for this set, and $V_j$ for a field as before.
For $i\in H,\ j\in V$ we have $h_i\ge h_j$, with strict
inequality if $j$ is fast, since these orders are integers.

In each group use its own price scale $\lambda_*=s^{L-\varpi_*}$
and $\partial=(s/(L-\varpi_*))d/ds$. The base price $\lbase=s^L$
is the same for the entire word, with $\lbase\le\lambda_*$.
In formulas involving prices we index a letter occurrence
by the letter when there is no ambiguity. Thus
$\Lambda_i=\rho_i\lambda_*$ may have different factors
$\rho_i$ at different occurrences. Write
$\mathcal B,\widehat{\mathcal B}$ for $B_i,\widehat B_i$
in \eqref{eq:bi} up to the point considered, allowing a
partial segment as in \eqref{eq:pre}. At successive segment ends within the group both sums are
nondecreasing, since $\partial$ has the same normalization
and $\partial t_m>0$ at every positive duration. For a definably chosen point,
\begin{equation}\label{eq:mathB}
 p\partial q=-\mathcal B,\qquad
 \mathcal B\asymp\widehat{\mathcal B}\asymp
 \Gamma=\sum_{\rm pre}\Lambda_m t_m=o(\lbase)
\end{equation}
when the prefix is nonempty. These sums refer to the
whole prefix, including positions before our group.
All estimates below are for a fixed word as $s\to0$.
We count cuts and their lengths in cycles, uniformly
in the word.

We first show that between the first and last uses of $E$
in the group,
\begin{equation}\label{eq:movement}
\begin{gathered}
 |z|\le C Y+o(\lambda_*),\\
 \begin{array}{lll}
 i\in H:&u_i(0)=\varepsilon U_i,\quad U_i>0,
           &\lambda_* r=O(Y),\\
 j\in V:& f_j\sim-\varepsilon c_j^+ r^{h_j},\quad c_j^+>0,
           &\lambda_*=O(r^{h_j}),\\
 k\in S:&&\lambda_*=O(Y).
 \end{array}
\end{gathered}
\end{equation}
The rows concern active segments of the indicated letter.
On $H$ segments, $r$ changes strictly in direction $\varepsilon$
and $Y$ changes by a factor $1+o(1)$. On $V$ segments, $Y$
changes strictly in direction $-\varepsilon$ and $r$ changes
by a factor $1+o(1)$. On $S$ segments both factors are
$1+o(1)$.

For the proof, \eqref{eq:axisdet} controls fast letters.
We propagate the height bound from one $E$ segment to the
next in time direction $-\varepsilon$, in which $Y$ increases
on $V$. At entry into a slow segment,
\[
 \lambda_*\lesssim r^{h_j}+Y+|z|
          \lesssim r^{h_j}+Y+o(\lambda_*)
\]
by \eqref{eq:cross}. Absorbing the last term gives the
corresponding price bound in \eqref{eq:movement}. On $V$
we integrate $|g_j|\lesssim|f_j|$ with respect to $Y$.
Appendix~\ref{sub:movement} verifies the signs and relative
changes for all three classes.
For $\varepsilon=-1$ the traversal is forward in time.
In that case the proof applies across successive groups
with their respective prices, since an $o(\Lambda_i)$
error stays of smaller order than every later price.

After omitting $S$, call a maximal run of $H$ or $V$ letters
an $H$ or $V$ \emph{interval}, including its internal $S$
segments. A \emph{turn} comprises the facing ends of unlike
intervals and the $S$ segments between them. An interval is
\emph{complete} if it has a turn at each end.

Each cycle has designated positions in $H$ and $V$. Thus
an interval or an $S$ string meets at most two cycle interiors,
and four consecutive cycles suffice to remove it with its
boundary turns. We work between the first and last $E$ uses
by omitting the end cycles. After each cut, omitting the outer
two cycles on each side leaves only intervals complete in
the original run.

\subsection{Leading monomials}\label{sub:monomials}
Choose one $j_0\in V$ and apply \eqref{eq:calibrate} with
$J=j_0$ and $y=Y$. The leading coefficient
$-\varepsilon c_{j_0}^+\ne0$ supplies the denominator.
Keep the same notation for fields,
covectors and coordinates after subtracting $\zeta(Y)$.
The estimates in \eqref{eq:movement} persist. Put
\begin{equation}\label{eq:dHV}
 d_i=r/U_i\quad(i\in H),\qquad
 l_j=Y/(c_j^+ r^{h_j})\quad(j\in V).
\end{equation}
In this section and the rest of the proof $l_j$ denotes
this time unit. We will write out the duration coefficients
when using \eqref{eq:pairvariation}.

Consider the monomials present in
\begin{equation}\label{eq:monom}
 d_i g_i(r,Y,0)\quad(i\in H),\qquad
 l_j g_j(r,Y,0)\quad(j\in V).
\end{equation}
After shifting all exponent pairs by a common pair, they
are nonnegative integers. Only finitely many pairs are
minimal in the coordinatewise order. Indeed in a list
of distinct minimal pairs ordered by increasing first
coordinate the second coordinates strictly decrease.
The same argument applies separately to each convergent
series. Add to the list of Section~\ref{sec:sectors} all
positive exponents $\nu$ at which any two distinct minimal
pairs under comparison have the same weighted degree
for weights $1,\nu$. We do this for the joint list, for
each individual series, and also for the separate series
$g_k(r,Y,0)$ for $k\in S$. We include the individual series
in a further finite collection of charts. In each, keep $r$
and use the initial $Y,z$ at $r=0$ along one of the fast
fields in $H$, starting in the coordinates just calibrated.
These charts exist since $u_i(0)\ne0$. We take the union
over all possible choices of the sector, signs, classes
and fields. The construction requires no previous knowledge
of the minimizing word.

In the absence of finite positive ratios, every nonzero
series in this comparison has a unique dominant exponent
pair. If \eqref{eq:monom} is not identically zero, write
$G=r^aY^b$ for the dominant monomial of the joint list,
omitting its coefficient. Thus
\begin{equation}\label{eq:AC}
 d_i g_i(r,Y,0)=A_i G+o(G),\qquad
 l_j g_j(r,Y,0)=C_j G+o(G).
\end{equation}
If all series in \eqref{eq:monom} vanish, put
$G=A_i=C_j=0$, with $a=b=0$ in terms involving $G$.
In that case $o(G)$ in the series estimates denotes zero.
We have $G=O(Y)$
and, for $G\ne0$,
\[
 b\ge0,\qquad A_i\ne0\ \Longrightarrow\ a\ge1,\qquad
 C_j\ne0\ \Longrightarrow\ b\ge1,\quad a+h_j\ge0 .
\]
These follow from the orders $h_i$ and \eqref{eq:HVS}.
Also $A_E=0$, and if $a=0$ then $C_{j_0}=0$ by
\eqref{eq:noh}.

We need an absolute error bound on boxes reaching the axes.
For a nonzero analytic series $f$ in two variables let
$\mathcal M$ be its minimal exponent pairs and $(u_0,v_0)$
the dominant pair, with coefficient $c$. Set
$H_0=r^{u_0}Y^{v_0}$. For fixed $C,k$ on $|X|,|t|\le C$,
\begin{equation}\label{eq:absolute}
 \left\|f(rX,Yt)-c H_0 X^{u_0}t^{v_0}\right\|_{C^k}
 \lesssim H_0\left(r+Y+
 \sum_{(u,v)\in\mathcal M}'
          \frac{r^uY^v}{H_0}\right)=o(H_0).
\end{equation}
The prime omits $(u_0,v_0)$ and the derivatives are in $X,t$. In particular
the error is measured at the original positive scales $r,Y$
even at $X=0$ or $t=0$. Indeed assign each monomial to a
minimal pair it dominates. After factoring out this pair,
the nonconstant terms have absolute sum $O(r+Y)$ on a
complex box twice as large. Cauchy's estimates give
\eqref{eq:absolute} on the smaller box. The same bound thus
applies to the absolute series. For \eqref{eq:monom} we
apply it to the analytic component first, then multiply
by the time unit \emph{frozen at the original point}.

The estimate also controls the weighted derivatives
$r\partial_r,Y\partial_Y$ at the given point. On a fixed
word, definable selection at a maximum bounds every small
ratio by $O(s^\delta)$ for some $\delta>0$. Thus the
relative errors at the original scales remain small even
after multiplication by $O(|\log s|)$. This applies in the
further charts whenever the second coordinate is asymptotic
to $Y$.

\subsection{Connections consisting of letters of \texorpdfstring{$S$}{S}}
To measure the covector in the two plane coordinates we now
use the signed components $P,Q$ and their total size $D_0$,
defined by
\begin{equation}\label{eq:PQ}
 P=-\varepsilon r p_r,\qquad Q=\varepsilon Y p_Y,\qquad
 D_0=|P|+|Q|.
\end{equation}
At a selected point, \eqref{eq:mathB} gives
\begin{equation}\label{eq:zeuler}
 |z|\lesssim D_0+\Gamma,\qquad \Gamma=o(\lambda_*).
\end{equation}
Indeed $p_z=1+o(1)$, the orders of $r,Y$ are positive,
and either $z$ vanishes or $|z|\lesssim|\partial z|$.
A uniform bound over each segment follows by selecting
a maximum ratio, or a point with unbounded ratio if the
estimate fails. The last assertion uses the bound on the
whole charge.

On any active $S$ segment,
\begin{equation}\label{eq:passive}
 |g_k(r,Y,0)|+|\dot P|+|\dot Q|\lesssim D_0+\lambda_* .
\end{equation}
In fact $u_k=O(r)$, $f_k=O(Y+|z|)$, $p_Y=O(1)$.
Thus $pV_k=-\Lambda_k$ and \eqref{eq:zeuler} give the
bound on $g_k(r,Y,0)$. Its weighted derivatives have the
same bound by the individual monomial comparison. For use
also on the other segments, the adjoint equations in
\eqref{eq:PQ} read, for components $(u,f,g)$,
\begin{equation}\label{eq:PQdot}
\begin{split}
 \dot P&=(u/r-u_r)P+(r f_r/Y)Q+\varepsilon p_z r g_r ,\\
 \dot Q&=(f/Y-f_Y)Q+(Y u_Y/r)P-\varepsilon p_z Y g_Y .
\end{split}
\end{equation}
On $S$, $r f_r=O(Y+|z|)$. Using $|Q|/Y=O(1)$
for the terms containing $z$ proves \eqref{eq:passive}.
Hence on any string of $S$ segments, $D_0+\lambda_*$ has
comparable size throughout and the changes of $P,Q$ are
$o(D_0+\lambda_*)$.

We show that the number of maximal $S$ strings with
$D_0=O(\lambda_*)$ at some point and with a neighboring
$H$ or $V$ segment is at most twenty in one group.
Choose one switch to such a neighbor for each string.
At the switch freeze $r,Y,\lambda_*$ as coordinate units
and multiply each field by its time unit $d$, namely
$1,d_i$ or $l_j$. Normalize the covector by dividing its
expression in these coordinates by $\lambda_*$. Since $\lambda_*=O(Y)$ by \eqref{eq:movement}
and $|z|=O(\lambda_*)$ by \eqref{eq:zeuler}, the scaled
covector and both fields with first derivatives are bounded
(Appendix~\ref{sub:switchunits}). In particular if the two fields in order are
$V_m,V_{m+1}$ and the neighbor has unit $d$, then
\[
 d\,|p[V_m,V_{m+1}]|\lesssim\lambda_* .
\]
In the scaled plane the neighbor velocity tends to
$(\varepsilon,0)$ or $(0,-\varepsilon)$, whereas the two
components of the scaled $\partial q$ tend to positive
numbers. Thus in \eqref{eq:pairvariation} we can take
the coefficient of the $S$ duration equal to one and
solve for the other duration coefficient and $\sigma_m$
to make the horizontal derivative at the switch zero
in this chart. The coefficients are respectively $O(d)$
and $O(1)$. Corollary~\ref{cor:exc}(2), with $\Sigma=1$,
applies since the $S$ duration tends to zero. The bracket
bound is incompatible with \eqref{eq:stricth}, proving
the count.

Discarding these strings allows us to assume on every
remaining $S$ connection that
\begin{equation}\label{eq:Sconn}
 \lambda_*=o(D_0),\qquad |\Delta P|+|\Delta Q|=o(D_0).
\end{equation}
The size on the right can be taken anywhere on the connection.
The count applies separately in each further chart once
the second coordinate is asymptotic to $Y$ and the bounds
\eqref{eq:movement} hold there. We use only the calibrated
chart until \eqref{eq:Azero} is proved.

\subsection{First variations at a turn}
We use the price amounts
\begin{equation}\label{eq:RL}
 R=\lambda_* r,\qquad R_i=\Lambda_i d_i,\qquad L_j=\Lambda_j l_j
\end{equation}
and the small ratios
\[
 \chi_i=r+r^{h_i+1}/Y,\qquad
 \psi_j=\begin{cases}l_j/r&j\text{ fast},\\ l_j&j\text{ slow}.\end{cases}
\]
At an active point of the indicated kind,
\begin{equation}\label{eq:PV}
\begin{array}{ll}
 H:& P=A_iG+R_i+o(G+R)+O(\chi_i |Q|),\\
 V:& Q=C_jG+L_j+o(G+\lambda_* l_j)+O(\psi_j |P|).
\end{array}
\end{equation}
For an empty position tested by \eqref{eq:design}, each
line gives the corresponding upper bound with its own
price. Indeed multiply $pV=-\Lambda$ or $pV\ge-\Lambda$
by $d_i$ or $l_j$ and use \eqref{eq:AC}. In the first line
the coefficient of $-P$ before division is
$\varepsilon u_i/U_i=1+o(1)$. In the second, the axis term
of $f_j$ gives coefficient $-1$ on $Q$, with errors
$O((r+l_j)|Q|)+O(l_j |z|)$ since $p_Y$ is bounded.
All other errors from evaluating the transverse components
at $z$ instead of zero are bounded by $C d|z|$ for the
corresponding time unit $d$. By \eqref{eq:zeuler} these
allow absorption of a small multiple of the unknown on
the left. The remaining height errors are included in
\eqref{eq:PV}. This derivation also works for a tested
field which has no active segment at the point.

At a turn of $i\in H$ and $j\in V$ the two lines apply
together, with \eqref{eq:Sconn} if needed. In particular
\begin{equation}\label{eq:Nturn}
 \begin{split}
 N&=G+R+L_j,\qquad D_0=O(N),\\
 P&=A_iG+R_i+o(N),\qquad Q=C_jG+L_j+o(N).
 \end{split}
\end{equation}
Here and below $r,Y$ may be taken at either end since the
ratios across the connection tend to one. If the connection
is nonempty then $\lambda_*=o(D_0)$, so $N\asymp G$ and
the connection errors are $o(G)$. We will need a sharper
one-sided bound for $Q$. For a direct turn substitute the
first line of \eqref{eq:PV} into the second and absorb
the term in $\psi_j\chi_i |Q|$. This gives
\[
 Q=C_jG+L_j+o(G+\lambda_* l_j)+O(\psi_j R).
\]
Since $\psi_j r=o(l_j)$ when $j$ is slow and $l_j=o(r)$
when $j$ is fast, we conclude in both kinds of turn that
\begin{equation}\label{eq:Qturn}
 Q\ge -C G-
    \begin{cases} C\lambda_* l_j & j\text{ fast},\\
                   0 & j\text{ slow} .
    \end{cases}
\end{equation}

\section{The covector along intervals and at turns}\label{sec:turns}

We eliminate the $H$ terms at height scale $G$, integrate
along $V$ intervals and compute the second variation at each
turn, retaining the contributions from all earlier durations.

\subsection{A lower bound on \texorpdfstring{$Q$}{Q} along a radial interval}
To compare two radial fields we first need a bound on the
negative part of $Q$ throughout a complete $H$ interval. We claim
\begin{equation}\label{eq:qlower}
 Q\ge-CG-o(R),\qquad |P|\le C(G+R)+o(1)|Q|.
\end{equation}
The second bound follows from \eqref{eq:PV} on $H$ and
extends by \eqref{eq:Sconn} to the connections.
On an $H$ segment \eqref{eq:PQdot} gives
\begin{equation}\label{eq:dQlog}
 \left|\frac{dQ}{d\log r}\right|
       \le C G+o(1)|Q|+O(RY) .
\end{equation}
When $A_i=0$ we can replace $C G$ by $o(G)$, in
particular if $a=0$. We integrate from the turn with smaller
$G$, using \eqref{eq:Qturn} for the initial negative part of
$Q$. For $a\ne0$ the integral of $G$ is controlled by its
larger value, while for $a=0$ the positive-power error
absorbs the logarithmic length. Even at the smaller radius
the integral of $O(RY)$ is $O(\lambda_*Y\max r)=o(R)$
since $Y=o(r)$ there. Appendix~\ref{sub:radialintegral}
gives the estimates including the $S$ connections.

\subsection{Comparing two radial fields}
We use the empty positions of \eqref{eq:design} only at the
start of a designated segment. We claim that
\begin{equation}\label{eq:Azero}
 A_i=0\qquad(i\in H).
\end{equation}
Consider such a start for $i\in H$, at price $\Lambda$.
Test a different $k\in H$ and any $j\in V$. Write the
empty prices as $\Lambda_k^*,\Lambda_j^*$. The latter test
and \eqref{eq:qlower} give
\[
 -C G-o(R)\le Q\le C G+\Lambda_j^* l_j+
                  o(\lambda_* l_j)+O(\psi_j |P|).
\]
Substitution of the bound on $P$ shows that
\[
 |Q|\le C G+o(R)+(1+o(1))\Lambda_j^* l_j
                    +o(\lambda_* l_j)+O(\psi_j R).
\]
Here and in this comparison an unspecified $C$ may depend
on the chosen family. We spell out the coefficients that
must be independent of it. For $m=i,k$, the coefficient
of $|Q|$ in the first line of \eqref{eq:PV} can be taken
to be
\[
 (|c_m|/U_m+o(1))\,r^{h_m+1}/Y+O(r)
\]
with the first term omitted for infinite order. Indeed
only the axis component of $f_m$ can contribute to it,
by the proof of \eqref{eq:PV}. We have
\[
 \chi_m l_j=O(r),\quad
 \chi_m l_j=o(r)\ \text{if }h_m>h_j,\qquad
 \chi_m\psi_j=o(1).
\]
Only for $h_m=h_j$ can the $\Lambda_j^*$ term be of order
$R$. Its bound then is
$(|c_m|/(U_m c_j^+)+o(1))\Lambda_j^* r$
by \eqref{eq:dHV}. Comparing the equality for $i$ with
the upper bound for $k$ gives
\begin{equation}\label{eq:testA}
 (A_i-A_k)G+\Lambda r/U_i
      \le C_0\Lambda r/K+o(G+R)
\end{equation}
where $C_0$ depends only on the finite field data, including
$1/U_k$ from the $k$ test. Take
$C_0/K<\min_{i\in H}1/(2U_i)$. Any strict inequality
$A_i>A_k$ is impossible. Every letter has a designated
use, and $A_E=0$, proving \eqref{eq:Azero}. In particular,
if $G\ne0$, then
\begin{equation}\label{eq:Csome}
 b\ge1,\qquad C_j\ne0\ \text{for some }j\in V .
\end{equation}

\subsection{Variation of \texorpdfstring{$P$}{P} along a transverse segment}
For an active $j\in V$, the first equation in
\eqref{eq:PQdot} in either time orientation gives
\begin{equation}\label{eq:dPlog}
 \frac{dP}{d\log Y}
   =-a C_jG+h_j L_j+o(G+L_j)+o(1)|P| .
\end{equation}
Indeed $Y/f_j\sim-\varepsilon l_j$ and
$r\partial_r f_j/f_j=h_j+o(1)$ by \eqref{eq:movement}
and $Y+|z|=o(r^{h_j})$ on the active segment. Also
\[
 l_j r\partial_r g_j=(a+h_j)C_j G+o(G)+O(l_j|z|).
\]
The term with $u_j$ in \eqref{eq:PQdot} contributes
$O(\psi_j)|P|$. Thus the main terms are
$h_j Q-(a+h_j) C_j G$, which reduce to
$-a C_j G+h_j L_j$ by \eqref{eq:PV}. The remaining height
error is controlled by \eqref{eq:zeuler}.

We record an estimate valid from the smaller $Y$ end of a
$V$ interval to any active point $*$ on that interval. The
smaller end means the initial end for $\varepsilon=-1$
and the final end for $\varepsilon=1$, allowing the relative
errors on $S$ connections. Define, for this portion only,
\begin{equation}\label{eq:Nportion}
 M_*=G_*+R_*+\max L
\end{equation}
where the maximum includes the amounts $L_m$ at all
active $V$ points of the portion. On the portion,
\begin{equation}\label{eq:portion}
 \begin{split}
 D_0&=O(M_*),\qquad Q=C_mG+L_m+o(M_*)\quad(m\in V
                              \text{ active}),\\
 P_*-P_{\rm small}
   &=\sum_m\int (-a C_mG+h_m L_m)\,|d\log Y|+o(M_*).
 \end{split}
\end{equation}
The integrals are over the $V$ segments or parts of segments
traversed. In fact $r/r_*=1+o(1)$ throughout. The integral
of $G$ is $O(G_*)$ by \eqref{eq:Csome} if $G\ne0$,
and on each segment the integral of $L_m$ is bounded by
a constant times its maximum since its $Y$ degree is one.
At the starting turn use \eqref{eq:Nturn}. On each $S$
connection \eqref{eq:Sconn} and \eqref{eq:PV} give changes
$o(M_*+|P|)$. Thus integration of \eqref{eq:dPlog} gives
$P=O(M_*)$ and the asserted formula. The other bounds
follow from \eqref{eq:PV}.

In fact at any active $j\in V$ point $*$,
\begin{equation}\label{eq:sharper}
 M_*\asymp G_*+R_*+L_j(*) .
\end{equation}
Otherwise all three terms on the right are $o(M_*)$.
Travel back towards smaller $Y$. On the current segment
$L_j$ stays $o(M_*)$. At its joint with the next segment
in this traversal \eqref{eq:portion} and \eqref{eq:Sconn}
give the same smallness for that segment's amount since
$G\lesssim G_*$. Continuing over the fixed finite word
contradicts the definition of the maximum.

One useful consequence concerns successive $V$ segments
$j,k$ with at most $S$ segments between them. At their
facing ends
\begin{equation}\label{eq:joinL}
 L_j+L_k=O(G+R).
\end{equation}
Otherwise \eqref{eq:portion}--\eqref{eq:sharper} and
\eqref{eq:Sconn} imply $L_j\sim L_k$. Their ratio has
limit zero or infinity for unequal $h_j,h_k$. For equal
orders the later amount is at least $(1+o(1))K_0$ times
the earlier, where
\begin{equation}\label{eq:K0}
 K_0=K\,\frac{\min_{m\in V} c_m^+}{\max_{m\in V} c_m^+} .
\end{equation}
We take $K_0>2$.

\subsection{The price of the prefix}
At a turn the earlier durations contribute a first-order
term. We bound the \emph{whole} prefix by
\begin{equation}\label{eq:prefY}
 \mathcal B+\widehat{\mathcal B}\lesssim Y
                  \qquad\text{at active }H\text{ points}.
\end{equation}
Apply the lift \eqref{eq:lift} in the original coordinates
and the flow box of the active field $i$. The transverse
first integral of the lift has size comparable to $Y$
by \eqref{eq:axisdet} and its proof. The vertical first
integral is $O(Y)$ by \eqref{eq:fastangle}. Hence the
point on the axis with the same first coordinate differs
from the lift by $O(Y)$ in space. Compared to the actual
point its original horizontal displacement is $O(Y)$ and
its height change is $h+O(Y)$, with $h$ as in
\eqref{eq:lift}. If that axis point is a forward source,
the comparison in the proof of \eqref{eq:bothsrc} gives
\[
 \Gamma\le h+C Y+o(1) h .
\]
If it is a return source, the comparison with the actual
uncharged prefix gives $h\le C Y$. Since $h\asymp\Gamma$
for a nonempty prefix by the positive fractions in
\eqref{eq:lift}, and $h\le(1-\delta)\Gamma$ by
\eqref{eq:h}, both estimates imply \eqref{eq:prefY}.
At a turn this applies at either end, since any $S$
connection costs $o(\lambda_*)$ with $\lambda_*=O(Y)$.

\subsection{A second variation at a turn}
Let $\eta=1$ for the order $i\in H$ followed by $j\in V$
and $\eta=-1$ for the opposite order. Put
\begin{equation}\label{eq:abturn}
 \alpha=\lim\partial r/r,\qquad \beta=\lim\partial Y/Y,\qquad
 T_{ij}=d_i l_j\,p[V_i,V_j] .
\end{equation}
Both orders $\alpha,\beta$ are positive. We always take the
$H$ field first in the bracket and evaluate the prefix sums
at the end of the earlier segment. We will cancel the two
terminal plane components at this particular turn.

\begin{lemma}\label{lem:turn}
Consider any turn in one group in the setting of
\eqref{eq:HVS}, \eqref{eq:movement} and \eqref{eq:Sconn}.
In the calibrated chart of Section~\ref{sub:monomials},
assume \eqref{eq:Azero} and let $N$ be as in \eqref{eq:Nturn}.
Then for either order of the two active letters,
\begin{align}
 T_{ij}&=\varepsilon(a C_jG-h_j L_j)+o(N),
                                      \label{eq:Tij}\\
 \widehat{\mathcal B}+\varepsilon(\beta L_j-\alpha R_i)
        &\le-\eta\alpha\beta T_{ij}+o(N),
 \qquad \mathcal B=O(N).              \label{eq:turn}
\end{align}
One can evaluate the estimates at either end of an
intervening $S$ connection.

The inequality and prefix bound \eqref{eq:turn} also hold
with $N$ replaced by any local scale $M>0$ satisfying
\begin{equation}\label{eq:turnM}
 D_0+R+L_j=O(M),\qquad M=O(Y)
\end{equation}
at the turn. This last assertion applies in the further charts
of Section~\ref{sub:monomials} if $Y$ is asymptotic to the
original second coordinate, \eqref{eq:movement},
\eqref{eq:Sconn} and \eqref{eq:turnM} hold there, and the
plane velocities in units $r,Y$ with times $d_i,l_j$
tend to $(\varepsilon,0),(0,-\varepsilon)$ respectively.
The plane differentials at zero must annihilate the original
vertical vector.
\end{lemma}

\begin{proof}
We prove \eqref{eq:turn} at scale $M$ first. The choice
$M=N$ satisfies \eqref{eq:turnM} by \eqref{eq:movement}
and \eqref{eq:Nturn}. The prefix bound \eqref{eq:prefY}
persists in the further charts since the two values of $Y$
are asymptotic.

Freeze $r,Y,M$ as spatial units at the turn, translating
height to its value at the earlier end. Use $d_i,l_j$ as
time units and divide the scaled covector by $M$.
The second row of \eqref{eq:switchunits} applies.
In particular $\tau|z|=o(M)$ for each neighbor with time
unit $\tau=d_i,l_j$, and the pairing bounds its individual
$\tau|g(r,Y,0)|$ by $O(M)$. Thus $T_{ij}=O(M)$.
An intervening $S$ flow is $I+o_{C^2}(1)$ on the scaled
box. It changes the scaled state and covector by $o(1)$,
and $T_{ij}$ by $o(M)$.

Use \eqref{eq:pairvariation} with prefix coefficient one
and denote the two duration coefficients by $s_i,s_j$
according to class. Pull the later field back to the
earlier end as in that equation. Write $W_i,W_j$ for
the fields there, with the earlier one unchanged.
Let $k$ be the pullback to this point of the original
terminal vertical unit vector by the fixed suffix
differential. Then $p k=1$, $k_r,k_Y=o(1)$ by the
differentials at zero and the vanishing duration of the
suffix. We require
\begin{equation}\label{eq:exactkill}
 \partial q+s_i W_i+s_j W_j
          =-(\mathcal B+\Lambda_i s_i+\Lambda_j s_j) k .
\end{equation}
It suffices to solve the first two equations, since pairing
with $p$ gives an identity and $p_z\to1$. In units $r,Y$
and unknowns $s_i/d_i,s_j/l_j$, the fields give columns
$(\varepsilon,0)+o(1)$ and $(0,-\varepsilon)+o(1)$.
All terms involving $k$ on the right in these two equations
have $o(1)$ coefficients including the constant term, by
\eqref{eq:prefY} and \eqref{eq:turnM}. Therefore
\[
 s_i=(-\varepsilon\alpha+o(1))d_i,\qquad
 s_j=(\varepsilon\beta+o(1))l_j .
\]
By \eqref{eq:exactkill} the terminal horizontal derivative
in the original coordinates is exactly zero. Hence
\eqref{eq:kernel} applies to this single variation without
any exceptional pairs. The diagonal in \eqref{eq:Hpair} is
nonnegative and equals
\[
 -\eta\alpha\beta T_{ij}
       -\widehat{\mathcal B}-\Lambda_i s_i-\Lambda_j s_j
       +o(\mathcal B+M).
\]
Indeed the two direct price rates equal one. The terms
$Z_m^*,L_m^*$ in \eqref{eq:hinge} are $o(1)$ since the
duration coefficients tend to zero. In $Q_m$ the pullback
of the later scaled field changes the bracket contribution
by $o(M)$. The sum $E_m$ over the $S$ segments is
$O(M\sum_{\rm between}t_n)=o(M)$ by the scaled bounds
and \eqref{eq:tder}. We obtain first $\mathcal B=O(M)$
using \eqref{eq:mathB}, and then \eqref{eq:turn} with $M$.
Across an $S$ connection the prefix sums change by
$o(\lambda_*)=o(M)$.

Finally take $M=N$. In the scaled variables the first
plane velocity has zero limiting derivative. Its scaled
height component and derivatives tend to zero by
\eqref{eq:Azero}, \eqref{eq:AC} and $d_i|z|=o(N)$.
For the second field the derivative in the first scaled
coordinate of the plane velocity tends to
$(0,-\varepsilon h_j)$. That of its height component is
$(a+h_j) C_j G/N+o(1)$. All derivatives of the scaled
fields with respect to height tend to zero. Pairing with
the covector gives
\[
 T_{ij}=\varepsilon\big((a+h_j) C_jG-h_j Q\big)+o(N).
\]
Now \eqref{eq:Nturn} proves \eqref{eq:Tij}.
\end{proof}

At the common scale we can drop $\widehat{\mathcal B}\ge0$
and divide \eqref{eq:turn} by $\alpha\beta$. Substituting
\eqref{eq:Tij} gives the same test in both directions,
\begin{equation}\label{eq:signedturn}
 \varepsilon\big[\eta(a C_jG-h_jL_j)+L_j/\alpha-R_i/\beta\big]
 \le o(N).
\end{equation}
Here $\alpha,\beta$ are fixed positive numbers for the chosen
word. Uniform lower bounds will be derived only where needed.
At a scale $M$ smaller than $N$ we use the undivided
inequality \eqref{eq:turn} and recompute $T_{ij}$.

\subsection{When the height terms all vanish}
When every series in \eqref{eq:monom} vanishes, one can
compare prices directly at successive turns.

\begin{lemma}\label{lem:zeroheight}
In the setting of \eqref{eq:HVS}, suppose $G=0$ and
$K>\max_{i\in H}U_i$, $K_0>2$ as in \eqref{eq:K0}.
Within a group satisfying \eqref{eq:movement} and
\eqref{eq:Sconn}, the number of consecutive complete cycles
is bounded in terms of the fixed alphabet, for either sign
of $\varepsilon$.
\end{lemma}

\begin{proof}
We use complete intervals in the interior of the run,
omitting boundary cycles as in Section~\ref{sec:unbalanced}.
Equation~\eqref{eq:joinL} gives $L_j+L_k=O(R)$ at each internal
joint of a $V$ interval. For any $j\in V$ the ratio $l_j/r$
tends either to zero or to infinity throughout by the
choice of exponents.

\noindent\textbf{Case 1. Increasing radius.}
For $\varepsilon=1$, at the smaller $Y$ end of
a $V$ interval, $\eta=-1$, so \eqref{eq:signedturn} gives
\[
 (h_j+1/\alpha)L_j\le R_i/\beta+o(R+L_j).
\]
Hence $l_j=o(r)$. Together with \eqref{eq:joinL} this
gives $L_m=o(R)$ on every segment of the interval.
By \eqref{eq:portion} and \eqref{eq:Nturn}, $P=R_i+o(R)$
throughout, where $i$ is the following $H$ occurrence.
At a designated $V$ start we also have $P\le\Lambda_E^* r$
by \eqref{eq:design} since $E=\partial_r$. This contradicts
the price increase for $K>\max_i U_i$.

\noindent\textbf{Case 2. Decreasing radius.}
For $\varepsilon=-1$, at the larger $Y$ end
of a $V$ interval, $\eta=-1$ gives
\[
 R_i/\beta\le (h_j+1/\alpha)L_j+o(R+L_j).
\]
Thus $R=o(L_j)$ and this interval has only one $V$ segment
by \eqref{eq:joinL}. At its end $Q=L_j+o(L_j)$. On the
following $H$ interval \eqref{eq:dQlog}, \eqref{eq:qlower}
and \eqref{eq:Sconn} give $\Delta Q=o(L_j)$ since
$G=0$ and $R$ can increase only by a factor $1+o(1)$.
At the next $V$ start with letter $k$, \eqref{eq:Nturn}
therefore gives $L_k\sim L_j$. Since $Y$ changes by a
factor $1+o(1)$ and $r$ decreases up to such factors,
$h_k\ge h_j$ would give $L_k/L_j\ge(1+o(1))K_0$.
Thus $h_k<h_j$. The number of successive complete $V$
intervals is at most the number of orders $h_j$ in $V$.
Every interior cycle contains a $V$ segment, and a $V$
interval meets at most two cycle interiors.
\end{proof}

By Lemma~\ref{lem:zeroheight} only $G>0$ remains. Thus
\eqref{eq:Csome} holds. We treat increasing radius first
and then decreasing radius.

\section{Increasing radius}\label{sec:outward}

Suppose $\varepsilon=1$. Within one group $Y$ decreases
on each $V$ interval, up to factors $1+o(1)$ from $S$
connections. We show that $L_j=O(G+R)$, then bound the
number of segments where $L_j$ is comparable to $G+R$.

\subsection{Bounds from the two turns}
Write $0,1$ for the ends of a complete $V$ interval, in
order of time. Put $W=a C_jG-h_j L_j$ using the $V$ letter
at the indicated turn, and use $i$ for the $H$ occurrence
there. The letters at the two ends may differ.
Since $\eta=1,-1$ at the two ends respectively,
\eqref{eq:signedturn} and \eqref{eq:turn} give
\begin{equation}\label{eq:outturn}
 \begin{array}{ll}
 W+L_j/\alpha-R_i/\beta\le o(N)&\text{at }0,\\
 W-L_j/\alpha+R_i/\beta\ge -o(N)&\text{at }1,\\
 \mathcal B=O(N)&\text{at both ends}.
 \end{array}
\end{equation}
At every active $V$ point we have
\begin{equation}\label{eq:outbound}
 L_j=O(G+R),\qquad D_0=O(G+R),\qquad Q=C_jG+L_j+o(G+R).
\end{equation}
Indeed if $L_j\gg G+R$ at some point, then $l_j\gg r$
throughout the sector and $G/L_j$ cannot increase along
this segment except by a factor $1+o(1)$ since $b\ge1$.
The inequality persists at its end. This contradicts
\eqref{eq:joinL} if there is another $V$ segment in the
interval, and the second line of \eqref{eq:outturn}
otherwise. Now apply \eqref{eq:sharper} and \eqref{eq:portion}.

From any active $V$ point $*$ to end $1$ we thus have
\begin{equation}\label{eq:outint}
 P_1-P_*=\sum_j\int(a C_jG-h_j L_j)\,|d\log Y|
                              +o(G_*+R).
\end{equation}
Here $R$ can be taken anywhere in the interval. At each
designated $V$ start,
\begin{equation}\label{eq:outstart}
 R=O(G_*).
\end{equation}
Otherwise the right side of \eqref{eq:outint} is at most
$o(R)$ because the amounts $h_j L_j$ are nonnegative and
the integral of $G$ is $O(G_*)$. But $P_1=R_{i(1)}+o(R)$
by \eqref{eq:Nturn} and $P_*\le\Lambda_E^* r$ by
\eqref{eq:design}, which is impossible for $K>\max_i U_i$.

\subsection{When a transverse amount is comparable to the height}
To retain entire cycles of designated starts satisfying
\eqref{eq:outstart}, we bound the number of segments on
which the transverse charge is comparable to $G+R$.

\begin{lemma}\label{lem:outcount}
The number of actual $V$ segments in complete $V$ intervals
having a point at which $L_j\asymp G+R$ is bounded independently
of the group and the word.
\end{lemma}

\begin{proof}
Since $l_j/r$ tends to zero or infinity, any such point
satisfies
\begin{equation}\label{eq:outevent}
 L_j\asymp G,\qquad R=o(G),\qquad
                  j\text{ slow},\qquad h_j>0 .
\end{equation}
By \eqref{eq:outbound} and the same monotonicity of $G/L_j$
as before, \eqref{eq:outevent} also holds at the end of
that segment. We select just its end and put $d=l_j$ there.
We bound their durations, then count orders of $d$ and ends
of a given order.

\noindent\textbf{Step 1. Duration estimates at selected ends.}
There is no $S$ connection here since
$D_0=O(\lambda_* d)=o(\lambda_*)$ and \eqref{eq:Sconn} holds.
The next letter $k$ has unit $d_k=r/U_k$ or $l_k$, and
$d_k=O(d)$ by \eqref{eq:outbound} and \eqref{eq:outevent}.
Using height unit $\lambda_* d$ as in
\eqref{eq:switchunits} gives
$d d_k |p[V_j,V_k]|\lesssim\lambda_* d$.
Take the coefficient of duration $j$ in \eqref{eq:pairvariation}
equal to one and solve for the other two coefficients to
cancel the plane derivative at this point. In scaled units
$\partial q$ has two strictly positive limiting plane
components and the next velocity is along one axis.
Thus the coefficient of duration $k$ is $O(d_k/d)$
and the prefix coefficient is $O(1/d)$. The bracket
term in \eqref{eq:hinge} is $O(\lambda_*/d)$.
For any set of these ends with $d\gtrsim D>0$ and
selected durations $o(D)$, Corollary~\ref{cor:exc}(2)
with $\Sigma=1/D$ bounds their number by twenty. Here
$D$ may tend to zero.

In addition, the sum of all durations in the group up to
each selected end is $O(d)$. Indeed \eqref{eq:outturn}
and \eqref{eq:outbound} at end $1$ of its interval give
$\mathcal B_1=O(G_1+R)=O(\lambda_* d)$. Each earlier
duration in this group contributes at least a positive
constant times $\lambda_*$ times that duration, by
\eqref{eq:mathB} and \eqref{eq:tder}.

\noindent\textbf{Step 2. Distinct orders and partial intervals.}
Fix $h=h_j>0$. Then $d\asymp Y/r^h$, which is nonincreasing
up to factors $1+o(1)$ apart from the fixed field constants.
Indeed along the group $r$ is nondecreasing and $Y$ is
nonincreasing up to such factors. If there were twenty-two
different orders of $d$, take one end of each order, in
chronological order. Let $D$ be the penultimate size.
The duration sum bound for the last one would give
$o(D)$ for the preceding twenty-one selected durations,
contradicting Step 1.

Between the first and last selected ends of the same order
and $h$, both $r$ and $Y$ stay comparable to their initial
values since $h>0$. At most two $V$ intervals are cut short.
At a selected joint, $C_j+\ell_j=C_k+\ell_k$ with
$\ell_m=\lim L_m/G$ and $\ell_j>0$. Here $h_k\le h$ by
Step~1, so either $\ell_k=0$ or $\ell_k\ge K_0\ell_j$.
One ratio with exponent $h$ thus lies in a fixed compact
subinterval of $(0,\infty)$. The ratios for this $h$ grow
by at least $K_0>2$ at successive occurrences, giving the
bound $C_{\rm part}$ per partial interval in
Appendix~\ref{sub:partverify}.

\noindent\textbf{Step 3. Complete intervals of comparable sizes.}
Consider a complete $V$ interval with
$k=\lim Y_1/Y_0>0$ and containing a selected end.
Now $G\asymp G_0$, $R=o(G_0)$ throughout, and
$P_0,P_1=o(G_0)$ by \eqref{eq:Nturn} and \eqref{eq:Azero}.
Use $t=Y/Y_0$. In the limit each $V$ segment gives
a decreasing interval of $t$, possibly a single point,
covering $[k,1]$ in succession. By \eqref{eq:outbound},
the limiting values of $Q/G_0$ on these intervals are
\begin{equation}\label{eq:qt}
 q(t)=C_j t^b+\mu_j t,\qquad
 \mu_j=\lim\frac{\Lambda_j Y_0}{c_j^+ r_0^{h_j} G_0}\ge0 .
\end{equation}
The values agree at joints, including those with $S$
connections by \eqref{eq:Sconn}. Thus $q$ is continuous.
Put $\Delta t_j\ge0$ equal to the limiting decrease of $t$
on each segment. From \eqref{eq:outint},
\begin{equation}\label{eq:outid}
 0=b\lim\frac{P_1-P_0}{G_0}
   =a(q(1)-q(k))-\sum_j(a+b h_j)\mu_j\,\Delta t_j .
\end{equation}
Indeed on each piece $b(a C_j t^b-h_j\mu_j t)
=a t q'(t)-(a+b h_j)\mu_j t$, and $r/r_0\to1$
uniformly.

We claim $a q(1)\le0$ and $a q(k)\ge0$. At $1$ use
the first line of \eqref{eq:outturn}. If $\mu_j>0$
there, $L_j\asymp G$ implies
\begin{equation}\label{eq:orderL}
 1=(a+h_j)\alpha+(b-1)\beta,\qquad
 1/\alpha-h_j-a=(b-1)\beta/\alpha\ge0 .
\end{equation}
Thus $a C_j+(1/\alpha-h_j)\mu_j\le0$ implies the claim
there. At $k$ use the second line of \eqref{eq:outturn},
which gives
\[
 a C_j k^b\ge(h_j+1/\alpha)\mu_j k .
\]
For $\mu_j>0$ this entails $C_j\ne0$ and $a+h_j\ge0$
by \eqref{eq:AC}. This proves the other inequality.

If $a\ge0$, every term on the right of \eqref{eq:outid}
is nonpositive, and $h_j>0$ for $\mu_j>0$.
Thus $\Delta t_j=0$ whenever $\mu_j>0$. If $a<0$,
then $q(1)\ge0$ and $q(k)\le0$. But $q(t)/t^b$ is
nondecreasing as $t$ decreases by \eqref{eq:qt} and
$b\ge1$. Hence $q$ vanishes identically. For $\mu_j>0$
we now have $C_j<0$, so $a+h_j\ge0$. Equality
$a+b h_j=0$ would require $b=1$ and $a+h_j=0$,
contrary to \eqref{eq:orderL} applied on that segment.
Again \eqref{eq:outid} gives $\Delta t_j=0$ whenever
$\mu_j>0$.

In particular all selected durations on these complete
intervals are $o(d)$ since $|f_j|\sim c_j^+ r^{h_j}$.
For each order in Step 2, use Step 1 with $D$ any one
of the comparable sizes, simultaneously on all the complete
intervals between the first and last selected ends of that
order. There are at most twenty selected ends on those complete
intervals together. Including the two partial intervals,
the bound over all $h$ and all orders is therefore
$21|V|(20+2C_{\rm part})$.
\end{proof}

\subsection{Comparison of successive transverse intervals}
By Lemma~\ref{lem:outcount} we may keep arbitrarily many
consecutive complete cycles such that on their interior
$V$ intervals
\begin{equation}\label{eq:outfree}
 L_j=o(G+R)\qquad\text{at all active }V\text{ points}.
\end{equation}
On each complete $V$ interval we have $R=O(G_0)$.
Otherwise the integral in \eqref{eq:outint} from end $0$
to end $1$ is at most $o(R)$. This gives
$R_{i(1)}\le R_{i(0)}+o(R)$ by \eqref{eq:Nturn},
contrary to increasing prices and
$K>\max_i U_i/\min_i U_i$ for $i\in H$.

All active $V$ points of this interval satisfying $R=O(G)$
have a common coefficient $C_j=C$. Indeed $G/R$ is
nonincreasing up to factors $1+o(1)$, so the same size
condition holds from end $0$ up to each such point.
At every intervening joint \eqref{eq:outbound} and
\eqref{eq:outfree} give $Q=C_jG+o(G)$ on each side, and
\eqref{eq:Sconn} gives agreement of the coefficients.

For $k=\lim Y_1/Y_0\in[0,1]$, we obtain
\begin{equation}\label{eq:outwhole}
 R_{i(1)}-R_{i(0)}
       =\frac{aC}{b}\,G_0(1-k^b)+o(G_0).
\end{equation}
In \eqref{eq:outint} the integral of each $L_j$ is
$o(G_0)$ by \eqref{eq:outfree} and the bound by a constant
times its maximum. On every segment starting at a positive
limiting ratio $Y/Y_0$ the coefficient is $C$. Every
remaining segment has integral of $G$ equal to $o(G_0)$.
Integrating $Y^b$ against $|d\log Y|$ and using the
relative errors on $r$ and at $S$ connections gives
\eqref{eq:outwhole} by \eqref{eq:Nturn}.

If $R\asymp G_0$, the first line of \eqref{eq:outturn}
gives $a C G_0\le R_{i(0)}/\beta+o(G_0)$.
Here $1=(a-1)\alpha+b\beta$ and $\beta\ge\alpha$, so
$\beta\ge1/(|a-1|+b)$. Therefore
\[
 R_{i(1)}\le (1+1/(b\beta))R_{i(0)}+o(R).
\]
This contradicts the price ratio if
\[
 K>2\big(1+(|a-1|+b)/b\big)\max_i U_i/\min_i U_i,
\]
a requirement over a finite table. Hence on every such interval
$R=o(G_0)$. Equation~\eqref{eq:outwhole} gives $aC=0$
or $k=1$. In the latter case \eqref{eq:outturn} gives
both $aC\le0$ and $aC\ge0$ since the end coefficients
agree and \eqref{eq:outfree} holds. Thus $aC=0$ in all
cases. For $a\ne0$ every designated $V$ start has $C_j=0$
by \eqref{eq:outstart}, contrary to \eqref{eq:Csome}.

For $a=0$, $G=Y^b$ changes by a factor $1+o(1)$ across
the $H$ interval to the next $V$ interval. Since $R=o(G)$
at the start of the latter and $r$ increases up to factors
$1+o(1)$, the same bound holds throughout the $H$ interval
and at the preceding turn. Thus the coefficient $C$ is
common up to the end of the preceding $V$ interval.
By \eqref{eq:dQlog}, with $o(G)$ in place of $C G$ by
\eqref{eq:Azero}, and \eqref{eq:Sconn}, the change of $Q$
along the $H$ interval is $o(G)$. It starts with $Q=O(G)$,
and the logarithmic length is $O(|\log s|)$. Hence the
next $V$ interval has the same coefficient. All designated
$V$ starts in the interior therefore have identical $C_j$.
But $C_{j_0}=0$ by the choice of height. This contradicts
\eqref{eq:Csome} and completes the exclusion of increasing radius.

\section{Decreasing radius and ordering on transverse intervals}\label{sec:inward}

For $\varepsilon=-1$ we first order the $C_j$ within each
$V$ interval. To continue this order across an $H$ interval
we will have to allow an arbitrarily large decrease of radius.

\subsection{Orders of the radii}
By \eqref{eq:movement} the radius $r$ is nonincreasing
and $Y$ is nondecreasing up to factors $1+o(1)$, even
across groups, after omitting the first and last groups.
By \eqref{eq:rates} successive group prices increase by
ratios tending to infinity. Consequently for
each fixed $p>0$ there is at most one group containing a
point with $\lambda_*\asymp r^p$, where $\lambda_*$ denotes
the scale of that group. Indeed two such points in different
groups would give a bounded ratio of the later to the
earlier price. Discard these groups for every positive entry $p$ of
the finite list
\begin{equation}\label{eq:ptable}
 a+h_j,\quad a_j+h_j\qquad (j\in V).
\end{equation}
Use all possible leading pairs $(a_j,b_j)$ for the
individual series $l_j g_j(r,Y,0)$ in the further charts of
Section~\ref{sec:unbalanced}, with $l_j$ as in \eqref{eq:dHV}.
The list may be formed before the word is chosen.
In particular,
\begin{equation}\label{eq:notcomp}
 b=1\ \Longrightarrow\ L_j\not\asymp G,\qquad
 b_j=1\ \Longrightarrow\ L_j\not\asymp r^{a_j}Y^{b_j}.
\end{equation}
If the required $p$ is nonpositive then comparability
is already impossible as $\lambda_*\to0$.

Work in a remaining group, with $\alpha,\beta$ denoting
the orders relative to $\lambda_*$ as in \eqref{eq:abturn}
also at interior points. Thus $\alpha$ is nondecreasing.
If any $j\in V$ has $h_j\ge1$, we may suppose $\alpha\le1$
in the interior cycles since there is a later designated
use of this letter with $\lambda_*=O(r^{h_j})$ by
\eqref{eq:movement}.
A lower bound is needed only at points where
\begin{equation}\label{eq:pressure}
 L_j\gg R,\qquad L_j\gtrsim G ,
\end{equation}
or with $G$ replaced in this condition by a nonzero
individual monomial $r^{a_j}Y^{b_j}$. Such a $j$ is slow
and $h_j\ge1$. Since $l_j\gg r$,
\[
 \beta\le(h_j+1)\alpha,\qquad
 1\le(a+h_j)\alpha+(b-1)\beta
\]
with the corresponding replacement for an individual
monomial. Thus $\alpha\ge c_*>0$ in either case. We can take $1/c_*$
to be the maximum of $1$ and
$|a+h_j|+(b-1)(h_j+1)$ over the common and individual
exponents under consideration. If all $h_j=0$, none of
these cases occurs.

For an $H$ interval let the subscripts $l,s$ mark the
large and small ends in time order. They refer to the ends
of the interval even when $r_s/r_l\to1$. Use
$j,k$ for its preceding and following $V$ letters. Thus
$\alpha_s\ge\alpha_l$. Make a fixed finite subdivision
of $(0,1]$ for $\alpha$ with one interval below $c_*/2$
and with endpoint ratios on the other intervals strictly
less than all the numbers
\begin{equation}\label{eq:grid}
 2,\qquad h_j/h_k\ (h_j>h_k>0),\qquad
 |a|/|a_k|\ (a<a_k<0).
\end{equation}
By monotonicity of $\alpha$, each division costs at most two
cycles. Within a remaining run, if either end has
$\alpha\ge c_*$, then $\alpha_s/\alpha_l$ is smaller
than all the ratios in \eqref{eq:grid}
(Appendix~\ref{sub:gridverify}). No subdivision is needed
when all $h_j=0$.

Write $D=L_j$ at $l$ and $E_*=L_k$ at $s$.
When the lower bound applies at either end, we have
\begin{equation}\label{eq:Ddrop}
 h_k<h_j\quad\Longrightarrow\quad E_*=o(D)
\end{equation}
since $h_k\alpha_s<h_j\alpha_l$ and the two $Y$ values
are asymptotic. For $h_k=0$ this is automatic.
Independently of the subdivision, the price increase gives
\begin{equation}\label{eq:Dgrow}
 h_k\ge h_j\quad\Longrightarrow\quad
 E_*/D\ge (1+o(1))K_0(r_l/r_s)^{h_j}.
\end{equation}
This also holds with exponent $h_k$ since the additional
factor in the quotient is then $r_l^{h_j-h_k}\ge1$.

\subsection{The radial price at turns}
We use both orders in Lemma~\ref{lem:turn}. For
$\varepsilon=-1$, \eqref{eq:signedturn} and \eqref{eq:turn} give
\begin{equation}\label{eq:inturn}
\begin{array}{ll}
 a C_jG\le(h_j+1/\alpha)L_j-R_i/\beta+o(N)
                   & (V\text{ to }H),\\
 a C_jG\ge(h_j-1/\alpha)L_j+R_i/\beta-o(N)
                   & (H\text{ to }V),\\
 \mathcal B=O(N)&\text{at both turns}.
\end{array}
\end{equation}
We show that, on retaining arbitrarily many consecutive
complete cycles, we can assume
\begin{equation}\label{eq:Rsmall}
 R=o(G+L_j)\qquad\text{at every turn}.
\end{equation}

Indeed if $R$ is comparable to $N$, then $L_j=o(R)$
since $l_j/r$ tends to zero or infinity. The strictly
positive $R_i/\beta$ in \eqref{eq:inturn} requires
$G\asymp R$. At any two turns of this kind the radii
have the same order. Otherwise the elapsed time between
them is at least a fixed multiple of the earlier radius
by bounded speed, whereas $\mathcal B$ at the later turn
is $O(\lambda_* r)$ with its own smaller radius. This
contradicts the lower bound on the contribution of the
intervening durations in \eqref{eq:mathB}. We may use
the actual $H$ ends of the turns here, since an $S$
connection changes the sums by $o(\lambda_*)$ and, if
present, would require $\lambda_*=o(D_0)=O(N)$ by
\eqref{eq:Sconn}, impossible for $N\asymp R$.

The $Y$ values at all these turns also have the same order
since $G\asymp R$ and $b\ge1$. Therefore $r$ and $Y$
are respectively comparable on the entire interval
between the first and last, by their directions of motion.
Throughout it $G\asymp R$. Suppose it contains sufficiently
many complete cycles to take successive complete $V$
intervals in the interior. On each $V$ segment either
$L_j\gg G$ or $L_j=o(G)$. In the first case the segment
occupies the whole of its $V$ interval apart from possible
$S$ segments, by \eqref{eq:joinL}. At the turn after it
$Q\sim L_j$ by \eqref{eq:Nturn}. Across the next $H$
interval, \eqref{eq:dQlog} with \eqref{eq:Azero} and
\eqref{eq:Sconn} give $\Delta Q=o(G+|Q_l|)$, since
$R\asymp G$ and the radii are comparable. The following
$V$ letter $k$ must then have $L_k\sim L_j$ at entry.
Unequal orders $h_j,h_k$ exclude this by comparable radii
and equal orders exclude it by \eqref{eq:Dgrow}.

Thus on a complete interior $V$ interval with a following
one all the amounts are $o(G)$. By \eqref{eq:portion}
and \eqref{eq:sharper} the coefficients $C_j$ agree
at successive joints. But \eqref{eq:inturn} requires
$a C_j>0$ at its start and $a C_j<0$ at its end. Ten complete cycles between the first and last
exceptional turns would already suffice for this contradiction. Indeed
each cycle contains a change of class, so even after omitting
the two outer cycles on each side we would have two successive
complete $V$ intervals. Removing this single run together
with its boundary cycles costs at most twenty cycles.
Keeping the longer remaining subword proves \eqref{eq:Rsmall}.

\subsection{Two successive transverse letters}
For an active $j$ point in a complete $V$ interval we
have, by \eqref{eq:Rsmall} at its initial turn and
\eqref{eq:Nportion}--\eqref{eq:sharper},
\begin{equation}\label{eq:inV}
 R=o(G+L_j),\qquad D_0=O(G+L_j),\qquad
 Q=C_jG+L_j+o(G+L_j).
\end{equation}
Indeed $R=o(M_*)$ since the portion contains the initial
turn and $G$ there is $O(G_*)$. At any joint of successive
$V$ letters $j,k$ we have $L_j+L_k=O(G)$ by \eqref{eq:joinL}
and \eqref{eq:inV}. We claim
\begin{equation}\label{eq:inorder}
 C_k\le C_j,\qquad
 C_k=C_j\ \Longrightarrow\ L_j+L_k=o(G).
\end{equation}
For the second assertion use \eqref{eq:inV} and
\eqref{eq:Sconn}. If either amount is comparable to $G$
then $L_j\sim L_k$, impossible by the two order or price
comparisons after \eqref{eq:joinL}. For $b=1$ both amounts
are $o(G)$ by \eqref{eq:notcomp}, so the two coefficients
already agree.

Suppose $b>1$. Scale by $r,Y,G$ with a height translation
as for \eqref{eq:turnM}, now using time units $l_j,l_k$.
The last row of \eqref{eq:switchunits} applies and both
plane velocities tend to $(0,1)$. Their derivatives in the
second scaled coordinate tend to zero. Those of their
height components tend to $(b-1)C_j,(b-1)C_k$ respectively,
since the power of $Y$ before multiplication by the frozen
time unit is $b-1$. The derivatives in height tend to
zero. Hence
\begin{equation}\label{eq:transbr}
 l_j l_k p[V_j,V_k]=(b-1)(C_k-C_j)G+o(G).
\end{equation}
If there is an intervening $S$ connection, its scaled
flow is again the identity up to $o(1)$ through two
derivatives, since $\lambda_*=o(G)$ there by \eqref{eq:Sconn}.

We use exact terminal cancellation as in \eqref{eq:exactkill}.
Here $\mathcal B=O(Y)$, by \eqref{eq:prefY} at the initial
turn and the fact that each $V$ segment up to the joint
has cost $O(\lambda_* l_m)=O(Y)$ using its own larger $Y$
end. This follows from $f_m\sim c_m^+ r^{h_m}$ and
\eqref{eq:movement}. Each $S$ contribution is also $O(Y)$.
Take the two duration coefficients to be $l_j,w l_k$ and
the prefix coefficient $\sigma$. In the scaled plane
$\partial r/r\to\alpha>0$, and the corrections from the
terminal vertical vector have $o(1)$ coefficients as before.
Thus $w=-1+o(1)$ and $\sigma=o(1)$.

In the diagonal of \eqref{eq:Hpair}, the contributions
other than the direct bracket term are bounded above by
\[
 -\widehat{\mathcal B}\sigma^2+o(\mathcal B\sigma^2)
                         +O(G)|\sigma|+o(G).
\]
Indeed the amount $U$ in \eqref{eq:UC} is
$O(\mathcal B|\sigma|+G)$, and the last row factor is
$o(1)|\sigma|+O(l_j+l_k)$ in norm. Use
$\mathcal B(l_j+l_k)=O(G)$ by \eqref{eq:mathB}
and the bounds on $L_j,L_k$. The intervening sum in
\eqref{eq:hinge} is $o(G)$ as for \eqref{eq:turn}.
This upper bound is at most $o(G)$ since
$\widehat{\mathcal B}\asymp\mathcal B$. Nonnegativity
on the terminal kernel and \eqref{eq:transbr} now give
$C_k\le C_j$, proving \eqref{eq:inorder}.

\section{Comparison across a radial interval}\label{sec:passage}

For $\varepsilon=-1$, fix a complete $H$ interval between
$j,k\in V$, including all intervening $S$ segments.
The end of $j$ and the start of $k$ have subscripts $l,s$
respectively. Although $Y_s\sim Y_l$, we may have
$r_s=o(r_l)$. When $C_j$ or $C_k$ vanishes we must
recover the individual height terms. We use one chart for
the whole interval and fix the intermediate radii exactly.

\subsection{A chart for the first radial field}
Let $i$ be the first actual $H$ letter between $j,k$.
Keep $r$ and change $Y,z$ to their initial values on
$r=0$ along $V_i$, using the calibrated coordinates of
\eqref{eq:monom}. These are among the further charts
of Section~\ref{sec:unbalanced}. The field is now
$(-U_i(q),0,0)$ with $U_i(0)=U_i>0$.
This preserves the physical duration and price.

At all interior
points we have $\lambda_* r=O(Y)$ by \eqref{eq:movement}
at an earlier $H$ point of the same group and the directions
of motion. Thus $r|z|=o(Y)$. Integration using $r$ as
variable shows that the new second coordinate differs
from the old by $O(r^{h_i+1}+r(Y+|z|))=o(Y)$. The height
still satisfies \eqref{eq:movement}. At new height zero
the inverse change has the finer estimates
\begin{equation}\label{eq:chartH}
 Y_{\rm old}=Y+o(Y),\qquad z_{\rm old}=o(G).
\end{equation}
Indeed at height zero \eqref{eq:absolute} and \eqref{eq:Azero}
give $r\sup|f_i|=o(Y)$ and $r\sup|g_i|=o(G)$ on the box
$|r'|\le2r,\ |Y'|\le3Y$. Integrating from $r'=0$ proves
\eqref{eq:chartH}. Appendix~\ref{sub:chartverify} proves it
with weighted derivatives and transforms the fields.
In particular, if $m\in V$, then $l_m u_m=o(r)$, and
the derivative of the height correction with respect to
$Y$ is $o(G/Y)$. Thus neither term alters $C_mG$ in
\eqref{eq:AC}. The bounds on the other two classes and
the vertical vector at zero persist as well.
We retain cycles satisfying \eqref{eq:Sconn} in all these
charts. When $C_m=0$ the estimate $o(G)$ does not identify
the first nonzero term in the new chart.

Use the new coordinates for $P,Q,z$ on the present interval.
For each $m\in V$ denote the leading monomial including
its coefficient by
\begin{equation}\label{eq:Fm}
 F_m(r,Y)=c_m' r^{a_m}Y^{b_m}\sim l_m g_m(r,Y,0).
\end{equation}
If the series vanishes identically, put $F_m=0$, $a_m=0$
and $b_m=1$ in expressions involving $F_m$. Otherwise
$a_m\ge-h_m$, $b_m\ge1$. By the chart comparison
$F_m=C_m G$ when $C_m\ne0$, and $F_m=o(G)$ otherwise.
At either end, whether or not $m$ is active there,
\eqref{eq:absolute} gives on every fixed box
\begin{equation}\label{eq:frozenF}
 l_m g_m(r X,Y t,0)=
 F_m X^{a_m+h_m}t^{b_m-1}+o_{C^2}(|F_m|).
\end{equation}
For an identically zero series both terms and the error
are zero. The powers are nonnegative because we scale
the analytic $g_m$ with $l_m$ held fixed. In particular the
error bound includes $t=0$ and involves $|F_m|$ at the
original positive point. No division by $t^{b_m-1}$ is needed.
The exponents and coefficients are fixed for each choice of
chart on the retained run. Use $F_j$ at $l$ and $F_k$ at $s$,
with
$D=L_j(l)$, $E_*=L_k(s)$. All quantities involving
$Y$ can use the new coordinate since the ratio tends to
one and all the orders are preserved.

\subsection{Estimates from the large-radius end}
Define the scale
\begin{equation}\label{eq:bridgeM}
 M=R_l+|F_j|+D .
\end{equation}
It is $O(Y_l)$. At the large-radius turn we have
\begin{equation}\label{eq:bridgeL}
 \begin{split}
 &D_0+\mathcal B+|z|=O(M),\qquad
 P=R_i+o(M),\qquad Q=F_j+D+o(M),\\
 &a_j F_j\le(h_j+1/\alpha_l)D-R_i/\beta_l+o(M).
 \end{split}
\end{equation}
Indeed $P=R_i(1+o(1))$ on the first $H$ segment since
$V_i$ has only a radial component. The second line of
\eqref{eq:PV} holds for this $V_j$ with $F_j$ instead
of $C_jG$ and $|F_j|$ instead of $G$ in the error.
These estimates and \eqref{eq:Sconn} first give
$D_0=O(M)$ on the turn and the two expansions for $P,Q$.
Thus \eqref{eq:turnM} holds. Lemma~\ref{lem:turn} gives
\eqref{eq:turn} at this scale $M$. In units $r_l,Y_l,M$ the scaled $V_i$ tends to $(-1,0,0)$
through first derivatives. For $V_j$ the derivative in the
first scaled coordinate is
$(0,h_j,(a_j+h_j)F_j/M)+o(1)$ by \eqref{eq:frozenF}.
Since the scaled row is $(P/M,-Q/M,1+o(1))$, we get
\[
 T_{ij}=h_jQ-(a_j+h_j)F_j+o(M)=-a_j F_j+h_jD+o(M).
\]
With $\eta=\varepsilon=-1$, \eqref{eq:turn} now gives the
inequality in \eqref{eq:bridgeL} and $\mathcal B=O(M)$.
Finally use \eqref{eq:zeuler} with
$\Gamma\lesssim\mathcal B$.

We claim that on the whole intervening interval
\begin{equation}\label{eq:bridgeprop}
 \begin{gathered}
 D_0+|z|=O(M),\\
 R_l=o(M)\quad\Longrightarrow\quad
       P=o(M),\quad Q=Q_l+o(M),\quad z=z_l+o(M).
 \end{gathered}
\end{equation}
Consider an $H$ segment of letter $m$ with starting
radius $x_0$. Assume the respective bounds at its start.
By the active pairing and $x_0 f_m/Y=o(1)$,
\begin{equation}\label{eq:xg}
 x_0 |g_m(x_0,Y,0)|=O(M),
 \quad\text{with }o(M)\text{ if }R_l=o(M).
\end{equation}
Indeed $x_0\Lambda_m=O(R_l)$, the radial term is
$O(|P|)$ and the height error is $O(x_0 |z|)$.
For the first $H$ letter the height component vanishes
identically. For every other one \eqref{eq:absolute} for its own
series extends \eqref{eq:xg} to $|r'|\le 2x_0$,
$|Y'|\le 2Y$, with derivatives in the scaled coordinates.
This uses nonnegative powers and absence of cancellation
at $(x_0,Y)$. Likewise $x_0 f_m(r',Y',0)=o(Y)$ there.

Use units $x_0,Y,M$ for the coordinates and $x_0$ for
time on this segment. Its scaled duration is bounded
since the radial speed is bounded away from zero.
On bounded sets of the scaled height the scaled field
and its first two derivatives are bounded. The errors from
height dependence in the last two components are
$O(x_0 M/Y)$ and $O(x_0)$ times the scaled height,
respectively. The scaled height thus stays bounded,
and the scaled covector, divided by $M$, is bounded by
the adjoint equation from its bounded initial value.
This gives $D_0+|z|=O(M)$ since $r/x_0$ is bounded.
For $R_l=o(M)$ the scaled field converges through two
derivatives to the constant $(-U_m,0,0)$. The normalized
height and covector then change by $o(1)$. Since the
initial radial covector in these units is $o(1)$ and
$Y$ changes by a factor $1+o(1)$, this proves the
second line of \eqref{eq:bridgeprop} for that segment.
The next segment uses its own initial radius, which can
be much smaller than $x_0$.

On any $S$ connection the inherited $D_0=O(M)$ and
\eqref{eq:Sconn} give $\lambda_*=o(M)$ and changes of
$P,Q$ of order $o(M)$. The active pairing gives
$g_m=O(D_0+\lambda_*)=O(M)$, using $f_m=O(Y)$ there.
Thus the change in $z$ is $o(M)$ as well. This proves
\eqref{eq:bridgeprop} by induction. In particular at the
small-radius end,
\begin{equation}\label{eq:bridgeS}
 |F_k|=O(M+E_*),\qquad Q_s=F_k+E_*+o(M+E_*),
\end{equation}
since the active pairing for $k$ first gives
$Q_s=F_k+E_*+o(|F_k|+E_*)+o(M)$. Absorb the $o(|F_k|)$
term using $Q_s=O(M)$ before substituting the bound back.

One further consequence will be useful. After discarding
at most one $H$ interval with $r_s=o(r_l)$ we may assume
\begin{equation}\label{eq:Rbridge}
 r_s=o(r_l)\quad\Longrightarrow\quad R_l=o(M).
\end{equation}
Indeed at a failure $\mathcal B_l=O(\lambda_* r_l)$ by
\eqref{eq:bridgeL}. An earlier such interval has spent
at least a constant times its own larger radius in time,
by bounded speed. This earlier radius is of strictly
larger size than the present $r_l$, contradicting the
prefix bound at a second failure in the same group.

\subsection{A variation fixing the intermediate radii}
When $r_s=o(r_l)$, an $o(r_l)$ error at the first turn
can exceed the radius at the second. We use one duration
variable for each radial segment to impose its final radius
exactly. This gives a comparison on the scale of the individual
terms, even when both are smaller than $G_l$.

\begin{lemma}\label{lem:radial-second}
Let $\varepsilon=-1$ and $G>0$. Consider a complete $H$ interval
from $j\in V$ to $k\in V$ in one group, with
\eqref{eq:movement} and \eqref{eq:Sconn} in the chart of its
first radial field. Use the individual terms \eqref{eq:Fm}
at the respective ends, $M$ from \eqref{eq:bridgeM} and
$E_*=L_k(s)$. If $R_l=o(M)$, then
\begin{equation}\label{eq:Fsort}
 (b_j-1)F_j-(b_k-1)F_k\ge-o(M+E_*).
\end{equation}
\end{lemma}

\begin{proof}
We fix the original terminal plane coordinates, so that the
penalty in \eqref{eq:min} will have zero variation. Write
$N'=M+E_*=O(Y_l)$, using \eqref{eq:movement} and $Y_s\sim Y_l$.

\noindent\textbf{Step 1. Duration variables.}
Change the durations of $j,k$ by $l_j v,l_k w$, respectively,
using the units at the two turns. By the flow law we may put
the first increment at the end of $j$ and the second at the
start of $k$. Hold all intervening $S$ durations fixed.
Vary each $H$ duration to restore the radius at the end of
that segment, except for the last, whose prescribed final
radius is its original value times $1+u$.

Signed increments give analytic extensions of the endpoint
maps. All varied positions have positive original durations
and the total duration bound is slack by \eqref{eq:smallcost}.
Hence for each fixed small $s$ a two-sided neighborhood of zero
gives admissible total durations. Only the analytic extensions
will be estimated on a neighborhood independent of $s$.

\noindent\textbf{Step 2. Passage through the intermediate segments.}
In the scaled maps below $o(1)$ denotes convergence to zero
through two derivatives in $v,w,u$ on such a neighborhood.
Use $Y_l$ and $N'$ for
the transverse units throughout, without translating the
height. By \eqref{eq:bridgeprop} the initial scaled heights
are bounded. In units $r_l,Y_l,N'$ at the first extension
the field scaled by $l_j$ is
\[
 \left(0,\ X^{h_j},\
    (F_j/N') X^{a_j+h_j} t^{b_j-1}\right)+o(1),
 \qquad X=r/r_l,\quad t=Y/Y_l .
\]
Here $l_j u_j/r_l=o(1)$, and \eqref{eq:frozenF} applies
with bounded $F_j/N'$. Appendix~\ref{sub:flowverify}
justifies the $C^2$ estimates on the flows below.
The radial increment is $o(1)$, the second increment
$v+o(1)$ and the height increment
\begin{equation}\label{eq:extj}
 \frac{F_j}{N'}\int_0^v(1+t)^{b_j-1}\dd t+o(1).
\end{equation}

For an $H$ segment with starting radius $x_0$ use $x_0$
again for both radius and time. The proof of
\eqref{eq:xg} gives convergence of the scaled field to
$(-U_m,0,0)$ through two derivatives, also with the
larger height unit $N'$ since $N'=O(Y_l)$. This holds
on boxes reaching all the way to radius zero, so the
prescribed terminal radius divided by $x_0$ may tend to
zero. Write $\mathcal R$ for the final radius divided by
$x_0$, $t$ for the duration, and $x_1$ for its unperturbed
final radius. We solve
\begin{equation}\label{eq:restore}
 \mathcal R=\frac{x_1}{x_0}(1+\delta_m u),\qquad
 \frac{\partial\mathcal R}{\partial(t/x_0)}=-U_m+o(1),
\end{equation}
where $\delta_m=1$ at the last radial position and is zero
elsewhere. The scaled flow and its first two derivatives
are bounded, and $U_m>0$. The implicit function theorem
therefore gives a change of duration, including its first
two derivatives, of size $O(x_0)$ in original units, even
if $x_1/x_0\to0$. Both scaled transverse increments are $o_{C^2}(1)$.
The new radial ratio relative to $x_1$ is exactly
$1+\delta_m u$. Thus changing to the next radius unit never
multiplies an error by $x_0/x_1$.

For an $S$ segment use its local radius. Its flow is
$I+o_{C^2}(1)$ by Appendix~\ref{sub:flowverify}. Thus
after the last radial condition the ratio $1+u$ becomes
$1+u+o(1)$, while earlier such segments carry $1+o(1)$
to $1+o(1)$.
The total change in intermediate charges, with its
first two derivatives, is $O(\lambda_* r_l)=o(N')$.

\noindent\textbf{Step 3. Restoring the terminal plane coordinates.}
At the second extension use $r_s$ as the radial unit.
The same field approximation applies with $k$ in place
of $j$ by \eqref{eq:bridgeS} and $Y_s/Y_l\to1$. Thus
the final radial and transverse plane increments relative
to the original start of $k$ are
\[
 u+o(1),\qquad v+(1+u)^{h_k}w+o(1).
\]
The scaled height increment from this extension is
\begin{equation}\label{eq:extk}
 \frac{F_k}{N'}(1+u)^{a_k+h_k}
 \int_0^w\big(1+v+(1+u)^{h_k}t\big)^{b_k-1}\dd t+o(1).
\end{equation}
Indeed $l_k$ is frozen at the original radius, so the
power of the new radial ratio in the height velocity is
$a_k+h_k$.

Keep the original suffix starting with the full duration
of $k$. Require that the new state just before this suffix
be the pullback by its flow of the original endpoint
displaced vertically by $N' d$ in the original coordinates.
The required increments at the start of the suffix in units
$r_s,Y_l,N'$ are
\[
 (o(1),o(1),d+o(1)).
\]
Indeed the suffix flow tends to the identity through two
derivatives, the vertical vector at zero is unchanged in
the chart, and $N'=O(Y_l)=O(r_s)$. The same estimate holds
through two derivatives in $d$.

Subtract the required increments from the actual ones.
The three differences vanish at $v=u=w=d=0$. By
\eqref{eq:extj} and \eqref{eq:extk} their Jacobian there
with respect to $(u,w,d)$ is
\[
 \begin{pmatrix}
 1&0&0\\
 0&1&0\\
 0&F_k/N'&-1
 \end{pmatrix}+o(1).
\]
By \eqref{eq:bridgeS}, $F_k/N'$ stays bounded. The inverses
are uniformly bounded. The scaled maps converge in $C^2$
since the bounded Puiseux ratios have limits. Thus we can
solve the exact equations for $u,w,d$ as functions of $v$.
The first two limiting equations are $u=0$ and
$v+(1+u)^{h_k}w=0$. Substituting in the last one gives,
through two derivatives,
\[
 \begin{split}
 u&=o(1),\qquad w=-v+o(1),\\
 d&=\frac{F_j}{N'}\int_0^v (1+t)^{b_j-1}\dd t+
 \frac{F_k}{N'}\int_0^{-v}(1+v+t)^{b_k-1}\dd t+o(1).
 \end{split}
\]

\noindent\textbf{Step 4. The cost.}
The terminal horizontal penalty is unchanged, and the
height change in the original coordinates is exactly $N'd$.
For the change $\Delta\Gamma$ in total charges,
\[
 \frac{(\Delta\Gamma)''(0)}{N'}
 =\frac{E_*}{N'}w''(0)+O\left(\frac{\lambda_*r_l}{N'}\right)
 =o(1).
\]
Here the change $Dv$ at $j$ is linear, $E_*\le N'$, and
the intermediate terms use Step~2. The second integral
in $d$ equals $-\int_0^v (1+t)^{b_k-1}\dd t$.
By minimality on the admissible neighborhood for this $s$,
$N'd''(0)+(\Delta\Gamma)''(0)\ge0$. Hence
\[
 -o(1)\le d''(0)
 =\frac{(b_j-1)F_j-(b_k-1)F_k}{N'}+o(1),
\]
which proves \eqref{eq:Fsort}.
\end{proof}

\subsection{Replacing a prefix between two large decreases of radius}
There is one configuration in which the smaller height term
at the larger radius will matter. We give the comparison
that bounds its repetitions. Here $G_s$ denotes the common
monomial $G$ evaluated at the small-radius end.

\begin{lemma}\label{lem:replace}
In a group with $\varepsilon=-1$ and $G>0$, use the chart
and estimates of Lemma~\ref{lem:radial-second}. Let $j,k\in V$
precede and follow a complete $H$ interval and let $i$ be its
first radial letter. Consider the intervals satisfying
\begin{equation}\label{eq:reset}
 \begin{gathered}
 r_s=o(r_l),\quad R_l=o(M),\quad a>0,\quad b>1,\quad h_j>0,\\
 F_j>0,\qquad F_j\asymp D\asymp G_s,\qquad a_j>0 .
 \end{gathered}
\end{equation}
For sufficiently large $K$ depending only on the finite
field data, two such intervals in one group with the same
$i,j,k$ cannot have three or more complete cycles between them.
\end{lemma}

\begin{proof}
Use a superscript $-$ for the first interval and plain
symbols for the second. Then $r_l=o(r_l^-)$ and
$r_s=o(r_s^-)$ by the two decreases of radius.
At both intervals $Y=Y_l\sim Y_s$ satisfies
\[
 Y^{b-1}\asymp\frac{\lambda_*}{r_s^a r_l^{h_j}},
 \qquad M\asymp\lambda_* Y/r_l^{h_j} .
\]
The price scale $\lambda_*$ is the same at both intervals.
Thus
\[
 \left(\frac{Y^-}{Y}\right)^{b-1}\asymp
 \left(\frac{r_s}{r_s^-}\right)^a
 \left(\frac{r_l}{r_l^-}\right)^{h_j}=o(1),\qquad
 \frac{M^-}{M}\asymp\frac{Y^-}{Y}
                   \left(\frac{r_l}{r_l^-}\right)^{h_j}=o(1).
\]
Here $b>1$ gives $Y^-=o(Y)$. Use the same chart
for $i$ at both intervals. At the first large-radius
point the height and charge are $O(M^-)$ by
\eqref{eq:bridgeL} and \eqref{eq:mathB}.

At the second large-radius point, $P=o(M)$,
$Q=F_j+D+o(M)$ and $z=O(M)$. Let
$\gamma=a_j\alpha_l+b_j\beta_l$, the positive order
of $M$ relative to $\lambda_*$. Then
$\partial z=\gamma z+o(M)$, including when $z=o(M)$.
Since $\varepsilon=-1$, \eqref{eq:mathB} gives
\[
 \gamma z=\beta_l Q-\mathcal B+o(M).
\]
We have $\Gamma=O(M)$ by \eqref{eq:bridgeL}. For each
prefix term $\Lambda_m t_m$ comparable to $M$,
$\partial t_m/t_m$ has limit $\gamma-\kappa_m$ where
$\kappa_m$ is the positive price rate for this $\partial$.
All other terms contribute $o(M)$ to $\mathcal B$.
Consequently $\mathcal B\le\gamma\Gamma+o(M)$, so
\begin{equation}\label{eq:paylower}
 z+\Gamma\ge\frac{F_j+D}{a_j+b_j}+o(M).
\end{equation}
Indeed $z+\Gamma\ge(\beta_l/\gamma)Q+o(M)$.
Since $\beta_l\ge\alpha_l$, we have
$\beta_l/\gamma\ge 1/(a_j+b_j)$, and both leading terms of
$Q$ are positive. The same lower bound holds
at the second small-radius point by \eqref{eq:bridgeprop} and
monotonicity of the charge.

Keep the original trajectory up to the first large-radius
point. Replace all durations from there to the second
small-radius point by zero except for three positions,
one designated position in each of three intervening cycles.
By Proposition~\ref{prop:repeat}\textup{(2)} they can be chosen
in the order $i,j,i$ within the original list. For a fixed
$w\in(0,1)$ we first follow $i$ to $r=w r_l$, then $j$
to the exact second coordinate $Y_s$ of the second small-radius
point, and finally $i$ to $r=r_s$. Both uses of $i$ keep
$Y,z$ fixed. Their total charge is
$O(\lambda_* r_l^-)=O(R_l^-)=o(M^-)=o(M)$ by \eqref{eq:reset}.

For the middle segment, $l_j\gg r_l$ by \eqref{eq:reset}.
Thus $j$ is slow, $u_j=O(r_l)$ and $Y\ll r_l^{h_j}$. Use units $w r_l,Y,M$
and time unit $w^{-h_j}l_j$. With $X=r/(wr_l)$ and
$t$ the second coordinate divided by $Y$, the scaled
field is
\begin{equation}\label{eq:trialscaled}
 \left(0,\ X^{h_j},\
 \frac{F_j}{M} w^{a_j} X^{a_j+h_j}t^{b_j-1}\right)+o(1).
\end{equation}
For fixed $w$, this holds uniformly near $X=1$, on
$0\le t\le2$ and bounded scaled heights by
\eqref{eq:frozenF}. The time factor $w^{-h_j}$ cancels $w^{h_j}$ in
the transverse velocity and leaves $w^{a_j}$ in the height
velocity. Terms depending on height are
$O(w^{-h_j}l_j)$ times the scaled height since $M=O(Y)$. Starting with $t=o(1)$ and
$z^-/M=o(1)$, Gronwall's inequality bounds the scaled
height on this passage. Thus $X=1+o(1)$ and the second
velocity is bounded away from zero. We reach $Y_s$ exactly
in time $(w^{-h_j}+o(1))l_j$. Integrating
$t^{b_j-1}$ from zero to one gives terminal height
$w^{a_j}F_j/b_j+o(M)$ and the radius is $(w+o(1))r_l$.
Thus the final radial leg to $r_s=o(r_l)$ has positive
duration.

The price at the new $j$ position is at most $1/K$ times
that at the second large-radius point. Thus the new height
plus total prefix charge at the second small-radius point
is at most
\begin{equation}\label{eq:payupper}
 \frac{w^{a_j}}{b_j}F_j+\frac{w^{-h_j}}{K}D+o(M).
\end{equation}
For every possible triple of exponents $(a_j,b_j,h_j)$
in \eqref{eq:reset}, require
\[
 w^{a_j}<\frac{b_j}{3(a_j+b_j)},\qquad
 K>3(a_j+b_j)w^{-h_j}.
\]
The finite exponent list and $a_j>0$ allow a single $w$
first, then a single lower bound on $K$. At the second
small-radius point \eqref{eq:paylower} and \eqref{eq:payupper}
now give
\[
 (z+\Gamma)_{\rm old}-(z+\Gamma)_{\rm new}
 \ \ge\ \frac{2(F_j+D)}{3(a_j+b_j)}+o(M).
\]
Since $F_j,D$ are both positive and comparable to $M$,
the saving is at least a positive multiple of $M$.

The two plane coordinates in the chart match exactly,
and the height difference is $O(M)$. On returning to
the original coordinates and applying the fixed suffix,
the original horizontal discrepancy changes by $o(M)$
and the height difference by $o(M)$, since the original
vertical vector is preserved at zero and the suffix
duration tends to zero. The penalty in \eqref{eq:min} therefore changes by at most
$o(M)$. The new durations tend to zero, so this strict
improvement is admissible, contradicting minimality.
\end{proof}

For each triple, the intervals covered by Lemma~\ref{lem:replace}
can therefore affect only boundedly many cycles. Indeed
each $H$ interval meets at most two cycles, and the first
and last occurrences of the triple cannot have three
whole cycles between them.

\section{Ordering across radial intervals}\label{sec:sorting}

We now order the two $V$ letters adjacent to a complete
$H$ interval, still with $\varepsilon=-1$ and $G>0$.
Use the group and cycle restrictions of
Sections~\ref{sec:inward} and~\ref{sec:passage}, in particular
\eqref{eq:notcomp}, \eqref{eq:grid}, \eqref{eq:Rsmall} and
\eqref{eq:Rbridge}. We first compare the coefficients at the
common scale. A separate comparison will be needed when the
coefficient at the larger radius vanishes.

\subsection{Inequalities at the common scale}
Use the notation
\begin{equation}\label{eq:commonW}
 g=G_l,\qquad \bar g=G_s,\qquad c=C_j,\qquad d=C_k,\qquad
 W=g+\bar g+D+E_* .
\end{equation}
In particular $\bar g/g=(1+o(1))(r_s/r_l)^a$.
By \eqref{eq:Rsmall}, $R_l=o(W)$. We claim that
\begin{equation}\label{eq:bridgecomp}
 \begin{split}
 cg+D&=d\bar g+E_*+o(W),\\
 D&\le E_*+o(W),\qquad d\bar g\le c g+o(W),\\
 W&=O(g+\bar g).
 \end{split}
\end{equation}
For the equality, $M=O(W)$ by \eqref{eq:bridgeM}.
If $R_l=o(M)$ apply \eqref{eq:bridgeL}--\eqref{eq:bridgeS}
and replace $F_j,F_k$ by $cg+o(g),d\bar g+o(\bar g)$.
Otherwise $M=O(R_l)=o(W)$ and the boundedness in
\eqref{eq:bridgeprop} suffices for the same conclusion.

Suppose $D-E_*$ is positive and comparable to $W$.
Then $M\asymp D\asymp W$ and $R_l=o(M)$. For $b>1$,
\eqref{eq:Fsort} yields
\[
 (b-1)(cg-d\bar g)\ge-o(W),
\]
contrary to the equality in \eqref{eq:bridgecomp}.
Indeed each nonzero common coefficient has individual
exponent $b$, and for a zero coefficient the individual
term is already $o(W)$. For $b=1$, \eqref{eq:notcomp}
gives $g=o(D)$. The equality would require $d>0$ and
$\bar g\asymp W$, so $a<0$. Also $E_*=o(\bar g)$ by
\eqref{eq:notcomp}, and the small-radius inequality in
\eqref{eq:inturn} implies $a d\ge0$, a contradiction.
This proves the two inequalities on the second line.
If the last line failed, the first would imply
$D\sim E_*\gg g+\bar g$. Since $R_l=o(W)$, condition
\eqref{eq:pressure} would hold, and either \eqref{eq:Ddrop}
or \eqref{eq:Dgrow} excludes this equivalence.

\subsection{Sign at the larger radius}
We prove
\begin{equation}\label{eq:ac}
 ac\le0 .
\end{equation}
First we obtain two implications with the same
$c_0>0$ independent of the selected word,
\begin{equation}\label{eq:c0}
 ac>0\ \Longrightarrow\ D\ge c_0 g,\qquad
 ad<0\ \Longrightarrow\ E_*\ge c_0\bar g .
\end{equation}
Dropping the radial price with its favorable sign in
\eqref{eq:inturn} and using \eqref{eq:Rsmall} gives
\[
 acg\le(h_j+1/\alpha_l)D+o(g+D),\qquad
 -ad\bar g\le(1/\alpha_s-h_k)E_*+o(\bar g+E_*).
\]
For a fixed word, if $ac>0$ then $D\gtrsim g$, so
$D\gg R_l$ by \eqref{eq:Rsmall}. Likewise if $ad<0$
then $E_*\gtrsim\bar g$ and $E_*\gg R_s$.
Now \eqref{eq:pressure} gives $\alpha\ge c_*$ at the
respective end. Both coefficients on the right are then
bounded above by $H_*=\max_{i\in V} h_i+1/c_*$. Let $\mu$
be the least positive $|aC_i|$ in the finite list, taking
$\mu=1$ if there is none. Bounding each error by
$\min(1,\mu/2)$ times its indicated scale gives
\eqref{eq:c0} with $c_0=\mu/(2+2H_*)$. Only the threshold
for $s$ in this last step may depend on the word.

We record a price comparison for later use as well.
If $c\ne0$, $a\ne0$, $D\ge c_0 g/2$ and $h_k\ge h_j$,
then \eqref{eq:Dgrow} contradicts the first line of
\eqref{eq:bridgecomp} for sufficiently large $K$.
For $a>0$ we have $\bar g\le(1+o(1))g$.
For $a<0$ we have $h_j\ge-a$ since $c\ne0$, so
\[
 E_*\ge(1+o(1)) K_0 D\,\bar g/g .
\]
In either case $E_*$ is at least a fixed positive multiple
of $K_0(D+g+\bar g)$. The first line of \eqref{eq:bridgecomp}
bounds it by a fixed multiple of $D+g+\bar g$, since
$c,d$ lie in a finite set and the $o(W)$ error can be
absorbed.

Suppose now that $ac>0$. By \eqref{eq:c0} and the price
comparison we must have $h_k<h_j$.
By \eqref{eq:Ddrop}, $E_*=o(D)$, whence $D=o(W)$ by
\eqref{eq:bridgecomp}. Since $g\le D/c_0$, we have
$\bar g\sim W\gg g+D$. The common-scale equality then
gives $d=0$, while $\bar g/g\to\infty$ requires $a<0$.
We need a more precise estimate than $F_k=o(\bar g)$,
namely
\begin{equation}\label{eq:Fkg}
 F_k(r_s,Y_s)=o(g).
\end{equation}
The individual term at $(r_l,Y_l)$ is $o(g)$ since $d=0$.
For $a_k\ge0$ the term cannot increase in modulus by
more than a factor $1+o(1)$, so we can assume $a_k<0$
and $F_k$ nonzero. If $b_k>b$, then
\[
 \frac{|F_k(r_s,Y_s)|}{g}
        \lesssim r_l^{-a}\frac{Y_s}{r_s^{h_k}}=o(1),
\]
using $a_k\ge-h_k$. If $b_k<b$, the ratio at the larger
radius is at least a positive multiple of $r_l^{-a}/Y_l$,
which tends to infinity. Indeed $h_j\ge-a$ and
$Y_l\ll r_l^{h_j}$. This contradicts the estimate there.
If $b_k=b$, then $a_k>a$ and the subdivision
\eqref{eq:grid} gives $a_k\alpha_s>a\alpha_l$ since
$\alpha_l\ge c_*$. This proves \eqref{eq:Fkg}.

Now $M\asymp D$ and $R_l=o(M)$. Equations
\eqref{eq:bridgeL}--\eqref{eq:bridgeS} with
\eqref{eq:Fkg} give $c g+D=o(D)$. In particular $c<0$
and $D\asymp g$. This is impossible for $b=1$ by
\eqref{eq:notcomp}. For $b>1$ the left side of
\eqref{eq:Fsort} is $(b-1)cg+o(D)$, negative and
comparable in modulus to $D$. This contradiction proves
\eqref{eq:ac}.

\subsection{An increase from zero}
When $\bar g=o(g)$ and $c=0$, even $d>0$ is compatible
with the error $o(W)$ in \eqref{eq:bridgecomp}. We recover
the individual term $F_j$ at the first end and compare at
scale $M+E_*$. The second variation controls cancellation
there. A cheaper prefix bounds the span of any remaining
increases.

\begin{lemma}\label{lem:no-rise}
In a group with decreasing radius and $G>0$, take a run
of cycles satisfying the restrictions of
Sections~\ref{sec:inward} and~\ref{sec:passage}.
For $K$ sufficiently large in terms of the fixed field and
coordinate data, one can remove at most $|I|$ intervals
of cycles if $b=1$, or at most $|I|^3$ if $b>1$, each of
length at most twenty. Across every complete $H$ interval
in the interior of a remaining run, $C_k\le C_j$.
\end{lemma}

\begin{proof}
We isolate the only possible increase, determine its scale
and bound its occurrences.

\noindent\textbf{Step 1. The only possible increase.}
If $a=0$, then $g\sim\bar g$ and \eqref{eq:bridgecomp}
gives $d\le c$. If $a<0$, then $c\ge0$ by \eqref{eq:ac}
and $\bar g\ge(1-o(1))g$, again giving $d\le c$.
If $a>0$, we have $c\le0$ and $\bar g\le(1+o(1))g$.
For $\bar g\asymp g$ this implies $d\le c$ by
\eqref{eq:bridgecomp}. For $\bar g=o(g)$ the latter
inequalities require $c=0$. Thus any strict increase must
satisfy
\begin{equation}\label{eq:increase}
 a>0,\qquad c=0,\qquad d>0,\qquad r_s=o(r_l).
\end{equation}

\noindent\textbf{Step 2. Recovering the smaller scale.}
Assume \eqref{eq:increase}. By \eqref{eq:Rbridge}, $R_l=o(M)$,
so Lemma~\ref{lem:radial-second} applies. We claim
\begin{equation}\label{eq:increaseM}
 F_j+D=d\bar g+E_*+o(M+E_*+\bar g),\qquad
                       M\asymp E_*+\bar g .
\end{equation}
Indeed $Q_l=F_j+D+o(M)$, $Q_s=Q_l+o(M)$ and
$Q_s=d\bar g+E_*+o(M+E_*)$ by
\eqref{eq:bridgeL}--\eqref{eq:bridgeS}. Since $d>0$,
$E_*+\bar g=O(M)$. If $E_*+\bar g=o(M)$, then
$F_j+D=o(M)$. As $M=R_l+|F_j|+D$ and $R_l=o(M)$,
this implies $F_j\sim-D$ and $D\asymp M$.
By \eqref{eq:notcomp}, $b_j\ne1$. Thus
$(b_j-1)F_j$ is negative of order $M$, whereas
$(b_k-1)F_k=o(M)$. This contradicts \eqref{eq:Fsort}.

We must have $D\asymp M$. Otherwise
$F_j\sim d\bar g+E_*>0$ to leading order and
$F_j\asymp M$. Its exponent $a_j$ must be positive,
since at the smaller radius the same monomial is
$o(\bar g)$ by $c=0$ and cannot decrease by such a
factor for $a_j\le0$. But then the last inequality
of \eqref{eq:bridgeL} is impossible with $D=o(M)$.
Also $E_*=o(M)$. Indeed if $E_*\asymp M$, condition
\eqref{eq:pressure} holds at the smaller radius by
\eqref{eq:increaseM}, $R_l=o(M)$ and $R_s\lesssim R_l$.
Thus $h_k>0$. For $h_k<h_j$ use \eqref{eq:Ddrop}
and for $h_k\ge h_j$ use \eqref{eq:Dgrow} with exponent
$h_k$ and $r_s=o(r_l)$. Both contradict $D\asymp E_*$.

We have proved
\begin{equation}\label{eq:rise-scale}
 D\asymp M\asymp\bar g,\qquad E_*=o(M),\qquad R_l=o(D).
\end{equation}
In particular $l_j\gg r_l$, which requires $h_j>0$.

\noindent\textbf{Step 3. Counting the exceptions.}
If $b=1$, taking orders of $D\asymp\bar g$ in
\eqref{eq:rise-scale} and cancelling the common order of
$Y_l\sim Y_s$ gives
\[
 1=h_j\alpha_l+a\alpha_s .
\]
For each fixed $h_j$ at most one such interval can occur.
At a later one the new larger-radius order is at least
the preceding smaller-radius order and the new smaller-radius
order is strictly larger, by \eqref{eq:increase}.

If $b>1$, then $F_k=d\bar g$ and $b_k=b$ because $d>0$.
By Lemma~\ref{lem:radial-second} and \eqref{eq:rise-scale},
\[
 (b_j-1)F_j\ge(b-1)d\bar g+o(M).
\]
Hence $b_j>1$, $F_j>0$ and $F_j\asymp M$. Again $a_j>0$
by comparing the individual term at the two radii.
These are exactly the hypotheses of Lemma~\ref{lem:replace}.
Consequently we need at most $|I|$ cuts for $b=1$ and
at most $|I|^3$ cuts for $b>1$, one for each triple.
In the latter case each cut covers the first to last
occurrence of its triple satisfying \eqref{eq:reset}.
There are at most two entire intervening cycles, and each
end interval meets at most two cycle interiors. Thus even
including the boundary cycles, twenty consecutive cycles
per cut suffice. 
\end{proof}

\subsection{The common nonzero coefficient}\label{sub:final-inward}
Take the interior of a longest run left by
Lemma~\ref{lem:no-rise}. By \eqref{eq:inorder} within $V$
intervals and the lemma across $H$ intervals, the sequence
of coefficients after omission of $H,S$ is nonincreasing.
Every cycle contains every $V$ letter. Thus the minimum in
one cycle is at least the maximum in the next, and these
two cycles use the same list of coefficients. All the
coefficients are therefore identical, say $C$. By \eqref{eq:Csome}, $C\ne0$. If $a=0$ we have
$C_{j_0}=0$ by the calibration, a contradiction.
Thus \eqref{eq:ac} leaves only
\[
 a C<0 .
\]
Consider a complete $V$ interval and write $0,1$ for its
initial and final ends, so $Y$ now increases. From the
second implication in \eqref{eq:c0}, applied
to the preceding $H$ interval, and \eqref{eq:Rsmall},
\begin{equation}\label{eq:instart}
 L_{\rm first}\ge c_0 G_0,\qquad L_{\rm first}\gg R,
                      \qquad h_{\rm first}>0 .
\end{equation}
Here the amounts refer to the adjacent $V$ occurrences.

Set $N_1=G_1+L_{\rm last}$, using the last amount at end
$1$. By \eqref{eq:sharper} and \eqref{eq:inV}, the maximum
in \eqref{eq:Nportion} up to end $1$ is $O(N_1)$ and
$R=o(N_1)$. Thus $P_0,P_1=o(N_1)$ by \eqref{eq:Nturn}
and \eqref{eq:Azero}. Equation~\eqref{eq:portion} gives
\begin{equation}\label{eq:inwhole}
 o(N_1)=P_1-P_0
       =\sum_m\int(h_m L_m+|a C|G)\dd\log Y+o(N_1).
\end{equation}
Every integral is nonnegative. If $L_{\rm last}=O(G_1)$,
integration of the $G$ term gives $Y_0/Y_1\to1$ since
$r$ changes by only a factor $1+o(1)$ and $b\ge1$.
If $L_{\rm last}\gg G_1$, it has $h_{\rm last}>0$
by \eqref{eq:Rsmall}. On this last segment $L_m/G$
is nonincreasing up to factors $1+o(1)$ since its
$Y$ degree is $1-b$. Thus already at its start the ratio
diverges, which excludes any preceding $V$ segment in
the interval by \eqref{eq:inorder}. Integration of the
$h_m L_m$ term on the single segment gives $Y_0/Y_1\to1$
also in this case. Now \eqref{eq:instart} and
\eqref{eq:inorder} in both cases exclude any joint within
the interval, since the first amount would still be
bounded below by a positive multiple of $G$ there.
Consequently at its end $D=L_{\rm last}\ge c_0 g/2$
in the notation of the following $H$ interval.

For $h_k\ge h_j$ this is precisely the price contradiction
following \eqref{eq:c0}. For $h_k<h_j$, \eqref{eq:pressure}
holds by \eqref{eq:Rsmall}, so $E_*=o(D)$ by
\eqref{eq:Ddrop}. Then \eqref{eq:bridgecomp} gives
$D=o(W)$ and $\bar g\gg D+g$. Its first line would give
$d=0$, contrary to $d=C\ne0$. This excludes decreasing
radius as well.

\subsection{Returning to a fixed pair of graphs}\label{sub:fixed-return}
We can now bound both repetition counts of
Section~\ref{sub:budget} using only the uniform data listed there.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:graphs}]
Suppose \eqref{eq:allfail} holds. We choose the separation
factor first, count the required consecutive groups and cycles,
and then return to fixed prices.

\noindent\textbf{Step 1. A single separation factor.}
There are finitely many possible alphabets, directions and
coordinate choices. Take $K$ large enough for \eqref{eq:testA},
\eqref{eq:K0}, Lemma~\ref{lem:zeroheight} and the comparisons
in Section~\ref{sec:outward}. In particular, when
$R\asymp G_0$ in \eqref{eq:outwhole}, the bound
$\beta\ge1/(|a-1|+b)$ uses only the finite list.
For decreasing radius, \eqref{eq:pressure} gives the uniform
lower bound $c_*$ on the required orders. Thus $c_0$ in
\eqref{eq:c0} and the lower bound on $K$ following it can be
chosen from the same finite data. For \eqref{eq:payupper}
choose $w$ from the exponent list first, then increase $K$
if necessary. We keep this $K$ fixed.

\noindent\textbf{Step 2. Counting groups and cycles.}
For each integer $B\ge2$, Proposition~\ref{prop:repeat}
now gives $B$ consecutive groups of $B$ cycles each. All
comparisons of orders are made as $s\downarrow0$ for this
one finite word. 

First count \emph{whole groups}. The all-slow case is
excluded for large $B$ by Proposition~\ref{prop:slowblock}.
Otherwise the crossing bound and the finite list in
Section~\ref{sec:sectors} allow only boundedly many cuts
to fix a sector, nearest axis and limit types.
In the order of Section~\ref{sub:branches},
Proposition~\ref{prop:long} bounds the cycles in one group
under \eqref{eq:long}. With a finite positive ratio in the
remaining case, Proposition~\ref{prop:comparable} bounds the
number of groups once each has enough cycles. Its divisions
count groups by their angular intervals of positive length.
In the different-scale case with decreasing radius we also
discard at most one group per positive entry in
\eqref{eq:ptable}, over all the auxiliary charts.

Now count \emph{cycles in one remaining group} in the
different-scale case. To obtain \eqref{eq:Sconn} there are
at most twenty exceptional strings per chart. Each string
or complete interval meets at most two cycle interiors,
and four cycles suffice to remove it with its boundary turns.
Lemma~\ref{lem:zeroheight} bounds repetitions if $G=0$.
For $G>0$ and increasing radius the only further exceptional
count is that of Lemma~\ref{lem:outcount}. For decreasing
radius, \eqref{eq:grid} costs at most two cycles per division,
\eqref{eq:Rsmall} one run of at most twenty, and
\eqref{eq:Rbridge} at most one radial interval. Finally
Lemma~\ref{lem:no-rise} removes boundedly many runs of bounded
length. In particular Lemma~\ref{lem:replace} bounds the
\emph{span} from the first to the last exception for each
triple. The contradictions in
Sections~\ref{sec:outward} and~\ref{sub:final-inward} use
only a fixed number of interior cycles after these cuts.

Thus we can work backwards by \eqref{eq:cuts}, first for the
cycles needed in a group and then for the number of groups.
The sparse blocks in the proof of Proposition~\ref{prop:ordered}
serve only to prove its numerical bound. Each subsequent
subdivision uses consecutive positions. Choosing $B$ larger
than both resulting requirements, maximized over the finite
choices, contradicts Proposition~\ref{prop:repeat}.

\noindent\textbf{Step 3. Fixed data.}
Consequently \eqref{eq:allfail} is false. For some fixed
$\mathcal T,\rho^0$, the limit of $m_{\mathcal T,\rho^0}$
exists in $(0,+\infty]$ by definability. Lemma~\ref{lem:fixed-test}
gives \eqref{eq:reslow} for $\Lambda_i=\lambda\rho_i^0$
throughout one interval $0<\lambda<c$. The continuity and
Lipschitz bounds in Section~\ref{sec:prices} and
Lemma~\ref{lem:gap} complete Proposition~\ref{prop:graphs}.
\end{proof}

Lemma~\ref{lem:meas} now gives the contradiction to STLC
in the proof of Theorem~\ref{thm:main}\textup{(1)}.
Proposition~\ref{prop:transfer} proves \textup{(2)}.

\appendix
\part{Proofs for leading directions and initial heights}\label{part:cutproofs}
\section{Two geometric consequences of controllability}\label{app:cone}
We prove the two assertions about $\mathcal C$ used in
Section~\ref{sec:directions}. The order of contact argument
is needed only in rank one. The second argument supplies
a transverse displacement by varying positive durations.

\subsection{Opposite displacements modulo the initial line}\label{sub:rankone}
The orbit calculations give finitely many candidates. The
restriction for measurable trajectories comes from separating
them by a single functional.

\begin{proof}[Proof of Lemma~\ref{lem:plane}]
Take linear coordinates $(x,w)\in\R\times\R^2$ in which $H$ is
the $x$-axis. Write $V_i(0)=(a_i,0)$ and denote the three sets of
labels by $I_+,I_-,I_0$ according to the sign of $a_i$. Both
$I_+$ and $I_-$ are nonempty.
We construct finitely many transverse directions, then show
that a functional strictly separating them from zero would
restrict all sufficiently short trajectories.

\smallskip
\noindent\textbf{Step 1. Transverse displacements.}
For $a_i\ne0$ the orbit through zero is an analytic graph
$w=\pi_i(x)$ with $\pi_i(0)=\pi_i'(0)=0$. For $i\in I_+$,
$j\in I_-$ write
\[
 \pi_i-\pi_j=c_{ij}x^{d_{ij}}+O(x^{d_{ij}+1}),\qquad c_{ij}\ne0 ,
\]
setting $d_{ij}=\infty$ when the graphs agree. For every finite
order we obtain two vectors in $\mathcal C$, identified by their
transverse components,
\begin{equation}\label{eq:pairterm}
 c_{ij},\qquad (-1)^{d_{ij}+1}c_{ij}.
\end{equation}
For the first, we follow $i$ to $x=b>0$ and $j$ back to $x=0$.
The return map in $w$, with $x$ as independent variable, takes
$\pi_j(b)$ to zero and has derivative $I+O(b)$. For the second we
follow $j$ to $-b$ and $i$ back. The hitting times are analytic
by transversality.

Let $D=\max_{i\in I_+,j\in I_-}d_{ij}$, and fix a pair $P,M$
realizing $D$. Temporarily replace $w$ by $w-\pi_P(x)$ and
write $V_i=(A_i,B_i)$ in these coordinates. For $i\in I_0$
with
\[
 B_i(x,0)=b_i x^{e_i}+O(x^{e_i+1}),\qquad b_i\ne0,\quad e_i<D ,
\]
we obtain two more vectors
\begin{equation}\label{eq:slowterm}
 b_i,\qquad (-1)^{e_i}b_i .
\end{equation}
We travel to $x=b$ along $P$ or to $x=-b$ along $M$, use $i$ for
time $\sqrt b$, and return to $x=0$ along $M$ or $P$, respectively.
At the start of the middle piece $w=O(b^D)$, with this term zero
for $D=\infty$. On that piece
\[
 x=\pm b+O(b^{3/2}),\qquad w=O(b^{e_i+1/2}),
\]
by $V_i(0)=0$ and $|B_i(x,w)|\le C(|x|^{e_i}+|w|)$.
Thus the change in $w$ is
\[
 (\pm1)^{e_i} b_i b^{e_i+1/2}+O(b^{e_i+1}).
\]
The graph of the return orbit has size $O(b^D)$ there and the
derivative of the return map is $I+O(b)$. Taking $b=s^2$ gives
\eqref{eq:slowterm}. These changes of coordinates preserve $w$
on $x=0$.

\smallskip
\noindent\textbf{Step 2. A separating functional.}
Suppose the finite list \eqref{eq:pairterm}--\eqref{eq:slowterm}
does not generate a cone containing a line. An empty list would
give $D=\infty$ and all fields tangent to the graph $w=0$,
contrary to STLC. Otherwise zero is outside the convex hull of
the list. There is a linear functional $\ell$ strictly positive
on every listed vector. Thus every finite $d_{ij}$ is odd and
every $e_i$ used in \eqref{eq:slowterm} is even.

For a nonzero initial velocity let $\rho_i$ be its orbit graph in
the current coordinates. If $\rho_i=c_i x^d+O(x^{d+1})$,
tangency gives
\begin{equation}\label{eq:orbit}
 B_i(x,0)=a_i d c_i x^{d-1}+O(x^d).
\end{equation}
For $d<D$, comparison with $M$ for positive velocities and with
$P$ for negative velocities gives $\ell(a_i c_i)>0$ and $d$ odd.
When $D=\infty$, this deals with all nonzero graphs. Each
identically zero graph gives $B_i(x,0)=0$.

For $D<\infty$, consider the labels with $\rho_i=O(x^D)$ and
$a_i\ne0$, and let $c_i$ now denote the coefficient of $x^D$.
Both signs occur. Each pair of opposite signs in this set has
contact exactly $D$. Consequently
\[
 \max_{j\in I_-,\,\rho_j=O(x^D)}\ell c_j
      <\min_{i\in I_+,\,\rho_i=O(x^D)}\ell c_i .
\]
Choose $c$ with $\ell c$ strictly between these bounds, and
replace $w$ by $w-cx^D$. Formula \eqref{eq:orbit} applies with
$c_i-c$ in place of $c_i$. For $i\in I_0$ the change in $B_i(x,0)$
is $O(x^D)$ since $A_i(x,0)=O(x)$.

In both cases there is a constant $\gamma>0$ such that
\begin{equation}\label{eq:sepfield}
 \ell B_i(x,0)\ge \gamma |B_i(x,0)|\qquad (i\in J),
\end{equation}
where $J$ comprises all labels if $D=\infty$ and otherwise
all nonzero initial velocities and all labels used in
\eqref{eq:slowterm}. In the finite case we also have
\[
 |B_i(x,0)|\ge\gamma |x|^{D-1}\quad(a_i\ne0),\qquad
 |B_i(x,0)|\le C|x|^D\quad(i\notin J).
\]

\smallskip
\noindent\textbf{Step 3. A restriction for measurable controls.}
Let $\theta_i$ be any measurable convex weights on $[0,\tau]$.
For the trajectory from zero put
\[
 r=\max|x|,\qquad
 S=\int_0^\tau \sum_{i\in J}\theta_i(t)|B_i(x(t),0)|\dd t .
\]
By Gronwall's inequality and \eqref{eq:sepfield},
\begin{equation}\label{eq:sepint}
 \|w\|_\infty\le C(S+\tau r^D),\qquad
 \ell w(\tau)\ge\gamma S-C\tau(S+r^D),
\end{equation}
where terms with $r^D$ are omitted for $D=\infty$.
For finite $D$ we have
\begin{align*}
 r^D/D
 &\le \int_0^\tau |x|^{D-1}|\dot x|\dd t\\
 &\le C S+C\tau(r^D+r^{D-1}\|w\|_\infty)
 \le C' S+C'\tau r^D .
\end{align*}
Here we used the lower bound on $|B_i(x,0)|$ for $a_i\ne0$,
and $|A_i|\le C(|x|+|w|)$ otherwise. For small $\tau$ this gives
$r^D\lesssim S$. Thus in either case $\ell w(\tau)\ge0$ for every
sufficiently short trajectory. On $x=0$ the same restriction holds
in the original coordinates, a contradiction.
\end{proof}

\subsection{A transverse displacement with positive durations}\label{sub:fullrank}
We use a maximum rank argument on analytic flow maps and
the horizontal correction \eqref{eq:corr}.

\begin{proof}[Proof of Lemma~\ref{lem:transverse}]
We first find a word whose endpoint $W(t)$
from zero has rank three as a function of the durations somewhere
in every open box of positive durations sufficiently near zero.
Let $r$ be the largest size of a minor of the duration derivative
of some endpoint map with nonzero analytic germ at zero durations.
Choose a word realizing $r$ and write $\Phi_t$ for its flow,
$W(t)=\Phi_t(0)$. Consider also the maps
\[
 (t,t',v)\longmapsto
       \exp(vV_i)\,\Phi_{t'}^{-1}(W(t))
\]
for all vertex fields. They are endpoint maps of longer words
with some durations negated, using the analytic extensions
to signed times. Thus all their ranks are at most $r$ on
a common neighborhood of zero parameters.

Take $t_*$ arbitrarily small with the chosen minor nonzero.
Near $t_*$ the map $t\mapsto\Phi_{t_*}^{-1}(W(t))$ has
constant rank $r$, so its local image is a submanifold
through zero. Differentiation in $v$ at zero with $t'=t_*$
shows that each $V_i$ is tangent to this submanifold.
Every sufficiently short measurable trajectory from zero
then stays on it. In coordinates flattening the submanifold,
the norm of the normal velocity is bounded by a fixed multiple
of the norm of the normal coordinate for every convex
combination. Hence $r=3$ by STLC. A nonzero analytic minor
cannot vanish throughout any open box near zero.

We use $W$ to find a transverse vector in $\mathcal C$.
For $t$ in a box about a fixed strictly positive vector, the
expression
\[
 s^{-\Khor}\pr_P F_{s,\theta}(W(s^{\Khor+1}t))
\]
extends analytically across $s=0$ with value $\theta$ there,
by \eqref{eq:corr}. The implicit function theorem gives
an analytic choice $\theta(s,t)$ near zero making the
expression zero.
The resulting height is not identically zero. Otherwise, at fixed
small $s>0$, differentiating the endpoint with respect to $t$ at
a point of rank three gives zero as the sum of a rank-three map
and one of rank at most two. The former rank follows from
invertibility of the initial-state derivative of $F_{s,\theta}$.
Fixing a suitable $t$, orienting $z$ and rescaling $s$ now yields
$e_z\in\mathcal C$.
\end{proof}

\section{Thresholds and gains on the ray}\label{app:classes}
We prove the assertions of Section~\ref{sec:heights} about
upper, lower and neutral germs for a fixed test family.
We use the horizontal corrections of Proposition~\ref{prop:half},
the return restriction of Lemma~\ref{lem:prohibit} and the
finite-dimensional properties of Section~\ref{sec:scales}.

\subsection{A threshold depending on one height}
The division by $1-s$ is harmless because \eqref{eq:rapid}
bounds the duration relative to the separation of the radii.

\begin{proof}[Proof of Lemma~\ref{lem:thresholds}]
Fix all parameters of one test except the values of $F$.
Subtract $(1-s)Q_F$ from the outward gain or add it to the
inward gain. What remains depends on at most one of $F(sr),F(r)$,
the height used at the start of the calculation, with the sign
included in the formula. The Lipschitz constant in that argument
is $O(\tau)$ by \eqref{eq:flow} and \eqref{eq:mixedbounds}, since
the initial height enters linearly with coefficient one in the
identity map. The remaining expression has modulus at most
$C(\tau+(1-s)r)$. The feasible parameter set does not depend on
the heights. These assertions include source substitutions since
they are allowed only at $s=0$ and their positions are $O(\tau)$.

After division by $1-s$ the outward condition is of the form
$Q_F>A(z_*)$ and the inward one $Q_F<A(z_*)$ with
$\Lip A\le C\eps$. If $z_*=F(sr)$ we extend $A$ by constant values
outside a fixed small height interval and solve
\begin{equation}\label{eq:qcontract}
 v=A(z-(1-s)v),\qquad z=F(r).
\end{equation}
The right side is a contraction. The solution is definable and
has Lipschitz constant in $z$ at most $C\eps/(1-C\eps)$.
Since $v$ minus the right side is strictly increasing, the test
becomes $Q_F>v$ or $Q_F<v$, respectively. For $z_*=F(r)$ the
threshold is already of the required form.

Taking the infimum of all outward thresholds and the supremum
of all inward thresholds gives the functions in the lemma.
The empty word is allowed. The sets of choices are nested in
$\eps$, and strict inequalities suffice even for unattained
extrema. At fixed $\eps$ the set of $r$ for which a test exists
is definable. If it accumulates at zero it contains a full small
interval, giving the last assertions.
\end{proof}

\subsection{Repetition towards the origin}
A gain with a large relative step can be used down to radius
zero at finite cost in time.

\begin{proof}[Proof of Lemma~\ref{lem:marked}]
Definable choice along a witnessing arc, reparametrized by $r$,
gives tests for which, with $\Delta=1-s$,
\[
 \Delta\asymp r^\alpha,\qquad
 \tau=O(r^\gamma),\qquad \gamma>\alpha\ge0,\qquad J\ge c r^b .
\]
Indeed $\tau/\Delta\to0$ and positive definable germs have
leading powers. If $\tau$ vanishes identically, any
$\gamma>\alpha$ suffices. Use the smaller radius as the next larger radius,
repeating until zero is reached or the radii tend to zero.
The lower bound on $\Delta$ ensures this alternative. The sum
of the times is bounded by
\[
 C\int_0^r v^{\gamma-\alpha-1}\dd v=O(r^{\gamma-\alpha}),
\]
since the integral on each individual step dominates its time
up to a constant. We traverse the steps toward the large radius
for an upper germ, toward zero for a lower one. The first test
chosen gives a power lower bound on the mass. Its total over any
finite chain is bounded by the height difference in absolute
value plus a constant times the duration, since all added heights are
nonnegative. This gives a power upper bound also for the
infinite chain, with tails tending to zero. The mass controls
the total variation of the added jumps. Assigning successive
time intervals of the stated lengths, with their limit at
zero in the outward case, therefore gives a compensated path
in the sense of Definition~\ref{def:comp}.

Membership in both classes would give a return forbidden by
Lemma~\ref{lem:prohibit}. If $G-F$ has positive leading term
$c r^k$, the increase of $Q_F$ is at least
$c\min(1,k)r^k/2$ for small $r$. By
Lemma~\ref{lem:thresholds} this dominates the threshold change
at sufficiently small $\eps$. This proves both order assertions.
On a fixed witnessing arc any sufficiently high order change
preserves the strict margin by \eqref{eq:qlead}. Finally the
horizontal corrections from zero reach $P_r$ with height
$O(r^{1+1/\Khor})$ in both directions of computation, by
\eqref{eq:corr} and the inverse estimate there. Take
$1<\beta<1+1/\Khor$ rational and $s=0$.
\end{proof}

\subsection{Positive gain at nearby radii}
The two radii can be so close that the test takes too long
relative to their difference. We now estimate gain per unit
time directly.

\begin{proof}[Proof of Lemma~\ref{lem:neutral}]
Fix a neutral $F$. It is $O(r^\beta)$ by Lemma~\ref{lem:marked}.
There is $\eps_0>0$ such that no positive gain with distinct
radii satisfies \eqref{eq:rapid} at $\eps_0$. By \eqref{eq:two-sources} a
positive gain at two zero radii is also excluded. Thus for
all sufficiently small $R,\tau$, with $\tau<\eps_0/3$,
\begin{equation}\label{eq:slowmove}
 J>0\quad\Longrightarrow\quad
 p,q>0,\qquad |p-q|\le \tau R/\eps_0,\qquad p/2\le q\le2p .
\end{equation}

For fixed small $\eps$ define
\begin{equation}\label{eq:rate}
 M_\eps(r)=\sup\{J_+/\tau: p=r,\ r/2\le q\le2r,\ 0<\tau\le\eps\}.
\end{equation}
This is bounded by \eqref{eq:slowmove} and the velocity bound.
In fact $M_\eps(r)\to0$. For sequences with $\tau\to0$ the
vertical velocities tend to zero, jumps can only reduce the
gain, and $F'=o(1)$ controls the height difference. For $\tau$
bounded below a positive limiting gain would give a test between
two zero radii with positive gain by compactness. By
Lemma~\ref{lem:parameters} and monotonicity in $\eps$, either
$M_\eps$ is the zero germ for all small $\eps$, or there is a
fixed positive rational order $h$ for all small $\eps$. In the
first case we have alternative (1) of Proposition~\ref{prop:ray}.
A zero-time test at equal positive radii has zero gain.

Suppose the order is $h$. If $F+\theta r^h$ is neutral for some
$\theta\ne0$, so are all intermediate germs by the order assertions.
In particular $h\ge\beta$. On this whole interval
\eqref{eq:slowmove} holds uniformly. Indeed in
\eqref{eq:Tout}--\eqref{eq:Sin} the change in $Q_F$ with increasing
coefficient dominates the threshold change, so it suffices to
check the two endpoints. On tests satisfying \eqref{eq:slowmove}
the change of $J$ is $O(\tau R^h)$, by the initial-height
Lipschitz estimate in Lemma~\ref{lem:thresholds} before division
and $|p^h-q^h|\lesssim\tau R^h$. Using \eqref{eq:rate} at the
original germ gives alternative (2), with the lower endpoint
taken as the new $F$.

There remains the case where $F+c r^h$ is upper and $F-c r^h$
is lower for every $c>0$. We claim that for some rational
$\delta>0$, $F+r^{h+\delta}$ is upper and $F-r^{h+\delta}$ lower.
In the upper test take $c,\eps,r$ tending to zero by definable
choice. Write the resulting positive germ as $c(r)$. Compare the
two secants computed with the same coefficient $c(r)$ at both
radii and with the additional term $r^{h+\delta}$, respectively.
For $0<\delta<\ord c$ the second secant exceeds the first by at
least $\frac12\min(1,h)r^{h+\delta}$, whereas the change in the
threshold is $O(\eps r^{h+\delta})$. The lower test has the
opposite change. Taking $\delta$ small enough for both proves
the claim.

Fix $0<\gamma<\delta/4$ rational. For every sufficiently small
fixed $\eps$, all sufficiently small $r$ admit a test in
\eqref{eq:rate} with $J>\tau r^{h+\gamma}$. We may thus select
such tests along a definable arc with $\eps\to0$, parametrizing
by $r$ so that $\tau\asymp r^b$, $b>0$. They start at radius
$r$ in original time and end at $r(1+O(r^b))$ by
\eqref{eq:slowmove}. Repeat with the new starting radius, for
$\lfloor r^{-b+l}\rfloor$ steps in total, where
$0<l<\min(b,\delta/4)$. All radii remain $r(1+O(r^l))$ by
summing the relative changes while the radii are within a factor
two of $r$. The total duration is $O(r^l)$ and the mass is at
least $c r^{h+\gamma+l}$. Join the two ends to zero using the
upper and lower germs in the claim. The two required errors
total $O(r^{h+\delta})$. The upper power bound on mass follows
from the durations and these errors. At $r=r_n$ this contradicts
Lemma~\ref{lem:prohibit}.
\end{proof}

\section{Contact of upper and lower germs}\label{sec:cut}

Suppose from now until the end of the proof of
Proposition~\ref{prop:ray} that every germ in
Definition~\ref{def:classes} belongs to one of the two classes.
For an upper germ $U$ and a lower germ $D$ the number
$\ord(U-D)$ measures their contact. We first prove that these
orders are unbounded. It matters here that the radii in the
tests have a variable ratio and that the functions used in
\eqref{eq:Tout}--\eqref{eq:Sin} have small Lipschitz constants.

\subsection{Consequences of a finite bound}
Let
\[
 \lambda=\sup_{D,U}\ord(U-D)\ge\beta
\]
and suppose for a contradiction that $\lambda<\infty$.

\begin{lemma}\label{lem:accum}
No pair realizes $\lambda$, and fixing either member gives a
strictly smaller supremum. There is an infinite sequence of
nonzero terms
\begin{equation}\label{eq:finitecut}
 c_j r^{k_j},\qquad
 \beta\le k_1<k_2<\cdots<\lambda,\qquad k_j\to\lambda ,
\end{equation}
whose truncation through any $k<\lambda$ is the common truncation
of every pair with contact greater than $k$.
\end{lemma}

\begin{proof}
If contact $\lambda$ is attained, take an attaining pair $D,U$
and consider $F_c=D+c(U-D)$ for $0\le c\le1$. By
Lemma~\ref{lem:marked} the coefficients giving lower germs
form an initial interval. Let $c_*$ be its supremum. If
$F_{c_*}$ is lower, choose strict
upper tests at $c>c_*$ with $(c,\eps,r)\to(c_*,0,0)$ by definable
choice. Since $c(r)-c_*$ is positive and tends to zero,
$c(r)$ increases with $r$ near zero by \eqref{eq:euler}.
Replacing $c(r)$ at the smaller radius by $c(sr)$ cannot
decrease the secant, leaving $F_{c(r)}(r)$
unchanged. Thus $D(r)+c(r)(U(r)-D(r))$ is upper, with contact
greater than $\lambda$ with $F_{c_*}$. If $F_{c_*}$ is upper, we
take lower tests with $c<c_*$ and the secant cannot increase. Either
case is impossible.

Now suppose the supremum for a fixed $D$ is $\lambda$. Put
\[
 Y_\eps(r)=\sup_{0\le s<1}
     \{S_\eps(r,s,D(r))-Q_D(r,s)\}.
\]
This germ is positive, and its order is a fixed rational $\mu$
for small $\eps$ by Lemma~\ref{lem:parameters} and definability.
For each $U$, with $\eps$ sufficiently small, $U$ has no lower
test and hence $Y_\eps=O(U-D)$ by \eqref{eq:qlead}. Thus
$\mu\ge\lambda$. For any rational $k>\lambda$ the germ $D+r^k$
is lower. Its strict test gives $Y_\eps\ge r^k/2$ for all
sufficiently small $r$, for each small fixed $\eps$. Hence
$\mu=\lambda$. In particular $\lambda$ is rational. Every
$D+c r^\lambda$, $c>0$, is now lower by nonattainment. At a
single fixed small $\eps$, using $\Lip_z S_\eps<1/2$ and
$\psi_\lambda\ge1$, we obtain
$Y_\eps\ge c r^\lambda/2$ eventually for each $c>0$. This
contradicts the finite leading coefficient. Interchanging
directions and negating height proves the assertion for fixed
$U$.

For $k<\lambda$ take the shared terms through $k$ of a pair
with greater contact. Two such intervals $[D,U]$ in the order
of germs intersect, so the truncations agree. There are finitely
many terms below each such $k$. If their union were finite, its
sum would belong to one class and have contacts with the other
class of supremum $\lambda$. The lower bound $\beta$ for the
first exponent follows from the two germs $\pm r^\beta$.
\end{proof}

\subsection{Fixed ratios}
The exponents in \eqref{eq:finitecut} have unbounded denominators.
For fixed parameters we can compare their coefficients with
those in a definable function, after controlling the dependence
on the input height.

\begin{lemma}\label{lem:fixedratio}
Let $A(r,\xi,z)$ be definable and have Lipschitz constant at most
$1/4$ in $z$ on a fixed small interval, for each fixed parameter
$\xi$ and sufficiently small $r$. Let $P_b$ be any fixed Puiseux
germ tending to zero. There is $k_*<\lambda$ such that for every
fixed $\xi$ and $s_0\in[0,1]$, and every Puiseux germ $P$ agreeing
with \eqref{eq:finitecut} through $k_*$,
\begin{equation}\label{eq:fixedratio}
 Q_{P-P_b}(r,s_0)-A(r,\xi,P(r))
\end{equation}
has a nonzero term of order at most $k_*$. The parameter $\xi$
may include $s_0$.
\end{lemma}

\begin{proof}
Use a cell decomposition in $z$ on which $A$ is twice differentiable
in the open intervals and $A_{zz}$ has constant sign and is
monotone. The finitely many boundary functions have a common
denominator $d$ in $r$ for all fixed $\xi$, by
Lemma~\ref{lem:parameters}. Choose $i$ with
$k_i\notin d^{-1}\Z$. Every boundary therefore differs from the
series in \eqref{eq:finitecut} by order at most $k_i$.

Write $P_j=\sum_{m\le j}c_m r^{k_m}$. On the interval of
radius $r^{k_{i+1}}$ about $P_{i+1}$ the distances to the
boundaries are at least $c_\xi r^{k_i}$. Since $|A_z|\le1/4$,
integrating $|A_{zz}|$ toward the side on which it increases
gives $|A_{zz}|\le C_\xi r^{-k_i}$ throughout that interval.
Apply Lemma~\ref{lem:parameters} also to
$A_z(r,\xi,P_{i+1}(r))$. For a fixed $\delta>0$ independent
of $\xi$, on the interval we have
\begin{equation}\label{eq:fixedder}
 A_z(r,\xi,z)=\alpha_\xi+O_\xi(r^\delta),\qquad
 |\alpha_\xi|\le1/4 .
\end{equation}
Indeed one can take the minimum of $k_{i+1}-k_i$ and the
reciprocal of the new denominator.

Fix $l>i+1$ with $k_l+\delta>\lambda$. Take a common denominator
$d'$ for $A(r,\xi,P_l(r))$, $P_l$ and $P_b$, then choose
$k_*=k_j$ with $j>l$ and $k_j\notin(d')^{-1}\Z$. By
\eqref{eq:fixedder},
\[
 A(r,\xi,P)=A(r,\xi,P_l)+\alpha_\xi(P-P_l)+o(r^{k_j}).
\]
The coefficient at $k_j$ of \eqref{eq:fixedratio} is
$c_j(\psi_{k_j}(s_0)-\alpha_\xi)\ne0$. All the choices of
exponents were independent of the fixed parameter values.
\end{proof}

\subsection{Ratios varying with the radius}
The previous lemma excludes approximation at any fixed ratio.
We now localize moving ratios by using two different orders of
contact.

\begin{proof}[Proof of Proposition~\ref{prop:cut}]
Continue to assume $\lambda<\infty$. First apply
Lemma~\ref{lem:fixedratio} with $A=T_\eps$, $\xi=(\eps,s)$
and $P_b=0$, restricting $\eps$ so that $C\eps<1/4$.
Take a pair $D_0,U_0$ of contact $k_0>k_*$, with $k_0>\beta$,
and a rational $h$ between $\max(\beta,k_*)$ and $k_0$.
For each sufficiently small fixed $\eps$ consider
\begin{equation}\label{eq:ratioset}
 \left\{s\in[0,1):
 \big|T_\eps(r,s,D_0(r))-Q_{D_0}(r,s)\big|\le r^h\right\}.
\end{equation}
For all small $r$ it is nonempty, since $D_0$ has no upper test
at this $\eps$ and $U_0$ has one, while their secants and
thresholds differ by $O(r^{k_0})$. Each fixed $s$ is eventually
outside \eqref{eq:ratioset}, by \eqref{eq:fixedratio}.

Decompose \eqref{eq:ratioset} into a uniformly finite list of
points and intervals. For fixed $\eps$ the two ends of each
eventually nonempty interval have the same limit
$s_j(\eps)\in[0,1]$, since otherwise a fixed interior point would
remain. By the common denominator for these endpoints there is
$\delta>0$, independent of $\eps$, such that in the $j$-th
component
\begin{equation}\label{eq:ratioorder}
 |s-s_j(\eps)|=O_\eps(r^\delta).
\end{equation}
This includes point components. Absent components may be given
an arbitrary limit and value in the definitions below.

Choose a pair $D_b,U_b$ of contact
$k_b>\max(h,\lambda-\delta)$, also greater than both
suprema obtained by fixing $D_0$ or $U_0$ in
Lemma~\ref{lem:accum}. Then $D_0<D_b<U_b<U_0$. Indeed $D_b\le D_0$ would imply
$\ord(U_b-D_0)\ge k_b$, and $U_0\le U_b$ is excluded in the
same way. For each component define
\[
 A_j(r,\eps,z)=
 \inf_{s\text{ in component }j}
 \big\{T_\eps(r,s,z)-Q_{D_b}(r,s)\big\},
\]
using zero on empty fibers. Apply Lemma~\ref{lem:fixedratio}
again with $P_b=D_b$ to these finitely many functions, obtaining
a common $k_{**}<\lambda$. Choose $D,U$ in $(D_b,U_b)$ with
contact $k>\max(k_b,k_{**})$. Fix $\eps$ small enough for $D$
and $D_0$ both to have no upper test. By the upper test at $U$,
at each small $r$ there is $s$ with
\[
 0\le T_\eps(r,s,D(r))-Q_D(r,s)=O(r^k).
\]
This $s$ belongs to \eqref{eq:ratioset} since
$D-D_0=O(r^{k_0})$. We may select one component $j$ for all
small $r$. Throughout this component
\[
 Q_{D-D_b}(r,s)=Q_{D-D_b}(r,s_j(\eps))
                  +O_\eps(r^{k_b+\delta}).
\]
This follows from \eqref{eq:ratioorder}, $\ord(D-D_b)\ge k_b>1$
and the Lipschitz estimates for $\psi_k$, summed over the
convergent series. On the whole component $T_\eps(r,s,D)-Q_D$
is nonnegative. Taking the infimum gives
\[
 A_j(r,\eps,D)-Q_{D-D_b}(r,s_j(\eps))=O_\eps(r^k),
\]
contradicting the second use of \eqref{eq:fixedratio}.

Thus the orders are unbounded. The intersection argument in
Lemma~\ref{lem:accum} now gives compatible truncations through
every finite order. A Puiseux germ agreeing with all of them
would be upper or lower and retain that classification under
all changes of sufficiently high order by Lemma~\ref{lem:marked}.
A pair of sufficiently high contact contradicts this.
\end{proof}

\subsection{Separation from the formal series}
We use the finite truncations and bands of
Section~\ref{sub:contact-step}. A preparation center or a
boundary of a cell can agree with $H$ only to bounded order.

\begin{proof}[Proof of Lemma~\ref{lem:band}]
Consider a boundary or center $\gamma(r,\eta)$ from preparation
in $z$. We can extend it by zero off its base. Its order of
agreement with $H$ is bounded for all sufficiently small fixed
$\eta$. Indeed, otherwise along a sequence $\eta\downarrow0$ it
agrees through arbitrarily high orders. By
Lemma~\ref{lem:parameters} all exponents of $H$ must then be on
one denominator lattice. Every coefficient of $\gamma$ agrees
with the corresponding coefficient of $H$ on a sequence tending
to zero. This equality is definable, by extracting finitely many
coefficients by limits, so holds on an interval ending at zero.
Analyticity extends it to the common parameter interval in that
lemma. At any one parameter in this interval $\gamma$ would be
a Puiseux germ with all the truncations of $H$.

Choose $N'$ strictly beyond all these orders of separation.
For fixed small $\eta$, the band at $N'$ eventually lies in
a single open fiber cell. This follows from definability on
its central curve and separation from every boundary. In
\eqref{eq:prep}, the factor $|z-\gamma|$ there is asymptotic
to $|P_{N'}-\gamma|$ uniformly, and every bounded argument of
the unit differs by $o(1)$ from its value on the central curve.
The asserted leading term or identical vanishing follows from
the same assertion at $P_{N'}$, with the nonzero orders uniformly
bounded above by Lemma~\ref{lem:parameters}. Increasing $N_0$
as necessary, every later band lies inside this one for small
$r$. For the last assertion each power in \eqref{eq:prep}
is a power of $t$ times an analytic unit, since the displacement
$r^N w$ has strictly higher order than the distance from the
center. Bounded inputs to $U$ have no negative powers after
this substitution. This gives the required expression.
\end{proof}

\subsection{A scalar equation with a singularity at zero}
Both the equation near the formal series and the choice of
a source in Appendix~\ref{sec:sources} require a convergent
solution on a narrowing strip. We prove the following lemma
directly from preparation and the stated strip bounds.

\begin{lemma}\label{lem:singular}
Let $k(t,z)$ be bounded and definable on
$0<t<t_0,\ |z|\le C t$, with $|k|\le K<C$ and
$\Lip_z k\le\delta/t$, $0\le\delta<1$.
Then $H'=k(t,H)$, $H(0)=0$, has a unique absolutely continuous
solution in this strip, and it is a Puiseux germ.
\end{lemma}

\begin{proof}
Extend by constant values outside the height interval for each
$t$. Put $a(t,v)=k(t,tv)$. For $v=H/t$ the equation is
$tv'=-v+a(t,v)$, and on bounded measurable functions
\[
 v(t)\longmapsto\int_0^1 a(tu,v(tu))\dd u
\]
is a contraction in the supremum norm. Its fixed point has modulus
at most $K$. Multiplying by $t$ gives existence and uniqueness.

Suppose $v$ is not a Puiseux germ. We claim that for every
bounded Puiseux germ $\beta(t)$ the difference $v-\beta$ has
a nonzero first term with rational exponent. In fact
\[
 h(t)=a(t,\beta)-\beta-t\beta'
\]
is bounded and definable. It cannot be the zero germ by uniqueness.
Write $h(t)\sim c t^\alpha$, $c\ne0$, $\alpha\ge0$. With
$D=v-\beta$ we have $tD'=(-1+w)D+h$, $|w|\le\delta$.
Integrating from zero gives
\[
 |D(t)|\le\int_0^t (u/t)^{1-\delta}|h(u)|\dd u/u=O(t^\alpha).
\]
Put $D=t^\alpha y$. Then
\begin{equation}\label{eq:regy}
 ty'=-(1+\alpha)y+F(t,y),\qquad
 F(t,y)=t^{-\alpha}\{a(t,\beta+t^\alpha y)-\beta-t\beta'\}.
\end{equation}
The functions $F(t,\cdot)$ are $\delta$-Lipschitz with
$F(t,0)\to c$. For every fixed $y$ they have a finite limit
$F_0(y)$ by definability, uniformly on compact $y$-intervals
by equicontinuity. There is a unique solution $y_0$ of
$(1+\alpha)y_0=F_0(y_0)$, and $y_0\ne0$. The bounded solution
in \eqref{eq:regy} satisfies
$y(t)=\int_0^1 u^\alpha F(tu,y(tu))\dd u$.
Subtracting the corresponding identity for $y_0$ and taking a
supremum on $(0,t]$ gives $y(t)\to y_0$ by contraction.
This proves the claim, including existence of $v(0^+)$ by
taking $\beta=0$.

Prepare $a(t,v)$ in $v$ by \eqref{eq:prep}. Among the finitely
many bounded boundary and center germs, together with the constant
$v(0^+)$, choose $\beta$ maximizing the order $\alpha$ of
$v-\beta$. Then $\alpha>0$. Substituting $v=\beta+t^\alpha y$,
each difference from a boundary or center is a power of $t$
times an analytic unit near $y_0$ after $t=s^d$ for a common $d$.
Indeed a cancellation at $y_0$ would give higher contact with
that germ. Thus a single open cell suffices. In \eqref{eq:prep}
each bounded argument of the unit has a nonnegative power of $s$,
so $F(s^d,y)$ has at most a finite polar part in $s$.
Its boundedness for real $y$ near $y_0$ annihilates every
coefficient of that part by analytic uniqueness. Its derivative in
$y$ has modulus at most $\delta$ at the center. On a small
complex neighborhood its Lipschitz constant is less than
$1+\alpha$. The integral operator for \eqref{eq:regy}, now
with $y(s^d)=Y(s)$ and integrand
$u^\alpha F(s^d u,Y(su^{1/d}))$, is a contraction on a small
closed ball of holomorphic functions about the constant $y_0$,
continuous up to a sufficiently small closed disk. It maps
the ball into itself by the equation for $y_0$.
By real uniqueness the solution agrees with $y(s^d)$.
Hence $v$ is a Puiseux germ, a contradiction.
\end{proof}

\subsection{The common equation on the band}
We prove the obstruction to high-order approximants by
constructing a convergent solution and recovering its coefficients.

\begin{proof}[Proof of Lemma~\ref{lem:regODE}]
Let $N$ exceed both the order defining the given band and
$2C+2$. With $t=r^N$ and $z=P_N(r)+v(t)$, the equation $z'=A(r,z)$
becomes
\[
 \frac{dv}{dt}=k(t,v)=
 \frac{r^{1-N}}N\big(A(r,P_N(r)+v)-P_N'(r)\big).
\]
The strip $|v|\le t$ lies inside the band for small $t$.
Take one approximant $P$ through $N$ with error $o(r^{N-1})$
in \eqref{eq:regerr}. Then
\[
 N|k(t,0)|\le r^{1-N}\left(
 \frac C r |P-P_N|+|P'-P_N'|+|P'-A(r,P)|\right)=o(1)
\]
by \eqref{eq:euler}. Since $\Lip_v k\le C/(Nt)$,
$|k|\le C/N+o(1)$ on the strip. Lemma~\ref{lem:singular}
with strip constant one gives a Puiseux solution
$z_*=P_N+v(r^N)$ with $z_*-P_N=O(r^N)$.

For each $j>N$, take arbitrarily precise $P$ with error
$O_P(r^{j-1})$ in \eqref{eq:regerr}. Between $s$ and $r$, $0<s<r$,
Gronwall's inequality gives
\[
 |P(r)-z_*(r)|\le(r/s)^C |P(s)-z_*(s)|
       +C_P\int_s^r (r/v)^C v^{j-1}\dd v .
\]
The first term is $O_P(r^C s^{N-C})$ and tends to zero as
$s\downarrow0$. The second
is $O_P(r^j)$. Hence $z_*$ has all the truncations of $H$,
contradicting Proposition~\ref{prop:cut}.
\end{proof}

\section{Paths closing to high order}\label{sec:precision}

Suppose we have the formal $H$ of Proposition~\ref{prop:cut}.
A pair $D_N,U_N$ approximating $H$ through $N$ supplies an
outward and an inward test with a common large radius. We will
analyze their projections. First we derive estimates which also
hold on subpaths and after cutting a piece at an arbitrary point.

\subsection{Enlarging the control parameters}
We work with a fixed finite bound on the number of pieces
in Definition~\ref{def:tests}, counting each jump as one piece.
We enlarge the parameters of the flows as follows. In \eqref{eq:profiles}, replace
$\rho^2|Q|$ by a free coefficient $b^2$, and the profile variable
$u$ by $v_0+u\Delta$. Use a compact parameter box, or finitely
many boxes, allowing a small open margin around all the original
parameters and all $v_0,v_0+\Delta\in[0,1]$. The fields retain
their signs. All pieces, their subintervals and the reversals of
profiles in the opposite time convention are included. The duration
of a subinterval is scaled by its relative length. We may include
additional fixed analytic nonnegative combinations of the vertex
fields and positive analytic changes of speed. With free parameters
fixed, the maps are analytic in initial state and duration, with
initial-state derivative $I+O(l)$ and uniformly bounded second
derivatives. These enlarged families are used to compare actual
paths supplied by Lemma~\ref{lem:marked}. They need not be tests
for the original classification.

For any fixed upper $U$ and lower $D$, start at $(P_r,U(r))$.
At an endpoint $(P,Z)$ of an enlarged word we have, for every
fixed $a_0>0$,
\begin{equation}\label{eq:compare}
 Z+a_0|P-P_s|\ge D(s)
\end{equation}
for all sufficiently small radii, durations and jumps in
any fixed cone of positive increments. The threshold can depend on $U,D$ and the
finite family. When an end is at zero one may use a corresponding
source with small bound $h$, using its actual position and height.
Indeed a violation with the small quantities tending to zero
admits a definable violating arc. The strict gain after the final
correction has a power lower bound. At each end of positive
radius, Lemma~\ref{lem:marked} supplies a path to or from zero.
At a source the bound $Ch$ suffices. Thus at the scales
\eqref{eq:scales} the total duration has a power upper bound,
and the added height violates Lemma~\ref{lem:prohibit}. The assertion in the opposite time convention
uses $-D,-U$.

In particular let $G_\eta(s)$ be the minimum of $Z+a_0|P-P_s|$
for a fixed enlarged family starting from zero, allowing a source at
the start and imposing a total bound $\eta$ on durations,
positive increments and the source bound.
The empty word is allowed. This minimum exists on compact definable
parameter sets. For the corresponding reverse tests write
$G_\eta^-$ in the opposite convention. There is a fixed integer
$d_1$ such that for every sufficiently large $N$ and then every
sufficiently small fixed $\eta$,
\begin{equation}\label{eq:directgap}
 G_\eta(s)\ge U_N(s)+c_\eta s^{d_1},\qquad
 G_\eta^-(s)\ge -D_N(s)+c_\eta s^{d_1}
\end{equation}
for all small $s>0$. To see this, use the separation of the
definable function $G_\eta$ from $H$ proved for the boundary
functions in Lemma~\ref{lem:band}. The first disagreement occurs
by a bounded order. Its sign is given by
$G_\eta\ge D_N$ from \eqref{eq:compare}, with $N$ larger than
that order. Apply the same argument to $-H$. The constant may
be reduced for a fixed finite collection of families.

\subsection{A strict inequality for two transverse fields}
Normalize the fast fields by positive analytic multipliers to
have $x$-components $\pm1$. Both signs occur by symmetry.
For a pair $E,W$ with these two signs write
$E+W=(0,f,g)$ in the original coordinates. The following
strict inequality will prevent both tests from being confined
to arbitrarily small neighborhoods of their large ends.

\begin{lemma}\label{lem:pairgap}
There are an integer $d$ and a precision $N_0$ such that for
every such pair and every approximant $P$ to $H$ through $N_0$,
\begin{equation}\label{eq:pairgap}
 (g-P'f)(0,r,P(r))\ge c_P r^d
\end{equation}
for all small $r>0$.
\end{lemma}

\begin{proof}
We use polynomials in the derivatives of $P$ with coefficients
analytic in $(r,P)$. Their truncations stabilize as the precision
of $P$ increases.
This follows from convergent Taylor series and
\eqref{eq:euler}. We say such an expression vanishes along $H$
if it is of arbitrarily high order on these approximants.

Write $L_P(x,y,z)=z-P(y)$ and $A=E+W$. If $A L_P$ on the
section has a nonzero first term, it must be positive. Otherwise
start at $U_N$ and follow $A$ for time $t=r^l$, with $l$ greater
than two and than the order of this term plus two. Since $x$
stays zero and $y$ remains comparable to $r$, the change in
$L_{U_N}$ is
\[
 t(A L_{U_N})(0,r,U_N(r))+O_N(t^2/r).
\]
For $N$ sufficiently large this violates \eqref{eq:compare} at
the final radius.

Suppose then that $A L_P$ vanishes along $H$. The pair $(f,g)$
restricted to $x=0$ cannot vanish along $H$. Indeed the wedge
in \eqref{eq:generic} is a nonzero germ by \eqref{eq:noaxis}
and transversality, and remains nonzero on this section.
The vanishing of both $f,g$ along $H$ would imply identical
vanishing on an open band by Lemma~\ref{lem:band}, contrary to
analyticity. Hence $f$ does not vanish along $H$.

Follow $E,W$ for equal times $t=r^l$ in either order. We end
again at $x=0$. The changes of $L_P$ are
\begin{equation}\label{eq:paircomm}
 t A L_P+\tfrac12 t^2\big(A^2 L_P\pm [E,W]L_P\big)
                 +O_P(t^3/r^2).
\end{equation}
We evaluate the terms on the right at $(0,r,P(r))$.
For the remainder we use $P^{(j)}(y)=O_P(r^{1-j})$ for
$j\le3$ and $y$ comparable to $r$. If $R_P(r)$ denotes
$A L_P$ at the initial point, then
$A^2 L_P=f R_P'+R_P\,\partial_z(A L_P)$ there, so this term
vanishes along $H$. If $[E,W]L_P$ has a first nonzero term,
choose $l$ larger than its order plus three and take $P=U_N$
with $N$ sufficiently large. One of the two orders violates
\eqref{eq:compare}. Thus $[E,W]L_P$ also vanishes along $H$.

Since $[E,W]^x=0$, the determinant in \eqref{eq:generic}
vanishes along $H$. Normalizing the fields multiplies it by
a nonvanishing factor. By Lemma~\ref{lem:band}, analyticity
and the choice of section, it vanishes identically near zero.
In the flow box of $E$ with coordinates $(x,Y,Z)$ equal to
$(x,y,z)$ on $x=0$, write $W=(-1,F,G)$. We obtain
\[
 F G_x-G F_x\equiv0 .
\]
For each fixed $(Y,Z)$, the vector $(F,G)$ takes values on one
line as $x$ varies, by constancy of direction where nonzero and
analytic continuation. Since the axes are different, we can
fix a small $x_*$ with $(F,G)(x_*,0,0)\ne0$. Put
$a(Y,Z)=(F,G)(x_*,Y,Z)$. The vector $(f,g)$
on the section is collinear with $a$. Since $f$ does not vanish
along $H$, we obtain $a_2-P'a_1=\high$ along the approximants.
As $P'\to0$, necessarily $a_1(0,0)\ne0$. This contradicts
Lemma~\ref{lem:regODE} for the analytic right side $a_2/a_1$.
Taking a common upper bound on the first orders for the finitely
many pairs proves the lemma.
\end{proof}

\subsection{Two paths with a common large end}
For each $N$ take strict tests, written in original time,
\begin{equation}\label{eq:twopaths}
 p\longrightarrow r\quad\text{on }U_N,\qquad
 r\longrightarrow q\quad\text{on }D_N,\qquad 0\le p,q<r.
\end{equation}
We use definable choices on arcs as in Lemma~\ref{lem:marked}.
The two tests have their own parameters $\tau$ and relative
steps $\Delta=1-p/r,1-q/r$, respectively, with
$\tau=o(\Delta)$ in each. The times need
not be comparable. We include the positive increments that give
the stated endpoints exactly. Connecting through a jump of
height $D_N(r)-U_N(r)$ and adjoining the outer paths to and
from zero gives a return with error $O_N(r^N)$. All times and
all added increments have power upper bounds at fixed $N$.
The supplementary paths to and from zero may depend arbitrarily
on the radius within the bounds of Lemma~\ref{lem:marked}.

We give the estimates for the finite part of this return. On the
sequence \eqref{eq:scales}, the total mass is $O_N(r_n^N)$ by
Lemma~\ref{lem:prohibit}. In particular this estimate holds on
the entire germ for the definable increments in the two tests.
If $p$ or $q$ were zero, the corresponding test, in the direction
from zero, would contradict \eqref{eq:directgap} for $N>d_1$.
Indeed the enlarged family includes the word in that direction
with the coefficients and any source fixed, and its height at
the large end equals $U_N(r)$ or $-D_N(r)$. Hence both smaller
ends are positive. Join all jumps by straight segments in space,
also at the common radius $r$, to get a continuous path with
a fixed bound on the number of pieces. Its coordinates, including
the points on the added segments, are definable. Endpoints of
partial increments on such segments can equally be treated as
points on the return.

At every point $(P,z)$ of this path,
\begin{equation}\label{eq:pointheight}
 |z|\le C_N(|P|+r^N).
\end{equation}
In fact, for $z$ too large compared with $|P|$ we may replace
the prefix from zero by a positive increment. For $-z$ too large
we may replace the suffix to zero. Either way the mass so obtained
is $O_N(r_n^N)$ on \eqref{eq:scales}. Taking the supremum of the
definable positive excess extends the bound uniformly to the
whole germ. Similarly, at a point above $P_v$ on the ray,
\begin{equation}\label{eq:sectionheight}
 D_N(v)-O_N(r^N)\le z\le U_N(v)+O_N(r^N).
\end{equation}
For the upper bound we substitute the path to
$U_N(v)$ followed by an upward jump. The supplementary times
have power upper bounds uniformly since $0\le v$ is at most
the maximal displacement of the finite path. For the lower
bound we use the return from $D_N(v)$. Errors of order
$O_N(r^N)$ in the horizontal matching can be retained as errors
in these comparisons.

We will also compare points from different returns. If two points
have matching horizontal positions up to $O_N(r^k)$ and the
errors on both returns are $O_N(r^k)$, their heights agree up
to $O_N(r^k)$. Otherwise, on a subsequence of
\eqref{eq:scales}, join the lower prefix to the higher suffix
by an upward jump and the allowed error. The same argument
applies to points on one return. Here we require the durations
and masses to have power upper bounds in the common parameter.
The conclusion on the sequence holds for arbitrary choices of
points. For definable quantities it again holds on the whole
germ, also uniformly on definable sets by taking suprema.

Let $m$ be the largest radius of a point on the ray on the joined
path. Then $m\ge r$. For an integer $A>d_1+1$ independent of $N$
we have, for all sufficiently large $N$,
\begin{equation}\label{eq:awayzero}
 |P|\ge m^A\quad\text{everywhere on the path}.
\end{equation}
In \eqref{eq:directgap} we take a family including any subword of
the two tests together, in either direction, with arbitrary cuts
in its first and last pieces. If \eqref{eq:awayzero} fails we
take a point with $|P|<m^A$ and travel from it to a maximal ray
point, reversing the convention if necessary. By
\eqref{eq:pointheight} the starting point in space is $O_N(m^A)$.
The final height is $U_N(m)+O_N(m^N)$, or
$-D_N(m)+O_N(m^N)$ in reverse time, by \eqref{eq:sectionheight}.
Using just the actual flows with the same parameters from zero
changes the endpoint by $O_N(m^A)$, since the discarded increments
and errors total $O_N(r^N)$. This contradicts
\eqref{eq:directgap}. All ray radii, including $p,q,r$, therefore
satisfy \eqref{eq:comppowers} relative to $m$ and to one another.
Upon reparametrization by any of them the two paths still have
errors and positive increments of arbitrarily high order in
their finite parts. In particular every ray height at radius $v$
agrees with $U_N(v)$ to arbitrarily high order.

\section{First variations and overlapping projections}\label{sec:overlap}

Near a closed path as in Appendix~\ref{sec:precision}, a negative
first variation of terminal height would yield a positive
increment larger than the closing error. We use the resulting
first-order estimates twice. They give a lower bound on the
relative steps of the two tests and prevent two different fast
axes from generating overlapping regions in the plane.

\subsection{First variations at the accuracy of the return}
For estimates involving actual return paths, $\high$ on the
sequence \eqref{eq:scales} means that for every $j>0$, for all
sufficiently large fixed $N$, the bound $O_N(r_n^j)$ holds as
$n\to\infty$. We may reparametrize the finite paths before
passing to the sequence, by \eqref{eq:comppowers}.

Consider a family of returns to zero, with positive-power
upper bounds on time and mass at fixed $N$, and errors $\high$.
Suppose a part starts at
\[
 Q_{\rm in}=(0,s,U_N(s)),\qquad s\text{ satisfying \eqref{eq:comppowers}},
\]
reached by Lemma~\ref{lem:marked}, and follows a word of bounded
length from the enlarged family. Its durations $t_i$ tend to
zero. The remaining parameters $\xi_i$ lie in compact sets with
room for two-sided variations. We include all the free coefficients
of Appendix~\ref{sec:precision} among these parameters. Paths may
have fixed added increments and errors. On a finite part,
increments of arbitrarily high order may equivalently be deleted
and the resulting errors retained at the end.

For each point of the word let $p$ be the derivative of the final
height of the return with respect to the state there. On enlarged
pieces we keep the parameters fixed and differentiate their
analytic flow maps, including any state dependence in the chosen
fields. On supplementary paths we keep the measurable control and
all added displacements fixed. For the latter paths the estimates
in \eqref{eq:flow} still hold with countably many increments of
summable variation. Indeed, in the integral equation the cumulative
added displacement is independent of the initial state, so the
first and second variational equations are unchanged. Thus $p$ is
a row covector, $p=dz+o(1)$, pulled back by each piece. For the
$i$-th endpoint map $\Phi_i$ write $p_i$ for the covector just
after it.

\begin{lemma}\label{lem:variation}
Under these conditions on the sequence \eqref{eq:scales},
\begin{equation}\label{eq:variation}
 p_{\rm in}(0,1,U_N'(s))=\high,\qquad
 t_i p_i\,\partial_{t_i}\Phi_i=\high,\qquad
 p_i\,\partial_{\xi_i}\Phi_i=\high .
\end{equation}
At any point of insertion of a new ordinary piece with field $V$
we have $pV\ge-\high$, meaning that the negative part is $\high$.
\end{lemma}

\begin{proof}
Vary $s$ by $v$, using the actual path to the new starting point.
Alternatively, replace $t_i$ by $(1+v)t_i$ or add $v$ to one
free parameter. The coefficients of $v$ in the final height
variation are precisely those in \eqref{eq:variation}. The
remainders are $O_N(v^2/s)$ for the starting point and
$O_N(v^2)$ otherwise. Here $U_N''=O_N(1/s)$ on a comparable
range and the flow derivatives are bounded. The change in
the terminal state is $O_N(|v|)$. For insertion we take $v\ge0$
as the new duration.

If a claimed estimate fails at order $j$, for arbitrarily large
$N$ there is a subsequence on which the relevant absolute value
or negative part is at least $r_n^j$. Fix
\[
 l>A+j+2,\qquad l/\Khor>j+1,
\]
with $A$ from \eqref{eq:comppowers} and $\Khor$ from
Proposition~\ref{prop:half}. Choose $|v|=r_n^l$ with the sign
decreasing height. For large enough fixed $N$ all preexisting
errors are $o(r_n^{j+l})$. We correct the final horizontal
position exactly using Proposition~\ref{prop:half}(1) at scale
$r_n^l$, at height cost $O_N(r_n^{l+l/\Khor})$. The final height
is then at most $-r_n^{j+l}/2$. A positive jump to zero gives
a return forbidden by Lemma~\ref{lem:prohibit}. The additional
duration has a positive-power upper bound, including any new
path to the modified entrance. The argument applies to arbitrary
selections of points or parameters with the stated uniform
bounds, by taking a violating subsequence.
\end{proof}

For an ordinary piece $pV$ is constant along the piece. If its
duration has a lower bound $c_N r^B$ with fixed $B$, then $pV=\high$
throughout. At a definably chosen point $Q(r)$ of this piece,
after deleting negligible increments on the finite part, we obtain
\begin{equation}\label{eq:orth}
 p\,Q'(r)=\high\qquad\text{at }r=r_n .
\end{equation}
Indeed, let $v$ be elapsed time on this last piece. Applying
the transported rows to the chain rule gives
\[
 \begin{split}
 pQ'={}&s'\,p_{\rm in}(0,1,U_N'(s))+v'\,pV\\
       &+\sum_{i\ {\rm earlier}}
        p_i\big(\partial_{t_i}\Phi_i\, t_i'
                      +\partial_{\xi_i}\Phi_i\,\xi_i'\big).
 \end{split}
\]
Here the entrance radius, durations and free parameters of
the finite part are definably chosen. By \eqref{eq:euler},
$|t_i'|\lesssim_N t_i/r$ and
$|\xi_i'|+|s'|+|v'|\lesssim_N1/r$. Now use
\eqref{eq:variation} and $pV=\high$. Reinstating definable
jumps of size $\high$ changes the derivative by $\high$.
This computation never differentiates the covector in $r$.

\subsection{Size of the radial steps}
A one-sided variation suffices to bound the displacement in
each of the tests \eqref{eq:twopaths}.

\begin{lemma}\label{lem:step}
For some fixed $B>0$ each of the two relative steps in
\eqref{eq:twopaths} satisfies $\Delta\ge c_N r^B$ for all
sufficiently large $N$ and all sufficiently small $r$ at that $N$.
\end{lemma}

\begin{proof}
Otherwise on a subsequence of $N$ the order of one $\Delta$
tends to infinity. Then $\Delta=\high$ and $\tau=o(\Delta)$.
Join the path to $Q=(0,r,U_N(r))$ with the path from
$(0,r,D_N(r))$ back to zero, using their height difference as
error. Applying Lemma~\ref{lem:variation} at $Q$ and normalizing
the last component to one gives, on \eqref{eq:scales},
\[
 p_y=-U_N'(r)+\high,\qquad p V_i(Q)\ge-\high
 \quad\text{for all vertex fields}.
\]
Normalize fast $x$-speeds to $\pm1$. By
Lemma~\ref{lem:pairgap} the sum of the pairings for each
opposite pair of signs is at least $c_N r^d$. The sum of
the two minima, one over each sign, therefore has this lower
bound. For at least one sign every fast pairing is at least
$c_N r^d/2$. We can return to the original speeds by
adjusting constants.

The actual test with the small $\Delta$, including its final
positive increments, stays within $\high$ of $Q$. Indeed its
total increments are $O_N(\tau+\Delta r)$ by bounded velocity
and the endpoint height difference. All the pairing inequalities
therefore hold throughout it up to $\high$. Its slow velocities
contribute at most $O_N(r\tau)=o(\Delta r)$ to displacement.
If the total jump norm is at least a sufficiently small fixed
multiple of $\Delta r$, its pairing with $p$ is at least another
positive multiple, since $p=dz+o(1)$. Otherwise the horizontal
displacement requires total fast time at least $c\Delta r$,
and both signs of $x$-velocity must have time at least
$c'\Delta r$, since the net $x$-change is zero. Here time is
counted with the actual convex weights, including any fast terms
of \eqref{eq:profiles}. Hence, writing $\Delta Q$ for the
displacement in original time, in both cases
\[
 p\,\Delta Q\ge c_N'' r^d\Delta r-\high\,\tau .
\]
On the other hand the endpoints are on the same graph $U_N$ or
$D_N$. Their derivatives differ by $\high$ at $r$, and their
second derivatives are $O_N(1/r)$ on the short interval. Thus
$p\,\Delta Q=\high\,\Delta r$. Since $\tau=o(\Delta)$ this is
a contradiction. The lower bound on $\Delta$ follows from the
one-variable leading orders.
\end{proof}

\subsection{A restriction on overlap}
We next use the variations on a whole interval of an ordinary
fast piece. For \eqref{eq:twopaths} the hypotheses on $Q_{\rm in}$
hold also on the second path, by starting at $U_N(r)$ with an
error of size $U_N(r)-D_N(r)$. In this subsection all powers
bounding times from below and all powers in
\eqref{eq:comppowers} are independent of $N$.

\begin{lemma}\label{lem:overlap}
Suppose a fast piece with field $E$ in one of the finite paths
has a definable subinterval of length at least $c_N r^B$. Suppose
at every point of this subinterval the horizontal position is
also attained on a fast piece with field $W$ on a possibly
different such path, up to a uniform error $\high$. The second
piece has at least $c_N r^B$ time before and after the matching
point. Its parameter may depend on the point but must satisfy
\eqref{eq:comppowers} uniformly relative to $r$.
If the axes of $E,W$ differ, these conditions cannot hold for
a sequence of $N$ tending to infinity.
\end{lemma}

\begin{proof}
A common projected interval would give a common normal
covector along one of the two pieces. In three steps we use
it to identify an analytic surface and recover the initial
height from finitely many critical values.

\smallskip
\noindent\textbf{Step 1. A common covector.}
On the sequence \eqref{eq:scales}, the matching heights agree
up to $\high$ by the exchange of prefixes in
Appendix~\ref{sec:precision}. For each point keep the first
suffix and use the second prefix. Varying the time in $W$
before the point as in Lemma~\ref{lem:variation} gives
$pW=\high$ for the covector of the first suffix. Indeed
the translation by the fixed matching error has derivative
the identity, and the shortened $W$ piece still has the
stated time lower bound. Replacing its final point by
the matched point on $E$ changes $W$ by $\high$.
The height estimate and the variation are uniform on
the interval. Indeed if either bound failed, we could use
a sequence of violating points and their matching prefixes.
Both returns have power upper bounds on time and mass, and the
errors are $\high$ in the same parameter by
\eqref{eq:comppowers}. We also have $pE=\high$.
We can work on the actual $E$-flow without increments, since
any changes of size $\high$ may be kept as matching errors.

In a flow box of $E$ centered at zero write $E=\partial_X$,
$W=(a,f,g)$, with transverse coordinates $Y,Z$ satisfying
$dZ(0)=dz$. Since the axes differ, at least one transverse
component of $W$ on $Y=Z=0$ is not identically zero. By adding
a multiple of $Z$ to $Y$, we can ensure
$\partial_X^d f(0,0,0)\ne0$ for some finite $d\ge0$. Use one
fixed choice for each pair. The components of $p$ in this box
are constant on the $E$-piece. Normalizing its last component
to one, write $p=(\high,-\mu,1)$ with $\mu=o(1)$. On an
$X$-interval $[\alpha,\beta]$ of length at least $c_N r^B$
we have
\begin{equation}\label{eq:ann}
 \sup_{\alpha\le X\le\beta}|g(X,Y,Z)-\mu f(X,Y,Z)|=\high .
\end{equation}

\smallskip
\noindent\textbf{Step 2. Identification of an analytic surface.}
The left side of \eqref{eq:ann} is a continuous definable
function of $(Y,Z,\mu,\alpha,\beta)$ on a small compact box
with $\alpha\le\beta$. When it vanishes, analyticity implies
\[
 (\beta-\alpha)\,\partial_X^d(g-\mu f)(0,Y,Z)=0.
\]
This is also true on the diagonal $\alpha=\beta$.
By \eqref{eq:loj} and the length lower bound we obtain, with
a fixed analytic function $k$,
\begin{equation}\label{eq:identify}
 \mu=k(Y,Z)+\high,\qquad
 k(Y,Z)=\frac{\partial_X^d g(0,Y,Z)}{\partial_X^d f(0,Y,Z)} .
\end{equation}
In particular $k(0,0)=0$. Choose a definable point inside this
interval, for instance its midpoint. By \eqref{eq:orth} and
\eqref{eq:identify} we have on $r=r_n$
\[
 Z'(r)-k(Y(r),Z(r))Y'(r)=\high .
\]
The expression on the left, unlike the actual suffix covector,
is a definable one-variable function at each $N$. It follows
that this estimate holds on the full germ. Let $G$ be the
analytic solution of $G'(Y)=k(Y,G(Y))$, $G(0)=0$.
Gronwall's inequality gives $Z-G(Y)=\high$, using integrability
of $|Y'|$ and $Y,Z\to0$. On the sequence the normalized $p$
thus differs from $d(Z-G(Y))$ by $\high$.

\smallskip
\noindent\textbf{Step 3. Critical values at the entrance.}
Pass to a subsequence fixing the finite word up to the chosen
point, cutting the last ordinary piece there. Let $\Phi_{t,\xi}$
be its flow, with durations $t$ and all other free parameters
$\xi$. We discard the negligible jumps. For entrance radius $s$,
the equation
\begin{equation}\label{eq:chi}
 (Z-G(Y))\big(\Phi_{t,\xi}(0,s,z)\big)=0
\end{equation}
has a unique analytic solution $z=\chi(s,t,\xi)$ near zero
durations and $s=z=0$. The derivative on the left with respect
to $z$ is one there, and compact parameter boxes suffice.
On \eqref{eq:scales} we obtain
\begin{equation}\label{eq:critical}
 U_N(s)-\chi(s,t,\xi)=\high,\qquad
 t_i\chi_{t_i}=\high,\qquad \chi_{\xi_j}=\high .
\end{equation}
The first estimate uses the value on the surface up to $\high$.
For the others, differentiate \eqref{eq:chi}, transporting the
normal back along the word. By Step 2 it is the suffix covector
up to a bounded positive normalization and errors $\high$.
The change of the entrance height likewise changes the
derivatives only by $\high$. Thus \eqref{eq:variation} applies,
using $pE=\high$ for the shortened last piece.

Let $\mathcal K$ in the compact parameter domain be given by
$t_i\chi_{t_i}=0$ for every $i$ and $\chi_{\xi_j}=0$ for every
$j$. By \eqref{eq:loj}, applied to distance from this set,
$(s,t,\xi)$ is within $\high$ of some $(s',t',\xi')\in\mathcal K$.
For each fixed $s'$ there are only uniformly finitely many values
of $\chi$ on this fiber of $\mathcal K$. Indeed partition by
which $t'_i$ vanish and use a cell decomposition over $s'$.
The derivative of $\chi$ on each fiber cell is zero, and these
cells are connected. The possible values for small positive $s'$
therefore lie on a fixed finite list of Puiseux germs $L_i(s')$.
By \eqref{eq:comppowers} we have $s'>0$, and replacing $s'$ by
$s$ in any such value costs only $\high$, by the power bounds on
the derivatives.

It follows that $U_N(s)$ is within $\high$ of this finite list
on the sequence. Every member differs at a fixed finite order
from $H$, and hence from $U_N$ for all sufficiently large $N$.
This contradicts \eqref{eq:comppowers}. Only finitely many words
and parameter boxes were involved, as required for a bound
independent of $N$.
\end{proof}

\section{From crossings to near returns of winding number one}\label{sec:winding}

We apply Lemma~\ref{lem:overlap} to the two paths
\eqref{eq:twopaths}. A path leaving the ray and returning very
close to its starting point can contain pieces almost parallel
to the ray. We first bound the change of radius accounted for
by those pieces.

\subsection{Successive visits to the ray}
Cut the two continuous projections at their visits to $x=0,y>0$.
There is a uniform finite bound on the number of connected
components of the visits by cell decomposition, since the pieces
belong to the fixed finite families, including straight segments
for jumps. Retain intervals on the ray separately. Each remaining
arc has its interior off the ray. Write $a,b$ for the starting
and ending radii of an arc and put $h=\max|x|$ on it.
Let $T_f$ be the total time of the ordinary fast pieces, and
$T_s$ the sum of slow times and all parameters $l$ of
\eqref{eq:profiles}, counted proportionally on subintervals.
By \eqref{eq:mixedbounds}, \eqref{eq:pointheight} and the
fixed bound on the number of pieces,
\begin{equation}\label{eq:striparc}
 T_f\le C h,\qquad
 \max |P|\le C(a+h)+\high,\qquad
 |b-a|\le C(h+a T_s)+\high .
\end{equation}
Indeed, each ordinary fast piece has monotone $x$ with
$|\dot x|$ bounded below. All other pieces apart from jumps
contribute at most $C T_s(\max|P|+\high)$ to the displacement,
which gives the bounds by absorption. We may exchange $a,b$.
For an interval on the ray the same estimates hold with $h=0$.

We pass to subsequences in $N$ as necessary. At each fixed $N$
the discrete choices are constant for all sufficiently small
$r$. The bound on the number of arcs is independent of $N$,
so we may fix their number and their types. Call an arc narrow
if $h=o(a)$ and wide otherwise. A wide arc has $h\gtrsim_N a$
and $h\gtrsim_N b$. Here and below, for a finite array of
positive definable germs indexed by $N$, we can pass to a
subsequence on which each has a fixed power lower bound or
is $\high$, by considering its leading orders.

\begin{lemma}\label{lem:windtypes}
After passage to a subsequence the following statements hold.
\begin{enumerate}
\item On narrow arcs $|b-a|\le C_N a T_s+\high$.
\item All wide arcs of both paths depart on the same side of the
ray and arrive on the other side.
\end{enumerate}
\end{lemma}

\begin{proof}
\noindent\textbf{(1)} By \eqref{eq:striparc} we need only consider
$aT_s=o(h)$ and $h$ with a fixed power lower bound. Reparametrize
by $a$, which is possible by \eqref{eq:awayzero} and the
one-variable expansions. On this narrow arc all $y=a+o(a)$.
The slow and extra pieces and all jumps move $x$ by $o(h)$
in total. Divide $x$ by $h$. The finitely many endpoints have
limits, and the limiting fast intervals go from zero to $1$ or
$-1$ and back to zero. Two of opposite directions therefore
cover a common closed interval of positive length in their
interiors.

On a smaller such interval the two pieces can be matched at
every $x$ by varying the radius parameter of the second piece.
In fact for $a'\in[(1-\delta)a,(1+\delta)a]$ the ratio
$h(a')/h(a)$ stays as close to one as desired for a small fixed
$\delta>0$ depending on $N$, by the leading power. Thus the
second piece still covers the interval in the original scale,
with time margins at least $c_N h$. Its ordinate at a fixed $x$
is continuous in $a'$ and equals $a'+o(a')$ uniformly. It
attains the required $a+o(a)$ by the intermediate value theorem.
The two fields have different axes since their $x$-speeds have
opposite signs and \eqref{eq:noaxis} holds. The matching violates
Lemma~\ref{lem:overlap}. This proves the estimate for narrow arcs.

\smallskip
\noindent\textbf{(2)} Suppose a departure and an arrival of wide
arcs occur on the same side, possibly on a single arc. From the
departure go up to the first $|x|=\delta_N a$ for a small fixed
$\delta_N>0$. By the proof of \eqref{eq:striparc} on this part
we have $|y-a|\le a/10$ after reducing $\delta_N$ and then $a$.
Thus $x$ has fixed sign in its interior. The pieces other than
ordinary fast pieces move by $o(a)$ in total. Divide $|x|$ by
$a$ and take the first piece with positive limiting end value.
It is an ordinary fast piece directed away from the ray, with
starting value tending to zero. All preceding fast times in
this part total $o(a)$. The same argument backwards at the
arrival with radius $b$ gives a fast piece with the opposite
$x$-velocity in original time.

Use $a$ and $b$ as separate parameters. Both cover entire small
intervals by \eqref{eq:awayzero}. For $a/2\le b\le2a$ the two
fast pieces cover the same range
$\gamma_N a\le |x|\le 2\gamma_N a$ on that side for a sufficiently
small fixed $\gamma_N>0$, with time margins at least $c_N a$.
There the ordinates are
\[
 a+O(\gamma_N a)+o(a),\qquad b+O(\gamma_N a)+o(a).
\]
The bounds follow from the preceding $o(a)$ displacements and
transversality of the fast pieces. Taking $\gamma_N$ small,
variation of $b$ matches the ordinates throughout the interval,
again contradicting Lemma~\ref{lem:overlap}. Thus no side can
serve for both a departure and an arrival. This proves (2).
\end{proof}

\subsection{A loop with a prescribed crossing}
A wide arc connects the two copies of the ray in the slit plane,
so its total continuous angle change is $2\pi$ or $-2\pi$,
with a common sign. We use one such arc from each path.

\begin{proof}[Proof of Proposition~\ref{prop:nearloop}]
On the first path at least one wide arc strictly increases the
radius. Indeed, if every wide arc had nonincreasing radius then
Lemma~\ref{lem:windtypes}(1) and \eqref{eq:striparc} on intervals
of visits would give $r\le p(1+C_N\tau)+\high$. This contradicts
$\tau=o(\Delta)$ and Lemma~\ref{lem:step}. The second path
likewise has a wide arc with strictly decreasing radius.

Reparametrize both selected arcs by their larger radius $v$.
Their endpoints on the ray have radii
\[
 a(v)<v\quad\text{to }v,\qquad
 v\quad\text{to }b(v)<v .
\]
All the estimates on the two arcs persist by
\eqref{eq:awayzero}. At $v$ their heights agree with $U_N(v)$
up to $\high$. In the closed strip of polar coordinates cut
at the ray, the two paths connect opposite sides in the same
direction with reversed orders at the sides. Hence they have
an interior intersection. For instance, disjoint compact
paths could be approximated by disjoint polygonal paths with
the same boundary order and interiors off the boundary.
Deleting loops from the first polygonal path then contradicts
the Jordan curve theorem in a rectangle containing the paths.
The intersection can be selected definably in the plane since
the interiors avoid the ray. The two heights there agree up to
$\high$ by the exchange of prefixes in
Appendix~\ref{sec:precision}.

From $v$ we follow the second arc up to the intersection and
the first from the intersection back to $v$. The horizontal
winding number has absolute value one since the two copies of
the intersection have the same angle in the strip. All jumps
and matching errors in this finite path are $\high$. Deleting
them, starting at $(0,v,U_N(v))$ and using the same flows and
parameters changes all points by $\high$, by \eqref{eq:flow}.
The actual projection closed by a short straight segment has
the same winding number, since its distance from zero before
the change has a fixed power lower bound by
\eqref{eq:awayzero}. The closing segment is in $y>0$, so the
actual path meets the required opposite half of the section.

For any extra piece the state norm stays comparable to its
original initial norm by \eqref{eq:mixedbounds}, even if we cut
or reverse the profile. The changes just made are negligible
relative to that norm by \eqref{eq:awayzero}. This gives
\eqref{eq:slowcenter}. The length bound counts only the original
finite tests and a bounded number of cuts.
\end{proof}

\section{Variations of an exact loop}\label{app:loopdiff}
We prove the arcwise estimates needed in
Section~\ref{sec:loops}. The two parameters vary one half
of the loop and one ordinary fast duration.

\subsection{Derivatives on a selected arc}
The intersection with the opposite half of the section gives
a nonzero derivative even if the radius there tends to zero
much faster than $r$.

\begin{proof}[Proof of Lemma~\ref{lem:twopar}]
We estimate the variation along an arbitrary Puiseux arc
$z=F(r)$ in $\mathcal B$. Split the selected word at a definably
chosen visit to $x=0,y\le0$. Write $A_r,B_r$ for the two
flows so that
\begin{equation}\label{eq:split}
 \begin{split}
 Q(r)&=(0,r,F(r)),\qquad Q_*(r)=(0,-s(r),w(r)),\\
 A_r(Q(r))&=Q_*(r),\qquad B_r(Q_*(r))=Q(r).
 \end{split}
\end{equation}
We have $s\ge0$ and $s,w\to0$. Along this arc all discrete
choices stabilize and all parameters are Puiseux germs, with
identically zero durations omitted.

Vary just the parameters of $A_r$ by replacing them with those
of $A_{r+u}$, keeping the starting state fixed. The derivative
of the intermediate state at $u=0$ is
$Q_*'-D A_r(Q)Q'$, by \eqref{eq:split}. After $B_r$ the
endpoint derivative is
\begin{equation}\label{eq:largevariation}
 (0,-1-s',w'-F')+O\big(\tau(1+|s'|+|w'|)\big).
\end{equation}
Since $s'\ge0$ eventually by \eqref{eq:euler}, $b=1+s'\ge1$.
By \eqref{eq:loopfirst} and $F'=o(1)$, $w'=O(b)$. Thus with
parameter $l=bu$, holding $b$ at its central value, the
horizontal derivative is $(o(1),-1+o(1))$. As second parameter
$v$ use an additive change in the duration of a positive-time
ordinary fast piece. Its horizontal derivative is bounded and
its $x$ component is bounded away from zero. The two horizontal
columns have a bounded inverse.

We next bound second derivatives at the center. For the durations
$t_i$ and bounded free parameters $\xi_i$ of $A_r$,
\[
 \sum |t_i'|=O(\tau/r),\qquad |\xi_i'|=O(1/r),\qquad
 \|\partial_r D A_r\|=O(\tau/r).
\]
Here $\partial_r$ differentiates the parameters at fixed state.
Each derivative of the flow or its state derivative with respect
to $\xi_i$ is $O(t_i)$. Moreover $Q''=O(1/r)$ and
$Q_*''=O(b/r)$ by \eqref{eq:euler} and the bound on $w'$.
Differentiating the first flow identity of \eqref{eq:split}
twice gives
\begin{equation}\label{eq:loopsecond}
 \partial_r^2 A_r(Q)=Q_*''-D A_r(Q)Q''
 -D^2 A_r(Q)[Q',Q']-2(\partial_r D A_r)(Q) Q' .
\end{equation}
The right side is $O(b/r)$. Applying $B_r$ contributes at
most $O(b^2)$ more. Division by $b^2$ gives a bound $O(1/r)$
for the second derivative in $l$. Mixed derivatives with $v$
or the initial coordinates are $O(1/r)$ by the first derivative
bounds on $t_i,\xi_i$ and bounded derivatives of the finite
flows. The other second derivatives are bounded.
Consequently, on this arc the endpoint as a function of
$(l,v,r',z')$, where $(0,r',z')$ is the independent initial
state, has bounded first derivatives, second derivatives
$O(1/r)$, and uniformly invertible horizontal derivative in
$(l,v)$ at the center. Constants so far can depend on the arc.
\end{proof}

\subsection{Uniform estimates on a band}\label{sub:uniform-loop}
We justify the choice used in \eqref{eq:looptaylor} for the
variations defined in Section~\ref{sec:loops}. At a fixed center
consider changes of the positive durations and free parameters
by two variables with invertible horizontal derivative. For the
variation we can use polynomials of degree at most two, since
they can realize the same first and second derivatives at the
center. 
For all sufficiently small $r$ throughout $\mathcal B$, we can
choose variations for which $\|D^2G(r,z,0)\|\le C/r$. Indeed,
take the infimum of $r\|D^2G\|$ over the described variations,
with value $+\infty$ for the empty set. This function is
definable by implicit differentiation, using finitely many
real derivatives of each parameter. A failure of boundedness
as $r\to0$ would give a definable arc of failure. Lemma~\ref{lem:twopar}
on that arc and the second derivative formula
for an implicit function give a bound, a contradiction.
Increasing the bound slightly permits a definable choice.

For each such selection the second derivative bound at the
center gives \eqref{eq:looptaylor} on a positive radius with
$k(r,z)=G_h(r,z,0)$ and $C'>C$. For this choice one can require the implicit solution to be
unique in a small parameter ball, all positive durations to
remain positive and the duration sum to be at most the central
sum plus $r$. These conditions and \eqref{eq:looptaylor} use
only definable quantification. Existence follows from the
central bound, continuity of the derivatives and the implicit
function theorem.

After reducing the band, the selected radius is continuous
and positive there, by cell decomposition and separation of
each boundary from $H$ as in Lemma~\ref{lem:band}. On a still narrower closed band the chosen radii
are at least $r^K$ for some fixed $K$, by taking the positive
definable fiber minimum.

\part{Proofs of the two-field comparisons}\label{part:sources}
\section{A finite choice of paths from the origin}\label{sec:sources}

We construct the source curves used in
Appendices~\ref{sec:fastpair} and~\ref{sec:fastslow}.
The list of curves must be fixed before we know the arc
with which they will be compared. We use the scalar
equation of Lemma~\ref{lem:singular} to choose their
positions and then solve the actual height equation.
Here $t$ is a coordinate along a curve and need not be
physical time.

\subsection{Choosing a position by critical values}
Consider a height equation $dz=k(t,a,z)\dd t$, where $a$ is
a second coordinate. For fixed $t,z$ we move $a$ in a direction
in which $k$ does not increase. The endpoint of this movement
can depend on the height. We need a finite list of positions
depending only on $t$.

\begin{lemma}\label{lem:position}
Let $l,u$ be bounded Puiseux germs with $0\le l(t)<u(t)$.
Let $k(t,a,z)$ be definable and analytic for $t>0$ on
\[
 l(t)\le a\le u(t),\qquad |z|\le C t
\]
with local analytic extension across the boundaries at positive
$t$. Assume $|k|\le K<C$ and $|k_z|\le\delta/t$ with
$0\le\delta<1/10$. There are finitely many Puiseux functions
$B(t)\in[l(t),u(t)]$ with the following property. For every
Puiseux arc $(t,A(t),H(t))$ in this region with
\begin{equation}\label{eq:above}
 H'(t)> k(t,A(t),H(t)),
\end{equation}
one of the functions $B$ satisfies, for all sufficiently small $t$,
\begin{equation}\label{eq:between}
 k(t,a,H(t))<H'(t)\qquad
   \text{for all $a$ between $A(t)$ and $B(t)$}.
\end{equation}
For this $B$ there is a Puiseux germ $H_c$ satisfying
\[
 H_c<H,\qquad H_c'=k(t,B(t),z_c(t)),\qquad H_c\le z_c\le H .
\]
At each $t$
the interval from $A$ to $B$ is covered by an initial interval
from $A$ along which $k(t,\cdot,H)$ is nonincreasing, followed
by positions critical for some height between $H_c$ and $H$.
Either interval may degenerate.
\end{lemma}

\begin{proof}
At fixed $t$ and height $H(t)$ choose a direction from $A(t)$
on which $k$ does not increase and go to the first stationary
point or endpoint. A stationary position or endpoint may be
retained. For a constant function take an endpoint. Use cell
decomposition in the order $t,z,a$ for $k_a=0$. At each fixed
$(t,z)$ there are finitely many roots unless the entire interval
is critical, by analyticity. Thus the choices can be listed on
open height bands by differentiable definable graphs
$a=\chi(t,z)$ and by the two endpoints. On a boundary graph
$z=\gamma(t)$ the nonconstant case yields finitely many
positions depending only on $t$, which we add separately.
After restricting to small $t>0$ we can keep a single choice
index along the given arc.

On an open height band set $k_c(t,z)=k(t,\chi(t,z),z)$.
Its height derivative is just $k_z$ at the critical position.
Extend $\chi$ to the closed height interval by its one-sided
limits at fixed $t$, which exist by definability and boundedness.
Outside it clip the height to that interval in both $\chi$ and
$k_c$. Call the extensions $\bar\chi,\bar k$. For endpoints
and for positions depending only on $t$ use the fixed position
for all heights and the actual value there, without clipping.
In each case $\bar\chi$ is continuous in height at fixed $t$,
and $\bar k$ has height Lipschitz constant at most $\delta/t$.
By Lemma~\ref{lem:singular} solve
$H_c'=\bar k(t,H_c)$ from zero. Our finite list consists of
$B(t)=\bar\chi(t,H_c(t))$.

For the chosen index let $d(t)=H'-\bar k(t,H)>0$.
The difference satisfies
\begin{equation}\label{eq:critdiff}
 0<H-H_c\le\int_0^t(t/u)^\delta d(u)\dd u
              \le 2 t d(t)
\end{equation}
for small $t$. The first bound follows by an integrating factor,
using $H-H_c=O(t)$ at zero. The second follows from the leading
term of the bounded positive Puiseux germ $d$. The clipped
height used at $H_c$ is between $H_c$ and $H$, since $H$ is
in the chosen band. Every position between $\bar\chi(t,H)$
and $B(t)$ is taken by $\bar\chi$ at an intermediate height.
For a moving graph it is critical there or at the corresponding
clipped height. At any such position the two Lipschitz estimates
for $k$ and $\bar k$ give
\[
 k(t,a,H)\le\bar k(t,H)+2\delta(H-H_c)/t<H'.
\]
The interval from $A$ to $\bar\chi(t,H)$ already has
\eqref{eq:between} by its choice. This proves the lemma.
\end{proof}

\subsection{Motion in two nondecreasing coordinates}
Suppose that two fields increase $a$ and $t$ separately and the
height obeys $dz=k(t,a,z)\dd t$. Take $l=0,\ u=2t$ in
Lemma~\ref{lem:position}. All the selected positions $B$ are
nonnegative, hence eventually nondecreasing, with bounded
derivatives since $B=O(t)$. Along each of them solve the
\emph{actual} equation
\begin{equation}\label{eq:actual}
 z_B'=k(t,B(t),z_B),\qquad z_B(0)=0 .
\end{equation}
By Lemma~\ref{lem:singular} the solution is a Puiseux germ.
The auxiliary $H_c$ served only to choose $B$.

For any $A,H$ in the lemma and $t=T$ sufficiently small,
we can reach $(T,A(T))$ with height strictly below $H(T)$
by following one such graph and at most one coordinate segment.
If $B(T)\le A(T)$ follow it to $T$ and increase $a$.
If $B(T)>A(T)$ leave the graph where $B(t_*)=A(T)$ and
increase $t$ at fixed $a$. On this last part
$A(t)\le A(T)\le B(t)$. When $A\equiv0$ we can use the axis
directly. The strict height comparison follows throughout from
\eqref{eq:between} and the integrating factor bound in
\eqref{eq:critdiff}. The height stays in the strip by
$|k|\le K<C$.

This construction gives sources in the sense of
Definition~\ref{def:tests} whenever the two coordinate velocities
are positive and their reciprocals are bounded by $C't^{-p}$
for some $0\le p<1$ in this region. In fact the required time
along a graph is at most
$C'\int_0^T(1+B'(t))t^{-p}\dd t=O(T^{1-p})$.
We use the two nonnegative time densities to realize the motion
by a convex combination. A last coordinate segment uses time
$O(T^{1-p})$ as well. The source sets can be formed by taking
points on the finitely many closed graph arcs, followed by
ordinary flows of small nonnegative durations. The bound $h$
of Definition~\ref{def:tests} can be a constant times a fixed
positive rational power of the graph parameter plus the sum
of appended durations. The resulting sets are compact and
definable. In particular every fixed small bound on $h$ retains
the needed comparisons for all sufficiently small $T$, with
the threshold allowed to depend on the tested arc.

\section{Sources for two fast fields}\label{sec:fastpair}

We apply the construction of Appendix~\ref{sec:sources}
to the fast fields of Section~\ref{sub:fast-pairs}, using the
coordinates specified there.

\subsection{Independent initial directions}
In this case the first integrals $a,t$ already provide
separate monotone coordinates.

\begin{proof}[Proof of Proposition~\ref{prop:independent}]
Use $t$ as parameter if $a\le t$, interchanging the fields
and coordinates if $a>t$. Write $a=A(t)$ and $Z=H(t)$.
The tangent minus $A'E/(Ea)+W/(Wt)$ equals
$(H'-k)\partial_Z$. Pairing with $n$ gives
\[
 (H'-k)n\partial_Z=-A'\frac{nE}{Ea}-\frac{nW}{Wt}>0 .
\]
Since $0\le A\le t$ and $k$ is analytic near zero,
Lemma~\ref{lem:position} applies with $l=0$, $u=2t$,
$C$ sufficiently large and bounded $k_Z$. Both coordinate
speeds are bounded below. The motion along \eqref{eq:actual}
and the final coordinate segment therefore give the assertion.
At fixed $a,t$ the two height choices have positive derivative
with respect to each other near zero.
\end{proof}

\subsection{Parallel initial directions}
In \eqref{eq:parallel} the two inverse speeds can diverge.
We track the loss on recovering the first coordinate.

Integrating back to the section gives
\begin{equation}\label{eq:bc}
 \begin{split}
 b&=-t+c x^s/s+O(x^{s+1}+x(|t|+|z|)),\\
 Z&= z-e x^s/s+O(x^{s+1}+x(|t|+|z|)).
 \end{split}
\end{equation}
The remainders are analytic sums of multiples of $x^{s+1},xt,xz$.
Indeed the transverse deviations on the orbit from $(x,0,0)$
are $O(x^s)$ by the integral equation. The general expansion
then follows by analyticity and the section values.

\begin{proof}[Proof of Proposition~\ref{prop:parallel}]
First $b+t\sim c x^s/s$ by \eqref{eq:bc} and the height bound,
so $f>0$ and $Eb>0$. Use $b,t$ as horizontal coordinates.
We establish the estimates needed in both orders of these
coordinates, compare heights there, and finally recover $x$.

\smallskip
\noindent\textbf{Step 1. The two coordinate systems.}
Let $R=b+t$, $b,t\ge0$ and $|z|\le C_1 R$ for any fixed
large $C_1$. In the first equation of \eqref{eq:bc} write
$x=R^{1/s}u$. After division by $R$ it becomes
$1=c u^s/s+O(R^{1/s})$, analytically in
$R^{1/s},t/R,z/R,u$ near the compact sets in question. The
positive branch near $u=(s/c)^{1/s}$ is unique and analytic in
the scaled variables by the implicit function theorem.
On this branch
\begin{equation}\label{eq:bcest}
 f,\ Eb\asymp R^{d/s},\qquad
 x_z=O(x^{1-d}),\qquad Z_z\big|_{b,t}=1+O(x).
\end{equation}
The derivatives are at fixed $b,t$, using
$\partial_z b|_{x,t}=O(x)$ and $\partial_x Z=O(x^d)$ at fixed
$t,z$. We may use either height, since
$Z/R=z/R-e/c+O(R^{1/s})$ also has an analytic inverse in
scaled variables.

For $b\le t$ use $t$ as parameter on $0\le b\le 2t$ with
height $z$. For $t<b$ use $b$ as parameter on $0\le t\le2b$
with height $Z$. The height equations, respectively, are
\[
 dz=K\dd t,\qquad K=g/f,\qquad
 dZ=\widehat K\dd b,\qquad \widehat K=EZ/Eb .
\]
The coefficients equal $e/c$ and $-e/c$, respectively, up to
$R^{1/s}$ times functions analytic in the scaled variables.
In particular their height derivatives are $O(R^{-d/s})$.
These estimates are uniform in any fixed height strip as above,
with thresholds depending on the strip. In Lemma~\ref{lem:position}
we can therefore choose $C,K$ to accommodate both equations
and the tested heights.

\smallskip
\noindent\textbf{Step 2. The source comparison.}
Both $t$ and $b$ increase along the arc by their Puiseux leading
terms. The differential inequality in the second choice is
$dZ/db>\widehat K$. Indeed in coordinates $(b,t,z)$ we have
$Z_t+Z_z K=0$ and $Z_b=\widehat K$, and $Z_z>0$.
In the first choice the required inequality is the hypothesis.
By \eqref{eq:bcest} the two speeds satisfy the final bound in
Appendix~\ref{sec:sources} with exponent $d/s<1$. Hence we have
finitely many source graphs and final segments. At $(b,t)$
there is a source with height $z_0=H(t)-D$ for some $D>0$,
using $Z_z>0$ when converting from $Z$. Both heights are
$O(R)$.

\smallskip
\noindent\textbf{Step 3. Returning to the original projection.}
If the actual first coordinate of this source is $x_0$, then
\[
 |x_0-x|\le C x^{1-d}D=O(x^2)
\]
by \eqref{eq:bcest}. For $x_0\le x$ append an $E$ segment.
For $x_0>x$ truncate the source at $x$. In the normalized
variables the first velocity is one on both fields and on all
convex combinations used. Along a source starting at zero,
$|y|+|z|=O(x^{d+1})$ by
$|f|+|g|\le C(x^d+|y|+|z|)$ and Gronwall's inequality.
The discarded transverse displacement is at most
$C x^d|x_0-x|=O(xD)$ in each component. This proves
\eqref{eq:fasttrial}. Every truncation is a point of one of
the source graphs or a point on an appended flow. Including
these points and up to two appended flows from the outset
still gives compact definable sources with the required time
bounds.
\end{proof}

\section{A slow field with relatively large transverse velocity}\label{sec:fastslow}

A field which vanishes at zero can still move a transverse
coordinate by more than its initial size in a time tending to
zero. This occurs near a fast axis. We need to control the time
spent following the graph chosen in Lemma~\ref{lem:position}.

We use the fields \eqref{eq:fs} and the target
\eqref{eq:fstarget} of Proposition~\ref{prop:fs}.

\subsection{Selection and the smallest permissible scale}
Apply \eqref{eq:calibrate} to $W$ with $t=y$ and $h_J=d$,
since $f_d(0,0)=c>0$ in \eqref{eq:fs}. The new
$g(x,t,0)$ has no $x^d$ term, so $e=0$. Subtracting
$\zeta(t)$ from the target height subtracts $\zeta'(t)$
from both sides of the strict slope inequality
\eqref{eq:fstarget}. We can enlarge $C_0$ since $\zeta=O(t)$.
On the region
\begin{equation}\label{eq:fsregion}
 D_0 t^{1/d}\le x\le x_0,\qquad |z|\le C_1 t
\end{equation}
we have, writing $k(t,x,z)=g(x,t,z)/f(x,t,z)$,
\begin{equation}\label{eq:fsbounds}
 f\asymp x^d,\qquad |a|\le C x,\qquad |k|\le1,\qquad
 |k_z|\le C/x^d\le\delta/t
\end{equation}
for fixed $\delta\in(0,1/10)$. Indeed $g=O(x^{d+1}+t+|z|)$,
$f=c x^d+O(x^{d+1}+t+|z|)$. First take $C_1>C_0+10$, then
$x_0$ small and $D_0$ large. Every target in
\eqref{eq:fstarget} is eventually in this region.

Apply Lemma~\ref{lem:position} in \eqref{eq:fsregion} to get
$B,H_c$ satisfying \eqref{eq:between}. If $B\asymp t^{1/d}$
then $1/f$ along this graph is of order $1/t$, which does
not give an admissible starting path. We prove that a source
of just three pieces suffices in this case.

\begin{lemma}\label{lem:fslowend}
If the chosen $B$ satisfies $B\asymp t^{1/d}$, a word $E,W,E$
of arbitrarily small prescribed total time bound gives
\eqref{eq:fsgoal} for all sufficiently small $t$.
\end{lemma}

\begin{proof}
We first compute the height of a three-piece trial, then use
the critical positions between $A$ and $B$.

\smallskip
\noindent\textbf{Step 1. A trial at a fixed multiple of $t^{1/d}$.}
For target parameter $T$ take $E$ up to $x=L T^{1/d}$, then
$W$ up to $y=T$ and $E$ up to $x=A(T)$, with $L$ a fixed
large number. If $g(x,t,0)$ vanishes identically then the height
of this trial is zero. Indeed $f\asymp L^d T$ on the middle
piece and $|a|\lesssim x$, so $x/(L T^{1/d})=1+O(L^{-d})$
by integration, and the middle time is $O(L^{-d})$.
The alternative $H\le0$ is impossible, since
$|k(t,A,H)|\le C |H|/A^d$ and for a negative Puiseux germ
$H'\sim(\ord H) H/t$. The case $H\equiv0$ itself violates
\eqref{eq:fstarget}.

Otherwise, assign weights $1,d$ to $x,t$. Among the terms of
lowest weight $m$ of $g(x,t,0)$ take the one $c_* x^i t^j$
of largest $x$-degree. Write $\gamma=m/d\ge1$ and recall
$i\ne d$. The trial has final height
\begin{equation}\label{eq:trialL}
 Z_L(T)=T^\gamma L^{i-d}
 \left(\frac{c_*}{c(j+1)}+O(L^{-1})+o_L(1)\right)
\end{equation}
as $T\to0$ for each large fixed $L$. To verify this, put
$x=T^{1/d}X,\ y=T u,\ z=T^\gamma v$. On the middle piece
\[
 \frac{dX}{du}=\frac{a/T^{1/d}}{f/T},\qquad
 \frac{dv}{du}=\frac{g/T^\gamma}{f/T},\qquad
 X(0)=L,\quad v(0)=0 .
\]
On $L/2\le X\le2L,\ 0\le u\le1$ and bounded $v$ at fixed $L$,
\begin{align*}
 a/T^{1/d}&=O(L+1+T^{\gamma-1/d}|v|),\\
 f/T&=c X^d+O(1+T^{\gamma-1}|v|)+o_L(1),\\
 g/T^\gamma&=c_* X^i u^j+O(L^{i-1})+O(|v|)+o_L(1).
\end{align*}
When $i=0$ the term from lower $x$-degrees at weight $m$ is
absent. On a tentative range $|v|\le C' L^{i-d}$, the denominator
is comparable to $L^d$ for $C'$ fixed large, then $L$ large
and $T$ sufficiently small. If $\gamma=1$ we have $i=0$,
and otherwise $T^{\gamma-1}$ tends to zero. Integration gives
$|X-L|\le C L^{1-d}$ and
$|v|\le C' L^{i-d}/2$, for $C'$ chosen large enough, since
the term in $|v|$ in the last line is divided by order $L^d$.
Continuation to $u=1$ and integration of the leading term now
give \eqref{eq:trialL}. The middle duration is $O(L^{-d})$
and the last piece is feasible by $T=o(A(T)^d)$.
All endpoints belong to the source consisting of three ordinary
flows with free small times. At fixed $L$ the stopping time is
definable by strict increase of $y$ and the analytic flow.

\smallskip
\noindent\textbf{Step 2. An intermediate position.}
Fix $L$ sufficiently large also for the time bound. If the
trial does not already give the conclusion, we have
$H\le Z_L$ as germs. Then
\begin{equation}\label{eq:Hlarge}
 |H|+|H_c|=O_L(t^\gamma).
\end{equation}
Indeed $H_c<H\le Z_L$, and at $B\asymp t^{1/d}$,
$g(B,t,0)=O(t^\gamma)$. By
Lemma~\ref{lem:position} and \eqref{eq:fsbounds} we have
\[
 |H_c'|\le C_L t^{\gamma-1}+
             (\delta/t)(|H_c|+C_L t^\gamma).
\]
If $|H_c|\gg t^\gamma$, this contradicts the leading term
of its derivative since $\ord H_c\ge1$.

For sufficiently small rational $\alpha>0$,
$x_*=t^{1/d-\alpha}$ lies strictly between $B$ and $A$.
In particular $k(t,x_*,H)<H'$ by \eqref{eq:between}. Moreover
\begin{equation}\label{eq:derbetween}
 k_x(t,x_*,z)<0\quad\text{for all }H_c\le z\le H
\end{equation}
is impossible. Indeed, on the initial interval of
Lemma~\ref{lem:position} we are moving to the left with
nonincreasing values if that interval contains $x_*$. Hence
$k_x(t,x_*,H)\ge0$. Otherwise $x_*$ is a critical position
at an intermediate height.

If $i>0$, uniformly for $H_c\le z\le H$ we have
\begin{equation}\label{eq:fsmon}
 k(t,x_*,z)\sim (c_*/c)x_*^{i-d}t^j,\qquad
 x_* k_x(t,x_*,z)\sim (i-d)(c_*/c)x_*^{i-d}t^j .
\end{equation}
For this expansion the terms of weight $m$ with lower
$x$-degree are smaller by a positive power of $t$. The
$O(|z|)$ term in $g$ is $O_L(t^\gamma)$, while
$x_*^i t^j=t^{\gamma-i\alpha}$. Higher weights are negligible
by taking a sufficiently long Taylor polynomial for
$\alpha<1/(2d)$, then reducing $\alpha$ for its finitely many
terms. The same reasoning applies to $xg_x$, and
$x_*f_x/f\to d$. Thus $(i-d)c_*<0$ is excluded by
\eqref{eq:derbetween}. If $i>d$ and $c_*>0$, the first
quantity in \eqref{eq:fsmon} is positive and much larger than
$t^{\gamma-1}$, contradicting \eqref{eq:Hlarge} and
\eqref{eq:between}. If $0<i<d$ and $c_*<0$, it is
$o(t^{\gamma-1})$, whereas $H\le Z_L$ gives
$H'\le-c_L t^{\gamma-1}$ with $c_L>0$ by \eqref{eq:trialL}
and \eqref{eq:Hlarge}. This also contradicts \eqref{eq:between}.

If $i=0$, we still have $k(t,x_*,H)=o(t^{\gamma-1})$,
since $g(x_*,t,H)=O_L(t^\gamma)$ and $x_*^d\gg t$.
Thus $c_*<0$ is excluded as before. For $c_*>0$,
$H\le C L^{-d}t^\gamma$. At $B$ we have
$g(B,t,0)\sim c_* t^\gamma$. For $z_c\ge0$ in
Lemma~\ref{lem:position}, increasing $L$ in advance ensures
$g(B,t,z_c)>0$. For $z_c<0$,
$H_c'\ge-\delta |H_c|/t$ by \eqref{eq:fsbounds}.
In either case $H_c<0$ is impossible by the derivative
leading term. Hence all intermediate heights are in
$[0,C L^{-d}t^\gamma]$. At $x_*$ we have
\[
 g\ge(c_*/2)t^\gamma,\qquad x_* g_x=o(t^\gamma),\qquad
 x_* f_x/f\to d
\]
uniformly in these heights. Here the only lowest weight term
has $x$-degree zero and the $z$-dependent part of $xg_x$ is
$O(x|z|)$. This gives \eqref{eq:derbetween}, a contradiction.
\end{proof}

\subsection{A terminal flow determined from the target}
For the remaining graphs the source either has integrable time
density or can be replaced by the axis of $E$. A final $W$
piece is best chosen by solving backwards from the tested point.

\begin{proof}[Proof of Proposition~\ref{prop:fs}]
By Lemma~\ref{lem:fslowend}, we may assume that $B$ has a
positive limit or $B\to0$ with $t=o(B^d)$. In the latter case
$B\asymp t^\alpha$ for some $0<\alpha<1/d$. Use the actual
solution \eqref{eq:actual} along $B$. By \eqref{eq:between}
and scalar comparison $z_B<H$. On $(B(t),t,z_B(t))$ take
the densities for $W,E$, in that order, to be
\begin{equation}\label{eq:fsdens}
 1/f,\qquad B'-a/f .
\end{equation}
Both are positive since $B'\sim\alpha B/t$ and
$|a/f|\lesssim B^{1-d}=o(B/t)$. Their integrals from zero
have positive-power upper bounds because $\alpha d<1$.
If $B(T)\le A(T)$ we can finish by following $E$.

For $B(T)>A(T)$, solve backwards in $W$ from the target
$(A(T),T,H(T))$. Write the solution as $(X(t),t,Z(t))$.
It extends to $t=0$ with
\begin{equation}\label{eq:fsback}
 X(t)=(1+o(1))A(T),\quad |Z(t)|\le(C_0+2)T,\quad
 \text{time}\le C T/A(T)^d=o(1)
\end{equation}
uniformly for $0\le t\le T$. Indeed on $A(T)/2\le X\le2A(T)$
and the displayed height range, $T=o(A(T)^d)$ implies
$f\asymp A(T)^d$, $|g/f|\le1$ and $|a|\le C A(T)$.
Integration of $X'=a/f,\ Z'=g/f$ gives continuation and
\eqref{eq:fsback}.

We have $X(t)>A(t)$ for $0<t<T$. At a possible equality
$A'(t)\asymp A(t)/t$ whereas
$|X'(t)|\lesssim A(t)^{1-d}=o(A(t)/t)$. Thus every crossing
as $t$ increases has the same strict direction, including
equality at the final time. Stop the backward solution at its
first meeting $X(t_*)=B(t_*)$, or at $t_*=0$ if there is none.
When $B\to0$ there is a meeting at positive $t_*$. For a
positive limiting $B$ there is none for small $T$.
Throughout this interval $A(t)\le X(t)\le B(t)$, so
$k(t,X(t),H(t))<H'(t)$ by \eqref{eq:between}.
The Lipschitz constant in height at $X(t)$ is at most
$C/A(T)^d$ on the height range of \eqref{eq:fsback}.
Backward scalar comparison yields $Z(t_*)>H(t_*)$, also if
$t_*=0$.

At $t_*>0$ reach $(B(t_*),t_*,z_B(t_*))$ by
\eqref{eq:fsdens}. At $t_*=0$ reach $(X(0),0,0)$ along $E$.
Either starting point lies strictly below the backward solution
by some amount $\Delta>0$, at identical horizontal position.
Now follow $W$ for precisely the time used by the backward
solution on $[t_*,T]$. By \eqref{eq:flow} the resulting
difference from the target is $-\Delta e_z+o(\Delta)$.
Restoring the original height changes the error by $o(\Delta)$.
The finite set of graphs, their small appended flows, and
the three-piece words in Lemma~\ref{lem:fslowend} are compact
definable sources when parametrized as in
Appendix~\ref{sec:sources}. In particular the large constant
$L$ of that lemma chooses durations in a fixed table.
\end{proof}

\section{Analytic families on a short interval}\label{sec:profiles}

We now construct motions between two nearby points of an arc.
To apply Proposition~\ref{prop:ray}, the controls for these
motions must already be available in the finite list
\eqref{eq:profiles}.
In particular, taking the velocity along an arbitrary Puiseux
arc as a control would leave a dependence on the whole arc.
This section provides two tools for obtaining a finite list.

\subsection{Normalization of analytic families}
In this and the next section we distinguish fixed data, such as
a prescribed definable family of fields, from the curve being
tested. For a particular curve the small parameter is $r>0$.
Constants and the size of the comparison interval can depend on
the curve, independently of $r$. The analytic functions used to
parametrize controls must depend only on the fixed data.

\begin{definition}\label{def:repr}
A collection of germs $F_r(v)$, with the tested curve implicit
in the index, has a \emph{finite analytic representation up to
a scalar} if there are finitely many functions $G_i(p,v)$,
analytic on neighborhoods of $K_i\times[-1,1]^k$ for compact
parameter boxes $K_i$, with the following property. For each
curve there is a positive diagonal matrix $D$ independent of $r$
such that for all sufficiently small $r$
\begin{equation}\label{eq:rep}
 F_r(Dv)=c_r G_i(p_r,v),\qquad p_r\in K_i,\quad |v_j|\le1 .
\end{equation}
The list is fixed. The scalar $c_r$, parameter $p_r$ and index
may depend on the curve and on $r$. When $c_r=1$ we say simply
\emph{finite analytic representation}. Vector functions are
treated componentwise.
\end{definition}

Uniform bounds on the functions allow us to eliminate the
scalar and to bound derivatives on a smaller box.

\begin{lemma}\label{lem:normalize}
Suppose \eqref{eq:rep} holds and $|F_r(Dv)|\le M_r$ on the
box. After shrinking the box by a fixed factor, $F_r/M_r$ has
a finite analytic representation, with value zero for $M_r=0$.
All derivatives of fixed order with respect to $v$ of $F_r(Dv)$
on the smaller box are $O(M_r)$.
\end{lemma}

\begin{proof}
Consider one $G$ near $(p_0,0)$. In
$G(p,v)=\sum_\alpha a_\alpha(p)v^\alpha$ the coefficient ideal
is generated by finitely many $a_{\alpha_j}$ by Noetherianity
of the ring of analytic germs \cite[Corollary 3.15]{Ad}.
For real coefficients the complex assertion applies by
complexifying the generators and taking real parts.
In the ring of germs in both sets of variables we have
\begin{equation}\label{eq:coeffideal}
 G(p,v)=\sum_{j=1}^l a_{\alpha_j}(p)G_j(p,v)
\end{equation}
with analytic $G_j$. Indeed let $R$ be the local ring in $(p,v)$,
$I=(v)$ and $M=R/(a_{\alpha_j})_j$. In a Noetherian local
ring, $\bigcap_n I^n M=0$ for any proper ideal $I$ and
finite module $M$ by Krull's intersection theorem
\cite[Lemma 10.51.4]{Kr}. Truncation of the series in $v$ at
each degree shows that the class of $G$ belongs to this
intersection.

Take small closed boxes within the domain of \eqref{eq:coeffideal}.
On the parameter box, with $V$ the chosen box around $v=0$,
\begin{equation}\label{eq:norm}
 \max_j |a_{\alpha_j}(p)|\le C\sup_{v\in V}|G(p,v)|.
\end{equation}
If this failed, divide by the left side and take a subsequence
on which the parameters and normalized coefficients converge.
By \eqref{eq:coeffideal}, on a smaller box the normalized
functions converge with every fixed number of derivatives.
Their limit must be zero, yet at least one of the selected
Taylor coefficients has limiting modulus one. This proves
\eqref{eq:norm}. Now use $c_r a_{\alpha_j}(p_r)/M_r$ as
bounded extra parameters in \eqref{eq:coeffideal}, and cover
the original compact parameter box by finitely many such
neighborhoods.
\end{proof}

We record how we use Lemma~\ref{lem:normalize}. A finite
analytic representation up to a scalar is preserved under
fixed finite sums, products and derivatives. In sums factor
out the largest absolute scalar. To shrink a variable box use
the ratios of side lengths as new parameters in $[0,1]$.
If the bound $M$ depends on the tested curve but is independent
of $r$, normalize by $\max(1,M)$, retaining this constant
separately. With scalars removed, analytic composition on
compact subsets of the domain, including division by a quantity
bounded away from zero, requires only a finite cover. For
example, if inner functions vanish at the center one can
subtract their central values in the representations and take
a uniformly smaller box. When their ranges must lie in boxes
depending on the curve, first rescale by those side lengths
and apply Lemma~\ref{lem:normalize} on a box where the
normalized ranges are bounded. We use these rules also for
families with a single parameter $r$ and no variation of the
tested curve.

For later use, consider an equation $v'=F_r(u,v)$ with $v(0)=0$.
Suppose its right side has \eqref{eq:rep} and is bounded on the
corresponding box by a constant depending on the curve.
Write $u=h s$, $v_i=d_i y_i$ with $d_i>0$ the side lengths
for the state after Lemma~\ref{lem:normalize}. For a bound $M\ge1$
the equations become
\[
 \frac{dy_i}{ds}=\frac{h M}{d_i}
     \frac{F_{r,i}(h s,(d_j y_j)_j)}{M}.
\]
We take $h>0$ small enough, depending on the curve, to fit
the time interval and to have $h M/d_i\le1$ for all $i$.
These factors are additional compact parameters, so the
rescaled right sides have a finite analytic representation.
Analytic dependence of local solutions
on time, initial state and parameters, with a finite cover
of the compact parameter sets, then gives such a representation
for the rescaled solution on a smaller interval. In the original
variables we obtain \eqref{eq:rep}. In particular the actual
time interval has positive length independent of $r$. The same
reasoning allows an initial value in the interior by translation
when the corresponding box about that value is available.

\subsection{Local coordinates for a definable choice}
For finitely many definable functions $D(r,t)$, with $t$ in
a fixed open interval, Lemma~\ref{lem:parameters} gives, on
some smaller nonempty open interval, either identical vanishing
or
\begin{equation}\label{eq:wi}
 D(r,t)=r^\alpha(c(t)+O(r^\delta)),\qquad
 \alpha\in\Q,\quad\delta>0,\quad c(t)\ne0 .
\end{equation}
On compact subintervals this holds uniformly with any fixed
number of $t$-derivatives. Indeed use the locally analytic
expansion in $r^{1/d},t$ there, avoiding zeros of the first
nonzero coefficient. By shrinking again we can fix any finite
collection of definable choices with finite range, including
the cells containing the relevant points. In particular a
bounded definable $D(r,t)$ on such an interval has a local
analytic representation after ramifying $r$. That representation
can depend on $D$. The next lemma is needed when the final
list must be independent of the arc substituted into $D$.

\begin{lemma}\label{lem:rectangle}
Fix a finite list of definable functions $G(p,t,Z)$ on definable
domains. Let $p=p(r)$, $H=H(r,t)$ be definable, with $H$ bounded
and $t$ in a fixed open interval. Suppose the functions are defined
at $(p(r),t,H(r,t))$ there for small $r$. On a smaller open
interval, with interior point $T$, there is a definable function
$\beta(p,t)$ such that, with $p=p(r)$ and
$h=|H(r,T)-\beta(p,T)|$,
\begin{equation}\label{eq:beta}
 |H-\beta|+|H_t-\beta_t|\le C h .
\end{equation}
If $h>0$ put $\sigma=\sgn(H(r,T)-\beta(p,T))$ and write
\begin{equation}\label{eq:hrect}
 Z=\beta(p,t)+h(\sigma+v).
\end{equation}
For $h=0$ use just $Z=\beta(p,t)=H(r,t)$. In a fixed small
box in $t-T,v$ (in $t-T$ alone for $h=0$) the points are
in the domains. Each $G$ is either identically zero there or
has a finite analytic representation, after division by
$G(p,T,H(r,T))$. The function $\beta$ has a finite analytic
representation up to a scalar. All lists in
Definition~\ref{def:repr} depend only on the original functions
and domains.
\end{lemma}

\begin{proof}
Use \eqref{eq:prep} with $Z$ last, including the domains in the
decomposition. List the centers, graph functions and finite
endpoints, and include zero. Apply \eqref{eq:prep} with $t$ last to
these functions, their pairwise differences, all base functions
of the first preparation, and the restrictions to graph cells.
After substitution of $p(r)$, each relevant $t$-center and
$t$-endpoint has a limit in the extended real line. Restrict
to an interval whose closure avoids these finitely many limits.
We may further restrict as in \eqref{eq:wi} to fix the cells
of the given points, and the choice of a nearest listed graph
$\beta$ to $H$ among the graphs defined on the base. We apply
\eqref{eq:wi} also to $H-\beta$ to obtain \eqref{eq:beta},
including the case of identical vanishing.

For a nonzero base function $B(p,t)$ to which we applied the second preparation,
the ratio $B(p,t)/B(p,T)$ has the required representation.
Indeed for every $t$-center $\gamma_0$,
\[
 \frac{t-\gamma_0(p)}{T-\gamma_0(p)}=
 1+\frac{t-T}{T-\gamma_0(p)} .
\]
Scale $t-T$ by a fixed small number so that the new coefficient
has absolute value at most $1/4$. Use this coefficient as a
parameter. All the required rational powers are analytic near
this range of ratios. The arguments of each unit are their
bounded central values times such powers. The inverse central
unit is bounded as well. A finite box cover around the compact
closure of the central arguments and a further shrinking give
the representation. This proves the assertion for $\beta$ and
for graph cells. If $h=0$ and $H=\beta$ lies in an open fiber,
the same base calculation applies to every difference
$\beta-\gamma$ with its center or finite endpoints $\gamma$.
Their signs persist on a smaller box and the first preparation
then applies there.

If $h>0$, for any center or finite endpoint $\gamma$ of the
open fiber the ratio
\[
 \frac{\beta(p,t)-\gamma(p,t)+h(\sigma+v)}
      {H(r,T)-\gamma(p,T)}
\]
has the same property. The contribution from $\beta-\gamma$
uses the preceding base calculation with multiplier of modulus
at most two. The multiplier of $\sigma+v$ has modulus at most
one, by the choice of $\beta$. All these ratios start at one.
On a smaller box they lie between $1/2$ and $3/2$, hence the
points remain in the open cell. We apply the same argument for
rational powers and units in the first preparation. All steps
use only finitely many expressions, with the central arguments
and bounded multipliers as parameters.
\end{proof}

\section{Short comparisons in a flow box}\label{sec:window}

Using Appendix~\ref{sec:profiles}, we construct a reference
motion between two points of a curve. Its velocity is a
nonnegative combination of two fields plus an upward
correction and a small error. In Appendix~\ref{sec:shortpaths}
we remove both additions to obtain a genuine motion ending
below the curve. We require the error in the first component
to vanish because the coordinate change there can magnify
that component by an unbounded factor.

Let $E=\partial_X$, $W=(a,f,g)$ in coordinates $(X,t,Z)$.
The field $W$ belongs to a fixed definable family with parameter
$p=p(r)$, a definable function of $r>0$. On a fixed open box the
chosen fields are analytic in space, bounded with bounded first
derivatives uniformly for small $r$. The box and the bounds
may depend on the chosen parameter curve. Let
\[
 Q_r(t)=(A_r(t),t,H_r(t))
\]
be definable in $(r,t)$, in a compact subset of the box for $t$
in a fixed open interval $J$, with $|A_r'|+|H_r'|\le C$. Omit
the index and set
\begin{equation}\label{eq:LD}
 \begin{split}
 L(X,t)&=A'(t)f(X,t,H(t))-a(X,t,H(t)),\\
 D(X,t)&=H'(t)f(X,t,H(t))-g(X,t,H(t)),\\
 L(t)&=L(A(t),t),\qquad d(t)=D(A(t),t).
 \end{split}
\end{equation}
Here $L(t)$ is the additional $E$-velocity needed to follow
the horizontal projection of the curve. The required additional
vertical velocity is $d(t)$.

\begin{proposition}\label{prop:window}
Suppose $L(t)\ge0$, $d(t)\ge d_0(r)>0$ on $J$.
Given any $\eta,w_0>0$, for every sufficiently small $r$
there is a reference motion from $Q_r(t_-)$ to $Q_r(t_+)$ with
$t_\pm\in J$, of the form
\begin{equation}\label{eq:ref}
 \begin{split}
 \dot q &= V(q)+k e_Z+\epsilon,\qquad
       k\ge0,\qquad \epsilon_X=0,\\
 \int k &\ge c_* d_0(r),\qquad
 \int |\epsilon|\le\eta\int k ,
 \end{split}
\end{equation}
where $c_*>0$ is independent of $r$. The time-dependent field
$V$ uses at most three consecutive pieces, each a nonnegative
combination of $E,W$. On rescaling each piece to $[0,1]$ the
two coefficients are $l$ times squares of analytic functions of
time and compact box parameters from a finite list depending
only on the original family. The sum of the nonnegative $l$'s
can be taken below $w_0$.
\end{proposition}

We first connect the curve to a short segment of a
trajectory. When the available interval is too narrow,
we select a critical point to determine the control on
that segment. In both cases we use \eqref{eq:wi} finitely many times, always retaining
a fixed open interval and working on smaller compact intervals
in its interior. Thus for a positive definable quantity we may
use bounded logarithmic derivative with respect to $t$, with
a bound depending on the chosen family of curves. A dot denotes
time derivative. For a segment called a reference $W$ segment
we use
\begin{equation}\label{eq:refW}
 \dot X=a(X,t,H(t)),\qquad \dot t=f(X,t,H(t)),\qquad Z=H(t).
\end{equation}
Its added velocity is $D(X,t)e_Z$ and
$d(X-A(t))/ds=-L(X,t)$ at time $s$.

\subsection{Horizontal intervals}
We first look for enough room to use a single reference $W$
segment, closing the horizontal displacement by $E$. All time
bounds below can be reduced by an arbitrary fixed factor.

If $L=O(d)$, start on the curve at an interior $T$ and follow
\eqref{eq:refW} for a small fixed time $w$. For $\Delta=X-A(t)$
we have
\[
 \dot\Delta=-L(t)+O(|\Delta|),\qquad \Delta(0)=0.
\]
Hence $\Delta\le0$, $|\Delta|\le C w d(T)$, since $L\ge0$
and $d(t)/d(T)=1+O(w)$. As $D_X$ is bounded,
$D(X,t)\ge d(T)/2$ for $w$ small. We return to the curve by
$E$ in time $|\Delta(w)|$. This gives \eqref{eq:ref} even for
$L\equiv0$.

Thus suppose $d=o(L)$. Let $I(t)$ be the closed component
containing $A(t)$ of
\begin{equation}\label{eq:I}
 |X-A(t)|\le c_0 L(t),\qquad D(X,t)\ge d(t)/2 .
\end{equation}
Since $L_X$ is bounded, we can choose $c_0>0$ small so that
this range is inside the box and $|L(X,t)-L(t)|\le L(t)/2$
throughout it. The endpoints are definable.
If the width to the left is comparable to $L(t)$, we can take
\eqref{eq:refW} from the curve for a small fixed time $w$
and return by $E$. Indeed $L(t)/L(T)=1+O(w)$ and
$-C w L(T)\le\Delta\le0$. If the width to the right is comparable
to $L(t)$, solve \eqref{eq:refW} backwards from the curve for
such a time and start the motion by $E$ at the resulting $t$.
These constructions meet the same bounds as before.

In the remaining case both endpoints have $D=d(t)/2$, and
\begin{equation}\label{eq:thin}
 |I(t)|=o(L(t)),\qquad M_1(t)=\max_{X\in I(t)}D(X,t)=o(L(t)).
\end{equation}
The second estimate follows from the bound on $D_X$.
By \eqref{eq:wi} the endpoint derivatives differ from $A'$
by $o(L(t))$. A point of $I(t)$ at height $H(t)$ can be reached
from the curve and returned to the curve using one segment each,
of duration $o(1)$. To see this, a point on the right can be
reached by $E$, and from a point on the left we can return by
$E$. From a point on the right, follow \eqref{eq:refW}
until $X=A(t)$. Its velocity relative to the right endpoint,
as well as relative to $A$, is negative of magnitude comparable
to $L(t)$. Thus the segment stays in $I$ and the hitting time
is $o(1)$. Solving backwards from a point on the left gives
the other connection. These segments use the original interval
in $t$, even when the central piece will occupy a much smaller
range.

Minimize $|f(X,t,H(t))|/D(X,t)$ on $I(t)$. If the minimum
is $o(1)$, take a minimizing point at $T$. There $a<0$ by
\eqref{eq:thin}, and $-g\sim D$. Use the constant coefficient
$-a$ at that point in $W-a E$ and hold the reference point
fixed for a small time $w$. This gives $k=-g$ and
$\epsilon=(0,-f,0)$. Adding the connections proves the
proposition in this case. Otherwise, shrinking the interval,
\begin{equation}\label{eq:fd}
 |f(X,t,H(t))|\ge c D(X,t)>0\qquad(X\in I(t)).
\end{equation}

\subsection{A critical position in a thin interval}
A position maximizing $D$ would require knowledge of $H'$.
Instead we select an extremum of a quotient which involves the
height but no derivative of the curve. We then construct a
nearby height by an equation from the fixed family.

Take an interior $T_0$ and put $M=M_1(T_0)$, $\lambda=7M/10$.
On a smaller fixed interval about $T_0$ we have
$2/3<\lambda/M_1(t)<3/4$ by \eqref{eq:wi}. At height $H(t)$
minimize $(g+\lambda)/f$ on $I(t)$ if $f>0$, and maximize if
$f<0$. Since
\[
 H'-(g+\lambda)/f=(D-\lambda)/f ,
\]
by \eqref{eq:fd} the extremum has $D>\lambda$, and lies
strictly between the endpoints. Its position is an isolated
root in $X$ of
\begin{equation}\label{eq:Xroot}
 g_X f-(g+\lambda) f_X=0
\end{equation}
by analyticity and nonconstancy of the quotient on $I(t)$.

For the original definable family, all isolated roots of
\eqref{eq:Xroot} with $f\ne0$ are given by a finite list of
definable functions $C(p,\lambda,t,Z)$. This follows from the
uniform finite bound on fibers applied to the set of isolated
roots. For each root include also
\[
 K=(g+\lambda)/f,\qquad f_C=f,\qquad a_C=a
 \quad\text{at }(C,t,Z).
\]
By \eqref{eq:wi} and cell decomposition we can choose a
fixed index of the extremizing root on a smaller interval.
Apply Lemma~\ref{lem:rectangle} with parameter $(p,\lambda)$
to $C,K,f_C,a_C$, writing $T$ for the new interior point.
Both $p$ and $\lambda$ are fixed as $t$ varies and are suppressed
below. With $F=|f_C(T,H(T))|$ we have on this rectangle
\begin{equation}\label{eq:rectsize}
 c M\le F\le C_0,\qquad |f_C|\asymp F,\qquad
 |K|\le C_0,\qquad |K_Z|\le C_0/F\quad(h>0).
\end{equation}
In fact at the central point $|H'-K|\le C M/F$ by the
extremum property and \eqref{eq:fd}. This gives the first
three bounds after shrinking, by the normalized representations
in Lemma~\ref{lem:rectangle}. The root remains inside the
space box by the same representation and the fixed margin.
On the open fiber, \eqref{eq:Xroot} yields
$K_Z=(g_Z-K f_Z)/f_C$, giving the last bound. In particular
we have no need of a bound on $C_Z$.
The graph $H(t)$ lies in the rectangle for small $|t-T|$
by \eqref{eq:beta}. There $|H'-K(t,H)|\le C M/F$.

Put $t=T+F u$. We seek a function $Z(t)$ with
\begin{equation}\label{eq:Zsmall}
 |Z(t)-H(t)|\le C |u| M
\end{equation}
for small $|u|$ independent of $r$, with a finite analytic
representation up to a scalar as a function of $u$.
If $h=O(M)$, set $Z=\beta(t)+\sigma h$, using $Z=\beta$
for $h=0$. The bound follows from \eqref{eq:beta}.
If $M=o(h)$, solve $Z'=K(t,Z)$ with $Z(T)=H(T)$.
In \eqref{eq:hrect} this becomes
\[
 \frac{dv}{du}=\frac{F}{h}
  \big(K(T+F u,\beta(T+F u)+h(\sigma+v))-\beta'(T+F u)\big),
 \qquad v(0)=0 .
\]
The right side at height $H$ is bounded by \eqref{eq:beta}
and the bound for $H'-K(t,H)$. Its $v$-derivative is bounded
by \eqref{eq:rectsize}. Hence the solution exists on a small
fixed interval, and \eqref{eq:Zsmall} follows by Gronwall's
inequality in $u$. By Lemma~\ref{lem:rectangle} the right
side has a finite analytic representation up to a scalar.
The rules following Lemma~\ref{lem:normalize} give the
representation for the solution and thus for $Z$. They also
apply in the case $h=O(M)$. We can therefore use
\begin{equation}\label{eq:Bt}
 B(t)=C(t,Z(t))
\end{equation}
and the corresponding values of $f_C,a_C$, with finite analytic
representations up to scalars in $u$.

We verify that on a smaller fixed interval in $u$
\begin{equation}\label{eq:Bgood}
 B(t)\in I(t),\qquad D(B(t),t)-d(t)/2\ge c_1 M,\qquad
 F(B'-A')=o(L(T)).
\end{equation}
For $h>0$ take any height $\zeta$ between $Z(t)$ and $H(t)$.
From \eqref{eq:rectsize}, \eqref{eq:Zsmall} and the fixed sign
of $f_C$,
\[
 f_C(t,\zeta)\big(H'-K(t,\zeta)\big)\ge -C |u| M .
\]
Indeed the product is positive at $H(t)$, and the change
of the second factor is at most $C |u|M/F$.
At fixed position $C(t,\zeta)$, changing the height from
$\zeta$ to $H(t)$ in $H'f-g$ gives
$D(C(t,\zeta),t)\ge\lambda-C'|u|M$ by the spatial derivative
bound. For small $|u|$ this exceeds $d(t)/2$ by at least
$c_1 M$. By continuity the position cannot pass either
endpoint of $I(t)$. For $h=0$ the same assertion follows
from the extremum property. We now have
$B-A=o(L(T))$ uniformly in this interval by \eqref{eq:thin}.
To differentiate this estimate apply Lemma~\ref{lem:normalize}
in $u$, temporarily including the local analytic representation
of $A(T+F u)$ given by \eqref{eq:wi} for this curve. This gives
the last estimate of \eqref{eq:Bgood} on a smaller interval.
No function of the tested curve is thereby required in a control.

\subsection{The control and the reference motion}
We now prescribe $t$ and the coefficient of $E$ using the
auxiliary height. For $0\le s\le w$ let
\begin{equation}\label{eq:alpha}
 \dot t=f_C(t,Z(t)),\qquad t(0)=T,\qquad
 \alpha=B'(t)f_C(t,Z(t))-a_C(t,Z(t)).
\end{equation}
Here $|u|\le C w$ by \eqref{eq:rectsize}. We claim
\begin{equation}\label{eq:alphaL}
 \alpha=(1+o(1)) L(t)>0 .
\end{equation}
Indeed by \eqref{eq:Bgood}, $M=O(F)$ and $M=o(L(T))$
we have $M(1+|B'|)=o(L(T))$. Changing the evaluation
height in $f_C,a_C$ to $H(t)$ at fixed $B(t)$ thus changes
$\alpha$ by $o(L(T))$. Next replace $B'$ by $A'$ using
\eqref{eq:Bgood} and $|f(B,t,H)|=O(F)$. Finally
$|L(B,t)-L(t)|\le C |B-A|=o(L(T))$, proving
\eqref{eq:alphaL}.

In variable $u$, $\alpha/L(T)$ has a finite analytic
representation up to a scalar, using only \eqref{eq:Bt},
\eqref{eq:alpha} and the scalars, since $B'=F^{-1}dB/du$.
We may restrict to $1/2\le\alpha/L(T)\le2$ by \eqref{eq:wi}.
The equation $\dot u=f_C/F$ also has bounded right side.
Apply Lemma~\ref{lem:normalize} and the solution and composition
rules following it to obtain a finite analytic representation
for $\sqrt{\alpha/L(T)}$ as a function of rescaled time.
In particular a further fixed reduction of $w$ is allowed,
using a ratio in $[0,1]$ as a parameter.

For the control $W+\alpha E$ we use the reference path
$(X_*,t,H(t))$ where
\begin{equation}\label{eq:Xstar}
 \dot X_*=a(X_*,t,H(t))+\alpha,\qquad X_*(0)=B(T).
\end{equation}
The position $B$ itself satisfies
$\dot B=a(B,t,Z(t))+\alpha$. By \eqref{eq:Zsmall}
and Gronwall's inequality,
$|X_*-B|\le C w^2 M$. By \eqref{eq:Bgood}, the bound on
$D_X$ and \eqref{eq:thin}, the whole interval between $B$
and $X_*$ remains in $I(t)$ with $D\ge c_1 M/2$. Thus the
connections of the first subsection apply at both ends.
Taking $k=D(X_*,t)$ on the central piece, the error in
\eqref{eq:ref} is
\[
 \epsilon=\big(0,1,H'(t)\big)
          \big(f_C(t,Z(t))-f(X_*,t,H(t))\big)=O(wM).
\]
The first component is exactly zero by \eqref{eq:Xstar}.
Since the connections add only nonnegative $k$, choosing
$w$ small gives \eqref{eq:ref} with $c_*>0$.

All scalar bounds on the coefficients are independent of $r$.
For example on the central piece use
$l=w\max(1,L(T))$, absorbing the square roots of the two
remaining scalar factors, each at most one, as parameters.
The connections have lengths $o(1)$, and all fixed durations
can be chosen arbitrarily small before letting $r$ tend to
zero. This proves Proposition~\ref{prop:window}.

\section{Short paths for pairs involving a slow field}\label{sec:shortpaths}

We now use Proposition~\ref{prop:window} to construct actual
motions between points near a Puiseux arc. For
Propositions~\ref{prop:shortfs} and~\ref{prop:shortss} the
goal is \eqref{eq:su} with the parameters and coordinates
specified in Sections~\ref{sub:insert}--\ref{sec:pairs}.

In fixed coordinates suppose the reference velocity is
$V+k e_z+\epsilon$, with $k\ge0$, $m_*=\int k$ and
$\int|\epsilon|\le\eta m_*$. If the nonnegative coefficients in
$V$ have integrated sum at most $w$ sufficiently small,
then $L=O(w)$ in \eqref{eq:strip}. Keeping these coefficients
and removing the last two terms changes the endpoint by
\begin{equation}\label{eq:remove}
 -m_* e_z+O\big((\eta+w(1+\eta))m_*\big).
\end{equation}

\subsection{A fast field and a slow field}
The first direction may need a larger spatial unit than
the other two. We use the vanishing of the first error
component in \eqref{eq:ref}.

\begin{proof}[Proof of Proposition~\ref{prop:shortfs}]
Put $b=|A(T)|+T$ and use $x=b X$, $y=T u$, $z=T Z$.
Take the fields $b E$ and $W$. In these coordinates the first
is $\partial_X$ and the second is
\[
 (a/b,f/T,g/T)(b X,T u,T Z).
\]
The latter belongs to a fixed definable family with parameters
$b,T$. On bounded boxes the field and its first derivatives are
bounded along the chosen parameters. Indeed $T\le b$ and
$f,g$ each belong to the analytic ideal $(x^d,y,z)$, omitting
$x^d$ if $d=\infty$. For finite $d$ we have $b^d=O(T)$.
On a fixed interval around one the transformed curve
$(A(Tu)/b,u,H(Tu)/T)$ has bounded slopes by \eqref{eq:euler}.
The quantities \eqref{eq:LD} on it are $L(Tu)/b$
and $D(Tu)/T$, the latter bounded below by $cD(T)/T$.

By Proposition~\ref{prop:window} we have \eqref{eq:ref}.
On returning to the original coordinates, both $k$ and the
error are multiplied by $T$, because $\epsilon_X=0$.
Thus $m_*\ge c_* D(T)$ and \eqref{eq:remove} proves
\eqref{eq:su} for small $\eta,w_0$.
To check the precise form of the controls, the initial
point has norm comparable to $b$ in the original space
coordinates. This follows from the leading powers and the
invertible coordinate change. The actual motion stays at
distance $O(w_0 b)$ from it by $W(0)=0$ and the coefficient
$b$ of $E$ in the coordinate scaling. At the start $Q_*$ of
each actual piece, $b/|Q_*|$ is therefore bounded. If
$R=\max(1,b/|Q_*|)$, replace $l$ by $R l$, the slow profile
by $R^{-1/2}$ times itself and take
$\rho^2=b/(R|Q_*|)$ in \eqref{eq:profiles}. These extra factors
are compact parameters. We can reduce $w_0$ in advance by any
fixed factor needed for the duration bound.
\end{proof}

\subsection{Two slow fields}
The two scales now depend on the tangent and the two
transverse velocities in \eqref{eq:vw}.

\begin{proof}[Proof of Proposition~\ref{prop:shortss}]
We first choose a flow box, then bound its derivatives and
apply the comparison in the box.

\noindent\textbf{Step 1. Choice of field and scales.}
If $d_i\ge K |v_i|$ for some $i$, with a sufficiently large
fixed $K$, follow the arc by $\dot x=a_i$ for a small fixed
time, starting at $T$. Since $a_i=O(x)$ the arc parameter
stays between $T/2$ and $2T$ and $d_i(x)\asymp d_i(T)$.
By \eqref{eq:vw} this reference motion uses $W_i$ with additional
velocity $d_i e_z$ and error at most
$(1+\sup|\mu|)d_i/K$. Thus \eqref{eq:remove} gives the result.

Otherwise $v_1v_2<0$ and $d_i<K |v_i|$. Interchange the indices
so that $m_0=|v_1(T)|\ge |v_2(T)|$, and set
\[
 M_0=\max\{m_0,|a_1(T)|,|a_2(T)|\},\qquad
 0<m_0\le M_0\lesssim T .
\]
Use $E=W_1+\theta W_2$, $W=W_2$ with $\theta=0$ or $1/4$.
The transverse coefficient $v_E=v_1+\theta v_2$ has the sign
of $v_1$ and magnitude at least $3m_0/4$ at the center. We can
choose $\theta$ so that the plane velocity of $E$ there has
magnitude at least $c M_0$. Indeed if $|a_2(T)|=M_0$, one
choice gives $|a_1+\theta a_2|\ge M_0/8$ at $T$.
If $|a_1(T)|=M_0$ use $\theta=0$, and if $m_0=M_0$ use
the bound on $Y'$. Choose a signed coordinate $x_0$ from
$x,y$ so the corresponding component of $E$ is at least
$c' M_0$. Denote the other signed plane unit vector by
$e_\perp$, with sign to be chosen. All these choices can be
fixed for small $T$ by definability.

Use the map
\begin{equation}\label{eq:psi}
 \Psi(X,t,Z)=\exp(XE)(Q(T)+m_0 t e_\perp+m_0 Z e_z).
\end{equation}
Here $\exp(XE)$ denotes the flow for time $X$.
The columns of $D\Psi$ are
\begin{equation}\label{eq:cols}
 E(\Psi),\quad m_0(e_\perp+O(|X|)),\quad m_0(e_z+O(|X|)).
\end{equation}
The first column changes from its central value by at most
$C(M_0|X|+m_0(|t|+|Z|))$, by the Lipschitz bound and the
integral equation. Thus after division by $M_0,m_0,m_0$
respectively, the matrix and its inverse are bounded in a
fixed small box. The normalized matrix is uniformly close
to its central value, whose determinant has modulus at least
$c'$. Integrating on line segments gives, on a small enough box,
\[
 |\Psi(\xi)-\Psi(\xi')|\gtrsim
 |\operatorname{diag}(M_0,m_0,m_0)(\xi-\xi')|,
 \qquad \xi=(X,t,Z).
\]
In particular the chart is one-to-one.

\noindent\textbf{Step 2. The curve and the second field.}
Parametrize the arc by $x=T+M_0 u$. In a small fixed
$u$-interval around zero its coordinates in \eqref{eq:psi}
satisfy
\begin{equation}\label{eq:ucontrols}
 |X|+|t|+|Z|\le C |u|,\qquad
 |X_u|+|Z_u|\le C,\qquad 0<c\le t_u\le C
\end{equation}
after choosing the sign of $e_\perp$. In fact on a sufficiently
small relative interval about $T$, by the leading terms in
\eqref{eq:vw},
\[
 E(Q)=a_E Q'+v_E e_y+O(m_0)e_z,\qquad
 |a_E|\lesssim M_0,\qquad |v_E|\asymp m_0 .
\]
Solve $D\Psi(X_u,t_u,Z_u)^{\mathsf T}=M_0 Q'$ by determinants.
The numerator of $t_u$ divided by $M_0 m_0$ is
$\det(E,Q',e_z)+O(|X|m_0)$, with leading term $-v_E$.
The bound on the error holds because the component parallel
to $Q'$ contributes zero. The same cancellation bounds the
numerator of $Z_u$ by $C M_0 m_0^2$ and this bound for $X_u$
follows directly from \eqref{eq:cols}. Integration and local
continuation from $u=0$ prove \eqref{eq:ucontrols}. In particular
the transformed arc has the form $(A(t),t,\mathcal H(t))$
with bounded slopes on a fixed interval. It is definable,
since all the maps used here are definable on their restricted
domains.

The field $(D\Psi)^{-1} W(\Psi)=(a,f,g)^{\mathsf T}$ belongs
to a fixed definable family, treating the central point and
$m_0$ as parameters. We prove the uniform bounds required by
Proposition~\ref{prop:window}. Every point of the box in
\eqref{eq:psi} is within $C m_0$ in the original space of an
arc point $Q(x_*)$ in the small relative interval. Indeed,
from $Q(T)$ follow $\dot x=a_E(x)$ on the arc for time $X$.
It stays in the interval for small enough $|X|$, and the
velocity differs from $E$ by $O(m_0)$ by \eqref{eq:vw}.
Gronwall's inequality gives the assertion, including the
initial transverse shift.

At this $Q(x_*)$ both $E,W$ are multiples of $Q'$ with
coefficients $O(M_0)$, up to $O(m_0)$. If $m_0\asymp M_0$,
the column bounds suffice. If $m_0=o(M_0)$ then
$|a_E|\gtrsim M_0$. Subtracting a bounded multiple of $E$
from $W$ gives $O(m_0)$, also at $\Psi$ by Lipschitz
continuity. Thus $a,f,g$ are bounded in both cases.
Derivatives in $t,Z$ of both $D\Psi$ and $W(\Psi)$ are
$O(m_0)$ by \eqref{eq:psi} and bounded second derivatives
of the flow. Since $\|(D\Psi)^{-1}\|\lesssim 1/m_0$, this
bounds the corresponding derivatives of $(a,f,g)$.

In the remaining direction
\[
 \partial_X(a,f,g)^{\mathsf T}=(D\Psi)^{-1}[E,W](\Psi).
\]
Write $R_i=W_i(Q)-a_i Q'$. By \eqref{eq:vw} and the Puiseux
expansions $R_i=O(m_0)$ and $R_i'=O(m_0/T)$ on the relative
interval. Also $|a_i'|\le C$ by the chain rule. Hence
\[
 [E,W](Q)=(a_E a_2'-a_2 a_E')Q'
             +O(m_0)+O(M_0 m_0/T).
\]
Indeed in $a_E(d/dx)W(Q)-a_2(d/dx)E(Q)$ the two terms
in $Q''$ cancel. The bracket is Lipschitz, so the same
argument as for $W$ bounds the derivative in $X$.

\noindent\textbf{Step 3. Signs and the original coordinates.}
Along the transformed arc let $L=A'f-a$ and
$D=\mathcal H'f-g$. Returning to the original coordinates gives
\[
 W=\gamma Q'-L E-m_0 D K_Z,\qquad
 K_Z=\Psi_Z/m_0=e_z+O(|X|)
\]
for some $\gamma$. By \eqref{eq:vw} and $d_i<K|v_i|$,
$\det(Q',W_i,K_Z)=v_i+O(|X|\,|v_i|)$, and the analogous
estimate holds for $E$ since $|v_E|\asymp m_0$. Taking
determinants, then applying $n$, gives
\[
 L=-(1+O(|X|))v_2/v_E>0,\qquad
 m_0 D\,n K_Z=d_2+L(d_1+\theta d_2).
\]
We may keep $n K_Z$ in $[1/2,2]$. Therefore
$D\ge c D_0(T)/m_0$, by \eqref{eq:ucontrols} and the
Puiseux expansions.

Apply Proposition~\ref{prop:window} to obtain \eqref{eq:ref}.
Under $D\Psi$ the integrated vertical addition becomes
$m_* =m_0\int k\ge c_* D_0(T)$ up to an error bounded by
$C\sup |X|\, m_*$. The other integrated error has norm
at most $C\eta m_*$ by \eqref{eq:cols} and $\epsilon_X=0$.
The initial box in $X$ and then $\eta,w_0$ may all be taken
sufficiently small. Formula \eqref{eq:remove} gives
\eqref{eq:su} in the original coordinates. Only nonnegative
combinations of $W_1,W_2$ are used, since $E=W_1+\theta W_2$.
One can include $W_2$ twice in \eqref{eq:profiles}, multiplying
one profile by $\sqrt{\theta}$.
\end{proof}

\part{Proofs of the variation and interval estimates}\label{part:auxiliary}
\section{Selecting a curve of prices on an open box}\label{app:prices}
We give the details of the successive limits in
Proposition~\ref{prop:repeat}. First we separate the prices at
different positions. After the stopping depth has been chosen
we need a single curve that retains the strict inequalities
for an open set of independent price factors.

\subsection{Products within a list}
At depth $\ell$ we number the groups by $0\le g<B$.
We multiply the prices in group $g$ by $h_\ell^{-g}$. Within
this group count each child list as one unit and each designated
position as one unit, in order starting at $j=0$.
Give unit $j$ the additional factor
\[
 (4K H_{\ell+1})^j ,
\]
where $H_{\ell+1}\ge1$ bounds all the products of factors
inside the child lists. These bounds can be defined from the
bottom by $H_{n_0+1}=1$ and
\[
 H_\ell=h_\ell^{-(B-1)}(4K H_{\ell+1})^{2 B n_0} H_{\ell+1}.
\]
We include the factor $\lbase\theta_k$ at each position $k$. Every factor other than
$\lbase,\theta_k$ is a positive constant times a monomial
with nonpositive integer exponents in the $h$'s. In
\eqref{eq:hier} the ratio of successive prices exceeds $K$
within and between units and across group boundaries. For the
last assertion $h_\ell^{-1}$ can dominate any fixed product
depending on later parameters.

\subsection{Realizing the successive limits}
On the open box in the proof of Proposition~\ref{prop:repeat}
we keep the discrete choices fixed. We may prescribe the
level $\ell$ before substituting powers.
For a definable condition true eventually in \eqref{eq:hier},
one can restrict each variable to a positive interval ending
at zero whose upper bound is a positive definable function of
the later variables and $\theta$. Indeed work with the
successive eventual truth sets. On the set where a condition
is eventually true in a variable, take half the supremum of
admissible upper bounds below one. This applies to the fixed
discrete choices and all price inequalities above. The
upper bounds may be made continuous on smaller open cells.
Freeze the $h$'s deeper than the chosen depth at suitable
positive constants, retaining a nonempty open box of $\theta$.
This is possible from the last variable backwards, shrinking
that box at each step. At this depth take $h_\ell=s$.
For the preceding depths in reverse order take sufficiently
large positive integer powers of $s$. At each step the
substituted upper bound has a positive Puiseux leading term
in $s$ with exponent fixed on a smaller open box of $\theta$,
by Lemma~\ref{lem:parameters}. Work inside this box on a
smaller closed box with nonempty interior, so that its
coefficient is bounded below. Thus one choice of power suffices.

Finally take $\lbase=s^L$ with $L$ a sufficiently large
positive integer. In addition to the preceding conditions
impose
\[
 |P|+e_{\lbase}(P)/\lbase+\max_k\Lambda_k/d<s .
\]
This is possible by the first limit of \eqref{eq:hier},
since $s$ itself is one of the later variables. The same
choice of a large power on an open box applies. This gives the monomials in \eqref{eq:rates}, since the powers
$\varpi_k$ of $s^{-1}$ in the multipliers are nonnegative
integers already fixed before choosing $L$. Enlarge $L$ to
exceed $2\max\varpi_k$. The successive price inequalities imply
that the $\varpi_k$ are nondecreasing along each word.

Apply Lemma~\ref{lem:parameters} once more, this time with
variable $s$, to all the selected points, times and terminal
covectors. On a smaller open box they have locally convergent
Puiseux expansions with analytic coefficients and fixed orders
for the nonzero components. Each factor left after taking out $s^{-\varpi_k}$ is
$\rho_k=c_k\theta_k$ with $c_k\ge1$ constant, so these coordinates
still vary independently. In particular $u_k$ in the proof of
Proposition~\ref{prop:repeat}(1) stays positive on a smaller
closed box for small $s$. Thus $\partial t_k/t_k\to\nu_k/L$
and $\partial_{\rho_j}t_k/t_k=(\partial_{\rho_j}u_k)/u_k$
is bounded there. At an identically empty position all the
derivatives vanish.

\section{The second variation for ordered pairs}\label{app:hessian}

For the variations of Section~\ref{sec:variations} we derive
\eqref{eq:allpairs} and prove Lemmas~\ref{lem:upperH} and~\ref{lem:compressed}. We keep
the intermediate segments between the two members of a pair
in both differentiations.

\subsection{Differentiating the pushed-forward field}
Use $\widetilde V_m$ and $\xi_m$ of
Section~\ref{sub:mixed}. The endpoint derivative is
$\partial_{t_m}\Phi=\widetilde V_m(q_N)$.
Thus for $m\ge i$
\begin{equation}\label{eq:commute}
 \mathcal H(a_i,e_m)=-U_i\xi_m k_i+
   \begin{cases}
    h_i p_m[V_m,W_{mj}](q_m),&i\le m<j,\\
    0,&m\ge j.
   \end{cases}
\end{equation}
The first term comes from varying the endpoint. For $m<j$,
increasing $t_j$ is conjugate to applying the flow of $W_{mj}$
just after $m$. The derivative of the pushforward
of $V_m$ by this flow at a fixed point is
$DW_{mj} V_m-DV_m W_{mj}$, by differentiating the flow
and its inverse. The fixed suffix then gives the pairing
with $p_m$. No other component of $a_i$ changes the suffix
after $m$.

Along the whole family the gradient of $p_f\Phi$ with
respect to $(u,t)$, holding $p_f$ fixed at each point, is
$(0,-\Lambda_1,\ldots,-\Lambda_N)$ by \eqref{eq:pstart}
and \eqref{eq:pairing}. Differentiating this equality along
the family and pairing with $a_i$ gives
\begin{equation}\label{eq:wholeH}
 \mathcal H(a_i,b_N^*)=-\widehat U_i+U_i(\partial p_f)k_i .
\end{equation}
Here the derivative of the row contributes
$(\partial p_f)D_i r_i=-U_i(\partial p_f)k_i$ on the left,
while differentiating the prices gives $-\widehat U_i$ on
the right.

For two ordered pairs $(i,j)$ and $(k,j')$ with $i\le k$,
subtract from \eqref{eq:wholeH} the sum of
$(\partial t_m)\mathcal H(a_i,e_m)$ for $m>k$. By
\eqref{eq:commute} the intervening brackets remain only if
$k=i$, since otherwise $k\ge j$. This gives
\[
 \mathcal H(a_i,b_k^*)=
 -\widehat U_i-U_i Z_k^* k_i-\ind_{i=k} E_i .
\]
The other two duration derivatives give
\[
 \mathcal H(a_i,l_k e_k+h_k e_{j'})=
 -U_i L_k^* k_i+\ind_{i=k}Q_i .
\]
Multiplying by $\sigma_k$ in the prefix term and adding the
duration terms, we obtain
\begin{equation}\label{eq:allpairs}
 \begin{split}
 \mathcal H(a_i,a_k)={}&
  \ind_{i=k}\big(Q_i-\sigma_i E_i\big)
  -\sigma_k\widehat U_i-U_i(\sigma_k Z_k^*+L_k^*)k_i,
             \qquad i\le k .
 \end{split}
\end{equation}
Taking $i=k$ gives \eqref{eq:Hpair}.

\subsection{The quadratic part in the prefix coefficients}
To bound \eqref{eq:allpairs} from above we must allow the
coefficients $\sigma_i$ to diverge. We use differences
in the two indices, retaining the order of the positions.

\begin{proof}[Proof of Lemma~\ref{lem:upperH}]
Define a symmetric matrix for all cut indices $1,\ldots,N-1$
by $M_{ik}=\widehat B_i+B_i Z_k^* k_i$ for $i\le k$.
Here $k_i$ is defined at every cut using the same vector
field $Z$ or the fixed $e_z$ of Section~\ref{sec:variations},
including cuts outside the chosen pairs. We take the zeroth
row and column zero. We claim that $M$
is positive semidefinite for small $s$. For any $x_i$
write $S_i=\sum_{m\ge i}x_m$. Substituting $x_i=S_i-S_{i+1}$
gives
\[
 \sum_{i,k}M_{ik}x_i x_k
  =\sum_{i,k}(M_{ik}-M_{i-1,k}-M_{i,k-1}+M_{i-1,k-1})S_iS_k .
\]
Let $\Delta$ denote the backward difference. By
\eqref{eq:tder} and increasing prices,
\[
 \Delta\widehat B_i\asymp\Delta B_i\asymp\Lambda_i t_i,
 \qquad B_{i-1} t_i\le C\Big(\sum_{m<i}t_m\Big)\Delta\widehat B_i .
\]
Thus $\Delta(B_i k_i)=O(\Delta\widehat B_i)$ by
\eqref{eq:kdiff}. The diagonal coefficient is
\[
 \Delta\widehat B_i+Z_i^*\Delta(B_i k_i)
    -(\Delta Z_i^*)B_{i-1} k_{i-1}
       =(1+o(1))\Delta\widehat B_i .
\]
For $i<k$ the coefficient is
$(\Delta Z_k^*)\Delta(B_i k_i)$, of size
$O(t_k\Delta\widehat B_i)$. Its total contribution in
absolute value is bounded by
\[
 C\sum_{i<k}t_k\Delta\widehat B_i(S_i^2+S_k^2)
       \le C'\Big(\sum_m t_m\Big)\sum_i\Delta\widehat B_i S_i^2 .
\]
For the terms with $S_k^2$ use $\Lambda_i\le\Lambda_k$.
Since $\sum t_m=o(1)$ this proves the claim.

Use $x_i=\sigma_i u_i$ on the chosen indices and zero
elsewhere. In \eqref{eq:allpairs} the contribution from $M$
is nonpositive. For the remaining terms
$|C_i|+|\widehat C_i|\lesssim A_*$ and $|L_i^*|\lesssim1$.
Also $B_i |L_k^*|\lesssim A_*\sum t_m$ when $i\le k$,
again by increasing prices. This gives \eqref{eq:upperH}.
\end{proof}

\subsection{Skipping segments of small scaled duration}\label{sub:compressed}
We now use the mixed derivative bound in a coordinate box
where a finite number of intervening flows tend to the identity.

\begin{proof}[Proof of Lemma~\ref{lem:compressed}]
In the scaled coordinates $\Psi_{ij}$ and all intervening
suffixes up to the start of $j$ differ from the identity
by $o(1)$ in $C^2$, by the first and second variational
equations. Thus $d_j D^{-1}W_{ij}$ differs from
$\mathcal V_j$ by $o(1)$ in $C^1$. To make $r_i$ vertical
in the chosen coordinates, solve the two horizontal equations
in \eqref{eq:pairvariation} with
\[
 l_i=d_i L,\qquad h_i=d_j H,\qquad
 |\sigma_i|+|L|+|H|\le C,\qquad LH\le-c<0 .
\]
Indeed the three two-dimensional columns are $J$ and the two
scaled velocities, the second velocity pulled back. Their
signed minors give such coefficients by the determinant
assumption. By \eqref{eq:hinge},
\[
 Q_i=M LH\big(\bar p_i[\mathcal V_i,\mathcal V_j]+o(1)\big),
 \qquad |E_i|\le CM\sum_{i<m<j}t_m/d_m=o(M).
\]
The second bound uses
$|h_i p_m[V_m,W_{mj}]|\le C M/d_m$ by the same change of
scales and \eqref{eq:tder} for its multiplier. Apply
Corollary~\ref{cor:exc}(1) with $\Sigma=1$ and
$A_*=o(M)$. This gives \eqref{eq:weakbr}.
\end{proof}

\section{Directions and higher derivatives on an interval}\label{sec:ordered}

To use the bracket signs of Section~\ref{sec:variations}
over many switches, we need estimates between switches.
We will follow finite lists of Lie brackets with a common
field. Their pairings with the transported covector form
chains in which differentiation gives a nonnegative multiple
of the next member plus errors. Here we establish two facts
about such chains. The first bounds changes of direction even
when the first vector may approach zero. The second bounds
higher members on an interval using only the first member
and integrated errors.

All functions in this section may depend on a parameter
tending to zero, as may the compact time interval $I$. The
dimensions and number of levels are fixed. For a nonzero
vector $v$ its direction is $v/|v|$, using chordal distance
on the unit sphere.

\subsection{Changes of direction}
For absolutely continuous vectors $Z_1,\ldots,Z_d$ put
$Y_j=(Z_1,\ldots,Z_j)$. Let $Q\ge0$ be nondecreasing, possibly
with jumps. Suppose that almost everywhere
\begin{equation}\label{eq:chain}
 \begin{split}
 |\dot Z_j-\alpha\,\iota_j Z_{j+1}|
        &\le \beta |Y_j|+\gamma Q\qquad (j<d),\\
 |\dot Z_d|&\le \beta |Y_d|+\gamma Q ,
 \end{split}
\end{equation}
where $\iota_j$ are fixed linear isometries into the preceding
spaces and $\alpha,\beta,\gamma$ are nonnegative integrable
functions.

\begin{lemma}\label{lem:dir}
Suppose $\int_I\alpha=O(1)$ and
$\int_I(\beta+\gamma)=o(1)$. Given $\delta,\epsilon>0$,
there is a partition into at most $N(d,\delta)$ subintervals
such that on each of them the following properties hold.
\begin{enumerate}
\item The directions of $Z_1$ at the points where
$|Z_1|\ge\epsilon Q$, $Z_1\ne0$, have diameter less than $\delta$.
\item With $M=|Z_1|$, one of the following estimates holds
for all $u\le v$ in the subinterval. We have
\begin{equation}\label{eq:quasi}
 M(u)\le2 M(v)+o(1)Q(v)
 \quad\text{or}\quad
 M(v)\le2 M(u)+o(1)Q(v).
\end{equation}
\end{enumerate}
The small errors are uniform within the partition. If only
$\int_I\gamma=O(1)$, the assertion holds with $Q$ replaced
by $D Q$ where $D\to\infty$ can be chosen arbitrarily slowly.
\end{lemma}

\begin{proof}
We can first assume $\int_I\alpha=o(1)$.
Indeed in the case of bounded $\int\gamma$ divide $\gamma$
by $D$ and multiply $Q$ by $D$. Once $\int(\beta+\gamma)=o(1)$,
replace $Z_j$ by $L^{j-1} Z_j$, with $L\to\infty$ so slowly that
$L^d\int(\beta+\gamma)=o(1)$. This leaves $Z_1$ unchanged.
The new shift coefficient is $\alpha/L$ and the two error
coefficients can be multiplied by $L^d$.

We prove the assertions for $Y_j$ in descending order of
$j$, using a smaller direction diameter at the preceding
induction step. For $Y_d$ the derivative has norm at most
$C(\alpha+\beta)|Y_d|+C\gamma Q$. Hence for $u\le v$,
\[
 |Y_d(v)-Y_d(u)|\le o(1)(|Y_d(u)|+Q(v))
\]
by Gronwall's inequality and monotonicity of $Q$. This
gives both estimates of \eqref{eq:quasi}. At the indicated
nonzero points one can absorb the error compared with
$|Y_d(u)|+|Y_d(v)|$, so the directions differ by $o(1)$.

For the induction step use a subinterval where the directions
of $Y_{j+1}$ at nonzero values of size at least $Q$ have
diameter less than $\delta'$, with $\delta'$ to be fixed in
terms of $\delta$. If there are no such points or at one of
them $|Y_j|\ge|Y_{j+1}|/2$, then
$|Y_{j+1}|\le C(|Y_j|+Q)$ throughout, provided $\delta'<1/4$.
We can use the preceding Gronwall argument for $Y_j$ with
an additional $C\alpha$ in the error coefficients.

In the remaining case the directions of $Z_{j+1}$ on the
indicated set lie in a cap of diameter at most $C\delta'$.
Decompose the derivative of $Y_j$ into three terms
\[
 \dot Y_j= B Y_j+w+g .
\]
Here $g$ is $\alpha\,\iota_j Z_{j+1}$ in the last component
on the indicated set, and zero elsewhere. The other terms
can be taken with $\|B\|\le C(\alpha+\beta)$ and
$|w|\le C(\alpha+\gamma)Q$, by splitting an error vector
in proportion to the two bounds and using a rank-one map
on $Y_j$ when it is nonzero. Let $\dot U=B U$ with initial
matrix the identity at the left endpoint $u_0$. Then
$U,U^{-1}=I+o(1)$ and
\[
 Y_j(t)=U(t)\big(L(t)+v(t)\big),\quad
 v(t)=\int_{u_0}^t U^{-1}w,\quad \dot L=U^{-1}g .
\]
By monotonicity $|v(t)|=o(1)Q(t)$.
Write $L=x e+y$ with $e$ a unit vector along the cap axis
in the space of $Y_j$ and $y\perp e$. Thus $x$ is nondecreasing
and $|\dot y|\le\eta\dot x$, where $\eta$ can be arbitrarily
small by taking $\delta'$ small. At a point minimizing $|x|$
let the value of $y$ be $y_0$. Then
$|y-y_0|\le\eta |x|$. On the two sides of zero in $x$,
$|xe+y_0|$ is monotone. Where it is nonzero the direction
of $xe+y_0$ traces an arc of length at most $\pi$, or is
constant on each side if $y_0=0$. Partition at the two sides
and by arcs of length less than $\delta/3$.

The error in replacing $Y_j$ by $xe+y_0$ is at most
$(C\eta+o(1))|xe+y_0|+o(1)Q(t)$. Hence the two conclusions
follow on the new intervals, with direction error at most
$C'\eta+o(1)/\epsilon$ at the required points. If $xe+y_0=0$
that point cannot contribute a direction under the stated
condition. All estimates extend to closed subintervals in
the partition. In particular the number of subdivisions
depends on the required diameter and the number of steps,
independently of the constants in the hypotheses.
\end{proof}

\subsection{Reparametrization by integrated speed}
The next estimate permits an interval on which the shift
coefficient has very small integral. Assume $\alpha>0$
almost everywhere and write $A=\int_I\alpha$.

\begin{lemma}\label{lem:polylim}
Let $0<A\le C$, $d\ge2$. Let absolutely continuous vectors
of the same dimension satisfy
\[
 \dot Z_j=\alpha Z_{j+1}+R_j \quad(1\le j\le d),\qquad
 Z_{d+1}=0 .
\]
Suppose, with $M_j=\sup_I |Z_j|$,
\begin{equation}\label{eq:interr}
 \int_I |R_j|\le o(1)\sum_{k\le j}M_k+B
\end{equation}
for $B\ge0$. Then
\begin{enumerate}
\item $\max_{2\le j\le d} A^{j-1}M_j=O(M_1+B)$.
\item For scalar $Z_j$, suppose $Q_*>0$, $B=O(AQ_*)$ and
$|Z_1|=O(A Q_*)$ at both endpoints. If $M_2/Q_*\to\infty$,
both $\max Z_2/Q_*$ and $-\min Z_2/Q_*$ tend to infinity.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Suppose $N=\max_{j\ge2}A^{j-1} M_j\gg M_1+B$ along
a subsequence. Use the increasing variable
$u(t)=A^{-1}\int_{\inf I}^t\alpha$ and the functions
$W_j(u(t))=A^{j-1} Z_j(t)/N$. By \eqref{eq:interr},
\[
 W_j(u)=W_j(0)+\int_0^u W_{j+1}(v)\dd v+o(1)
\]
uniformly, with $W_{d+1}=0$. Indeed $A^{j-k}$ is bounded
for $k\le j$. Take a subsequence on which all initial values
converge. From the last member downwards the functions converge
uniformly to polynomials, each the derivative of the preceding
one. The first polynomial is zero but some higher polynomial
has supremum norm one. This is impossible.

\noindent(2) Now $N\ge A M_2\gg A Q_*$. Integration of
the first equation gives $M_1=O(N)$, absorbing the
$o(1)M_1$ term. The same normalization gives polynomial limits,
with the first polynomial zero at both ends and some higher
polynomial nonzero. The first derivative must take both strict
signs. Thus on this subsequence $Z_2$ has both signs with
magnitude at least a positive multiple of $N/A\gg Q_*$.
If either conclusion failed we could have started with a
subsequence on which that signed maximum divided by $Q_*$
was bounded.
\end{proof}

\section{A bound on repetitions with small transverse velocities}\label{app:count}

We give the interval estimate used in Proposition~\ref{prop:marked}.
Its proof uses the two estimates of Appendix~\ref{sec:ordered}
and the finite path argument \eqref{eq:walk}. Only the number
of letters and the number of levels enter the bound.

\subsection{Hypotheses on the interval}
Let an interval of length $T=o(1)$ be divided into a fixed
finite sequence of segments with letters in a set of size
$n\ge2$, consecutive letters different. All data may depend
on a parameter tending to zero. Fix a reference letter $E$,
a nonempty subset of \emph{marked} letters, and scales
$0<\sigma\le1$, $\xi>0$. On the interval let $a_i$ be bounded
continuous real functions, one per letter, with $a_E=1$.
Write $a=a_i$ on an actual segment of letter $i$.
Suppose $a>0$, marked letters have $a=O(\sigma)$ when in use,
and unmarked letters have $a$ bounded below by a positive
constant when in use. For a subinterval $I$ put
$A(I)=\int_I a$. Assume
\begin{equation}\label{eq:amp}
 \begin{split}
 &A([0,T])=O(\sigma),\\
 &\sup_I|a_i-a_i(t_0)|
      \le C(T |a_i(t_0)|+A(I))\qquad(t_0\in I),
 \end{split}
\end{equation}
and that $a$ on each single segment varies by a factor
$1+o(1)$. We allow a measurable $a_*$ with $a/2\le a_*\le2a$.

There is a scalar $S$, absolutely continuous on each closed
segment, with possibly different one-sided values $S_i,S_j$
at a switch $i\to j$. It is zero on $E$. We assume at switches that
\begin{equation}\label{eq:order}
 \begin{cases}
 S_i-S_j\gg \xi/\min(a_i,a_j)^2
       &\text{if either letter is marked},\\
 S_j-S_i\le C\xi &\text{otherwise}.
 \end{cases}
\end{equation}
The first inequality means a positive difference with ratio
tending to infinity. Finally there are absolutely continuous
scalars $P,Z_{i,k}$, $1\le k\le d$, with $d\ge2$ fixed,
$Z_{E,k}=0$ and $|P|\le C\xi$ on $E$. On an actual segment
of letter $i$ suppose
\begin{equation}\label{eq:orderflow}
 \begin{split}
 \dot P&=-Z_{i,1},\qquad |Z_{i,1}-aS|\le C(|P|+\xi),\\
 \left|\dot S-Z_{i,2}/\sigma\right|
       &\le C\big(|S|+(\xi/a+|P|)/\sigma\big).
 \end{split}
\end{equation}
For every letter $j$, active or not, suppose
\begin{equation}\label{eq:orderchain}
 \left|\dot Z_{j,k}-\frac{a_*}{\sigma} Z_{j,k+1}\right|
 \le C\left(\sum_{\ell=k_0}^k|Z_{j,\ell}|+
        a|S|+\frac{\xi+a|P|}{\sigma}\right)
       \qquad(k_0\le k\le d),
\end{equation}
where $Z_{j,d+1}=0$. We require this for $k_0=1$ and
$k_0=2$. In the applications $Z_{j,k}$ will be
$\sigma^{k-1}$ times a bracket pairing.

\begin{proposition}\label{prop:ordered}
Under these hypotheses the number of successive disjoint
blocks each containing all letters is bounded in terms of
$n,d$ only.
\end{proposition}

\subsection{Selecting blocks on which a maximum is attained}
Suppose arbitrarily many such blocks are possible. By taking
an interior point of an $E$ segment in every third block we
obtain arbitrarily many intervals between successive selected
points. Call these the blocks from now on. Each contains
an entire segment and a switch for every letter. We argue
for a sufficiently large fixed finite number of blocks, then
pass to subsequences of the small parameter, keeping their
indices fixed. All comparisons of finitely many sizes can
be made with limiting ratios in $[0,\infty]$.

We will use two finite selection facts. In either the forward
or the reverse order one can retain arbitrarily many terms
of a sufficiently long list of nonnegative numbers so that
each retained term is a maximum from the first retained
index up to itself, including intervening terms. Indeed choose
a maximum, keep the longer side and repeat. This gives as many
steps as desired. Retain the steps for which the discarded
maximum was on the same side, and read those maxima in reverse
order of selection. The second fact is the finite Ramsey
property for pairs of indices. Given finitely many colors on
pairs, we can retain arbitrarily many indices with all pairs
of the same color if the original list is long enough. To
see this, choose the first index and keep the largest class
of remaining indices according to their color with that index.
Repeat, then select first indices with the same class color.

Apply the first fact to the block maxima of $|S|$, counting
both one-sided values. Each maximum is positive by
\eqref{eq:order}. We call a retained block a record block.
If we reverse time, change $S$ to $-S$ and $Z_{i,k}$ to
$(-1)^k Z_{i,k}$, leaving $P$ unchanged apart from the
time reversal. All the hypotheses persist. For two record
blocks take as their span $I$ the interval from the start
of the first to the end of the second. Color the pair by
the set of letters $i$ for which $a_i$ at one prescribed
switch of $i$ in the first block is much larger than $A(I)$.
Pass to a sequence with this set, denoted $\mathcal D$,
common to every pair. The finite choices can be fixed on a
subsequence of parameters. Let $I_0$ be the total span and
$A_0=A(I_0)$. By \eqref{eq:amp} we have
\begin{equation}\label{eq:Dsplit}
 \begin{array}{ll}
 i\in\mathcal D: & a_i=(1+o(1))c_i\ \text{on }I_0,\qquad
                    A_0=o(c_i),\\
 j\notin\mathcal D: & |a_j|\le C A(I)\ \text{on each pair span } I .
 \end{array}
\end{equation}
Here $c_i$ is the prescribed value in the first retained
block, with $c_E=1$. Since $A_0=o(1)$, $E$ and all unmarked
letters belong to $\mathcal D$. Moreover for $j\notin\mathcal D$
the bound $|a_j|\le C A(I)$ holds on \emph{any} interval
$I\subset I_0$ containing two complete retained blocks.
First apply it on their span and then use \eqref{eq:amp}
from a point of that span to the whole interval.

Starting at the left endpoint of $I_0$ put
$Q(t)=\max_{u\le t}|S(u)|$, always including the intervening
unselected blocks. Thus each retained block attains the value
of $Q$ at its end. At a jump consider its two sides in order,
using the running maximum up to the indicated side.
On any interval $I$ meeting an $E$ segment,
\eqref{eq:orderflow} and Gronwall's inequality give
\begin{equation}\label{eq:Porder}
 \sup_I |P|\le C\big(\xi+A(I)\sup_I|S|\big).
\end{equation}
Write $c_*=\min_{i\in\mathcal D} c_i$.
After the first retained block,
\begin{equation}\label{eq:tinyxi}
 \xi=o(\sigma^2 Q),\qquad \xi=o(c_*^2 Q).
\end{equation}
The first assertion uses a switch involving a marked letter
in that block and the bound $a=O(\sigma)$ there. For the
second, if a minimizing letter is marked use its switch and
\eqref{eq:Dsplit}. Otherwise $c_*$ is bounded below.

\subsection{Letters outside the selected set}
We show that on an interval still containing arbitrarily many
retained blocks and all segments between them we have
\begin{equation}\label{eq:secondsmall}
 |Z_{j,2}(t)|\le C\sigma Q(t)
     \quad\text{whenever }j\notin\mathcal D\text{ is active}.
\end{equation}
The running maximum continues to be taken from the same
starting point. In particular we may work after the first
block, where $Q>0$.

Take the intervals between starts of consecutive retained
blocks. On each and for each such $j$ take the supremum of
$|Z_{j,2}|/(\sigma Q)$ on the active portions, counting
one-sided values. By taking a subsequence we may classify
each supremum as bounded or tending to infinity. If there
is no arbitrarily long consecutive string with all bounded,
there are arbitrarily many exceptional intervals for one
letter $j$, which can be chosen at least five indices apart.
Discard the first four intervals. In each exceptional one
choose a point $t$ interior to a segment of $j$ such that
$|Z_{j,2}(t)|\gg \sigma Q(t)$. This is possible by
one-sided continuity on the segment. In the third preceding retained
block choose a switch $t_0$ involving $j$. The intervals
$I=[t_0,t]$ are disjoint and each contains two complete
retained blocks. Put $A=A(I)$ and $Q_f=Q(t)$.

By \eqref{eq:Dsplit} and its extension to $I$, $|a_j|\le C A$
throughout $I$. At $t_0$ the strict inequality
\eqref{eq:order} gives $\xi=o(A^2 Q_f)$. Hence
\eqref{eq:Porder} and \eqref{eq:orderflow} imply
\[
 \sup_I |P|\le C A Q_f,\qquad
 |Z_{j,1}(t_0)|+|Z_{j,1}(t)|\le C A Q_f .
\]
We integrate \eqref{eq:orderchain} over $I$ with $k_0=1$.
The terms involving $Z_{j,\ell}$ in the error have integral
bounded by $C T\sum_{\ell\le k}\sup_I|Z_{j,\ell}|$.
The remaining terms give at most
\[
 C\big(A Q_f+T\xi/\sigma+A(\xi+A Q_f)/\sigma\big)
              \le C' A Q_f
\]
because $A=O(\sigma)$. Apply Lemma~\ref{lem:polylim}(2)
with shift integral comparable to $A/\sigma$ and
$Q_*=\sigma Q_f$. In $I$ the function $Z_{j,2}$ must have
both signs with absolute values much larger than $\sigma Q_f$.

On the other hand, throughout $I_0$ after the first block,
\eqref{eq:Porder} gives $|P|\le C(\xi+A_0 Q)=O(\sigma Q)$.
For $k_0=2$ in \eqref{eq:orderchain} we can therefore use
Lemma~\ref{lem:dir} with threshold function $\sigma Q$ and
\[
 \alpha=a_*/\sigma,\qquad \beta=C,\qquad
 \gamma=C\big(a/\sigma+\xi/(\sigma^2 Q)\big).
\]
Here $\int\gamma=O(1)$ by \eqref{eq:tinyxi}. Choose the
diverging multiplier of the threshold so slowly that both
signed values in each of the finitely many intervals just
obtained still exceed the raised threshold in modulus.
With $\delta=1$, $\epsilon=1$ each interval must contain an
interior division point. This contradicts the uniform bound
on their number and proves \eqref{eq:secondsmall}.

\subsection{Comparing successive occurrences of the other letters}
In the interval just obtained consider two consecutive
occurrences of letters in $\mathcal D$, i.e., two segments
with such letters and no such intervening segment. Call the
interval from the end of the first occurrence to the start
of the second a gap $[u,v]$, allowing a single switch as a
gap. Use at $u,v$ the one-sided values belonging to those
two letters. We have
\begin{equation}\label{eq:skipgap}
 \begin{split}
 S(v)&\le S(u)+o(Q(v)),\\
 \sup_{[u,v]}|S|&\le\max(|S(u)|,|S(v)|)+o(Q(v)).
 \end{split}
\end{equation}
Indeed in a gap of positive length all intervening segments
have marked letters and every jump is a decrease. On each
of these segments $\xi/(a\sigma)=o(Q(v))$ by the strict
inequality at one end, $a=O(\sigma)$ and relative stability
of $a$ on that segment. Also $|P|=O(\sigma Q(v))$ and
\eqref{eq:secondsmall} applies. Hence the total continuous
variation of $S$ in this gap is $O(T Q(v))$ by
\eqref{eq:orderflow}. For a single switch the possible
increase is $O(\xi)=o(Q(v))$.

Use the vectors and their first norm
\begin{equation}\label{eq:zd}
 W_k=(Z_{i,k}/c_i)_{i\in\mathcal D},\qquad M=|W_1|.
\end{equation}
At every point of an active segment with $i\in\mathcal D$,
\begin{equation}\label{eq:seen}
 S(t)=(1+o(1))(W_1)_i(t)+o(Q(t)).
\end{equation}
Indeed $|P|\le C(\xi+A_0 Q)=o(c_* Q)$ by
\eqref{eq:Dsplit}, \eqref{eq:tinyxi} and \eqref{eq:Porder}.
In each retained block in the interval there is therefore
a point of a segment with letter in $\mathcal D$ such that
\begin{equation}\label{eq:Mrecord}
 M(t)\ge Q(\text{end of block})/2 .
\end{equation}
If the maximum of $|S|$ was attained inside a gap, use
\eqref{eq:skipgap} and the fact that both ends of the block
are inside $E$ segments. In particular $\mathcal D$ cannot
consist of $E$ alone.

Apply Lemma~\ref{lem:dir} to $W_1,\ldots,W_d$ with $Q$.
By \eqref{eq:orderchain} with $k_0=1$, using
$|P|\le C\sigma Q$, we may take
\begin{equation}\label{eq:dcoeff}
 \alpha=a_*/\sigma,\qquad \beta=C,\qquad
 \gamma=C\big(a/c_*+\xi/(\sigma c_* Q)\big).
\end{equation}
Thus $\int\alpha=O(1)$ and $\int(\beta+\gamma)=o(1)$
by $A_0=o(c_*)$ and \eqref{eq:tinyxi}.
Choose $\epsilon=1/100$, $\delta<1/(20 n^{3/2})$.
One partition interval still contains arbitrarily many
whole retained blocks, including all the segments between
them. For each fixed word we can fix their indices along a
subsequence, regardless of how the partition was made.

Between the end of the first of these blocks and the start
of the last, at every point of a segment with letter in
$\mathcal D$ we have
\begin{equation}\label{eq:Mlower}
 M(t)\ge Q(t)/10 .
\end{equation}
If the second estimate of \eqref{eq:quasi} holds, use
\eqref{eq:Mrecord} in the last block, whose final running
maximum is at least $Q(t)$. If the first estimate holds,
apply \eqref{eq:Mrecord} in the first block to bound the
running maximum at its end by $4M(t)+o(Q(t))$. Between
that end and $t$, every active $\mathcal D$ value of $|S|$
is bounded by $3M(t)+o(Q(t))$ by \eqref{eq:seen} and
\eqref{eq:quasi}. The intervening values satisfy the same
bound up to $o(Q(t))$ by \eqref{eq:skipgap}. This proves
\eqref{eq:Mlower} also in this case.

At a jump the bound in \eqref{eq:Mlower} for the earlier
side uses $Q(t-)$ when appropriate. Indeed \eqref{eq:quasi}
with this right endpoint follows by taking a left limit.
The direction conclusion with threshold $Q/100$ also holds
there if $M(t)\ge Q(t-)/10$, by continuity from the left.
We use only points interior to the selected partition interval.

\subsection{The variation across a gap}
Discard three more complete retained blocks at either end.
For every gap $[u,v]$ in the remaining interval we claim
\begin{equation}\label{eq:across}
 \sup_{t\in[u,v]}|W_1(t)-W_1(u)|=o\big(M(u)+M(v)\big).
\end{equation}
This is immediate at a single switch. Otherwise if the first
estimate of \eqref{eq:quasi} holds, take a longer interval $I$
ending at $v$ and starting at the beginning of a retained
block so there are two complete retained blocks before the
gap in $I$. In the other case start $I$ at $u$ and end it
at the end of a retained block so that it contains two
complete retained blocks after the gap. With $A=A(I)$ and
$K=M(u)+M(v)$ we have
\begin{equation}\label{eq:gapshort}
 \int_u^v a_* \le C T A=o(A),\qquad
 \sup_I M+\sup_I Q\le C K .
\end{equation}
The first bound follows from the extension of \eqref{eq:Dsplit}
to $I$, since all intervening letters lie outside $\mathcal D$.
In the first case the second bound follows from
\eqref{eq:Mlower} at $v$ and \eqref{eq:quasi}. In the second
use \eqref{eq:Mrecord} in the final block of $I$ together
with \eqref{eq:quasi} from $u$ to that point. This bounds
$\sup_I Q$ by $C M(u)$ and then gives the bound on $M$.

On $I$ the errors of \eqref{eq:interr} for the $W_k$ have
$B=o(K)$ by \eqref{eq:dcoeff} and \eqref{eq:gapshort}.
Lemma~\ref{lem:polylim}(1) gives
$\sup_I |W_2|\le C\sigma K/A$. Integrating the first equation
only over the gap, \eqref{eq:gapshort} gives
\eqref{eq:across}. In particular $M(v)/M(u)\to1$.

Take a unit vector $w=W_1/|W_1|$ at one active $\mathcal D$
point in this range, so $w_E=0$. By \eqref{eq:Mlower} all
the required directions lie within $\delta$ of $w$.
For any two successive occurrences $i,j$ in $\mathcal D$,
divide the first inequality in \eqref{eq:skipgap} by $M(u)$.
Using \eqref{eq:seen}, \eqref{eq:Mlower} and
\eqref{eq:across} gives
\[
 w_j\le w_i+2\delta+o(1).
\]
Two whole retained blocks now give \eqref{eq:walk}, a contradiction.
This proves Proposition~\ref{prop:ordered}.

\section{Differential estimates for the bracket pairings}\label{app:transport}
We verify the transport assertions of Section~\ref{sec:transport}
under \eqref{eq:scaletrans}, \eqref{eq:base0} and either
\eqref{eq:firstscale} or \eqref{eq:secondscale}. We use the
definitions \eqref{eq:decomp}, \eqref{eq:Sdef} and \eqref{eq:Zpair}.
We first control the transverse coefficients, then differentiate
the scalar $S$ and the bracket pairings on each segment.

\subsection{Variation of transverse coefficients}
First work with $J$ at fixed fraction. We claim for every
letter $W$ that
\begin{equation}\label{eq:aW}
 |\dot a_W|\le C(a+|a_W|).
\end{equation}
In particular $|\dot a|\le C a$ on an actual segment.
To account for changes of selection in \eqref{eq:Jdelta},
put
\[
 U_W=\pi DW\,V-a_W\pi DE\,V .
\]
By differentiating \eqref{eq:decomp} in time and along the
chosen parameter arc, respectively, we get
\[
 \dot a_W=U_W-b_W\pi\dot J,\qquad
 \pi DW\,J=\delta a_W+a_W\pi DE\,J+b_W\pi\delta J-\Delta U_W .
\]
Substitute $V=a E+b J+c e$ in $U_W$ and the latter identity
for both $W$ and $V$ in the terms containing $J$. This gives
\begin{equation}\label{eq:dotaW}
 \begin{split}
 (1+\Delta b)\dot a_W={}&a\pi[E,W]+b\delta a_W-b_W\delta a
       +c\pi DW\,e\\
   &+(a c_W-a_W c)\pi DE\,e-\omega b_W a
       +\Delta b_W\dot a .
 \end{split}
\end{equation}
Indeed the terms in $\pi\delta J$ cancel and the terms
containing $\Delta$ before rearrangement are
$\Delta(-b U_W+b_W U_V)=\Delta(-b\dot a_W+b_W\dot a)$.
With $W=V$ the identity reduces to
$\dot a=a\pi[E,V]+c\pi DV\,e-\omega b a$.
Now $|c|\lesssim\xi+a|P|$ by \eqref{eq:base0}, so
$|c|\|\pi\|\lesssim a$ under either set of bounds. Hence
$|\dot a|\lesssim a$. Also $\delta a_W=O(|a_W|)$ by
\eqref{eq:frozen}, since the ratio of plane determinants
at fixed fraction is an unscaled ratio times $d_W/d_E$.
For the term in $DE$ use \eqref{eq:firstscale} or $DE=0$.
This proves \eqref{eq:aW} by definable selection.

Since all $a_W$ are continuous across switches, integration
of \eqref{eq:aW} in either direction gives \eqref{eq:amp}.
On an actual segment the relative change is $1+O(T)$.

\subsection{Derivative on an actual segment}
In the rest of this calculation write $J,\partial p$ for
the versions from commuting derivatives, agreeing with
$\delta q,\delta p$ at the chosen point. Use $K=[E,V]$ and
$F=pK$. From \eqref{eq:decomp} and \eqref{eq:Sdef},
\begin{equation}\label{eq:ell}
 \begin{split}
 \dot P&=-F,\qquad G=F+b\partial P+c\,p DE\,e-\theta\ell e,\\
 \ell J&=\partial(pV)-a\partial P-c\,(\partial p)e .
 \end{split}
\end{equation}
At a selected point $|\partial P|\lesssim |P|$
by \eqref{eq:frozen}. Thus $|F-aS|\lesssim|P|+\xi$,
$|\ell J|\lesssim\xi+a|P|$ and $|\ell|\lesssim1$.

For a vector $W$ and a row $l$ along the segment use the
derivatives
\[
 \nabla W=\dot W-DV\,W,\qquad
 \nabla l=\dot l+l DV ,
\]
which satisfy the product rule for their pairing. Then
$\nabla p=0$, $\nabla V=\nabla J=0$ and
\begin{equation}\label{eq:nabU}
 \nabla U=-K-\dot\theta e+\theta DV\,e,\qquad p\nabla U=0.
\end{equation}
For the row in \eqref{eq:Sdef} we have
\begin{equation}\label{eq:nabell}
 \nabla\ell=a\,p DK+c\,pD^2 V(e,\cdot)
              +\dot b\,\partial p-\dot a\,p DE .
\end{equation}
In fact
\begin{align*}
 \nabla(p DV)&=p D^2 V(V,\cdot),&
 \nabla(\partial p)&=-p D^2 V(J,\cdot),\\
 \nabla(p DE)&=p D^2 E(V,\cdot)-p DV\,DE+p DE\,DV .
\end{align*}
Using $V-bJ=aE+c e$ gives \eqref{eq:nabell}.

The first and second coordinates of $\nabla U$ in the
basis $U,J,e$ are bounded by $C,C/\sigma$ respectively
by \eqref{eq:nabU}, \eqref{eq:firstscale} and
\eqref{eq:secondscale}. The third is $O(\xi/\sigma)$
since $p U=p\nabla U=0$ and $pJ=O(\xi)$.
Consequently
\begin{equation}\label{eq:LNU}
 |\ell\nabla U|\lesssim |G|+(\xi+a|P|)/\sigma .
\end{equation}
From $\nabla V=0$,
\begin{equation}\label{eq:abdot}
 \dot a U+\dot b J=-a\nabla U-\dot\gamma e+\gamma DV\,e .
\end{equation}
Taking the first two coordinates gives
\[
 |\dot a|\lesssim a,\qquad
 |\dot b|\lesssim a/\sigma+\xi\|\psi\|,\qquad
 |\dot b|\,|P|\lesssim(a|P|+\xi)/\sigma .
\]
The last estimate uses $\|\psi\|\,|P|\lesssim1/\sigma$.
Under \eqref{eq:firstscale}, $|\dot b|\lesssim a$ and
$|\dot\gamma|\lesssim\xi$, since $pV,pJ$ are constant
for these commuting derivatives.

Evaluate \eqref{eq:nabell} on $U$. The first two terms
give $a p DK\,E+O(\xi+a|P|)$. The last two are
\[
 \dot b(\partial P-\theta\partial p_z)
   +p DE\,(a\nabla U+\dot\gamma e-\gamma DV\,e)
\]
by \eqref{eq:abdot}. The first term here is
$O((\xi+a|P|)/\sigma)$. The term involving $DE$ vanishes
under \eqref{eq:secondscale}. Under \eqref{eq:firstscale}
it equals $-a\,p DE\,K+O(|G|+\xi+a|P|)$, since
\[
 \dot\theta=-F/p_z+\theta p DV\,e/p_z,\qquad
 a|\dot\theta|\lesssim |G|+\xi+a|P| .
\]
Together with \eqref{eq:LNU} this gives
\[
 \dot G=a p[E,K]+O\big(|G|+(\xi+a|P|)/\sigma\big).
\]
Dividing by $a$ and using $|\dot a|\lesssim a$ proves
\eqref{eq:orderflow} for the variables \eqref{eq:Zpair}.
In particular the error from $P$ in $\dot S$ has no factor
$1/a$. We can return to fixed fraction in this conclusion,
since $S$ is unchanged and the coefficient $a$ changes only
by a factor $1+o(1)$.

\subsection{All bracket pairings}
For any letter $j$, the transport equation and
\eqref{eq:decomp} yield
\begin{equation}\label{eq:FK}
 \dot F_{j,k}=a F_{j,k+1}+b\partial F_{j,k}
             +c\,p DK_{j,k}\,e-\ell K_{j,k}.
\end{equation}
The derivative $\partial F_{j,k}$ is $O(|F_{j,k}|)$ at
the selected point by \eqref{eq:frozen}, since the bracket
pairing has acquired the factor $d_j d_E^k/D_z$.
In the basis $U,J,e$ the first two coordinates of $K_{j,k}$
are $O(\sigma^{1-k})$ and $O(\sigma^{-k})$. The last is
$F_{j,k}/p_z+O(\sigma^{-k}\xi)$ by pairing with $p$.
By \eqref{eq:ell}, multiplying \eqref{eq:FK} by
$\sigma^{k-1}$ gives
\begin{equation}\label{eq:shift}
 |\dot Z_{j,k}-(a/\sigma) Z_{j,k+1}|
 \lesssim |Z_{j,k}|+a|S|+(\xi+a|P|)/\sigma .
\end{equation}
For $k=d$ omit the shift on the left, adding at most
$C a\sum_{\ell=2}^d |Z_{j,\ell}|$ to the right by
\eqref{eq:noeth}.

\subsection{One shift coefficient for all brackets}\label{sub:commonshift}
We need a common measurable coefficient $a_*$ for
\eqref{eq:orderchain} and, separately, for \eqref{eq:unmarkZ}. The coefficient $a$ in the shift
of \eqref{eq:shift} was evaluated using the derivative
along each selection. At each point, using now $a$ at fixed
fraction, minimize over $[a/2,2a]$ the maximum of the error
ratios in \eqref{eq:shift} over all letters and all $k<d$, replacing the shift
coefficient $a$ by this variable. The denominators use the
fixed-fraction $a$, and are positive since $\xi>0$.
This is a definable selection problem. If the minimum were
unbounded along a selected arc, the derivative along that
arc would give a feasible coefficient with bounded ratios
by \eqref{eq:Jdelta} and \eqref{eq:shift}. Thus a minimizing
choice supplies a common measurable $a_*$. This proves \eqref{eq:orderchain} for either starting level.

\subsection{Transport after normalizing the covector}\label{sub:normalized}
We prove \eqref{eq:unmarkflow} and \eqref{eq:unmarkZ} under
the hypotheses of Proposition~\ref{prop:unmarked}. On a segment of letter $i$ the normalized row satisfies
\[
 \dot p=-p DV_i+\omega_i p,\qquad \omega_i=p DV_i e=O(D_*).
\]
At a selected point use $J=\delta q$, writing $\partial$
for this derivative in the following identities.
The vertical coefficient is $c_j=P_j-a_j P-b_j pJ$.
For any letters $i,j$, substitution of \eqref{eq:decomp}
gives
\begin{align*}
 p[V_i,V_j]={}&a_i F_{j,1}-a_j F_{i,1}
       +b_i\partial P_j-b_j\partial P_i
       +(a_i b_j-a_j b_i)\partial P\\
   &+c_i p DV_j e-c_j p DV_i e+
                   (a_i c_j-a_j c_i)p DE\,e .
\end{align*}
Indeed $(\partial p)e=0$. In the second line every
$c_j$ occurs with a factor $O(D_*)$. The first line uses
$|\partial P_j|\lesssim |P_j|$ by \eqref{eq:frozen}
and $p_z^0\to1$. On the active segment
$P_i=-\xi d_i\rho_m/p^0_z$ for the fixed price multiplier
$\rho_m$, hence $|P_i|\lesssim\zeta$.
At a switch we also have $|P_j|\lesssim\zeta$.
These bounds give \eqref{eq:unmarkflow} since
$\dot P_j=p[V_i,V_j]+\omega_i P_j$.

For $V=V_i$ and $\ell=p DV-a p DE+b\partial p$ we now have
\[
 \ell E=F_{i,1}+b\partial P+c\,p DE\,e,\qquad
 \ell J=\partial P_i-a\partial P,\qquad |\ell e|\lesssim D_* .
\]
The vertical coefficient of $K_{j,k}$ in \eqref{eq:decomp}
is $F_{j,k}-(\pi K_{j,k})P-(\psi K_{j,k})pJ$.
Using \eqref{eq:FK} with the additional term $\omega_i F_{j,k}$
and multiplying by $\sigma^{k-1}$ gives
\eqref{eq:unmarkZ}. Indeed $pJ$ enters only in a vertical
coefficient multiplied by $O(D_*)$. At $k=d$ we use
\eqref{eq:noeth} to bound the last bracket. The selection
in Appendix~\ref{sub:commonshift} applies with the right
side of \eqref{eq:unmarkZ}, positive since $\zeta>0$.
Here $a_i\to A_i>0$ for each active letter, so $a_*$
is bounded above and below by positive constants.

\part{Proofs for the changes of scale}\label{part:scalechecks}
\section{Verification of the local scalings}\label{app:scales}
Here we check the hypotheses of Propositions~\ref{prop:marked}
and~\ref{prop:unmarked} for the three choices in
\eqref{eq:local-table}. We distinguish the derivative at
fixed segment fraction from the derivative along a selection,
as in \eqref{eq:Jdelta}.

\subsection{A reference field for a group of slow letters}\label{sub:slowverify}
We use the notation of Proposition~\ref{prop:slowblock}.
We propagate \eqref{eq:nearline} before comparing $m_1$ to
$m_0$. Parametrize the arc of initial points by its first
coordinate as $Q(x)$, so $Q'$ is bounded. At its initial
coordinate $x_0$ and on $x_0/2\le x\le2x_0$, the Puiseux
leading terms in \eqref{eq:nearline} give
\[
 V_i(Q(x))=(V_i)_x(Q(x)) Q'(x)+O(m_1) .
\]
Follow this arc using $\dot x=(V_i)_x(Q(x))$ on each
successive segment. The parameter stays within the interval
since this speed is $O(x)$. Gronwall's inequality compares
this motion to the actual one with error $O(Tm_1)$.
Using the actual $x$ as argument changes $Q$ by at most a
constant times this error. Thus for any selected point,
\begin{equation}\label{eq:nearQ}
 q-Q(x)=O(Tm_1),\qquad \delta q-Q'(x)\delta x=O(Tm_1)
\end{equation}
by \eqref{eq:euler}. This proves \eqref{eq:nearline} with
$\delta q$ as column at every selected point. It also holds
for $J$ by \eqref{eq:Jdelta}, since the active field itself
is a bounded multiple of $\delta q$ up to $O(m_1)$.

At a selected point, for any two analytic fields written as
$V=\beta_V\delta q+O(m_1)$, $W=\beta_W\delta q+O(m_1)$
with bounded definable coefficients, we have
\begin{equation}\label{eq:nearbracket}
 [V,W]=(\beta_V\delta\beta_W-\beta_W\delta\beta_V)\delta q
                    +O(m_1).
\end{equation}
In fact substitute the decompositions into $DW\,V-DV\,W$
and use $DW\,\delta q=\delta(W(q))$ and the analogous
identity for $V$. The two terms with $\delta^2 q$ cancel,
and the differentiated errors remain $O(m_1)$.
This argument iterates for every fixed number of brackets.
The resulting coefficients stay bounded because the Euler
derivative of a bounded Puiseux germ is bounded.

Once $m_1=O(m_0)$ as proved in Section~\ref{sec:slowblock},
we can control the change of all the $v_i$.
In \eqref{eq:nearQ}, the difference of the slopes in the
first two coordinates is $O(Tm_0/r)$. It has the same bound
with the fixed-fraction derivative, since the change is
a multiple $o(T)$ of an active field with transverse error
$O(m_0)$. The initial arc quantity
$(V_i)_y(Q(x))-Y'(x)(V_i)_x(Q(x))$, $Y$ the second component
of $Q$, changes by $O(Tm_0)$ for $x=x_0(1+O(T))$ by
\eqref{eq:euler}. Spatial displacement contributes
$O(Tm_0)$ as well. Therefore $v_i=v_i(q_0)+O(Tm_0)$
throughout for both derivative conventions.
In particular $v_E=(1+o(1))m_0$, with sign determined at
an actual use of $E$.

\subsection{Distance from a fast axis}\label{sub:axiscompare}
We finish the comparison in \eqref{eq:axisdet}, using
$r\Lambda\lesssim |Y_i|$ and $|Z_i|\le C|Y_i|+o(\lbase)$
from Section~\ref{sec:sectors}. Here $i$ is the active letter.
Write $(r,y_i(r),z_i(r))$ for axis $i$ in the $E$ box.
Both transverse coordinates are $O(r^{h_i+1})$, and
\[
 y_i(r)\sim\frac{c_i}{(h_i+1)u_i(0)}\,r^{h_i+1}
                  \quad(h_i<\infty).
\]
These facts follow by integrating the field divided by $u_i$,
using bounded transverse derivatives. For infinite order
the axes agree. Since $Y_i,Z_i$ vanish on this axis, Taylor
expansion in the transverse coordinates gives
\begin{align*}
 Y_i&=a_i^0(y-y_i(r))
       +O\big(r(|y-y_i(r)|+|z-z_i(r)|)\big),\\
 Z_i&=z-z_i(r)+O\big(r(|y-y_i(r)|+|z-z_i(r)|)\big),
\end{align*}
where $a_i^0\ne0$ since $u_i(0)\ne0$. The variable
$z=O(r)$ by \eqref{eq:qsmall}. Use the bound for $Z_i$ to get
\[
 |z|\le C(|Y_i|+Y+r^{h_i+1})+o(\lbase).
\]
In the first expansion we can absorb $O(r|Y_i|)$ and
$o(r\lbase)$ into $|Y_i|$ to obtain the upper bound.
For the lower bound use \eqref{eq:nearest} if
$r^{h_i+1}=O(Y)$. Otherwise $Y=o(r^{h_i+1})$ and the
upper bound gives $r|z|=o(r^{h_i+1})$ from the last
estimate for $z$ and $r\lbase\lesssim |Y_i|$.
The leading term of $y_i$ gives the lower bound. This
proves \eqref{eq:axisdet}.

\subsection{Bounds when the radius can change order}\label{sub:longverify}
Under \eqref{eq:long} we use the price and height bounds of
Step~1 in the proof of Proposition~\ref{prop:long}. We check
\eqref{eq:scaleH} in both derivative conventions.
In scaled coordinates the fields are $V_i(q)=\bar V_i(Hq)$
for fast letters and $V_i(q)=H^{-1}\bar V_i(Hq)$ for slow
letters. Thus $E=\partial_x$, $p^0=\bar p$,
$T=T_f/H+T_s=o(1)$ and $\xi=\lambda_*/H$.
All fields and their derivatives of fixed orders are bounded,
and derivatives of positive order of the fast fields are
$O(H)$. Denote the scaled transverse components by $f_i',g_i'$
and the scaled longitudinal variable by $x'$. For $k\ge0$
of any fixed order we have
\begin{equation}\label{eq:derH}
 \sigma^k\big(|\partial_{x'}^k f_i'|
               +|\partial_{x'}^k g_i'|\big)\le C S_0 .
\end{equation}
Indeed before scaling,
$R^k|\partial_x^k f_i|\lesssim R^{h_i}+|y|+|z|$, and
likewise for $g_i$. For a slow letter use $|z|=O(S)$.
For fast letters use $|z|\lesssim S/H$ proved in Step 1.

Write $r'=r/H$. At any definably chosen point, the
longitudinal and transverse components of the scaled parameter
derivative satisfy
\begin{equation}\label{eq:JH}
 |J_x|\lesssim r',\qquad
 J_y=(1+o(1))(\partial S)/H,\qquad |J_y|\asymp S_0
\end{equation}
where $y>0$. Here $\partial S$ differentiates the unscaled
maximum of $Y$, and the divisor $H$ is frozen. For the derivative
along the choice these estimates follow from $Y=(1+o(1))S$
and the leading terms. For the version
at fixed fraction the difference in $J_y$ is $o(S_0)$ by
\eqref{eq:Jdelta} and \eqref{eq:derH}. On a slow segment
the difference in $J_x$ is $o(r')$ by the speed bound.
On a fast segment $x$ has constant sign and is monotone,
with speed bounded above and below in modulus. At elapsed
fraction $u$, $t_m\min(u,1-u)\lesssim r$ by integration from
the smaller end. Since $|\partial u|\lesssim\min(u,1-u)$
by the Puiseux expansions of $u,1-u$, the correction to
$J_x$ is $O(r')$.

In particular $b_i=f_i'/J_y$ is bounded, and
$a_i=(V_i)_x-b_i J_x$. On fast letters $a_i=u_i(0)+o(1)$
and on slow letters $a_i=O(r')$. Every $a_i$ is positive
on its own segments by \eqref{eq:cross} and the fixed sign
of $J_y$, comparing with an actual use of $E$. Hence all
fast $u_i(0)>0$ in the reflected coordinates.
The first row of the basis is $\pi W=W_x-J_x W_y/J_y$,
the second $\psi W=W_y/J_y$. Consequently
\[
 \|\pi\|\lesssim r'/S_0,\quad \|\psi\|\lesssim1/S_0,\quad
 |\pi K_{i,k}|\lesssim\sigma^{1-k},\quad
 |\psi K_{i,k}|\lesssim\sigma^{-k},
\]
by $S_0\lesssim r'\le\sigma$ and \eqref{eq:derH}, since
$K_{i,k}=\partial_{x'}^k V_i$. Also $|p^0 J|=o(\xi)$ by
\eqref{eq:pre}.

\subsection{Bounds when both relative changes are small}\label{sub:boxverify}
Use \eqref{eq:digeneral} and \eqref{eq:smbox} with
$D=\operatorname{diag}(R,S,S)$, $\sigma=1$.
By the first part of the proof of Proposition~\ref{prop:box},
$\xi D_*=O(1)$ and $|z|=O(S)+o(S/D_*)$.
All scaled fields and their fixed-order spatial derivatives
are bounded along the path. Indeed
\[
 R^k\big(|\partial_x^k f_i|+|\partial_x^k g_i|\big)
       \lesssim R^{h_i}+S+|z|\lesssim S/d_i
\]
in the original coordinates. A transverse derivative supplies
a factor $S$ in the scaled variables. In the first component
use $S=O(R)$ and the bound on $u_i$ for order zero.
Each derivative involving the vertical coordinate is $O(d_i)$.
The product rule gives the corresponding bounds for all fixed
brackets, with $O(D_*)$ for derivatives involving the vertical
coordinate. The scaled fields change by $o(1)$ along the path,
by integration of their derivatives in time.

Here $d_E=R$, and the scaled $E$ is $\partial_x$ with the
sign convention of Section~\ref{sec:nearaxis}. At an actual $E$ point
$|p^0_x|=O(\xi R)=O(1)$ by \eqref{eq:pairing}, and
$p^0_y,p^0_z$ are bounded directly. The scaled adjoint
equation with bounded coefficients gives bounded $p^0$
throughout. Also $p^0_z=1+o(1)$ and $p^0 J=o(\xi)$ by
\eqref{eq:pre}. The two horizontal components of $J$ have
nonzero constant limits given by the signed orders of $R,S$
with respect to the group Euler derivative. Indeed
\eqref{eq:smbox} gives these limits on every selection
with the scales frozen, and the change of derivative in
\eqref{eq:Jdelta} adds $o(1)$ horizontally. Hence $\pi,\psi$
are bounded. All $a_i,b_i$ are bounded and have constant
limits throughout the group. For $a_i$ the limits are
nonnegative, since the sign at active points is positive by
\eqref{eq:cross} and the comparison with $E$. At those points
\[
 a_i\gtrsim \xi d_i
\]
by scaling the determinant in \eqref{eq:cross}. Moreover
at a fast letter its limit is strictly positive, since
$Y+r^{h_i+1}\asymp RS/d_i$ and \eqref{eq:axisdet} applies
there.

\section{Bounds for motion on a common power scale}\label{app:common}
We justify the two estimates that must remain valid when the
height scale in \eqref{eq:Mcomp} is much smaller than the
transverse scale. The first bounds the covector. The second
counts intervals of the limiting scalar equation.

\subsection{Integration of the adjoint equations}\label{sub:adjointverify}
In the notation of Section~\ref{sec:comparable} we prove
\eqref{eq:absorbcommon} using only \eqref{eq:compfirst},
\eqref{eq:Mcomp} and the unscaled pairing and prefix bounds.
At a chosen $E$ point in the first group,
$|\partial z|\lesssim\mathcal P+o(\lbase)$ by
\eqref{eq:pre}, with the same bound for $|z|$ by the
Puiseux leading term. In time divided by $d_i$ on a segment
of letter $i$, we have $|\dot z|\lesssim M+d_i Z_0$
by \eqref{eq:Mcomp}. Since the original duration is $o(1)$
and the scaled duration bounded,
\begin{equation}\label{eq:Zprior}
 Z_0\le C(M+\mathcal P)+o(\lbase).
\end{equation}
In the same time variable, the adjoint equations give
\begin{equation}\label{eq:priorPQ}
 \begin{split}
 |\dot P|&\lesssim M+d_i Z_0+|P|+|Q|,\\
 |\dot Q|&\lesssim M+d_i Z_0+d_i(|P|+|Q|).
 \end{split}
\end{equation}
Indeed at height zero,
$d_i(R|\partial_x g_i|+S|\partial_y g_i|)\lesssim M$
by the weighted series in \eqref{eq:Mcomp}. Changing height
adds at most $C d_i Z_0$. The other estimates use
\[
 (d_i/S)R|\partial_x f_i|\lesssim1,\qquad
 (d_i/R)S|\partial_y u_i|\lesssim d_i .
\]
The first follows from $R|\partial_x f_i|\lesssim
R^{h_i}+S+Z_0$ and \eqref{eq:compfirst}. When
$\delta_i>0$ and $\delta_i+h_i>\nu$, that first quantity
is $o(1)$ by $Z_0=O(S)+o(S/D)$.
Thus in the first line of \eqref{eq:priorPQ} the coefficient
of $|P|+|Q|$ is $o(1)$ on such segments.

At the chosen $E$ point $|P|\le A$. Follow the word forward
to the start of the first subsequent segment whose letter
satisfies \eqref{eq:carrier}. Such a segment exists at
latest in the second group. Intervening segments of
$\delta_i=0$ have scaled duration $o(1)$, while all others
satisfy the improved first line of \eqref{eq:priorPQ}.
Consequently at the stopping point
\[
 |P|\le C M+o(1)\mathcal P+\eta Z_0,\qquad
 \eta=o(1),\quad \eta=O(D).
\]
Both bounds on $\eta$ follow by integrating $C d_i$,
using the original and the scaled time bounds respectively.
For the letter $i$ now reached,
$|(d_i/S) f_i|\gtrsim1$, $(d_i/R)u_i=O(1)$ and
$d_i |g_i|\lesssim M+d_i Z_0$. Its pairing is
$-\Lambda_a$ with $d_i\Lambda_a\le A$. Thus $|Q|$ has
the same bound, allowing a larger $\eta$ since $d_i=o(1)$
and $d_i\le D$. Integrating \eqref{eq:priorPQ} in both
directions from here by Gronwall's inequality gives
\[
 \mathcal P\le C M+o(1)\mathcal P+\eta' Z_0,\qquad
 \eta'=o(1),\quad \eta'=O(D).
\]
Together with \eqref{eq:Zprior} this gives \eqref{eq:absorbcommon}.

\subsection{Rational functions at successive joins}\label{sub:modeverify}
For the equations of Lemma~\ref{lem:modes} we give a partition
whose size is independent of $m$.

\begin{proof}[Proof of Lemma~\ref{lem:modes}]
Divide at zeros of the nonzero differences of $A$'s and
$B$'s and of the nonzero signed areas of triples of points
$(A_i,B_i)$. Merge identical functions. Two indices with
identical $A$ and different $B$ cannot join inside a resulting
interval. For each other pair put
\[
 v_{ij}=\frac{B_i-B_j}{A_j-A_i},\qquad
 L_{ij}=(\partial_u-m H_i\partial_v)(H_j-H_i)
                       \big|_{v=v_{ij}} .
\]
Divide also at zeros of nonidentically zero $L_{ij}$. These
are again rational functions with degrees bounded independently
of $m$. On each open interval all the indicated expressions
have fixed strict sign or vanish identically.

Consider three consecutive pieces $i,j,k$ after joining
adjacent identical pieces. On the middle piece put
$D=H_i-H_j$. At its left endpoint $D=0$, and along the
piece $D'=-L_{ij}+c(u)D$ with $c$ continuous. This follows
by subtracting the value of the affine derivative at
$v_{ij}$. Thus $D$ is positive at the right endpoint for
a strict first join and zero there for an equality join.
Likewise $H_k-H_j$ is positive or zero at the left endpoint
according to the second join, integrating backwards.
These endpoint expressions are the differences evaluated
respectively at $v_{jk}$ and $v_{ij}$. Each is the signed
area determinant of the three points divided, up to sign,
by a nonzero difference of $A$'s. Thus if one is zero,
both vanish. If both are positive, they are positive at
any common $u$ in the open interval. In that case
\[
 (A_i-A_j)(v_{jk}-v_{ij})>0,\qquad
 (A_k-A_j)(v_{ij}-v_{jk})>0 ,
\]
so $A_j$ lies strictly between $A_i$ and $A_k$.

It follows that all joins are strict or all are equalities.
In the first case the $A_i$ have strict monotone order along
the list of pieces, bounding their number by the number of
indices. In the second case $L_{ij}\equiv0$ at each joined
pair in the sense of the rational function on the interval.
Differentiating $H_j(u,v_{ij})-H_i(u,v_{ij})=0$ gives
$v_{ij}'=-m H_i(u,v_{ij})$ since $A_j-A_i\ne0$.
Hence $v_{ij}$ solves both equations. By uniqueness of the
linear equations and agreement at each join, a single equation
gives $v,H$ on the entire interval. The argument includes
one join or no joins.
\end{proof}

\section{Estimates at turns and transverse switches}\label{app:turnunits}
We verify the motion estimates in Section~\ref{sec:unbalanced}
and the integration along radial intervals in Section~\ref{sec:turns}.
We then check the spatial scales for the second variation and
two counts used in the separate directions of motion.

\subsection{Motion within the three classes}\label{sub:movement}
We prove \eqref{eq:movement} between successive occurrences
of $E$, first for fast fields and then by propagation through
the slow ones.
The common determinant sign is $-\varepsilon$,
by using $E$ and $\partial Y\asymp Y$. On $H$ segments
\eqref{eq:axisdet} gives the height and price bounds, so
$r f_i=o(Y)$. This proves the sign of $u_i(0)$ by
$\partial r\asymp r$. With $r_+$ the larger radius on such
a segment, the duration is $O(r_+)$ and
$r_+^{h_i+1}=o(Y)$ at that end. Integration of
$|\dot Y|\lesssim r^{h_i}+Y+|z|$ gives the relative change
asserted, absorbing $O(r_+)\sup Y$.

For fast $j\in V$, \eqref{eq:axisdet} gives
$\lambda_*=O(r^{h_j})$ and $z=o(r^{h_j})$. Thus $f_j$ is
asymptotic to its axis term. Since
$u_j\partial Y=o(r |f_j|)$ we get its sign.
Constancy of $Y_j$ and \eqref{eq:axisdet} give comparability
of the radii throughout this segment. Its duration is then
$o(r)$ since $Y\ll r^{h_j+1}$, proving the assertion on $r$.

To propagate the height estimate start at an $E$ segment
and proceed in time direction $-\varepsilon$ up to another
$E$ segment. For fast $j\in V$, $|g_j|\lesssim |f_j|$
and $Y$ increases in this direction, so the estimate
propagates. At entry into a slow segment in this traversal,
\eqref{eq:cross} gives
\[
 r\lambda_*\lesssim |(\partial r) f_j-(\partial Y)u_j|
         \lesssim r(r^{h_j}+Y+|z|).
\]
Here $u_j=O(r)$ by \eqref{eq:qsmall}. For $j\in V$ this
implies $\lambda_*=O(r^{h_j})$ and $Y+|z|=o(r^{h_j})$
at entry. The duration is $o(1)$, so $r$ changes by a
factor $1+o(1)$ and integration of the bounds on $f_j,g_j$
gives $Y+|z|=o(r^{h_j})$ throughout. Thus $f_j$ again has
its axis term as leading term. The determinant gives its
sign, and $|g_j|\lesssim|f_j|$ propagates the height
estimate. For $j\in S$ the same entry inequality gives
$\lambda_*=O(Y)$ and $|z|=O(Y)$. Both transverse components
of the field are $O(Y+|z|)$ so the assertions follow by
integration. The finite induction proves \eqref{eq:movement}.

\subsection{Integration along a radial interval}\label{sub:radialintegral}
We derive \eqref{eq:dQlog} from \eqref{eq:PQdot}
using $|u_i|\gtrsim1$ on an $H$ segment. We have $r f_i/Y=o(1)$ by \eqref{eq:movement}. The term
with $u_Y$ contributes $O(Y|P|)$. By \eqref{eq:AC},
\[
 rY|\partial_Y g_i|\le C G+O(rY|z|).
\]
Use \eqref{eq:zeuler} and the second bound
in \eqref{eq:qlower}. When $A_i=0$ the $C G$ term can be
replaced by $o(G)$. On $S$ connections the increments of
$Q$ are $o(G+R+|Q|)$. More precisely they are
$o(G+|Q|)$ since $\lambda_*=o(D_0)$.

Starting at a turn, integrate towards larger $r$ if
$a\ge0$ or $G=0$, and towards smaller $r$ if $a<0$.
Thus $G$ is nondecreasing up to factors $1+o(1)$.
On any portion traversed, if $a\ne0$ the integral of
$G$ against $|d\log r|$ is bounded by a constant times
its final value, since $Y$ varies by a factor $1+o(1)$.
If $a=0$ then $A_i=0$ on every $H$ segment and the
corresponding integral of $o(G)$ is $o(G)$.
Here all small coefficients in the estimates have positive
power bounds and the logarithmic length is $O(|\log s|)$.
In particular the coefficient of $|Q|$ integrates to $o(1)$.
The integral of $O(RY)$ is $O(\lambda_* Y\max r)=o(\lambda_* r)$
even at the smaller radius, since $Y=o(r)$ there.
By \eqref{eq:Qturn} the negative part at the initial turn
is bounded by $C G$ with a possible extra $C\lambda_* l_j$
for fast $j$. This extra term is $o(R)$ at any subsequent
point in the integration. For increasing $r$ this follows
from $l_j=o(r)$ at the start. For decreasing $r$, the
initial $l_j$ is at most $(1+o(1))$ times the same
expression at the current radius, still $o(r)$. Applying
the integral inequality to the negative part of $Q$
proves \eqref{eq:qlower}.

\subsection{Four choices of units}\label{sub:switchunits}
In the notation of \eqref{eq:HVS} and \eqref{eq:dHV}, freeze the
plane units $r,Y$ and the time unit $\tau$ of each field
($d_i,l_j,1$ on $H,V,S$, respectively). Let $B$ denote
the local height unit in this appendix. In every row of
the following table the scaled fields, with derivatives
through order two, and the covector divided by $B$ in
the scaled coordinates are bounded.
\begin{equation}\label{eq:switchunits}
\begin{array}{@{}llll@{}}
 \text{Location}&B&\text{Bound used}&\text{Plane variation fixed at}\\ \hline
 \text{End of an }S\text{ string}&\lambda_*&
    D_0=O(\lambda_*)&\text{switch}\\
 \text{Turn in Lemma~\ref{lem:turn}}&M&
    \eqref{eq:turnM}&\text{original endpoint}\\
 \text{End in }\eqref{eq:outevent}&\lambda_*d&
    \eqref{eq:outbound},\ d=l_j&\text{switch}\\
 V\text{ joint in }\eqref{eq:inorder}&G&
    \eqref{eq:inV},\ \eqref{eq:joinL}&\text{original endpoint}
\end{array}
\end{equation}
We translate height to the chosen point, which is optional
in the first row since $|z|=O(\lambda_*)$. In all rows
$D_0=O(B)$, $B=O(Y)$ and $\lambda_*\tau=O(B)$.
For the third row use $G\asymp\lambda_*d$ and $d_k=O(d)$.
For the fourth, at a joint $L_j+L_k=O(G)$. Any intervening
$S$ connection in the second or fourth row has
$\lambda_*=o(D_0)$ by \eqref{eq:Sconn}.

For an active $H$ or $V$ field at its end,
$\tau|z|=o(B)$ by \eqref{eq:zeuler}, since $\tau\to0$ and
$\Gamma=o(\lambda_*)$. For an active $S$ field, $\tau=1$
and $|z|=O(B)$. The plane bounds are
$\tau|u|\lesssim r,\ \tau|f|\lesssim Y$. They hold through
two scaled derivatives on fixed small boxes by the axis
orders. Indeed the axial part of $f$ costs $O(\tau r^h)$,
the rest $O(\tau(Y+|z|+B))$, using also the bound on
$\tau|z|$. For the $u$ component use $\tau=O(r)$ for a
fast field and $u(0)=0$ for a slow field.
The active identity $pV=-\Lambda$ and $p_z\to1$ give
\[
 \tau|g(r,Y,0)|\lesssim \tau\Lambda+D_0+\tau|z|=O(B).
\] The absolute estimate
\eqref{eq:absolute} for this individual series extends
the bound to the box. The height-dependent term in $g$
is $z$ times an analytic function. After translation and
scaling its size, including two derivatives, is bounded
by $C\tau(|z|+B)/B$.

The resulting bounds also hold in the charts of
\eqref{eq:chartH} by Appendix~\ref{sub:chartverify}. They give
$\tau_i\tau_j |p[V_i,V_j]|\lesssim B$ for adjacent fields.
The intervening $S$ flows in the second and fourth rows
are $I+o_{C^2}(1)$, so pulling a scaled field back through
them changes it by $o_{C^1}(1)$.

\subsection{Selected ends in a partial interval}\label{sub:partverify}
In Step~2 of Lemma~\ref{lem:outcount} fix an order of
$d=l_j$ and a value $h=h_j>0$. We bound the number
of selected ends in a single $V$ interval or part thereof.
At most one selected end there faces $H$. At every other
one the next letter $k\in V$ satisfies $h_k\le h$ since
$d_k=O(d)$, and, writing $\ell_m=\lim L_m/G$ at the joint,
\[
 C_j+\ell_j=C_k+\ell_k,\qquad \ell_j>0 .
\]
If $h_k<h$, then $\ell_k=0$ and $\ell_j$ is a positive
difference of two field coefficients. If $h_k=h$, then
$\ell_k\ge K_0\ell_j>2\ell_j$ and
$C_j-C_k\le\ell_k\le2(C_j-C_k)$. Thus at least one
side with order $h$ has its limiting amount ratio
in a fixed compact subinterval of $(0,\infty)$, using
the finite list of positive differences. With no such
difference these joints cannot occur. In chronological
order along this $V$ interval, the amount ratios of equal
$h$ at distinct occurrences increase by at least the
factor $K_0$ in the limit, because $r$ changes by a factor
$1+o(1)$ and $Y^{1-b}$ does not decrease up to such factors.
A single occurrence can account for at most two joints.
Writing $m_+,M_+$ for the least and greatest positive
differences, the compact interval can be taken to be
$[m_+,2M_+]$. Hence one partial interval contributes at most
\[
 C_{\rm part}=1+2\big(1+\lceil\log_2(2M_+/m_+)\rceil\big)
\]
selected ends of the given order and $h$. Take $C_{\rm part}=1$
if there is no positive difference.

\subsection{Subdivision by the order of the radius}\label{sub:gridverify}
For \eqref{eq:grid} the finite list of ratios has minimum
$\theta>1$. Use $(0,c_*/2)$ and divide $[c_*/2,1]$
geometrically with ratio $\sqrt\theta$, shortening the
last interval and assigning each internal endpoint to
the interval on its right.
If all $h_j=0$ we need no subdivision. Each internal division
point separates the cycles below it from those at or above
it, since $\alpha$ is nondecreasing.
Removing at most two cycles at each division suffices to
leave runs of whole cycles, one of which can be arbitrarily
long.
Thus when either end satisfies $\alpha\ge c_*$ from \eqref{eq:pressure}, $\alpha_s/\alpha_l$ is smaller than every
ratio in \eqref{eq:grid}.

\section{The radial chart and the differentiated flows}\label{app:radial}
During a large decrease of radius, estimates on a box
bounded away from the axis need not reach the next
segment. We use \eqref{eq:absolute} first for the chart
and then for the flows used in Lemma~\ref{lem:radial-second}.

\subsection{The change of transverse coordinates}\label{sub:chartverify}
We prove \eqref{eq:chartH} with derivatives and compare
the transformed velocities. Start in old coordinates at $(0,Y,0)$. On the box
$|r'|\le 2r$, $|Y'|\le 3Y$, all monomials of
$r g_i(r',Y',0)$ have absolute sum $o(G)$ by
\eqref{eq:Azero}, \eqref{eq:AC} and \eqref{eq:absolute}. The nonnegative powers
of $r',Y'$ allow the box to extend to both axes.
Also $r f_i(r',Y',0)=o(Y)$ there. The terms depending on
height have bounded first derivatives. Integrating the
transverse equations divided by $u_i$ thus gives
\eqref{eq:chartH} by Gronwall's inequality, with the
second coordinate staying in the stated box. The same
estimates hold with weighted derivatives through any
fixed order. For example all absolute series bounds hold
on the complex boxes with these radii. Integrating on
straight segments from $0$ to the complex first coordinate
gives the same bounds on the differences for initial
second coordinate of modulus at most $2Y$. Cauchy's
estimates on smaller boxes give the derivative bounds.
The derivative of the inverse change in the height
variable has last two components $O(r),1+O(r)$, since
the change is the identity at $r=0$.

In particular the estimates on the plane speeds in
\eqref{eq:movement} persist. To see the leading terms
in the new chart, write the old last two coordinates
as $(Y+\phi,z+\psi)$ and evaluate at $z=0$ in the new
chart. The new transverse components solve
\[
 \begin{pmatrix}1+\phi_Y&\phi_z\\
                 \psi_Y&1+\psi_z\end{pmatrix}
 \binom{f_{\rm new}}{g_{\rm new}}
 =
 \binom{f_{\rm old}-u\phi_r}{g_{\rm old}-u\psi_r}.
\]
In this formula $r\phi_r,Y\phi_Y=o(Y)$ and
$r\psi_r,Y\psi_Y=o(G)$ by \eqref{eq:chartH}.
For $m\in V$ multiply by $l_m$. Since $l_m u_m=o(r)$,
the radial errors are $o(Y),o(G)$ respectively.
The old transverse entries at the changed argument
are $Y+o(Y),C_mG+o(G)$ after this multiplication,
by \eqref{eq:chartH} and the leading series.
The term $\psi_Y\,l_m f_{\rm new}$ is $o(G/Y)O(Y)=o(G)$.
The inverse matrix is bounded with $\phi_z,\psi_z=O(r)$.
Thus the two leading terms persist.
For $m\in H$ multiply by $r$ to get $o(Y),o(G)$
respectively. For $m\in S$, $u_m=O(r)$ and the old
transverse entries are $O(Y)$ at the changed argument,
so both new entries are $O(Y)$. These comparisons at
height zero hold with weighted derivatives. At actual
height the error before multiplying is $O(|z|)$, which
suffices by \eqref{eq:movement}. Thus the argument for
\eqref{eq:Sconn} applies in these finitely many charts.
We retain cycles on which all the required connections
satisfy that estimate. The plane differential at zero
still annihilates the original vertical vector, which
in this chart has components $(0,0,1)$ at zero.

\subsection{Control of two derivatives in the duration variables}\label{sub:flowverify}
We justify the $C^2$ estimates in
\eqref{eq:extj}--\eqref{eq:extk}. For the extensions at the
two ends use the respective radii $r_l,r_s$, together
with $Y_l,N'$ where $N'=M+E_*$. With $m=j,k$, the
scaled height component is given by \eqref{eq:frozenF}
divided by $N'$, with $|F_m|/N'=O(1)$ by
\eqref{eq:bridgeM} and \eqref{eq:bridgeS}. Replacing $Y_s$
by $Y_l$ in the coordinate unit changes the expression
by $o_{C^2}(1)$. On a bounded height box the terms
containing height in the last two scaled velocities
are $O_{C^2}(l_m N'/Y_l)$ and $O_{C^2}(l_m)$ respectively.
For each intervening radial segment, \eqref{eq:xg}
applies on its entire scaled box with initial radius $x_0$.
As $R_l=o(M)$, the height velocity at height zero there
is $o(M/N')$, and the terms involving height are
$O_{C^2}(x_0 N'/Y_l)$ and $O_{C^2}(x_0)$.
The $S$ segments have unit time scale and bounded scaled
fields through two derivatives by \eqref{eq:Sconn},
\eqref{eq:bridgeprop} and the individual series bound for
$g_m$ as in Appendix~\ref{sub:switchunits}.

For a scaled field $W$ the flow $\Phi_t$ has derivatives
$A=D\Phi_t$, $B=D^2\Phi_t$ in its starting point, satisfying
\[
 \dot A=DW(\Phi_t)A,\qquad
 \dot B=DW(\Phi_t)B+D^2W(\Phi_t)[A,A],
 \qquad (A,B)(0)=(I,0).
\]
On bounded scaled times these equations and the flow
equation give convergence through two derivatives, including
time derivatives, when the fields converge in $C^2$.
We use slightly larger boxes for the unperturbed flow
and shrink the parameter neighborhood to stay inside.
For $S$ the times tend to zero and are held fixed, so
$\Phi_t-I=o_{C^2}(1)$ with respect to the starting point.

At a radial segment the equation for the terminal radius
in units $x_0$ has the form $F(v,u,t/x_0)=0$. Its derivative
in the last variable tends to $-U_m\ne0$ and its right hand
side in \eqref{eq:restore} has bounded derivatives.
In the implicit solution, the first derivatives divide
by this same nonvanishing derivative. The second derivatives
also divide by it, with numerators containing only bounded
first derivatives and second derivatives of $F$.
The transverse increments tend to zero in $C^2$ after
substitution. The exact terminal radius condition resets
the unit before the next segment. Thus the same estimates
apply inductively, on a fixed neighborhood for the finite
list. No uniformity over the length of the list is used.

\section*{Use of artificial intelligence}
GPT-6.3 Astra assisted with the research, including the development
of the proof and the analysis of its estimates, and with drafting
and revising the manuscript. In a separate reading of an earlier
version, GPT-6.3 Astra reconstructed the arguments for both
conclusions of Theorem~\ref{thm:main}. That reading checked the
hypotheses and uses of auxiliary results and examined in detail
the second variation and the comparison of competing paths across
different scales. No formal verification is claimed.

\end{document}